\pdfoutput=1
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hyphens]{url}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Supercongruences for factorial blocks at complex multiplication parameters},
  pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathcal A}
\newcommand{\Fr}{\mathfrak F}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\dd}{\mathrm d}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\renewcommand{\epsilon}{\varepsilon}
\begin{document}
\begingroup
\setbox0=\hbox{\normalfont\small\rmfamily X\textsc{X}\texttt{X}\textit{X}\textbf{X} \(X_1^2\)
 \footnotesize X\textsc{X}\textit{X}\texttt{X} \(X_1^2\)
 \scriptsize X\textsc{X}\textit{X}\texttt{X} \(X_1^2\)}
\endgroup

\title[Supercongruences for factorial blocks]{Supercongruences for factorial blocks at complex multiplication parameters}

\author{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}

\date{December 9, 2026}
\subjclass[2020]{Primary 11A07, 11B65; Secondary 11G15, 11S80, 33C20}
\keywords{Supercongruence, hypergeometric series, complex multiplication, Frobenius structure, Ramanujan-type series, isogeny}

\begin{abstract}
We study weighted sums of central binomial cubes at bases $1$ and $4096$ and of quartic multinomial coefficients at base $81$. For every prime $p>7$ the normalized blocks of length $p^a$ satisfy a one-step congruence modulo $p^{2a+2}$ at every offset. We compute the inert quadratic and cubic moments modulo $p^2$ in terms of a single binomial sum. Together with the split evaluations these results prove Z.-H. Sun's Conjectures~2.20 and~2.21 and correct the denominator in the false split cubic clause of Conjecture~2.22. A rank-four extension of the transfer operator detects when the block exponent increases to $3a+3$. We obtain this exponent at base $81$ for every prime other than $3$, and prove the complete-sum, half-sum and denominator assertions of Z.-W. Sun's Conjecture~5.3. For central binomial cubes with weight $21n+8$ we prove both parts of his Conjecture~21, including multipliers with carries. At base $648$ a comparison at a pole of the quartic parameter gives the Euler-number congruence for all primes $p>3$ and all positive multipliers.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}
Conjectures 2.20--2.24 of Z.-H. Sun \cite{Sun} concern five hypergeometric parameters whose fibres are elliptic curves with complex multiplication by an order of $\Q(\sqrt{-7})$. The two parameters of Conjectures 2.23 and 2.24 are treated in \cite{SDT}. The remaining three are treated below by the same method: their affine weights satisfy the one-step block congruence at every height and every offset (Theorem~\ref{th:onestep}), and their quadratic and cubic moments are evaluated at inert primes (Theorem~\ref{th:inert}). Combined with Sun's split-prime work, these calculations prove Conjectures 2.20 and 2.21 and the corrected Conjecture 2.22 (Corollary~\ref{cor:sunconj}).

A refinement of the block law, combined with separate endpoint calculations, settles three conjectures of Z.-W. Sun on Ramanujan-type series. At base $81$ it proves all assertions of \cite[Conjecture~5.3]{ZWSun} (Theorem~\ref{th:intro81}); for the central binomial cube with weight $21n+8$ it proves both parts of \cite[Conjecture~21]{SunOpen2019} (Theorem~\ref{th:intro-cube}); at base $648$ it supplies the residue identity behind the Euler-number congruence of \cite[Conjecture~1.1]{EulerSun} and \cite[Conjecture~23]{SunOpen2019} (Theorem~\ref{th:intro648}).

\subsection{Notation}
The notation of \cite{SDT} is kept, and the part of it that is needed is recalled first. Unless another range is specified, $p>7$ is prime. We write $\Q_p$ for the field of $p$-adic numbers, $\Z_p$ for its valuation ring and $\F_p$ for the residue field. Normalize $v_p(p)=1$ and set $v_p(0)=+\infty$. A bar denotes reduction modulo $p$. For odd $p$, $\leg{b}{p}$ is the Legendre symbol, with value zero when $p\mid b$. A congruence of quotients modulo $p^j$ means that their difference lies in $p^j\Z_p$ after division in $\Q_p$. Two of the four elliptic signatures of \cite{SDT} occur: for $d\in\{2,4\}$ and integers $n\ge0$ put
\[
 g_n=\binom{2n}{n}^{3}\quad(d=2,\ N=64),\qquad
 g_n=\frac{(4n)!}{(n!)^{4}}=\binom{2n}{n}^{2}\binom{4n}{2n}\quad(d=4,\ N=256),
\]
and $\sigma_2=1/4$, $\sigma_4=3/16$, so that $g_{n+1}/g_n=N(n+\tfrac12)(n^2+n+\sigma_d)/(n+1)^3$. For $w\in\Z_p^\times$ write $z=Nw$; the point $w$ is \emph{regular} if $1-Nw$ is a unit. Put $\mathsf H_p(w)=\sum_{r=0}^{p-1}g_rw^r$, and call the residue $\bar w$ a \emph{double Hasse root} if $\mathsf H_p$ and its derivative vanish at $\bar w$ modulo $p$. Let $\omega$ be the root of unity of order dividing $p-1$ that is congruent to $w$ modulo $p$, and for $\varkappa\in 1+p\Z_p$ (in $1+4\Z_2$ when $p=2$) let $U_\varkappa(x)=\varkappa^x=\exp(x\log\varkappa)$; multiplication by this series is also denoted by $U_\varkappa$. For an affine weight $f(x)=\lambda_1x+\lambda_0$ with $\lambda_0,\lambda_1\in\Z_p$ put $\widetilde f=U_{w/\omega}f$ and, for integers $a,m\ge0$,
\begin{equation}\label{eq:block}
 I_{a,m}=\sum_{mp^a\le n<(m+1)p^a}g_nw^nf(n),\qquad B_a(m)=\frac{I_{a,m}}{p^a g_m\omega^m}.
\end{equation}
The number $a$ is the \emph{height} of the block and $m$ its \emph{offset}. These are the blocks of \cite[equation~(1.1)]{SDT}. The letter $\Lambda$ always denotes $\log(w/\omega)\in p\Z_p$, so that $\widetilde f(x)=e^{\Lambda x}f(x)$; the series called $\Lambda$ in \cite{SDT} is not used below.

The three parameters are indexed by the base $\beta\in\{1,4096,81\}$ of Sun's sums, with $w=1/\beta$:
\begin{equation}\label{eq:table}
\begin{array}{c|c|c|c|c|c|c}
 \beta& d& z=N/\beta& 1-z& f_\beta(x)&\chi_\beta&\text{conjecture of \cite{Sun}}\\\hline
 1&2&64&-63&21x+8&1&2.20\\[2pt]
 4096&2&1/64&63/64&42x+5&\leg{-1}{p}&2.21\\[2pt]
 81&4&256/81&-175/81&35x+8&1&2.22
\end{array}
\end{equation}
Since $63=3^2\cdot7$ and $175=5^2\cdot7$, each $w=1/\beta$ is a regular unit for every $p>7$. A prime $p>7$ is called \emph{inert} if $p\bmod7\in\{3,5,6\}$ and \emph{split} if $p\bmod7\in\{1,2,4\}$; in the second case $p=x_7^2+7y_7^2$ with integers $x_7,y_7$. Following Sun, put
\[
 R_7(p)=\sum_{k=0}^{(p-1)/2}\frac{1}{k+1}\binom{2k}{k}^{3}.
\]
For $j\ge0$ the \emph{moments} of base $\beta$ are
\[
 S_{\beta,j}=\sum_{k=0}^{p-1}k^{j}\,\frac{g_k}{\beta^{k}},
\]
with $0^0=1$ in the zeroth moment and $g_k$ of signature $d=2$ for $\beta\in\{1,4096\}$ and of signature $d=4$ for $\beta=81$. For $d=2$ and $(p-1)/2<k<p$ the integer $\binom{2k}{k}$ is divisible by $p$, so $g_k\in p^3\Z$; hence, modulo $p^3$, the sums $S_{1,j}$ and $S_{4096,j}$ may be stopped at $k=(p-1)/2$. Conjecture~2.21 uses the half range and Conjecture~2.20 the full range.

\subsection{The one-step law}
The first result is the analogue of \cite[Theorem~D]{SDT} for the three affine weights of \eqref{eq:table}.
\begin{introtheorem}[One step at every height]\label{th:onestep}
Let $p>7$ be a prime and let $\beta\in\{1,4096,81\}$. Form the blocks \eqref{eq:block} with $w=1/\beta$, the factorial ratio $g_n$ of the signature in \eqref{eq:table}, and $f=f_\beta$. Then $B_a(m)\in\Z_p$ for all $a,m\ge0$, and
\begin{equation}\label{eq:step}
 B_{a+1}(m)\equiv\chi_\beta\,B_a(m)\pmod{p^{2a+2}}\qquad(a,m\ge0).
\end{equation}
In particular, for every $a\ge0$,
\begin{equation}\label{eq:dwork}
 \sum_{n=0}^{p^{a+1}-1}f_\beta(n)\frac{g_n}{\beta^n}\equiv\chi_\beta\,p\sum_{n=0}^{p^{a}-1}f_\beta(n)\frac{g_n}{\beta^n}\pmod{p^{3a+3}},
 \qquad
 I_{a,0}\equiv f_\beta(0)\,\chi_\beta^{a}\,p^{a}\pmod{p^{a+2}}.
\end{equation}
\end{introtheorem}
At $a=0$ the first congruence in \eqref{eq:dwork} reads $\sum_{n<p}f_\beta(n)g_n\beta^{-n}\equiv f_\beta(0)\chi_\beta\,p\pmod{p^3}$. For $\beta=1$ this is due to Z.-W. Sun \cite{ZWSun}, in the form recalled in \cite[proof of Theorem~3.1]{SunSplit}. For $\beta=4096$ the half truncation is (K.2) of van Hamme, proved modulo $p^4$ by Osburn and Zudilin \cite{OZ}. Its tail vanishes modulo $p^3$ term by term, so it gives the full sum at that precision. At $p=11$ the half sum is $14586$ and the full sum is $1276$ modulo $14641$, showing why the fourth digit cannot be transferred this way. For $\beta=81$ it is due to Sun at split primes \cite[Theorem~5.2]{SunSplit}; at inert primes Theorem~\ref{th:onestep} raises the known modulus $p^2$ to $p^3$. For the $p^2$ input see the marked derivative $8/35$ in \cite[Section~2]{Five} and the discussion of arguments of absolute value at least one in \cite[Remark~2 after Theorem~1]{Chisholm}. Remark~\ref{rem:height-one} specifies how the height-one input enters the proof. For $21k+8$, Zhang--Zhang--Wu \cite{ZZW} also give a stronger congruence for initial sums at every height; Section~\ref{sec:open} uses it to handle arbitrary normalized blocks. The content of Theorem~\ref{th:onestep} is the relative precision $p^{2a+2}$ at every height $a$ and every offset $m$, at inert as well as split primes. The first congruence in \eqref{eq:dwork} has the shape of the Dwork-type supercongruences conjectured by Swisher for the series of van Hamme \cite{Swisher} and proved in several cases by Guo and Zudilin \cite{GuoZudilin}; the truncations here are at $p^{a}$.

\subsection{Inert moments}
The second result evaluates the first four moments at inert primes in terms of the single sum $R_7(p)$.
\begin{introtheorem}[Inert moments]\label{th:inert}
Let $p>7$ be a prime with $p\bmod7\in\{3,5,6\}$. For each $\beta\in\{1,4096,81\}$ one has $S_{\beta,0}\equiv0\pmod{p^2}$, and, modulo $p^2$,
\begin{equation}\label{eq:inert-table}
\begin{array}{c|l|l|l}
 \beta&\chi_\beta S_{\beta,1}&\chi_\beta S_{\beta,2}&\chi_\beta S_{\beta,3}\\\hline
\rule{0pt}{19pt} 1&\dfrac{8}{21}\,p&\dfrac{8}{63}R_7(p)-\dfrac{256}{1323}\,p&-\dfrac{256}{1323}R_7(p)+\dfrac{128}{27783}\,p\\[10pt]
 4096&\dfrac{5}{42}\,p&\dfrac{8}{63}R_7(p)+\dfrac{349}{2646}\,p&\dfrac{4}{1323}R_7(p)+\dfrac{1013}{222264}\,p\\[10pt]
 81&\dfrac{8}{35}\,p&\dfrac{36}{175}R_7(p)+\dfrac{96}{6125}\,p&-\dfrac{13824}{30625}R_7(p)-\dfrac{283264}{1071875}\,p
\end{array}
\end{equation}
Here $\chi_1=\chi_{81}=1$ and $\chi_{4096}=\leg{-1}{p}=(-1)^{(p-1)/2}$.
\end{introtheorem}
The entries in the columns of $S_{\beta,2}$ and $S_{\beta,3}$ are the right sides of the inert clauses of \cite[Conjectures~2.20, 2.21 and 2.22]{Sun}. The three rows have different status. In the row $\beta=1$ the sum $R_7(p)$ is the sum with weight $1/(k+1)$ of the same series, and the two clauses follow from Sun's finite-difference identities \cite[Theorem~2.2]{SunSplit} together with two published congruences: $S_{1,0}\equiv0\pmod{p^2}$ \cite[Theorem~3.2]{SunII} and the congruence of Z.-W. Sun for the weight $21k+8$ quoted above. That row is therefore not claimed as new; it is included because the proof is uniform and because it is the row that defines the common Frobenius coefficient. In the rows $\beta=4096$ and $\beta=81$ the same identities express the moments through the sums $\sum_kg_k\beta^{-k}/(k+1)$ of those series, and the theorem amounts to the following evaluation of these sums in terms of $R_7(p)$, which relates different fibres.
\begin{introcorollary}[The sums with weight $1/(k+1)$]\label{cor:omega}
Let $p>7$ be a prime with $p\bmod7\in\{3,5,6\}$. Then, modulo $p^2$,
\[
 \sum_{k=0}^{p-2}\frac{\binom{2k}{k}^{3}}{4096^{k}(k+1)}\equiv-\leg{-1}{p}\big(64R_7(p)+66\,p\big),
 \qquad
 \sum_{k=0}^{p-2}\frac{\binom{2k}{k}^{2}\binom{4k}{2k}}{81^{k}(k+1)}\equiv\frac32R_7(p)+\frac43\,p .
\]
\end{introcorollary}
\begin{introcorollary}[Sun's Conjectures 2.20, 2.21 and 2.22]\label{cor:sunconj}
Conjectures~2.20 and~2.21 of \cite{Sun} hold for $p\ne2,3,7$. Conjecture~2.22 as printed is false. Replacing $1071785$ by $1071875=5^5\cdot7^3$ in its split cubic clause gives a true statement throughout its domain $p>7$. The inert clauses of Conjectures~2.21 and~2.22 are Theorem~\ref{th:inert}. The split clauses are due to Sun: for Conjectures~2.20 and~2.21 they are \cite[Theorem~3.1]{SunSplit}, and for Conjecture~2.22 they follow from \cite[Theorem~5.2]{SunSplit} and \cite[Theorem~1.8]{SunYeSplit} by Sun's finite-difference identities (Proposition~\ref{prop:split222}).
\end{introcorollary}
The denominator of the cubic split clause of Conjecture~2.22 is printed as $1071785$ in \cite{Sun}; the value $1071875$ is the one produced by the identities and it agrees with the denominator of the inert clause. The prime $p=5$, which is inert and belongs to the domains of Conjectures~2.20 and~2.21, is checked directly in Section~\ref{sec:split}.

\subsection{Base \texorpdfstring{$81$}{81} and Z.-W. Sun's Conjecture 5.3}
At base $81$ the one-step law of Theorem~\ref{th:onestep} gains $a+1$ digits at height $a$, and the two height-one evaluations predicted by Z.-W. Sun in 2011 propagate to every multiplier and height. For the quartic sums below put $g_k=(4k)!/(k!)^4$, $C_n=\binom{2n}n$,
\[
 S(n)=\sum_{k=0}^{n-1}(35k+8)\frac{g_k}{81^k}\quad(n\ge1),\qquad
 V(n)=\sum_{k=0}^{(n-1)/2}(35k+8)\frac{g_k}{81^k}\quad(n\ge1\text{ odd}),
\]
$\mathcal B_j$ are the Bernoulli numbers, $t/(e^t-1)=\sum_j\mathcal B_jt^j/j!$, and $q_p(3)=(3^{p-1}-1)/p$.
\begin{introtheorem}[Base $81$]\label{th:intro81}
\begin{enumerate}
\item For every prime $p\nmid81$ the normalized blocks \eqref{eq:block} with $w=1/81$ and $f(x)=35x+8$ \textup{(}with $\omega=1$ at $p=2$\textup{)} satisfy $B_a(m)\in\Z_p$ and $B_{a+1}(m)\equiv B_a(m)\pmod{p^{3a+3}}$ for all $a,m\ge0$.
\item For every prime $p>3$ and every $n\ge1$ the quotient $(S(pn)-pS(n))/(p^4n^4g_n81^{-n})$ lies in $\Z_p$ and is congruent to $52\mathcal B_{p-3}$ modulo $p$. In particular
\[
 \frac{S(p^a)}{p^a}\equiv8+\frac{416}{27}p^3\mathcal B_{p-3}\pmod{p^4}\qquad(a\ge1).
\]
\item For every prime $p>3$, every odd $n\ge1$ and $m=(n-1)/2$ the quotient $(V(pn)-pV(n))/(p^2n(2n-1)g_m)$ lies in $\Z_p$ and is congruent to $8\cdot81^{-m}q_p(3)$ modulo $p$. In particular $V(p^a)/p^a\equiv8\cdot3^{p-1}\pmod{p^2}$ for every $a\ge1$.
\item For every $n\ge1$ put $\mathsf T_n=\sum_{k=0}^{n-1}(35k+8)g_k81^{n-1-k}/(4n(2n+1)C_n)$. In lowest terms the denominator of $\mathsf T_n$ is $3$ if $2n+1$ is a power of $3$, and $1$ otherwise.
\end{enumerate}
\end{introtheorem}
Parts (2)--(4) are the three assertions of \cite[Conjecture~5.3]{ZWSun}, with the multiplier forms in (2) and (3) strengthening the prime-power evaluations, and parts (2) and (3) also give \cite[Conjecture~29(ii)]{SunOpen2019}. For $a=m=0$ part (1) gives $S(p)\equiv8p\pmod{p^4}$; modulo $p^3$ this congruence is due to Sun at split primes \cite[Theorem~5.2]{SunSplit} and is Theorem~\ref{th:onestep} at inert primes. Part (1) improves the modulus $p^{2a+2}$ of that theorem to $p^{3a+3}$ and extends it to $p=2,5,7$. Remark~\ref{rem:two-bernoulli} compares the normalized and unnormalized forms of (2). The proofs are Theorem~\ref{th:exact81} and Corollary~\ref{cor:unit-primes-81} for (1), Theorem~\ref{th:quartic-complete-wz-five} and Corollary~\ref{cor:quartic-complete-all-heights} for (2), Theorem~\ref{th:quartic-inverse-wz-half} and Corollary~\ref{cor:wz-half-all-odd-towers} for (3), and Theorem~\ref{th:integer-all} for (4). At $p=2$ Theorem~\ref{th:binary-full-step} gives the exact valuations.

\subsection{The central binomial cube with weight \texorpdfstring{$21n+8$}{21n+8}}
Base one is the parameter of Conjecture~2.20. Its affine weight is also the subject of Z.-W. Sun's Conjecture~21 in \cite{SunOpen2019}, which concerns every multiplier and the half truncations. Put $H_0=0$, $H_j=\sum_{i=1}^j 1/i$ for $j\ge1$, and $h_p=H_{p-1}/p^2$. Define the Euler numbers by $\operatorname{sech}t=\sum_{j\ge0}E_jt^j/j!$. For integers $a\ge0$, $M,n\ge1$ write
\[
 W_a(M)=\sum_{0\le n<Mp^a}(21n+8)\binom{2n}n^3,\qquad V_1(n)=\sum_{k=0}^{(n-1)/2}(21k+8)\binom{2k}k^3\quad(n\text{ odd}).
\]
\begin{introtheorem}[The central binomial cube]\label{th:intro-cube}
\begin{enumerate}
\item For every prime $p>7$ and all $M\ge1$, $a\ge0$,
\[
 \frac{W_{a+1}(M)-pW_a(M)}{M^4p^{4a+4}\binom{2Mp^a}{Mp^a}^{3}}\equiv-6h_p\pmod{p^2}.
\]
\item For every prime $p\ne2,5$ and every integer $n\ge1$,
\[
 \frac{W_1(n)-pW_0(n)}{(pn)^4\binom{2n}{n}^{3}}\equiv-6h_p\pmod{p^2}.
\]
This is \cite[Conjecture~21(i)]{SunOpen2019}. At $p=3$ the product $-6h_3$ equals $-1$ although $h_3$ itself is not integral.
\item For every prime $p>3$, every odd $n\ge1$ and $m=(n-1)/2$,
\[
 \frac{V_1(pn)-pV_1(n)}{(pn)^3\binom{2m}m^3}\equiv32\leg{-1}{p}E_{p-3}\pmod p,
\]
which is \cite[Conjecture~21(ii)]{SunOpen2019}.
\end{enumerate}
\end{introtheorem}
Part (1) removes the central-binomial unit hypothesis of Zhang, Zhang and Wu \cite[Theorem~1]{ZZW}; it is Theorem~\ref{th:all-multipliers}. Part (2) follows from (1) at $a=0$, Theorem~\ref{th:cubic-three} at $3$ and Section~\ref{sec:exceptional-bernoulli-digits} at $7$. Part (3) is Theorem~\ref{th:odd-half}. At $p=5$, which Sun's statement omits, Section~\ref{sec:exceptional-bernoulli-digits} gives the corrected residue. Theorem~\ref{th:harmonic-mult} proves the harmonic congruence \cite[Eq.~(42)]{SunHarmonic} for the same weight.

\subsection{Base \texorpdfstring{$648$}{648}}
The quartic series at base $648$ with weight $7k+1$ carries an Euler-number term at the fourth digit. The companion article \cite{SDT} proves its affine one-step law at every prime $p>7$, reduces the full-multiplier congruence to a single residue, and treats $p=5,7$ directly; the identity below evaluates that residue.
\begin{introtheorem}[Base $648$]\label{th:intro648}
Let $g_n=(4n)!/(n!)^4$, $W(n)=\sum_{k=0}^{n-1}(7k+1)g_k/648^k$ and $\chi=(-1)^{(p-1)/2}$. For every prime $p>3$ and every $n\ge1$ the number
\[
 \mathfrak e_p(n)=\frac{648^{n-1}(W(pn)-\chi pW(n))}{(pn)^3g_n}
\]
lies in $\Z_p$ and satisfies $\mathfrak e_p(n)\equiv-\tfrac{5}{72}E_{p-3}\pmod p$.
In particular $W(p)\equiv\chi p-\tfrac53p^3E_{p-3}\pmod{p^4}$ for every prime $p>3$, including $p=149$.
\end{introtheorem}
This proves \cite[Conjecture~1.1, Eq.~(1.4)]{EulerSun}, \cite[Conjecture~23, Eq.~(2.24)]{SunOpen2019} and the affine clause of \cite[Conjecture~2.6]{Sun}. Corollary~\ref{cor:sun-mult} gives the reduction to multiplier one for $p>7$. Theorem~\ref{th:euler-cusp} then relates the residue at base $648$ to the one at base $-8$ evaluated by Chen, Xie and He \cite{CXH}. Corollary~\ref{cor:euler-all-primes} completes the proof using \cite[Theorem~9.7 and Proposition~A.1]{SDT}. Corollary~9.8 of \cite{SDT} is a consequence of this comparison and is never used here.

\subsection{Relation to earlier manuscripts}
The arithmetic content overlaps with three earlier manuscripts. Section~5 of \cite{R11} already settles 2.20 and 2.21. The reciprocal sums of Corollary~\ref{cor:omega} and the inert closed form for $R_7\bmod p$ are Theorem~1 of \cite{Five}. The failure of printed 2.22 and the corrected split cubic are Theorems~1--2 of \cite{Counter}. The proofs below give a marked de Rham derivation and the additional block arithmetic of Section~\ref{sec:open}.

\subsection{Method of proof}\label{subsec:method}
The proofs have four layers. Figure~\ref{fig:dependencies} records which statement uses which, and which of the statements \ref{F:blocks}--\ref{F:odd} taken from \cite{SDT} enter each step.

\smallskip\noindent\emph{From digits to a three-dimensional quotient.}
Let $\A=\Z_p\langle x\rangle$ consist of the power series whose coefficients tend to zero in $\Z_p$. For $0\le r<p$, let $\Phi_r$ interpolate $\Phi_r(m)=g_{pm+r}/g_m$ at integers $m\ge0$ as in \cite[Section~3]{SDT}. For $t\in\Z_p$ and $P\in\A$ the two operators are
\[
 (T_tP)(x)=\sum_{r=0}^{p-1}t^r\Phi_r(x)P(px+r),\qquad
 (K_tP)(x)=x^3P(x)-Nt\,\mathcal H(x)P(x+1),
\]
where $\mathcal H(x)=(x+\tfrac12)(x^2+x+\sigma_d)$. Iteration gives $B_a(m)=p^{-a}(T_\omega^a\widetilde f)(m)$ by \ref{F:blocks}. At a regular unit $w$, reduction modulo $K_w\A$ leaves a unique polynomial of degree at most two. The map $T_w$ from this quotient to the one at $w^p$ has matrix $\Fr(w)$ in the monomial bases, with coefficients written as rows \ref{F:kernel}, \ref{F:frob}. Parallel transport back to $w$ gives the closed Frobenius $F_{\rm cl}(w)$ of \ref{F:closed}. The underlying differential equation is a symmetric square \ref{F:families}. The product of the two eigenlines of the elliptic endomorphism in \ref{F:mixed} gives a Frobenius eigenline, called the mixed line. An affine weight spanning this line yields the one-step law by \ref{F:eigen} and Proposition~\ref{prop:regular}.

\smallskip\noindent\emph{The three fibres and Theorems~\ref{th:onestep} and~\ref{th:inert}.} For each base $\beta$ the two eigenlines are made explicit (Section~\ref{sec:fibres}). The fibres of base $1$ and $81$ are models of the curve with $j$-invariant $-3375$ of \ref{F:cm}; the fibre of base $4096$ is related to it by an isogeny of degree two, written with V\'elu's formulas (Lemmas~\ref{lem:velu} and~\ref{lem:b-fibre}). In each case the row of the weight $f_\beta$ spans the mixed line (Lemma~\ref{lem:rows} and the table \eqref{eq:data}). The closed Frobenius is then computed in the basis of the two squares and the product of the eigenclasses (Lemma~\ref{lem:marked}): the product has an eigenvalue $\gamma$, and at inert primes the two squares are interchanged, with one coefficient $\Theta_\beta$. Naturality of the crystalline map \ref{F:xi} shows that $\Theta_\beta$ does not depend on the model and is multiplied by $4/81$ along the isogeny, so that it is expressed through the coefficient $\vartheta_p$ of \ref{F:theta} (Lemma~\ref{lem:transport}, Proposition~\ref{prop:Theta}). For Theorem~\ref{th:onestep} it remains to show $\gamma=\chi_\beta p$. At inert primes the parameter is a double Hasse root and \ref{F:eigen} gives the sign (Lemma~\ref{lem:hasse}); at split primes the determinant of $\Fr$ shows that $\gamma/p$ is a sixth root of unity, a known congruence of height one modulo $p^2$ identifies it, and Proposition~\ref{prop:regular} passes from the eigenrow to all heights. For Theorem~\ref{th:inert}, the entries of index zero of the rows of $F_{\rm cl}$ are the moments $S_{\beta,0},S_{\beta,1},S_{\beta,2}$ modulo $p^2$ (Lemma~\ref{lem:firstcol}); two finite-difference identities give the cubic moment and the sums with weight $1/(k+1)$ (Lemma~\ref{lem:findiff}, Proposition~\ref{prop:inert-general}). Corollary~\ref{cor:sunconj} adds the split clauses, which follow from the evaluations of Sun and of Sun and Ye by the same identities (Proposition~\ref{prop:split222}).

\smallskip\noindent\emph{The gain of $a+1$ digits.} Put $D_0(x)=\prod_{i\ge0}\Phi_0(p^ix)$ as in \ref{F:kernel}. For an eigenweight with eigenvalue $\gamma$ as in Proposition~\ref{prop:regular}, define $Q$ by $(T_\omega-\gamma)\widetilde f=p^3K_\omega[D_0Q]$. Theorem~\ref{conj:digit} proves existence and uniqueness. We attach the base as a subscript to distinguish these series. The error of the one-step law is $p^{2a+2}$ times the value at the offset of $K_\omega[D_0(x)Q(p^ax)]$ by \eqref{eq:obstruction}. The modulus $p^{3a+3}$ holds at all heights and offsets exactly when $Q(0)=0$ (Theorem~\ref{conj:digit}). At base one this vanishing follows from a theorem of Zhang, Zhang and Wu. The scalar $Q(0)$ is an entry of the transfer operator in the quotient of rank four of $\A$ by $K_t[x\A]$ (Lemma~\ref{lem:Q0}). Put $\mathsf L(y)=16y(1-y)^2/(1+y)^4$. On the Legendre line the systems of signature two at $z=4\tau(1-\tau)$ and of signature four at $z=\mathsf L(\tau)$ and $z=\mathsf L(1-\tau)$ are identified by an explicit gauge, and one identity between logarithmic derivatives relates the three extensions of rank four (Proposition~\ref{prop:trace}); the relation is proved over a ring of functions on the Legendre line, by a differential equation and the values at $\tau=0$. At $\tau_1=(1+3\sqrt{-7})/2$ it gives $-\tfrac29Q_{81}(0)=5Q_1(0)$, hence the modulus $p^{3a+3}$ at base $81$ (Theorem~\ref{th:exact81}).

\smallskip\noindent\emph{Complete sums, half sums and special primes.} Keeping every power of the dilation on the image of $K_\omega$ gives recurrences of every order and, at base one, the congruence for every multiplier (Theorems~\ref{th:height-recurrences}, \ref{th:height-jets} and~\ref{th:all-multipliers}). Summing the identity \eqref{eq:qdef} over the offsets telescopes to an endpoint formula for $W(pn)-\gamma W(n)$, where $W(n)=\sum_{k=0}^{n-1}g_kw^kf(k)$ (equation \eqref{eq:single-multiplier}); with it, a congruence at height one propagates to every multiplier and height once $Q(0)=0$ is known. At base $81$ a finite Wilf--Zeilberger identity gives the half sum (Theorem~\ref{th:quartic-inverse-wz-half}). For the complete sum a reflected pair first gives a central-binomial formula. A terminating transformation and Saalsch\"utz summation then give the fifth-power congruence (Theorem~\ref{th:quartic-complete-wz-five}). Section~\ref{sec:endpoints-new} propagates these evaluations. At base $648$ we first control the term of Proposition~\ref{prop:trace} whose quartic parameter has a pole at $\tau=2$. Specializing the resulting regular expression gives $Q_{648}(0)=45Q_{-8}(0)$ (Theorem~\ref{th:euler-cusp}), and the congruence of Chen, Xie and He evaluates $Q_{-8}(0)$. The primes $2$, $3$, $5$ and $7$, at which a parameter is not regular or the bounds of \cite{SDT} are not available, are treated separately in Section~\ref{sec:exceptional-closures}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font={\scriptsize\hyphenpenalty=10000 \exhyphenpenalty=10000 },
  box/.style={draw, rounded corners=1.5pt, align=center, text width=29mm, inner sep=1.8pt, minimum height=15.5mm},
  main/.style={box, very thick, fill=black!7},
  ext/.style={box, dashed},
  arr/.style={-{Stealth[length=1.7mm]}, semithick},
  x=38mm, y=-22mm]
\node[ext]  (ext)    at (0,0) {Congruences at height one\\ \cite{SunII,SunSplit,SunYeSplit,ZWSun,OZ}};
\node[box]  (fib)    at (1,0) {De Rham data of the three fibres\\ Lemmas~\ref{lem:gm}--\ref{lem:b-fibre}\\ \ref{F:families}, \ref{F:cm}, \ref{F:gm}};
\node[box]  (marked) at (2,0) {$F_{\rm cl}$ on the marked classes\\ Lemmas~\ref{lem:rows}, \ref{lem:marked}\\ \ref{F:mixed}, \ref{F:xi}};
\node[box]  (Theta)  at (3,0) {The coefficients $\Theta_\beta$\\ Lemma~\ref{lem:transport}, Prop.~\ref{prop:Theta}\\ \ref{F:theta}};
\node[box]  (reg)    at (0,1) {Eigenrow at a regular point\\ Proposition~\ref{prop:regular}\\ \ref{F:blocks}, \ref{F:kernel}, \ref{F:frob}, \ref{F:closed}};
\node[main] (thA)    at (1,1) {Theorem~\ref{th:onestep}\\ Lemma~\ref{lem:hasse}\\ \ref{F:hasse}, \ref{F:eigen}};
\node[box]  (mom)    at (2,1) {Moments from $F_{\rm cl}$\\ Lemmas~\ref{lem:firstcol}, \ref{lem:findiff}, Prop.~\ref{prop:inert-general}\\ \ref{F:blocks}--\ref{F:closed}};
\node[main] (thB)    at (3,1) {Theorem~\ref{th:inert}\\ Corollary~\ref{cor:omega}};
\node[ext]  (zzw)    at (0,2) {Zhang--Zhang--Wu \cite{ZZW}};
\node[box]  (obs)    at (1,2) {The scalar $Q(0)$; base one\\ Theorem~\ref{conj:digit}, Cor.~\ref{cor:lead-one}\\ \ref{F:small}};
\node[box]  (desc)   at (2,2) {Descent on the Legendre line\\ Lemmas~\ref{lem:rel-division}--\ref{lem:intertwine}, Prop.~\ref{prop:trace}\\ \ref{F:odd}};
\node[main] (corS)   at (3,2) {Corollary~\ref{cor:sunconj}\\ Proposition~\ref{prop:split222}};
\node[box]  (rec)    at (0,3) {Recurrences of every order\\ Theorems~\ref{th:height-recurrences}--\ref{th:all-multipliers}\\ \ref{F:kernel}, \ref{F:small}};
\node[box]  (wz)     at (1,3) {Height one at base $81$\\ Theorems~\ref{th:quartic-inverse-wz-half}, \ref{th:quartic-complete-wz-five}};
\node[box]  (th81)   at (2,3) {Base $81$ modulo $p^{3a+3}$\\ Theorem~\ref{th:exact81}};
\node[box]  (e648)   at (3,3) {Residues at $648,-8$\\ Theorem~\ref{th:euler-cusp}, Cor.~\ref{cor:euler-all-primes}\\ \cite{CXH}, \cite[Thm.~9.7]{SDT}};
\node[main] (thF)    at (0,4) {Theorem~\ref{th:intro-cube}};
\node[main] (thE)    at (1,4) {Theorem~\ref{th:intro81}};
\node[box]  (prop)   at (2,4) {Base $81$ at every multiplier and height\\ Section~\ref{sec:endpoints-new}};
\node[main] (thG)    at (3,4) {Theorem~\ref{th:intro648}};
\node[box] (exF) at (0,5) {Cubic endpoints\\ Theorems~\ref{th:odd-half}, \ref{th:cubic-three}\\ Section~\ref{sec:exceptional-bernoulli-digits}};
\node[box] (exE) at (1,5) {Quartic primes $2,5,7$\\ Corollary~\ref{cor:unit-primes-81}\\ Denominators, Thm.~\ref{th:integer-all}};
\node[box] (propE) at (2,5) {Odd multipliers\\ and exact divisors\\ Theorem~\ref{th:odd-half}, Section~\ref{sec:exceptional-closures}};
\node[ext] (exG) at (3,5) {Base $648$ at $5,7$\\ \cite[Prop.~A.1]{SDT}};
\draw[arr] (fib) -- (marked);
\draw[arr] (marked) -- (Theta);
\draw[arr] ([xshift=-4mm]ext.south east) -- ([xshift=4mm]thA.north west);
\draw[arr] ([xshift=4mm]marked.south west) -- ([xshift=-4mm]thA.north east);
\draw[arr] (marked) -- (mom);
\draw[arr] ([xshift=4mm]Theta.south west) -- ([xshift=-4mm]mom.north east);
\draw[arr] (reg) -- (thA);
\draw[arr] (thA) -- (mom);
\draw[arr] (mom) -- (thB);
\draw[arr] ([xshift=-4mm]reg.south east) -- ([xshift=4mm]obs.north west);
\draw[arr] (thA) -- (obs);
\draw[arr] ([xshift=-4mm]thA.south east) -- ([xshift=4mm]desc.north west);
\draw[arr] ([xshift=-4mm]mom.south east) -- ([xshift=4mm]corS.north west);
\draw[arr] (thB) -- (corS);
\draw[arr] (zzw) -- (obs);
\draw[arr] (obs) -- (desc);
\draw[arr] (zzw) -- (rec);
\draw[arr] ([xshift=4mm]obs.south west) -- ([xshift=-4mm]rec.north east);
\draw[arr] (desc) -- (th81);
\draw[arr] ([xshift=-4mm]desc.south east) -- ([xshift=4mm]e648.north west);
\draw[arr] (rec) -- (thF);
\draw[arr] (th81) -- (prop);
\draw[arr] ([xshift=-4mm]wz.south east) -- ([xshift=4mm]prop.north west);
\draw[arr] (exF) -- (thF);
\draw[arr] (exE) -- (thE);
\draw[arr] (propE) -- (prop);
\draw[arr] (exG) -- (thG);
\draw[arr] (prop) -- (thE);
\draw[arr] (e648) -- (thG);
\end{tikzpicture}
\caption{Reading paths to Theorems A, B, E, F, G and Corollaries C, D (shaded). Arrows point from inputs to conclusions. Dashed boxes indicate external results. References \ref{F:blocks}--\ref{F:odd} identify the inputs from \cite{SDT} collected in Section~\ref{sec:facts}. The bottom row supplies the endpoint and exceptional-prime arguments. The split clauses of Corollary~\ref{cor:sunconj} also use \cite{SunSplit,SunYeSplit}.}\label{fig:dependencies}
\end{figure}

\subsection{Organization}
Section~\ref{sec:facts} lists the statements of \cite{SDT} that are used. Sections~\ref{sec:fibres} and~\ref{sec:frob} compute the de Rham data of the three fibres and the closed Frobenius on the marked classes. Section~\ref{sec:onestep} proves Theorem~\ref{th:onestep}, Section~\ref{sec:moments} proves Theorem~\ref{th:inert} and Corollary~\ref{cor:omega}, and Section~\ref{sec:split} proves Corollary~\ref{cor:sunconj}; Section~\ref{sec:numerics} records the numerical checks. Section~\ref{sec:open} proves the stronger block law at bases one and eighty-one, and Section~\ref{sec:height-expansions} proves the all-order recurrence and Theorem~\ref{th:intro-cube}(1). Section~\ref{sec:endpoints-new} proves Theorem~\ref{th:intro648}, reduces the base-$81$ predictions to height one and treats the half truncations. Section~\ref{sec:exceptional-closures} treats the exceptional primes $2$, $3$, $5$ and $7$ and proves Theorem~\ref{th:intro81}(4). Section~\ref{sec:derivatives-new} proves two harmonic congruences, and Section~\ref{sec:offsets} describes the quartic error at individual offsets. Appendix~\ref{app:transformations} computes a fourth Taylor coefficient over the prime field, Appendix~\ref{sec:two-height-one-tests} gives an exact harmonic companion to the complete sum at base $81$, and Appendix~\ref{sec:reflection-and-trace} proves the two base-$81$ evaluations at height one.

A reader interested only in the regular block laws can stop after Section~\ref{sec:height-expansions}. For the Euler congruence, follow the rank-four comparison in Section~\ref{sec:open} directly to Theorem~\ref{th:euler-cusp}. The harmonic congruences and the offset analysis refine different aspects of the block calculation. The former recover derivatives of the weight, while the latter distinguish gains at particular offsets from uniform gains. Neither is a hypothesis of Theorems~\ref{th:intro81}--\ref{th:intro648}. In Appendix~\ref{sec:reflection-and-trace}, Theorems~\ref{th:inverse-both-reflections} and~\ref{th:negative-digit-inverse-81} explain how the defects behave under reflection. The two height-one proofs use only the indicated finite identities. Corollary~\ref{cor:quartic-complete-wz-six} gives the extra digit in Corollary~\ref{cor:quartic-complete-all-heights}.

\section{Statements used from the stationary digit transfer}\label{sec:facts}
We use the following results of \cite{SDT}, with numbering as in the version dated 9 December 2026. The four signatures are $d\in\{2,3,4,6\}$, with respective scales $N=64,108,256,1728$. In all four cases put
\[
 \sigma_d=\frac{d-1}{d^2},\qquad
 \mathcal H(x)=(x+\tfrac12)(x+\tfrac1d)(x+1-\tfrac1d),\qquad
 g_0=1,\quad g_{n+1}=\frac{N\mathcal H(n)}{(n+1)^3}g_n .
\]
This gives the two sequences in Section~\ref{sec:intro} and, for $d=3,6$, respectively, $\binom{2n}n^2\binom{3n}n$ and $(6n)!/((3n)!(n!)^3)$. The facts concerning operators apply to all four signatures. In \ref{F:families}--\ref{F:xi} we describe only the two elliptic models used here, $d=2,4$. We use \ref{F:blocks}--\ref{F:theta} in Sections~\ref{sec:fibres}--\ref{sec:split} and the two additional estimates \ref{F:small}, \ref{F:odd} starting in Section~\ref{sec:open}.

\begin{enumerate}[label=\textup{(F\arabic*)},ref=\textup{(F\arabic*)},leftmargin=3.2em,itemsep=4pt]
\item\label{F:blocks}\emph{Transfer operator and blocks} \cite[Sections~1.3 and~3]{SDT}. Let $\A=\Z_p\langle x\rangle$ be the algebra of power series with coefficients in $\Z_p$ tending to zero. Use $v_p(p)=1$, $v_p(0)=+\infty$ and the Gauss norm $\|\sum_j a_jx^j\|=\max_jp^{-v_p(a_j)}$. For $0\le r<p$ the digit interpolant $\Phi_r\in\A$ is characterized by $\Phi_r(n)=g_{pn+r}/g_n$ for all integers $n\ge0$. Define
\[
 (T_tf)(x)=\sum_{r=0}^{p-1}t^r\Phi_r(x)f(px+r)\qquad(t\in\Z_p).
\]
The substitution is continuous because $\|px+r\|\le1$. Thus $T_t$ is $\Z_p$-linear and has norm at most one. For $f\in\A$ the constant term of $T_tf$ is $\sum_{r=0}^{p-1}t^rg_rf(r)$, the coefficient of $x$ lies in $p\Z_p$, the coefficient of $x^2$ lies in $p^2\Z_p$, and the coefficient of $x^j$ lies in $p^3\Z_p$ for $j\ge3$. For every unit $w$, every affine $f$ and all $a,m\ge0$,
\[
  I_{a,m}=g_m\omega^m\,(T_\omega^a\widetilde f)(m),\qquad\text{so that}\qquad B_a(m)=p^{-a}(T_\omega^a\widetilde f)(m).
\]
\item\label{F:kernel}\emph{The kernel} \cite[Proposition~4.1]{SDT}. For $t\in\Z_p^\times$ define
\[
 (K_tP)(x)=x^3P(x)-Nt\mathcal H(x)P(x+1).
\]
Since $\|x+1\|=1$ and $\mathcal H\in\Z_p[x]$, this $\Z_p$-linear operator on $\A$ has norm at most one. If $1-Nt$ is a unit, then $\A=\Z_p[x]_{<3}\oplus K_t\A$, where $\Z_p[x]_{<3}$ denotes the polynomials of degree less than three, and both projections have norm at most one. Write $\mathcal R_t(f)\in\Z_p^3$ for the coefficient row $(v_0,v_1,v_2)$ of the component $v_0+v_1x+v_2x^2$ of $f$; thus $\mathcal R_t$ fixes polynomials of degree less than three, has norm at most one, and its kernel is $K_t\A$. For every $t\in\Z_p^\times$ and $P\in\A$,
\[
 T_tK_t[P]=p^3K_{t^p}\big[\Phi_0(x)P(px)\big],
\]
where $\Phi_0\in1+p^3x\A$ is the interpolant of the zero digit, $\Phi_0(k)=g_{pk}/g_k$ for integers $k\ge0$. The product $D_0(x)=\prod_{i\ge0}\Phi_0(p^ix)$ converges to a unit $D_0\in1+p^3x\A$. At $t=\omega$ every element of $K_\omega\A$ is $K_\omega[D_0Q]$ for some $Q\in\A$, and
\[
 T_\omega K_\omega[D_0Q]=K_\omega\big[D_0\cdot p^3Q(px)\big]\qquad(Q\in\A).
\]
\item\label{F:hasse}\emph{Double roots} \cite[Lemma~5.1 and Proposition~5.3]{SDT}. Every root of $\mathsf H_p\bmod p$ at which $1-Nw$ does not vanish is a double root. Hence, if $w$ is a regular unit and $\mathsf H_p(w)\equiv0\pmod p$, then $\bar w$ is a double Hasse root. At a double Hasse root, $\mathsf H_p(w)\in p^2\Z_p$ for every lift $w$. Put $\chi_{\rm H}=-\leg{1-N\bar w}{p}$.
\item\label{F:frob}\emph{The Frobenius matrix} \cite[Section~6.1, Lemma~6.1 and Proposition~6.6]{SDT}. Let $A(z)$ be the companion matrix of \cite[Section~6.1]{SDT}; its rows, indexed from zero, are
\[
 (0,1,0),\qquad (0,0,1),\qquad
 \frac{z}{1-z}(\sigma_d/2,\,1/2+\sigma_d,\,3/2).
\]
In particular its first column is $(0,0,A_{2,0}(z))^{\mathsf t}$, and its entries are integral where $z$ is integral and $1-z$ is a unit. For a regular unit $w$ let $\Fr(w)$ be the $3\times3$ matrix whose row of index $i$ is $\mathcal R_{w^p}(T_wx^i)$. It has entries in $\Z_p$ and satisfies
\begin{equation}\label{eq:row}
 \mathcal R_{w^p}(T_wf)=\mathcal R_w(f)\,\Fr(w)\qquad(f\in\A),\qquad\qquad(\det\Fr(w))^2=p^6\Big(\frac{1-Nw^p}{1-Nw}\Big)^3 .
\end{equation}
If $\bar w$ is a double Hasse root, then $\Fr(\omega)^2=p^2I$.
\item\label{F:closed}\emph{Transport and the closed Frobenius} \cite[Section~8.2; proofs of Lemmas~8.1 and~9.3]{SDT}. For $t_1,t_2$ in one residue disc of regular points, $\mathcal P(t_1,t_2)$ denotes the value at $t_1$ of the matrix solution of $\theta_t\mathcal P=A(Nt)\mathcal P$ with value $I$ at $t_2$, where $\theta_t=t\,\dd/\dd t$; it satisfies $\mathcal P(t_1,t_2)\mathcal P(t_2,t_3)=\mathcal P(t_1,t_3)$. The \emph{closed Frobenius} is
\[
 F_{\rm cl}(w)=\Fr(w)\mathcal P(w^p,w)=\mathcal P(w,\omega)\,\Fr(\omega)\,\mathcal P(\omega,w),
\]
and, with $\delta=w^p-w\in p\Z_p$,
\[
 \mathcal P(w^p,w)\in I+\frac{\delta}{w}A(Nw)+p^2\,\mathrm M_3(\Z_p).
\]
\item\label{F:families}\emph{The elliptic families and the cyclic basis} \cite[Section~6.2 and Lemma~6.3]{SDT}. For $\tau\ne0,1,1/2$ let $\mathcal E_\tau$ be the smooth projective model of the curve $Y^2=\mathfrak f_d(X,\tau)$, where
\[
 \mathfrak f_2=X(X-1)(X-\tau),\qquad \mathfrak f_4=X\big(X^2+X+\tau/4\big),
\]
with invariant differential $\eta=\dd X/Y$. The parameters are related by $z=4\tau(1-\tau)$, and $\theta=z\,\dd/\dd z$ corresponds to $\frac{\tau(1-\tau)}{1-2\tau}\partial_\tau$. With $\nabla_\theta$ the Gauss--Manin connection,
\[
 \nabla_\theta^2[\eta]=G_1\nabla_\theta[\eta]+G_0[\eta],\qquad G_1=\frac{z}{2(1-z)},\quad G_0=\frac{\sigma_dz}{4(1-z)} ,
\]
and the classes $\boldsymbol{\epsilon}_0=[\eta]^2$, $\boldsymbol{\epsilon}_1=\nabla_\theta\boldsymbol{\epsilon}_0$, $\boldsymbol{\epsilon}_2=\nabla_\theta\boldsymbol{\epsilon}_1$ form a basis of $\Sym^2H^1_{\rm dR}(\mathcal E_\tau)$, the \emph{cyclic basis}. A class is identified with its coordinate row in this basis.
\item\label{F:mixed}\emph{The mixed line} \cite[Lemma~8.1 and its proof]{SDT}. Let $w\in\Z_p^\times$ be regular and let $\tau_*$ be a root of $4\tau(1-\tau)=Nw$; then $\tau_*$, $1-\tau_*$ and $1-2\tau_*$ are units, and the model $Y^2=\mathfrak f_d(X,\tau_*)$ is smooth over the ring of integers of the field generated by $\tau_*$. Assume that $\mathcal E_{\tau_*}$ has an endomorphism $\phi$ whose action $\phi^*$ on $H^1_{\rm dR}(\mathcal E_{\tau_*})$ has two distinct eigenvalues, and that $\tau_*$, the coefficients of $\phi$ and the two eigenvalues lie in a finite unramified extension $\mathcal K$ of $\Q_p$. If a nonzero row $v_{\rm mix}\in\Q_p^3$ spans the line generated by the product of the two eigenlines, then $v_{\rm mix}F_{\rm cl}(w)=\gamma\,v_{\rm mix}$ with $\gamma\in\Q_p^\times$, and $\gamma\in\{p,-p\}$ if $\bar w$ is a double Hasse root.
\item\label{F:xi}\emph{The crystalline map} \cite[proof of Lemma~8.1, Steps~1--3]{SDT}. Let $y\mapsto y^\flat$ be the automorphism of $\mathcal K$ that induces $y\mapsto y^p$ on the residue field; an object obtained by applying it to the coefficients of another carries the same superscript. Every elliptic curve $\mathcal E$ with a smooth Weierstrass model over the ring of integers of $\mathcal K$ has a $\mathcal K$-linear isomorphism
\[
 \Xi_{\mathcal E}:H^1_{\rm dR}(\mathcal E^\flat/\mathcal K)\longrightarrow H^1_{\rm dR}(\mathcal E/\mathcal K),
\]
the crystalline pullback by the relative Frobenius of the reduction, with $p$ inverted. It is natural: for a morphism $\lambda:\mathcal E_1\to\mathcal E_2$ of such models,
\begin{equation}\label{eq:natural}
 \lambda^*\circ\Xi_{\mathcal E_2}=\Xi_{\mathcal E_1}\circ(\lambda^\flat)^* .
\end{equation}
This follows from the naturality of the relative Frobenius, $\mathrm{Frob}\circ\bar\lambda=\overline{\lambda^\flat}\circ\mathrm{Frob}$, and from the functoriality of the crystalline--de Rham comparison \cite[Theorem~7.1, Corollary~7.4 and Remark~7.5]{BerthelotOgus}; in \cite{SDT} it is used for endomorphisms and for isomorphisms of models, and the argument is the same for any morphism of smooth models. For the fibre $\mathcal E=\mathcal E_{\tau_*}$ of \ref{F:mixed} write $\mathrm r_\tau(X)\in\mathcal K^3$ for the coordinate row of a class $X\in\Sym^2H^1_{\rm dR}(\mathcal E_\tau/\mathcal K)$ in the cyclic basis at $\tau$. Then
\begin{equation}\label{eq:R1R2}
 \mathrm r_{\tau_*^\flat}(X^\flat)=\mathrm r_{\tau_*}(X)^\flat,\qquad
 \mathrm r_{\tau_*}\big(\Sym^2\Xi_{\mathcal E}(Y)\big)\,F_{\rm cl}(w)=\mathsf c\;\mathrm r_{\tau_*^\flat}(Y)
\end{equation}
for all classes $X$ at $\tau_*$ and $Y$ at $\tau_*^\flat$, with a scalar $\mathsf c\in\mathcal K^\times$ that does not depend on $Y$. The first identity says that the cyclic basis is defined over $\Q$; the second is the statement that right multiplication by $F_{\rm cl}(w)$ is $\mathsf c$ times the inverse of the symmetric square of $\Xi_{\mathcal E}$.
\item\label{F:eigen}\emph{From an eigenrow to the one-step law at a double Hasse root} \cite[Proposition~8.2 and Step~1 of its proof]{SDT}. Let $w$ be a regular unit and $f(x)=\lambda_1x+\lambda_0$ with $\lambda_0,\lambda_1\in\Z_p$. Then $\mathcal R_\omega(\widetilde f)=(\lambda_0,\lambda_1,0)\,\mathcal P(w,\omega)$. If moreover $\bar w$ is a double Hasse root, $\lambda_1$ is a unit, and the row $(\lambda_0,\lambda_1,0)$ spans an eigenline of $F_{\rm cl}(w)$, then the eigenvalue is $\chi_{\rm H}\,p$ and $B_{a+1}(m)-\chi_{\rm H}B_a(m)\in p^{2a+2}\Z_p$ for all $a,m\ge0$.
\item\label{F:cm}\emph{The curve with $j=-3375$} \cite[Section~8.1]{SDT}. Let $\mathcal E:Y^2=\xi^3+\mathsf P\xi+\mathsf Q$ be an elliptic curve in characteristic zero with $j$-invariant $-3375$, and $\eta=\dd\xi/Y$. Then $\mathsf Q^2/\mathsf P^3=-28/125$, the classes $[\eta]$ and $[\xi\eta]$ form a basis of $H^1_{\rm dR}(\mathcal E)$, and over the field obtained by adjoining either root $\varrho$ of $\varrho^2-\varrho+2=0$ there is an endomorphism $\phi_\varrho$ of degree two with
\[
 \phi_\varrho^*[\eta]=\varrho[\eta],\qquad\phi_\varrho^*[(\xi+\mathfrak k)\eta]=(1-\varrho)[(\xi+\mathfrak k)\eta],\qquad\mathfrak k=\frac{5\mathsf Q}{14\mathsf P}.
\]
The two eigenlines do not depend on the choice of $\varrho$. Put $\eta_1=[\eta]$ and $\eta_2=[(\xi+\mathfrak k)\eta]/\mathfrak k$.
\item\label{F:gm}\emph{The derivative of the invariant differential} \cite[Sections~8.1 and~9.4]{SDT}. Let $\mathfrak f=X^3+\mathsf f_2X^2+\mathsf f_1X+\mathsf f_0$ be a monic cubic whose coefficients depend on $\tau$, and put $\xi=X+\mathsf f_2/3$, $\mathsf P=\mathsf f_1-\mathsf f_2^2/3$, $\mathsf Q=\mathsf f_0-\mathsf f_2\mathsf f_1/3+2\mathsf f_2^3/27$, $\Delta_0=4\mathsf P^3+27\mathsf Q^2$. Work on the smooth locus $\Delta_0\ne0$ of $Y^2=\mathfrak f$, with $\eta=\dd X/Y$. Then $\nabla_{\partial_\tau}[\eta]=[(\mathfrak u+\mathfrak v\xi)\eta]$ with
\[
 \mathfrak u=\frac{-2\mathsf P^2\partial_\tau\mathsf P-9\mathsf Q\partial_\tau\mathsf Q}{2\Delta_0},\qquad
 \mathfrak v=\frac{-6\mathsf P\partial_\tau\mathsf Q+9\mathsf Q\partial_\tau\mathsf P}{2\Delta_0},
\]
also when $\mathsf f_2$ depends on $\tau$. For $1-2\tau\ne0$ this gives $\nabla_\theta[\eta]=[(\mathfrak u_\theta+\mathfrak v_\theta\xi)\eta]$ with $\mathfrak u_\theta=\frac{\tau(1-\tau)}{1-2\tau}\mathfrak u$ and $\mathfrak v_\theta=\frac{\tau(1-\tau)}{1-2\tau}\mathfrak v$.
\item\label{F:theta}\emph{The common Frobenius coefficient} \cite[Lemmas~9.1 and~9.2, Proposition~9.4]{SDT}. Let $p$ be inert. The residue of $w=1$ is a double Hasse root of signature two, with fibre at $\tau=(1+3\sqrt{-7})/2$ of $j$-invariant $-3375$. For the short model $\mathcal E$ of this fibre and the classes $\eta_1,\eta_2$ of \ref{F:cm}, one has $\Xi_{\mathcal E}\eta_1^\flat=\mathsf c_1\eta_2$ and $\Xi_{\mathcal E}\eta_2^\flat=\mathsf c_2\eta_1$ with $\mathsf c_1\mathsf c_2\ne0$, and the number $\vartheta_p=p\,\mathsf c_2/\mathsf c_1$ lies in $\Z_p$ and satisfies
\begin{equation}\label{eq:theta}
 \vartheta_p\equiv112R_7(p)+128p\pmod{p^2}.
\end{equation}
\item\label{F:small}\emph{Small precision} \cite[proof of Corollary~3.2]{SDT}. Let $s$ be an integer with $1\le s<p-1$. For every $f\in\A$ the series $T_\omega f$ is congruent modulo $p^s\A$ to a polynomial of degree less than $s$. More precisely, every digit interpolant $\Phi_r$ is congruent modulo $p^s\A$ to a polynomial whose coefficient of $x^j$ lies in $p^j\Z_p$.
\item\label{F:odd}\emph{The zero digit} \cite[Lemma~2.2 and the proof of Lemma~6.1]{SDT}. There is an odd series $\Lambda_1\in x\A$, depending only on $p$, such that $\Phi_0(x)=\exp\big(\sum_\ell e_\ell\Lambda_1(\ell x)\big)$, where $g_n=\prod_\ell((\ell n)!)^{e_\ell}$ is the factorial ratio; thus $(\ell,e_\ell)=(1,-6),(2,3)$ for $d=2$ and $(1,-4),(4,1)$ for $d=4$. Since $\sum_\ell\ell e_\ell=0$, the linear term of the exponent vanishes, and with $\kappa_*$ the coefficient of $y^3$ in $\Lambda_1(y)$,
\[
 \Phi_0(x)=1+\kappa_dx^3+O(x^5),\qquad\kappa_d=\kappa_*\sum_\ell e_\ell\ell^3,\qquad\kappa_2=18\kappa_*,\quad\kappa_4=60\kappa_* .
\]
\end{enumerate}

\section{The de Rham data of the three fibres}\label{sec:fibres}
For each base $\beta$ a fibre $\tau_\beta$ above $z=N/\beta$ is fixed, together with two classes $\eta_1,\eta_2$ spanning the eigenlines of an endomorphism, and the coefficients $\mathfrak l,\mathfrak m$ of $\nabla_\theta\eta_1=\mathfrak l\,\eta_1+\mathfrak m\,\eta_2$ are computed. All computations are in characteristic zero. The outcome is the table \eqref{eq:data}.

\subsection{The Gauss--Manin coefficients in signatures two and four}
The coefficients $\mathfrak u_\theta,\mathfrak v_\theta$ of \ref{F:gm} have closed forms in the two families on the locus $\tau(1-\tau)(1-2\tau)\ne0$.
\begin{lemma}\label{lem:gm}
In the notation of \ref{F:gm}, for $\tau\ne0,1,1/2$:
\[
\begin{array}{c|c|c|c|c|c}
 d&\mathsf P&\mathsf Q&\Delta_0&\mathfrak u_\theta&\mathfrak v_\theta\\\hline
\rule{0pt}{19pt} 2&-\dfrac{\tau^2-\tau+1}{3}&-\dfrac{(\tau+1)(2\tau-1)(\tau-2)}{27}&-\tau^2(1-\tau)^2&-\dfrac16&-\dfrac{1}{2(1-2\tau)}\\[10pt]
 4&\dfrac{3\tau-4}{12}&\dfrac{8-9\tau}{108}&-\dfrac{\tau^2(1-\tau)}{16}&\dfrac{3\tau-2}{12(1-2\tau)}&\dfrac{1}{2(1-2\tau)}
\end{array}
\]
\end{lemma}
\begin{proof}
\emph{Signature four.} Here $\mathfrak f_4=X^3+X^2+(\tau/4)X$, so $\mathsf f_2=1$, $\mathsf f_1=\tau/4$, $\mathsf f_0=0$, and $\mathsf P=\tau/4-1/3=(3\tau-4)/12$, $\mathsf Q=-\tau/12+2/27=(8-9\tau)/108$. Then
\begin{align*}
 4\mathsf P^3+27\mathsf Q^2&=\frac{(3\tau-4)^3+(8-9\tau)^2}{432}\\
 &=\frac{27\tau^3-108\tau^2+144\tau-64+64-144\tau+81\tau^2}{432}=\frac{\tau^2(\tau-1)}{16}.
\end{align*}
With $\partial_\tau\mathsf P=1/4$ and $\partial_\tau\mathsf Q=-1/12$ the numerators of $\mathfrak u$ and $\mathfrak v$ are
\begin{align*}
 -2\mathsf P^2\partial_\tau\mathsf P-9\mathsf Q\partial_\tau\mathsf Q&=-\frac{(3\tau-4)^2}{288}+\frac{8-9\tau}{144}=\frac{-9\tau^2+6\tau}{288}=-\frac{\tau(3\tau-2)}{96},\\
 -6\mathsf P\partial_\tau\mathsf Q+9\mathsf Q\partial_\tau\mathsf P&=\frac{3\tau-4}{24}+\frac{8-9\tau}{48}=-\frac{\tau}{16}.
\end{align*}
Dividing by $2\Delta_0=-\tau^2(1-\tau)/8$ gives $\mathfrak u=(3\tau-2)/(12\tau(1-\tau))$ and $\mathfrak v=1/(2\tau(1-\tau))$, and multiplication by $\tau(1-\tau)/(1-2\tau)$ gives the last two entries of the row.

\emph{Signature two.} Here $\mathfrak f_2=X^3-(1+\tau)X^2+\tau X$, so $(\mathsf f_2,\mathsf f_1,\mathsf f_0)=(-(1+\tau),\tau,0)$ and
\[
 \mathsf P=\tau-\frac{(1+\tau)^2}{3}=-\frac{\tau^2-\tau+1}{3},\qquad
 \mathsf Q=\frac{(1+\tau)\tau}{3}-\frac{2(1+\tau)^3}{27}=-\frac{(1+\tau)(2\tau^2-5\tau+2)}{27},
\]
and $2\tau^2-5\tau+2=(2\tau-1)(\tau-2)$. Put $\varsigma=\tau^2-\tau$. Then $\mathsf P=-(\varsigma+1)/3$, and $(1+\tau)(\tau-2)=\varsigma-2$ gives $\mathsf Q=-(2\tau-1)(\varsigma-2)/27$. The discriminant of $X(X-1)(X-\tau)$ is $\tau^2(1-\tau)^2$, and for a cubic $\xi^3+\mathsf P\xi+\mathsf Q$ the discriminant is $-(4\mathsf P^3+27\mathsf Q^2)$; hence $\Delta_0=-\tau^2(1-\tau)^2=-\varsigma^2$. Since $\partial_\tau\varsigma=2\tau-1$ and $(2\tau-1)^2=4\varsigma+1$,
\[
 \partial_\tau\mathsf P=-\frac{2\tau-1}{3},\qquad
 \partial_\tau\mathsf Q=-\frac{2(\varsigma-2)+(2\tau-1)^2}{27}=-\frac{6\varsigma-3}{27}=-\frac{2\varsigma-1}{9}.
\]
Therefore
\begin{align*}
 -2\mathsf P^2\partial_\tau\mathsf P-9\mathsf Q\partial_\tau\mathsf Q
  &=\frac{(2\tau-1)\big(2(\varsigma+1)^2-(\varsigma-2)(2\varsigma-1)\big)}{27}=\frac{(2\tau-1)\,9\varsigma}{27}=\frac{(2\tau-1)\varsigma}{3},\\
 -6\mathsf P\partial_\tau\mathsf Q+9\mathsf Q\partial_\tau\mathsf P
  &=\frac{-2(\varsigma+1)(2\varsigma-1)+(4\varsigma+1)(\varsigma-2)}{9}=\frac{-9\varsigma}{9}=-\varsigma .
\end{align*}
In the first line $2(\varsigma+1)^2-(\varsigma-2)(2\varsigma-1)=2\varsigma^2+4\varsigma+2-2\varsigma^2+5\varsigma-2=9\varsigma$; in the second, $-2(2\varsigma^2+\varsigma-1)+(4\varsigma^2-7\varsigma-2)=-9\varsigma$. Dividing by $2\Delta_0=-2\varsigma^2$ gives $\mathfrak u=-(2\tau-1)/(6\varsigma)$ and $\mathfrak v=1/(2\varsigma)$. As $\tau(1-\tau)=-\varsigma$, multiplication by $\tau(1-\tau)/(1-2\tau)=\varsigma/(2\tau-1)$ gives $\mathfrak u_\theta=-1/6$ and $\mathfrak v_\theta=1/(2(2\tau-1))$.
\end{proof}
At the quartic fibre of \cite[Section~8.1]{SDT} the lemma returns the values found there: for $d=4$ and $\tau=64/63$ one has $1-2\tau=-65/63$, hence $\mathfrak v_\theta=-63/130$ and $\mathfrak u_\theta=(66/63)\cdot(-63/780)=-11/130$.

\subsection{The fibres of base \texorpdfstring{$1$}{1} and \texorpdfstring{$81$}{81}}
These two fibres are models of the elliptic curve with $j$-invariant $-3375$, so the endomorphism $\phi_\varrho$ and the classes $\eta_1,\eta_2$ of \ref{F:cm} are available on their short models. Fix a square root $\sqrt{-7}$.
\begin{lemma}\label{lem:a-c-fibres}
Put $\tau_1=(1+3\sqrt{-7})/2$ for $d=2$ and $\tau_{81}=(9+5\sqrt{-7})/18$ for $d=4$. Then $4\tau_1(1-\tau_1)=64$ and $4\tau_{81}(1-\tau_{81})=256/81$, both short models have $\mathsf Q^2/\mathsf P^3=-28/125$, and
\[
\begin{array}{c|c|c|c|c|c|c}
 \beta&\mathsf P&\mathsf Q&\mathfrak k&\mathfrak v_\theta&\mathfrak l=\mathfrak u_\theta-\mathfrak v_\theta\mathfrak k&\mathfrak m=\mathfrak v_\theta\mathfrak k\\\hline
\rule{0pt}{19pt} 1&5&2\sqrt{-7}&\dfrac{\sqrt{-7}}{7}&-\dfrac{\sqrt{-7}}{42}&-\dfrac{4}{21}&\dfrac{1}{42}\\[10pt]
 81&\dfrac{5(-3+\sqrt{-7})}{72}&\dfrac{7-5\sqrt{-7}}{216}&\dfrac{-7+\sqrt{-7}}{84}&\dfrac{9\sqrt{-7}}{70}&-\dfrac{4}{35}&-\dfrac{3(1+\sqrt{-7})}{280}
\end{array}
\]
In both rows $\nabla_\theta\eta_1=\mathfrak l\,\eta_1+\mathfrak m\,\eta_2$ for the classes $\eta_1,\eta_2$ of \ref{F:cm}.
\end{lemma}
\begin{proof}
The last assertion holds for any values of $\mathfrak u_\theta,\mathfrak v_\theta,\mathfrak k$ with $\mathfrak k\ne0$: by \ref{F:gm}, $\nabla_\theta\eta_1=[(\mathfrak u_\theta+\mathfrak v_\theta\xi)\eta]$ and
\[
 (\mathfrak u_\theta+\mathfrak v_\theta\xi)\eta=(\mathfrak u_\theta-\mathfrak v_\theta\mathfrak k)\eta+\mathfrak v_\theta\mathfrak k\cdot\frac{(\xi+\mathfrak k)\eta}{\mathfrak k}.
\]
\emph{Base $1$.} This row is \cite[Section~9.4]{SDT}; with Lemma~\ref{lem:gm} it is obtained as follows. One has $(1+3\sqrt{-7})(1-3\sqrt{-7})=1+63=64$, so $4\tau_1(1-\tau_1)=64$ and $\varsigma=\tau_1^2-\tau_1=-16$. Hence $\mathsf P=-(\varsigma+1)/3=5$ and, with $2\tau_1-1=3\sqrt{-7}$, $\mathsf Q=-(3\sqrt{-7})(-18)/27=2\sqrt{-7}$. Thus $\mathsf Q^2/\mathsf P^3=-28/125$ and $\mathfrak k=5\mathsf Q/(14\mathsf P)=\sqrt{-7}/7$. Lemma~\ref{lem:gm} gives $\mathfrak u_\theta=-1/6$ and $\mathfrak v_\theta=1/(2(2\tau_1-1))=1/(6\sqrt{-7})=-\sqrt{-7}/42$. Therefore $\mathfrak m=(-\sqrt{-7}/42)(\sqrt{-7}/7)=7/294=1/42$ and $\mathfrak l=-1/6-1/42=-4/21$.

\emph{Base $81$.} One has $(9+5\sqrt{-7})(9-5\sqrt{-7})=81+175=256$, so $4\tau_{81}(1-\tau_{81})=256/81$. Lemma~\ref{lem:gm} gives
\begin{align*}
 \mathsf P&=\frac{3\tau_{81}-4}{12}=\frac{(9+5\sqrt{-7})-24}{72}=\frac{5(-3+\sqrt{-7})}{72},\\
 \mathsf Q&=\frac{8-9\tau_{81}}{108}=\frac{16-(9+5\sqrt{-7})}{216}=\frac{7-5\sqrt{-7}}{216}.
\end{align*}
To compute $\mathsf Q^2/\mathsf P^3$ note that $(-3+\sqrt{-7})^2=2-6\sqrt{-7}$ and
\[
 (-3+\sqrt{-7})^3=(2-6\sqrt{-7})(-3+\sqrt{-7})=-6+2\sqrt{-7}+18\sqrt{-7}+42=4(9+5\sqrt{-7}),
\]
while $(7-5\sqrt{-7})^2=49-70\sqrt{-7}-175=-14(9+5\sqrt{-7})$. Hence
\[
 \frac{\mathsf Q^2}{\mathsf P^3}=\frac{-14(9+5\sqrt{-7})}{216^2}\cdot\frac{72^3}{500(9+5\sqrt{-7})}=-\frac{14\cdot8}{500}=-\frac{28}{125},
\]
because $72^3/216^2=8$. Next
\[
 \mathfrak k=\frac{5\mathsf Q}{14\mathsf P}=\frac{7-5\sqrt{-7}}{42(-3+\sqrt{-7})}=\frac{(7-5\sqrt{-7})(-3-\sqrt{-7})}{42\cdot16}=\frac{-56+8\sqrt{-7}}{672}=\frac{-7+\sqrt{-7}}{84},
\]
where $(7-5\sqrt{-7})(-3-\sqrt{-7})=-21-7\sqrt{-7}+15\sqrt{-7}-35$ and $(-3+\sqrt{-7})(-3-\sqrt{-7})=16$. Since $1-2\tau_{81}=-5\sqrt{-7}/9$ and $1/\sqrt{-7}=-\sqrt{-7}/7$, Lemma~\ref{lem:gm} gives
\begin{align*}
 \mathfrak v_\theta&=\frac{1}{2(1-2\tau_{81})}=-\frac{9}{10\sqrt{-7}}=\frac{9\sqrt{-7}}{70},\\
 \mathfrak u_\theta&=\frac{3\tau_{81}-2}{12(1-2\tau_{81})}=\frac{-3+5\sqrt{-7}}{6}\cdot\frac{-3}{20\sqrt{-7}}=-\frac18-\frac{3\sqrt{-7}}{280}.
\end{align*}
For the last value, $(-3+5\sqrt{-7})/\sqrt{-7}=5+3\sqrt{-7}/7$, and multiplication by $-1/40$ gives the stated number. Finally
\begin{align*}
 \mathfrak m&=\frac{9\sqrt{-7}}{70}\cdot\frac{-7+\sqrt{-7}}{84}=\frac{9(-7\sqrt{-7}-7)}{5880}=-\frac{3(1+\sqrt{-7})}{280},\\
 \mathfrak l&=-\frac18-\frac{3\sqrt{-7}}{280}+\frac{3(1+\sqrt{-7})}{280}=-\frac{4}{35}.
\end{align*}
\end{proof}
In the row of base $81$ the coefficient $\mathfrak l$ is rational and $\mathfrak m$ is not. The other root $1-\tau_{81}$ of $4\tau(1-\tau)=256/81$ is the complex conjugate of $\tau_{81}$, and the data of that fibre are the conjugates of those in the table; in particular
\begin{equation}\label{eq:norm-m}
 \mathfrak m\,\overline{\mathfrak m}=\frac{9(1+\sqrt{-7})(1-\sqrt{-7})}{280^2}=\frac{72}{78400}=\frac{9}{9800}.
\end{equation}

\subsection{The fibre of base \texorpdfstring{$4096$}{4096}: an isogeny of degree two}
The fibre above $z=1/64$ in signature two has $j$-invariant $255^3$. It is not a model of the curve of \ref{F:cm}, and its two lines are obtained by pulling back those of an isogenous model with $j=-3375$. The isogeny is given by V\'elu's formulas, which \cite[Section~8.1]{SDT} uses for one particular root of the cubic; the fibre of base $4096$ requires them for an arbitrary root.
\begin{lemma}[Quotient by a point of order two]\label{lem:velu}
Let $\mathcal E:Y^2=\xi^3+\mathsf P\xi+\mathsf Q$ be an elliptic curve over a field of characteristic zero, with $\eta=\dd\xi/Y$, and let $\xi_0$ be a root of $\xi^3+\mathsf P\xi+\mathsf Q$. Work over the field obtained by adjoining $\xi_0$ and use $O$ for the point at infinity on each Weierstrass model. Put $\mathsf P_*=3\xi_0^2+\mathsf P$, $\widehat{\mathsf P}=-4\mathsf P-15\xi_0^2$ and $\widehat{\mathsf Q}=22\mathsf Q+14\mathsf P\xi_0$. Then $\widehat{\mathcal E}:\widehat Y^2=\hat\xi^3+\widehat{\mathsf P}\hat\xi+\widehat{\mathsf Q}$ is an elliptic curve, and
\[
 \hat\xi=\xi+\frac{\mathsf P_*}{\xi-\xi_0},\qquad\widehat Y=Y\Big(1-\frac{\mathsf P_*}{(\xi-\xi_0)^2}\Big)
\]
define an isogeny $\psi:\mathcal E\to\widehat{\mathcal E}$ of degree two with kernel $\{O,(\xi_0,0)\}$. With $\hat\eta=\dd\hat\xi/\widehat Y$,
\[
 \psi^*[\hat\eta]=[\eta],\qquad\psi^*[\hat\xi\hat\eta]=[(2\xi-\xi_0)\eta].
\]
\end{lemma}
\begin{proof}
Write $\zeta=\xi-\xi_0$. Expanding $(\zeta+\xi_0)^3+\mathsf P(\zeta+\xi_0)+\mathsf Q$ and using $\xi_0^3+\mathsf P\xi_0+\mathsf Q=0$ gives
\[
 Y^2=\zeta^3+3\xi_0\zeta^2+\mathsf P_*\zeta .
\]
The roots of the cubic are distinct, so $\zeta^2+3\xi_0\zeta+\mathsf P_*$ has two distinct nonzero roots; that is, $\mathsf P_*\ne0$ and $9\xi_0^2-4\mathsf P_*\ne0$. Put $\hat\zeta=\zeta+3\xi_0+\mathsf P_*/\zeta$, so that $\hat\zeta=Y^2/\zeta^2$ and $\hat\xi=\zeta+\xi_0+\mathsf P_*/\zeta=\hat\zeta-2\xi_0$. Then
\[
 (\hat\zeta-3\xi_0)^2-4\mathsf P_*=\Big(\zeta+\frac{\mathsf P_*}{\zeta}\Big)^2-4\mathsf P_*=\Big(\zeta-\frac{\mathsf P_*}{\zeta}\Big)^2,
 \qquad
 \widehat Y=\frac{Y}{\zeta}\Big(\zeta-\frac{\mathsf P_*}{\zeta}\Big),
\]
and therefore $\widehat Y^2=\hat\zeta\big((\hat\zeta-3\xi_0)^2-4\mathsf P_*\big)=(\hat\xi+2\xi_0)\big((\hat\xi-\xi_0)^2-4\mathsf P_*\big)$. Expanding,
\[
 (\hat\xi+2\xi_0)\big(\hat\xi^2-2\xi_0\hat\xi+\xi_0^2-4\mathsf P_*\big)=\hat\xi^3+(-3\xi_0^2-4\mathsf P_*)\hat\xi+2\xi_0^3-8\xi_0\mathsf P_* .
\]
Here $-3\xi_0^2-4\mathsf P_*=-15\xi_0^2-4\mathsf P=\widehat{\mathsf P}$ and $2\xi_0^3-8\xi_0(3\xi_0^2+\mathsf P)=-22\xi_0^3-8\mathsf P\xi_0=22(\mathsf P\xi_0+\mathsf Q)-8\mathsf P\xi_0=\widehat{\mathsf Q}$. The roots $-2\xi_0$ and $\xi_0\pm2\sqrt{\mathsf P_*}$ of the new cubic are distinct, because $\mathsf P_*\ne0$ and $9\xi_0^2\ne4\mathsf P_*$; so $\widehat{\mathcal E}$ is an elliptic curve.

The rational map $(\xi,Y)\mapsto(\hat\xi,\widehat Y)$ extends to a morphism of the smooth curve $\mathcal E$ \cite[Ch.~II, Proposition~2.1]{Silverman}. At $O$ the function $\xi$ has a pole and $\mathsf P_*/(\xi-\xi_0)$ a zero, so $\hat\xi$ has a pole and $O$ maps to $O$; a morphism of elliptic curves preserving $O$ is a homomorphism \cite[Ch.~III, Theorem~4.8]{Silverman}. The points above $O$ are the poles of $\hat\xi$, namely $O$ and $(\xi_0,0)$. In characteristic zero the isogeny is separable, so its degree is the order two of its kernel.

For the differentials, $\dd\hat\xi=(1-\mathsf P_*/\zeta^2)\,\dd\xi$, hence $\dd\hat\xi/\widehat Y=\dd\xi/Y$ and $\psi^*\hat\eta=\eta$. Differentiating $Y^2=\zeta^3+3\xi_0\zeta^2+\mathsf P_*\zeta$ gives $2Y\dd Y=(3\zeta^2+6\xi_0\zeta+\mathsf P_*)\dd\zeta$, and
\[
 \dd\Big(\frac Y\zeta\Big)=\frac{(3\zeta^2+6\xi_0\zeta+\mathsf P_*)\zeta-2Y^2}{2Y\zeta^2}\,\dd\zeta=\frac{\zeta^3-\mathsf P_*\zeta}{2Y\zeta^2}\,\dd\zeta=\frac12\Big(\zeta-\frac{\mathsf P_*}{\zeta}\Big)\eta .
\]
Thus $(\mathsf P_*/\zeta)\eta$ and $\zeta\eta$ differ by an exact form, and $\psi^*[\hat\xi\hat\eta]=[(\xi+\mathsf P_*/\zeta)\eta]=[(\xi+\zeta)\eta]=[(2\xi-\xi_0)\eta]$.
\end{proof}
Two standard facts are used with this lemma. First, pullback on first de Rham cohomology is additive in the endomorphism: for endomorphisms $\phi_1,\phi_2$ of an elliptic curve $\mathcal E$ in characteristic zero, $(\phi_1+\phi_2)^*=\phi_1^*+\phi_2^*$ on $H^1_{\rm dR}(\mathcal E)$. Indeed, by the K\"unneth formula $H^1_{\rm dR}(\mathcal E\times\mathcal E)=\mathrm{pr}_1^*H^1_{\rm dR}(\mathcal E)\oplus\mathrm{pr}_2^*H^1_{\rm dR}(\mathcal E)$; for the addition morphism $\mathrm{add}:\mathcal E\times\mathcal E\to\mathcal E$ and a class $\mathsf x$, the restrictions of $\mathrm{add}^*\mathsf x$ to $\mathcal E\times\{O\}$ and to $\{O\}\times\mathcal E$ are both $\mathsf x$, so $\mathrm{add}^*\mathsf x=\mathrm{pr}_1^*\mathsf x+\mathrm{pr}_2^*\mathsf x$, and composing with $(\phi_1,\phi_2):\mathcal E\to\mathcal E\times\mathcal E$ gives the claim. In particular multiplication by an integer $n$ acts on $H^1_{\rm dR}(\mathcal E)$ as the scalar $n$. Second, an isogeny $\psi$ of degree $n$ has a dual isogeny $\hat\psi$ with $\hat\psi\circ\psi=[n]$ and $\psi\circ\hat\psi=[n]$ \cite[Ch.~III, Theorem~6.1]{Silverman}. Consequently $\psi^*\circ\hat\psi^*=n$ and $\hat\psi^*\circ\psi^*=n$ on first de Rham cohomology, so $\psi^*$ is an isomorphism.

\begin{lemma}[The fibre of base $4096$]\label{lem:b-fibre}
Fix a square root $\sqrt7$ and put $\tau_{4096}=(8+3\sqrt7)/16$ for $d=2$, so that $4\tau_{4096}(1-\tau_{4096})=1/64$. Let $\mathcal E'$ be the short model of $\mathcal E_{\tau_{4096}}$, with coordinate $\xi=X-(1+\tau_{4096})/3$ and $\eta=\dd\xi/Y$.
\begin{enumerate}
\item One has $\mathsf P=-85/256$ and $\mathsf Q=57\sqrt7/2048$, and the $j$-invariant of $\mathcal E'$ is $255^3$. The point $X=\tau_{4096}$ of order two has $\xi$-coordinate $\xi_0=\sqrt7/8$.
\item The quotient of $\mathcal E'$ by this point, in the sense of Lemma~\ref{lem:velu}, is
\[
 \widehat{\mathcal E}:\ \widehat Y^2=\hat\xi^3-\frac{5}{16}\,\hat\xi+\frac{\sqrt7}{32},
\]
which has $\widehat{\mathsf Q}^2/\widehat{\mathsf P}^3=-28/125$, hence $j$-invariant $-3375$, and $\hat{\mathfrak k}=5\widehat{\mathsf Q}/(14\widehat{\mathsf P})=-\sqrt7/28$.
\item Let $\hat\eta_1=[\hat\eta]$ and $\hat\eta_2=[(\hat\xi+\hat{\mathfrak k})\hat\eta]/\hat{\mathfrak k}$ be the classes of \ref{F:cm} on $\widehat{\mathcal E}$, and put $\mathfrak k'=-9\sqrt7/112$, $\eta_1'=[\eta]$ and $\eta_2'=[(\xi+\mathfrak k')\eta]/\mathfrak k'$ on $\mathcal E'$. Then
\[
 \psi^*\hat\eta_1=\eta_1',\qquad\psi^*\hat\eta_2=\frac92\,\eta_2' .
\]
\item The endomorphism $\phi'=\hat\psi\circ\phi_\varrho\circ\psi$ of $\mathcal E'$ satisfies $\phi'^*\eta_1'=2\varrho\,\eta_1'$ and $\phi'^*\eta_2'=2(1-\varrho)\,\eta_2'$.
\item One has $\nabla_\theta\eta_1'=\mathfrak l'\eta_1'+\mathfrak m'\eta_2'$ with $\mathfrak l'=-5/84$ and $\mathfrak m'=-3/28$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Since $(8+3\sqrt7)(8-3\sqrt7)=64-63=1$, one has $\tau_{4096}(1-\tau_{4096})=1/256$, so $4\tau_{4096}(1-\tau_{4096})=1/64$ and $\varsigma=\tau_{4096}^2-\tau_{4096}=-1/256$. By Lemma~\ref{lem:gm}, $\mathsf P=-(\varsigma+1)/3=-(255/256)/3=-85/256$, and with $2\tau_{4096}-1=3\sqrt7/8$ and $\varsigma-2=-513/256$,
\[
 \mathsf Q=-\frac{(2\tau_{4096}-1)(\varsigma-2)}{27}=\frac{3\sqrt7}{8}\cdot\frac{513}{256\cdot27}=\frac{57\sqrt7}{2048}.
\]
The $j$-invariant of the Legendre cubic is $256(\tau^2-\tau+1)^3/(\tau^2(1-\tau)^2)=256(255/256)^3\cdot256^2=255^3$. The $\xi$-coordinate of $X=\tau_{4096}$ is $\tau_{4096}-(1+\tau_{4096})/3=(2\tau_{4096}-1)/3=\sqrt7/8$.

(2) With $\xi_0=\sqrt7/8$, so $\xi_0^2=7/64$, Lemma~\ref{lem:velu} gives
\[
 \widehat{\mathsf P}=-4\mathsf P-15\xi_0^2=\frac{85}{64}-\frac{105}{64}=-\frac{5}{16},\qquad
 \widehat{\mathsf Q}=22\mathsf Q+14\mathsf P\xi_0=\frac{1254\sqrt7}{2048}-\frac{1190\sqrt7}{2048}=\frac{\sqrt7}{32}.
\]
Then $\widehat{\mathsf Q}^2/\widehat{\mathsf P}^3=(7/1024)\cdot(-4096/125)=-28/125$, which by the formula $j=1728\cdot4\widehat{\mathsf P}^3/(4\widehat{\mathsf P}^3+27\widehat{\mathsf Q}^2)$ is equivalent to $j=-3375$, as in \ref{F:cm}. Finally $\hat{\mathfrak k}=5(\sqrt7/32)/(14\cdot(-5/16))=-\sqrt7/28$.

(3) By Lemma~\ref{lem:velu}, $\psi^*\hat\eta_1=[\eta]=\eta_1'$ and
\[
 \psi^*\hat\eta_2=\frac{[(2\xi-\xi_0+\hat{\mathfrak k})\eta]}{\hat{\mathfrak k}}=\frac{2}{\hat{\mathfrak k}}\Big[\Big(\xi+\frac{\hat{\mathfrak k}-\xi_0}{2}\Big)\eta\Big].
\]
Here $(\hat{\mathfrak k}-\xi_0)/2=\tfrac12(-\sqrt7/28-\sqrt7/8)=-\tfrac12\cdot9\sqrt7/56=-9\sqrt7/112=\mathfrak k'$, so $\psi^*\hat\eta_2=(2\mathfrak k'/\hat{\mathfrak k})\,\eta_2'$, and $2\mathfrak k'/\hat{\mathfrak k}=2\cdot(9/112)\cdot28=9/2$.

(4) By the two facts recalled before the lemma, $\phi'^*\circ\psi^*=\psi^*\circ\phi_\varrho^*\circ\hat\psi^*\circ\psi^*=\psi^*\circ\phi_\varrho^*\circ(\psi\circ\hat\psi)^*=2\,\psi^*\circ\phi_\varrho^*$. Applying this to $\hat\eta_1$ and $\hat\eta_2$ and using \ref{F:cm} gives $\phi'^*\psi^*\hat\eta_1=2\varrho\,\psi^*\hat\eta_1$ and $\phi'^*\psi^*\hat\eta_2=2(1-\varrho)\,\psi^*\hat\eta_2$; by (3) the classes $\psi^*\hat\eta_i$ are nonzero multiples of $\eta_i'$.

(5) Lemma~\ref{lem:gm} gives $\mathfrak u_\theta=-1/6$ and $\mathfrak v_\theta=1/(2(2\tau_{4096}-1))=4/(3\sqrt7)=4\sqrt7/21$. As in the proof of Lemma~\ref{lem:a-c-fibres}, $\nabla_\theta\eta_1'=(\mathfrak u_\theta-\mathfrak v_\theta\mathfrak k')\eta_1'+\mathfrak v_\theta\mathfrak k'\,\eta_2'$, and
\[
 \mathfrak m'=\mathfrak v_\theta\mathfrak k'=\frac{4\sqrt7}{21}\cdot\Big(-\frac{9\sqrt7}{112}\Big)=-\frac{252}{2352}=-\frac{3}{28},
 \qquad
 \mathfrak l'=-\frac16+\frac{3}{28}=-\frac{5}{84}.
\]
\end{proof}
The point $X=\tau_{4096}$ is the only point of order two that leads to the curve of \ref{F:cm}. Indeed the points $X=0$ and $X=1$ have $\xi$-coordinates $\xi_0=\mp\tfrac12-\tfrac{\sqrt7}{16}$, and Lemma~\ref{lem:velu} gives for them
\begin{gather*}
 \widehat{\mathsf P}=-\frac{725}{256}\mp\frac{15\sqrt7}{16},\qquad\widehat{\mathsf Q}=\pm\frac{595}{256}+\frac{1849\sqrt7}{2048},\\
 j=137458661985000\pm51954490735875\sqrt7,
\end{gather*}
with the upper signs for $X=0$ and the lower signs for $X=1$; here $j=1728\cdot4\widehat{\mathsf P}^3/(4\widehat{\mathsf P}^3+27\widehat{\mathsf Q}^2)$. To check the division let $s=\sqrt7$ for $X=0$ and $s=-\sqrt7$ for $X=1$. Then $\widehat{\mathsf P}=-(725+240s)/256$ and $\widehat{\mathsf Q}^2=(1849s+4760)^2/2048^2$. In both cases
\[
 j=1728\frac{(725+240s)^3}{(725+240s)^3-27(4760+1849s)^2}.
\]
The cube is $1258038125+475218000s$. Subtracting $27(4760+1849s)^2$ leaves $129536-48960s$, of norm $129536^2-7\cdot48960^2=4096$. Multiplication by $(129536+48960s)/4096$ now gives the displayed values. Their irrationality excludes both kernels and explains the choice $X=\tau_{4096}$.

\subsection{Summary}
For $\beta=1$ and $\beta=81$ let $\eta_1,\eta_2$ be the classes of \ref{F:cm} on the short model of $\mathcal E_{\tau_\beta}$ and $\phi=\phi_\varrho$; for $\beta=4096$ let $\eta_1=\eta_1'$, $\eta_2=\eta_2'$ and $\phi=\phi'$. In all three cases $\eta_1=[\eta]$ is the class of the invariant differential, $\eta_1$ and $\eta_2$ span the two eigenlines of $\phi^*$, whose eigenvalues are $\varrho,1-\varrho$ or $2\varrho,2(1-\varrho)$, and $\nabla_\theta\eta_1=\mathfrak l\,\eta_1+\mathfrak m\,\eta_2$ with
\begin{equation}\label{eq:data}
\begin{array}{c|c|c|c|c|c|c}
 \beta&\tau_\beta&\mathfrak l&\mathfrak m&G_1=\dfrac{z}{2(1-z)}&-2\mathfrak l&4\mathfrak l^2+2G_1\mathfrak l\\[8pt]\hline
\rule{0pt}{19pt} 1&\dfrac{1+3\sqrt{-7}}{2}&-\dfrac{4}{21}&\dfrac{1}{42}&-\dfrac{32}{63}&\dfrac{8}{21}&\dfrac{448}{1323}\\[10pt]
 4096&\dfrac{8+3\sqrt7}{16}&-\dfrac{5}{84}&-\dfrac{3}{28}&\dfrac{1}{126}&\dfrac{5}{42}&\dfrac{5}{378}\\[10pt]
 81&\dfrac{9+5\sqrt{-7}}{18}&-\dfrac{4}{35}&-\dfrac{3(1+\sqrt{-7})}{280}&-\dfrac{128}{175}&\dfrac{8}{35}&\dfrac{1344}{6125}
\end{array}
\end{equation}
The last column is computed as follows: $\tfrac{64}{441}+\tfrac{256}{1323}=\tfrac{192+256}{1323}$ for $\beta=1$; $\tfrac{25}{1764}-\tfrac{5}{5292}=\tfrac{75-5}{5292}=\tfrac{5}{378}$ for $\beta=4096$; and $\tfrac{64}{1225}+\tfrac{1024}{6125}=\tfrac{320+1024}{6125}$ for $\beta=81$. In each row $-2\mathfrak l=f_\beta(0)/f_\beta'(0)$, the quotient of the constant term of the affine weight of \eqref{eq:table} by its slope: $8/21$, $5/42$ and $8/35$.

\section{The closed Frobenius on the marked classes}\label{sec:frob}
The closed Frobenius $F_{\rm cl}(w)$ is written in the basis formed by the squares and the product of the two classes $\eta_1,\eta_2$. This extends \cite[Lemma~9.2]{SDT} in two directions: the coefficient $\mathfrak m$ may lie outside $\Q_p$, and the fibre may be isogenous, instead of isomorphic, to the curve with $j$-invariant $-3375$.

Throughout this section $\beta\in\{1,4096,81\}$, $w=1/\beta$, and $\mathcal K$ is a finite unramified extension of $\Q_p$ containing $\sqrt{-7}$, $\sqrt7$ and the finitely many square roots introduced below; it exists because $p>7$ and all the numbers concerned are units. The automorphism $y\mapsto y^\flat$ is that of \ref{F:xi}. On $\Q_p(\sqrt{-7})$ it is the identity if $p$ is split and the nontrivial automorphism if $p$ is inert; in particular, for a root $\varrho$ of $\varrho^2-\varrho+2=0$,
\begin{equation}\label{eq:rho-flat}
 \varrho^\flat=\varrho\ \ \text{if $p$ is split},\qquad\varrho^\flat=1-\varrho\ \ \text{if $p$ is inert}.
\end{equation}
Write $\tau=\tau_\beta$, $\eta_1,\eta_2$, $\phi$, $\mathfrak l$, $\mathfrak m$ for the data of \eqref{eq:data}; recall that $\mathfrak l\in\Q$. The short model of $\mathcal E_\tau$ is obtained from the model $Y^2=\mathfrak f_d(X,\tau)$ by the translation $\xi=X+\mathsf f_2/3$ of \ref{F:gm}, which is an isomorphism of smooth models because $p\ne3$; de Rham classes on the two models are identified by it, and by \eqref{eq:natural} the maps $\Xi$ of the two models correspond. The \emph{marked classes} at $\tau$ are
\[
 \mathsf H=\eta_1^2,\qquad\mathsf M=\eta_1\eta_2,\qquad\mathsf J=\eta_2^2
\]
in $\Sym^2H^1_{\rm dR}(\mathcal E_\tau/\mathcal K)$; the class $\mathsf M$ spans the product of the two eigenlines of $\phi^*$.

\subsection{Coordinates of the marked classes}
The first step is purely algebraic: the coordinate rows of $\mathsf H,\mathsf M,\mathsf J$ in the cyclic basis.
\begin{lemma}\label{lem:rows}
With $G_0,G_1$ as in \ref{F:families}, the coordinate rows of the marked classes are
\[
 \mathrm r_\tau(\mathsf H)=(1,0,0),\qquad
 \mathrm r_\tau(\mathsf M)=\frac{1}{2\mathfrak m}\,(-2\mathfrak l,\,1,\,0),\qquad
 \mathrm r_\tau(\mathsf J)=\frac{1}{2\mathfrak m^2}\,\big(2\mathfrak l^2-2G_0,\,-(2\mathfrak l+G_1),\,1\big).
\]
Consequently
\begin{equation}\label{eq:flat-rows}
 \mathrm r_\tau(\mathsf H)^\flat=\mathrm r_\tau(\mathsf H),\qquad
 \mathrm r_\tau(\mathsf M)^\flat=\frac{\mathfrak m}{\mathfrak m^\flat}\,\mathrm r_\tau(\mathsf M),\qquad
 \mathrm r_\tau(\mathsf J)^\flat=\Big(\frac{\mathfrak m}{\mathfrak m^\flat}\Big)^{2}\mathrm r_\tau(\mathsf J),
\end{equation}
and for an affine weight $f(x)=\lambda_1x+\lambda_0$ with $\lambda_0=-2\mathfrak l\lambda_1$ the row $(\lambda_0,\lambda_1,0)$ equals $2\lambda_1\mathfrak m\,\mathrm r_\tau(\mathsf M)$.
\end{lemma}
\begin{proof}
By definition $\boldsymbol{\epsilon}_0=[\eta]^2=\mathsf H$. The product rule and $\nabla_\theta\eta_1=\mathfrak l\eta_1+\mathfrak m\eta_2$ give
\[
 \boldsymbol{\epsilon}_1=2\eta_1\nabla_\theta\eta_1=2\mathfrak l\,\mathsf H+2\mathfrak m\,\mathsf M .
\]
Differentiating once more and using $\nabla_\theta^2\eta_1=G_1\nabla_\theta\eta_1+G_0\eta_1$ from \ref{F:families},
\begin{align*}
 \boldsymbol{\epsilon}_2&=2(\nabla_\theta\eta_1)^2+2\eta_1\nabla_\theta^2\eta_1
  =2(\mathfrak l\eta_1+\mathfrak m\eta_2)^2+2\eta_1\big(G_1(\mathfrak l\eta_1+\mathfrak m\eta_2)+G_0\eta_1\big)\\
  &=(2\mathfrak l^2+2G_1\mathfrak l+2G_0)\,\mathsf H+(4\mathfrak l+2G_1)\mathfrak m\,\mathsf M+2\mathfrak m^2\,\mathsf J .
\end{align*}
The first relation gives $\mathsf M=(\boldsymbol{\epsilon}_1-2\mathfrak l\boldsymbol{\epsilon}_0)/(2\mathfrak m)$, which is the stated row. Substituting it in the second,
\[
 2\mathfrak m^2\,\mathsf J=\boldsymbol{\epsilon}_2-(2\mathfrak l^2+2G_1\mathfrak l+2G_0)\boldsymbol{\epsilon}_0-(2\mathfrak l+G_1)(\boldsymbol{\epsilon}_1-2\mathfrak l\boldsymbol{\epsilon}_0)
  =\boldsymbol{\epsilon}_2-(2\mathfrak l+G_1)\boldsymbol{\epsilon}_1+(2\mathfrak l^2-2G_0)\boldsymbol{\epsilon}_0 ,
\]
because $-(2\mathfrak l^2+2G_1\mathfrak l+2G_0)+2\mathfrak l(2\mathfrak l+G_1)=2\mathfrak l^2-2G_0$. The numbers $\mathfrak l$, $G_0$, $G_1$ are rational, so the three rows are a rational row divided by $1$, $2\mathfrak m$ and $2\mathfrak m^2$, which gives \eqref{eq:flat-rows}. The last assertion is $(\lambda_0,\lambda_1,0)=\lambda_1(-2\mathfrak l,1,0)$.
\end{proof}
For $\beta=1$ and $\beta=4096$ the number $\mathfrak m$ is rational and the factors in \eqref{eq:flat-rows} are $1$. For $\beta=81$ one has $\mathfrak m^\flat=\mathfrak m$ at split primes and $\mathfrak m^\flat=\overline{\mathfrak m}$ at inert primes, where the bar is complex conjugation of $\Q(\sqrt{-7})$; by \eqref{eq:norm-m},
\begin{equation}\label{eq:mm}
 \mathfrak m\,\mathfrak m^\flat=\frac{9}{9800}\quad\text{for $\beta=81$ and $p$ inert},\qquad
 \mathfrak m\,\mathfrak m^\flat=\mathfrak m^2=\frac{1}{1764},\ \frac{9}{784}\quad\text{for $\beta=1,\,4096$}.
\end{equation}

\subsection{The action of the closed Frobenius}
The second step combines the coordinates with the crystalline map of \ref{F:xi}.
\begin{lemma}[The closed Frobenius on the marked classes]\label{lem:marked}
Let $\mathcal E$ be the short model of $\mathcal E_\tau$, and let $\gamma\in\Q_p^\times$ be the eigenvalue of the row $(-2\mathfrak l,1,0)$ for $F_{\rm cl}(w)$ given by \ref{F:mixed}.
\begin{enumerate}
\item If $p$ is inert, there are $\mathsf c_1,\mathsf c_2\in\mathcal K^\times$ with $\Xi_{\mathcal E}\eta_1^\flat=\mathsf c_1\eta_2$ and $\Xi_{\mathcal E}\eta_2^\flat=\mathsf c_2\eta_1$. Put $\Theta_\beta=p\,\mathsf c_2/\mathsf c_1$. Then
\begin{align*}
 \mathrm r_\tau(\mathsf M)F_{\rm cl}(w)&=\gamma\,\mathrm r_\tau(\mathsf M),\\
 \mathrm r_\tau(\mathsf J)F_{\rm cl}(w)&=\frac{\gamma}{p}\,\Theta_\beta\,\frac{\mathfrak m^\flat}{\mathfrak m}\,\mathrm r_\tau(\mathsf H),\qquad
 \mathrm r_\tau(\mathsf H)F_{\rm cl}(w)=\gamma\,p\,\Theta_\beta^{-1}\,\frac{\mathfrak m}{\mathfrak m^\flat}\,\mathrm r_\tau(\mathsf J),
\end{align*}
and $\det F_{\rm cl}(w)=-\gamma^3$.
\item If $p$ is split, there are $\mathsf c_1,\mathsf c_2\in\mathcal K^\times$ with $\Xi_{\mathcal E}\eta_1^\flat=\mathsf c_1\eta_1$ and $\Xi_{\mathcal E}\eta_2^\flat=\mathsf c_2\eta_2$, the three rows $\mathrm r_\tau(\mathsf H)$, $\mathrm r_\tau(\mathsf M)$, $\mathrm r_\tau(\mathsf J)$ are eigenrows of $F_{\rm cl}(w)$ with eigenvalues $\gamma\,\mathsf c_2\mathfrak m^\flat/(\mathsf c_1\mathfrak m)$, $\gamma$ and $\gamma\,\mathsf c_1\mathfrak m/(\mathsf c_2\mathfrak m^\flat)$, and $\det F_{\rm cl}(w)=\gamma^3$.
\end{enumerate}
\end{lemma}
\begin{proof}
The hypotheses of \ref{F:mixed} hold: $w$ is a regular unit, so the model of $\mathcal E_\tau$ is smooth over the ring of integers of $\mathcal K$; $\tau$, $\varrho$, the coefficients of the model and those of $\phi$ lie in $\mathcal K$ (for $\beta=4096$ the endomorphism $\phi'=\hat\psi\circ\phi_\varrho\circ\psi$ is a composite of maps defined over $\Q(\sqrt7,\sqrt{-7})$, the dual isogeny being unique); the two eigenvalues of $\phi^*$ are distinct, since $\varrho\ne1-\varrho$; and by Lemma~\ref{lem:rows} the rational row $(-2\mathfrak l,1,0)$ spans the line of $\mathsf M$. Hence $(-2\mathfrak l,1,0)$ is an eigenrow, with an eigenvalue $\gamma\in\Q_p^\times$.

Let $\rho_1,\rho_2$ be the eigenvalues of $\phi^*$ on $\eta_1,\eta_2$; they are $\varrho,1-\varrho$ or $2\varrho,2(1-\varrho)$. Applying the automorphism $\flat$ to the identity $\phi^*\eta_i=\rho_i\eta_i$ of algebraic de Rham classes gives $(\phi^\flat)^*\eta_i^\flat=\rho_i^\flat\eta_i^\flat$ on the conjugate curve $\mathcal E^\flat$. By \eqref{eq:natural} with $\lambda=\phi$,
\[
 \phi^*\big(\Xi_{\mathcal E}\eta_i^\flat\big)=\Xi_{\mathcal E}\big((\phi^\flat)^*\eta_i^\flat\big)=\rho_i^\flat\,\Xi_{\mathcal E}\eta_i^\flat ,
\]
so $\Xi_{\mathcal E}\eta_i^\flat$ is an eigenclass of $\phi^*$ with eigenvalue $\rho_i^\flat$; it is nonzero because $\Xi_{\mathcal E}$ is an isomorphism.

(1) Let $p$ be inert. By \eqref{eq:rho-flat}, $\rho_1^\flat=\rho_2$ and $\rho_2^\flat=\rho_1$, so $\Xi_{\mathcal E}\eta_1^\flat=\mathsf c_1\eta_2$ and $\Xi_{\mathcal E}\eta_2^\flat=\mathsf c_2\eta_1$ with $\mathsf c_1\mathsf c_2\ne0$. The symmetric square of $\Xi_{\mathcal E}$ therefore sends
\[
 \mathsf H^\flat\mapsto\mathsf c_1^2\,\mathsf J,\qquad\mathsf M^\flat\mapsto\mathsf c_1\mathsf c_2\,\mathsf M,\qquad\mathsf J^\flat\mapsto\mathsf c_2^2\,\mathsf H .
\]
Apply the second identity of \eqref{eq:R1R2} to $Y=\mathsf H^\flat,\mathsf M^\flat,\mathsf J^\flat$ and then the first identity:
\[
 \mathsf c_1^2\,\mathrm r_\tau(\mathsf J)F_{\rm cl}(w)=\mathsf c\,\mathrm r_\tau(\mathsf H)^\flat,\qquad
 \mathsf c_1\mathsf c_2\,\mathrm r_\tau(\mathsf M)F_{\rm cl}(w)=\mathsf c\,\mathrm r_\tau(\mathsf M)^\flat,\qquad
 \mathsf c_2^2\,\mathrm r_\tau(\mathsf H)F_{\rm cl}(w)=\mathsf c\,\mathrm r_\tau(\mathsf J)^\flat .
\]
By \eqref{eq:flat-rows} the middle identity reads $\mathrm r_\tau(\mathsf M)F_{\rm cl}(w)=\mathsf c\,\mathfrak m/(\mathsf c_1\mathsf c_2\mathfrak m^\flat)\cdot\mathrm r_\tau(\mathsf M)$. As $\mathrm r_\tau(\mathsf M)$ is a multiple of $(-2\mathfrak l,1,0)$, this identifies the eigenvalue:
\[
 \gamma=\frac{\mathsf c\,\mathfrak m}{\mathsf c_1\mathsf c_2\,\mathfrak m^\flat},\qquad\text{that is,}\qquad\mathsf c=\gamma\,\mathsf c_1\mathsf c_2\,\frac{\mathfrak m^\flat}{\mathfrak m}.
\]
Substituting this value of $\mathsf c$ in the other two identities and using \eqref{eq:flat-rows},
\[
 \mathrm r_\tau(\mathsf J)F_{\rm cl}(w)=\gamma\,\frac{\mathsf c_2}{\mathsf c_1}\,\frac{\mathfrak m^\flat}{\mathfrak m}\,\mathrm r_\tau(\mathsf H),\qquad
 \mathrm r_\tau(\mathsf H)F_{\rm cl}(w)=\gamma\,\frac{\mathsf c_1}{\mathsf c_2}\,\frac{\mathfrak m^\flat}{\mathfrak m}\Big(\frac{\mathfrak m}{\mathfrak m^\flat}\Big)^{2}\mathrm r_\tau(\mathsf J)=\gamma\,\frac{\mathsf c_1}{\mathsf c_2}\,\frac{\mathfrak m}{\mathfrak m^\flat}\,\mathrm r_\tau(\mathsf J).
\]
With $\mathsf c_2/\mathsf c_1=\Theta_\beta/p$ these are the stated formulas. In the basis $\mathrm r_\tau(\mathsf H),\mathrm r_\tau(\mathsf M),\mathrm r_\tau(\mathsf J)$ of $\mathcal K^3$, right multiplication by $F_{\rm cl}(w)$ fixes the line of $\mathrm r_\tau(\mathsf M)$ with factor $\gamma$ and interchanges the other two basis rows with factors whose product is $\gamma^2$; its determinant is $-\gamma^2\cdot\gamma=-\gamma^3$.

(2) Let $p$ be split. By \eqref{eq:rho-flat}, $\rho_i^\flat=\rho_i$, so $\Xi_{\mathcal E}\eta_i^\flat=\mathsf c_i\eta_i$ with $\mathsf c_1\mathsf c_2\ne0$, and the symmetric square of $\Xi_{\mathcal E}$ sends $\mathsf H^\flat,\mathsf M^\flat,\mathsf J^\flat$ to $\mathsf c_1^2\mathsf H$, $\mathsf c_1\mathsf c_2\mathsf M$, $\mathsf c_2^2\mathsf J$. As before \eqref{eq:R1R2} gives
\[
 \mathsf c_1^2\,\mathrm r_\tau(\mathsf H)F_{\rm cl}(w)=\mathsf c\,\mathrm r_\tau(\mathsf H)^\flat,\qquad
 \mathsf c_1\mathsf c_2\,\mathrm r_\tau(\mathsf M)F_{\rm cl}(w)=\mathsf c\,\mathrm r_\tau(\mathsf M)^\flat,\qquad
 \mathsf c_2^2\,\mathrm r_\tau(\mathsf J)F_{\rm cl}(w)=\mathsf c\,\mathrm r_\tau(\mathsf J)^\flat ,
\]
and the middle identity gives again $\mathsf c=\gamma\,\mathsf c_1\mathsf c_2\,\mathfrak m^\flat/\mathfrak m$. With \eqref{eq:flat-rows} the three rows are eigenrows with eigenvalues
\[
 \frac{\mathsf c}{\mathsf c_1^2}=\gamma\,\frac{\mathsf c_2\,\mathfrak m^\flat}{\mathsf c_1\,\mathfrak m},\qquad\gamma,\qquad
 \frac{\mathsf c}{\mathsf c_2^2}\Big(\frac{\mathfrak m}{\mathfrak m^\flat}\Big)^{2}=\gamma\,\frac{\mathsf c_1\,\mathfrak m}{\mathsf c_2\,\mathfrak m^\flat},
\]
whose product is $\gamma^3$.
\end{proof}

\subsection{Independence of the model and transport by the isogeny}
The number $\Theta_\beta$ of Lemma~\ref{lem:marked}(1) is now expressed through the coefficient $\vartheta_p$ of \ref{F:theta}. For an elliptic curve $\mathcal E:Y^2=\xi^3+\mathsf P\xi+\mathsf Q$ over $\mathcal K$ with $j$-invariant $-3375$ one has $4\mathsf P^3+27\mathsf Q^2=\mathsf P^3(4-\tfrac{756}{125})=-\tfrac{256}{125}\mathsf P^3$ and $\mathsf Q^2=-\tfrac{28}{125}\mathsf P^3$. Hence, for integral $\mathsf P,\mathsf Q$, the model is smooth over the ring of integers of $\mathcal K$ exactly when $\mathsf P$ is a unit, and then $\mathsf Q$ is a unit as well. Call such a model a \emph{unit model}.
\begin{lemma}[Transport of the Frobenius coefficient]\label{lem:transport}
Let $p$ be inert.
\begin{enumerate}
\item For every unit model $\mathcal E$ of $j$-invariant $-3375$, with the classes $\eta_1,\eta_2$ of \ref{F:cm}, there are $\mathsf c_1,\mathsf c_2\in\mathcal K^\times$ with $\Xi_{\mathcal E}\eta_1^\flat=\mathsf c_1\eta_2$ and $\Xi_{\mathcal E}\eta_2^\flat=\mathsf c_2\eta_1$, and $p\,\mathsf c_2/\mathsf c_1=\vartheta_p$.
\item Let $\psi:\mathcal E'\to\widehat{\mathcal E}$ be an isogeny of elliptic curves with smooth Weierstrass models over the ring of integers of $\mathcal K$, where $\widehat{\mathcal E}$ is a unit model of $j$-invariant $-3375$ with classes $\hat\eta_1,\hat\eta_2$. Let $\eta_1',\eta_2'$ be classes on $\mathcal E'$ with $\psi^*\hat\eta_1=\mathsf a_1\eta_1'$ and $\psi^*\hat\eta_2=\mathsf a_2\eta_2'$, where $\mathsf a_1,\mathsf a_2\in\mathcal K^\times$. Then $\Xi_{\mathcal E'}\eta_1'^\flat=\mathsf c_1'\eta_2'$ and $\Xi_{\mathcal E'}\eta_2'^\flat=\mathsf c_2'\eta_1'$ with
\[
 p\,\frac{\mathsf c_2'}{\mathsf c_1'}=\vartheta_p\cdot\frac{\mathsf a_1\mathsf a_1^\flat}{\mathsf a_2\mathsf a_2^\flat}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The existence of $\mathsf c_1,\mathsf c_2$ is the argument at the beginning of the proof of Lemma~\ref{lem:marked}, which uses only $\phi_\varrho$ and \eqref{eq:natural}; a morphism between the generic fibres of smooth Weierstrass models extends to the models by the N\'eron mapping property, as in \cite[proof of Lemma~8.1, Step~1]{SDT}. Let $\mathcal E_1,\mathcal E_2$ be two unit models, with coefficients $(\mathsf P_i,\mathsf Q_i)$, coordinates $(\xi_i,Y_i)$, constants $\mathfrak k_i=5\mathsf Q_i/(14\mathsf P_i)$, classes $\eta_{1,i},\eta_{2,i}$ and constants $\mathsf c_{1,i},\mathsf c_{2,i}$. Put
\[
 \mathfrak a=\frac{\mathsf Q_2/\mathsf P_2}{\mathsf Q_1/\mathsf P_1}.
\]
From $\mathsf Q_2^2/\mathsf P_2^3=\mathsf Q_1^2/\mathsf P_1^3$ one gets $\mathfrak a^2=(\mathsf Q_2^2/\mathsf Q_1^2)(\mathsf P_1^2/\mathsf P_2^2)=\mathsf P_2/\mathsf P_1$ and then $\mathfrak a^3=\mathfrak a\cdot\mathsf P_2/\mathsf P_1=\mathsf Q_2/\mathsf Q_1$. The number $\mathfrak a$ is a unit. Adjoin a square root of the nonzero residue of $\mathfrak a$ to the residue field and take the corresponding unramified extension of $\mathcal K$. The reduced root is simple since $p$ is odd. Hensel's lemma lifts it to $\mathfrak b$ with $\mathfrak b^2=\mathfrak a$. The substitution $\xi_2=\mathfrak b^2\xi_1$, $Y_2=\mathfrak b^3Y_1$ turns $Y_2^2=\xi_2^3+\mathsf P_2\xi_2+\mathsf Q_2$ into $Y_1^2=\xi_1^3+(\mathsf P_2/\mathfrak b^4)\xi_1+\mathsf Q_2/\mathfrak b^6=\xi_1^3+\mathsf P_1\xi_1+\mathsf Q_1$, so it defines an isomorphism $\iota:\mathcal E_1\to\mathcal E_2$ of the smooth models. Its pullback is
\[
 \iota^*\frac{\dd\xi_2}{Y_2}=\frac{\mathfrak b^2\dd\xi_1}{\mathfrak b^3Y_1}=\mathfrak b^{-1}\frac{\dd\xi_1}{Y_1},\qquad
 \iota^*\frac{(\xi_2+\mathfrak k_2)\,\dd\xi_2}{\mathfrak k_2Y_2}=\frac{(\mathfrak b^2\xi_1+\mathfrak b^2\mathfrak k_1)\,\dd\xi_1}{\mathfrak b^2\mathfrak k_1\cdot\mathfrak bY_1}=\mathfrak b^{-1}\frac{(\xi_1+\mathfrak k_1)\,\dd\xi_1}{\mathfrak k_1Y_1},
\]
where $\mathfrak k_2=\mathfrak a\mathfrak k_1=\mathfrak b^2\mathfrak k_1$. Thus $\iota^*\eta_{j,2}=\mathfrak b^{-1}\eta_{j,1}$ for $j=1,2$, and applying $\flat$, $(\iota^\flat)^*\eta_{j,2}^\flat=(\mathfrak b^\flat)^{-1}\eta_{j,1}^\flat$. By \eqref{eq:natural} with $\lambda=\iota$,
\[
 \Xi_{\mathcal E_1}\eta_{1,1}^\flat=\mathfrak b^\flat\,\Xi_{\mathcal E_1}\big((\iota^\flat)^*\eta_{1,2}^\flat\big)=\mathfrak b^\flat\,\iota^*\big(\Xi_{\mathcal E_2}\eta_{1,2}^\flat\big)=\mathfrak b^\flat\,\mathsf c_{1,2}\,\iota^*\eta_{2,2}=\frac{\mathfrak b^\flat}{\mathfrak b}\,\mathsf c_{1,2}\,\eta_{2,1},
\]
so $\mathsf c_{1,1}=(\mathfrak b^\flat/\mathfrak b)\,\mathsf c_{1,2}$; the same computation with the indices of the classes exchanged gives $\mathsf c_{2,1}=(\mathfrak b^\flat/\mathfrak b)\,\mathsf c_{2,2}$. Hence $\mathsf c_{2,1}/\mathsf c_{1,1}=\mathsf c_{2,2}/\mathsf c_{1,2}$: the quotient is the same for all unit models. By \ref{F:theta} it equals $\vartheta_p/p$ for the short model of the fibre of base $1$, whose coefficients $\mathsf P=5$ and $\mathsf Q=2\sqrt{-7}$ are units.

(2) Applying $\flat$ to $\psi^*\hat\eta_i=\mathsf a_i\eta_i'$ gives $(\psi^\flat)^*\hat\eta_i^\flat=\mathsf a_i^\flat\eta_i'^\flat$. Let $\hat{\mathsf c}_1,\hat{\mathsf c}_2$ be the constants of $\widehat{\mathcal E}$ from (1). By \eqref{eq:natural} with $\lambda=\psi$,
\[
 \Xi_{\mathcal E'}\eta_1'^\flat=\frac{1}{\mathsf a_1^\flat}\,\Xi_{\mathcal E'}\big((\psi^\flat)^*\hat\eta_1^\flat\big)=\frac{1}{\mathsf a_1^\flat}\,\psi^*\big(\Xi_{\widehat{\mathcal E}}\hat\eta_1^\flat\big)=\frac{\hat{\mathsf c}_1}{\mathsf a_1^\flat}\,\psi^*\hat\eta_2=\frac{\hat{\mathsf c}_1\mathsf a_2}{\mathsf a_1^\flat}\,\eta_2',
\]
and in the same way $\Xi_{\mathcal E'}\eta_2'^\flat=(\hat{\mathsf c}_2\mathsf a_1/\mathsf a_2^\flat)\,\eta_1'$. Therefore $\mathsf c_1'=\hat{\mathsf c}_1\mathsf a_2/\mathsf a_1^\flat$, $\mathsf c_2'=\hat{\mathsf c}_2\mathsf a_1/\mathsf a_2^\flat$ and
\[
 p\,\frac{\mathsf c_2'}{\mathsf c_1'}=p\,\frac{\hat{\mathsf c}_2}{\hat{\mathsf c}_1}\cdot\frac{\mathsf a_1\mathsf a_1^\flat}{\mathsf a_2\mathsf a_2^\flat}=\vartheta_p\cdot\frac{\mathsf a_1\mathsf a_1^\flat}{\mathsf a_2\mathsf a_2^\flat}
\]
by (1).
\end{proof}
\begin{proposition}[The three Frobenius coefficients]\label{prop:Theta}
Let $p$ be inert. The numbers $\Theta_\beta$ of Lemma~\ref{lem:marked}(1) are
\[
 \Theta_1=\vartheta_p,\qquad\Theta_{81}=\vartheta_p,\qquad\Theta_{4096}=\frac{4}{81}\,\vartheta_p ,
\]
and consequently, by \eqref{eq:mm},
\begin{equation}\label{eq:2mmTheta}
 2\mathfrak m\mathfrak m^\flat\,\Theta_\beta=\frac{\vartheta_p}{882},\quad\frac{\vartheta_p}{882},\quad\frac{9\,\vartheta_p}{4900}\qquad\text{for }\beta=1,\ 4096,\ 81\text{ respectively.}
\end{equation}
\end{proposition}
\begin{proof}
For $\beta=1$ this is the definition of $\vartheta_p$ in \ref{F:theta}. For $\beta=81$ the short model has $j$-invariant $-3375$ by Lemma~\ref{lem:a-c-fibres}, and its coefficient $\mathsf P=5(-3+\sqrt{-7})/72$ is a unit, because $(-3+\sqrt{-7})(-3-\sqrt{-7})=16$; Lemma~\ref{lem:transport}(1) applies. For $\beta=4096$ apply Lemma~\ref{lem:transport}(2) to the isogeny $\psi$ of Lemma~\ref{lem:b-fibre}: the model $\mathcal E'$ is smooth because $\Delta_0=-\tau^2(1-\tau)^2=-1/256^2$ is a unit, $\widehat{\mathcal E}$ is a unit model because $\widehat{\mathsf P}=-5/16$, and $\mathsf a_1=1$, $\mathsf a_2=9/2$. Hence $\Theta_{4096}=\vartheta_p/(9/2)^2=4\vartheta_p/81$. For \eqref{eq:2mmTheta}: $2/1764=1/882$; $2\cdot\tfrac{9}{784}\cdot\tfrac{4}{81}=\tfrac{72}{63504}=\tfrac1{882}$; and $2\cdot\tfrac{9}{9800}=\tfrac{9}{4900}$.
\end{proof}

\section{Proof of the one-step law}\label{sec:onestep}
Theorem~\ref{th:onestep} follows once the eigenvalue $\gamma$ of the mixed row is shown to be $\chi_\beta\,p$. At inert primes this is the sign computation of \cite{SDT} at a double Hasse root. At split primes the point is not a Hasse root, and the passage from the eigenrow to the blocks is made by Proposition~\ref{prop:regular}, which is valid at every regular point.

\subsection{From an eigenrow to all heights at a regular point}
The following statement isolates what the proof of \cite[Proposition~9.5]{SDT} uses; the argument is given in full because it is applied to new weights.
\begin{proposition}\label{prop:regular}
Let $p>7$, take one of the four signatures, and let $w\in\Z_p^\times$ be regular. Let $f(x)=\lambda_1x+\lambda_0$ with $\lambda_0,\lambda_1\in\Z_p$, and suppose that
\[
 (\lambda_0,\lambda_1,0)\,F_{\rm cl}(w)=\gamma\,(\lambda_0,\lambda_1,0)\qquad\text{with }\gamma\in p\Z_p .
\]
Put $\varepsilon=\gamma/p$. Then:
\begin{enumerate}
\item $(T_\omega-\gamma)\widetilde f\in p^3K_\omega\A$;
\item $I_{1,0}\equiv\lambda_0\gamma\pmod{p^3}$;
\item $B_a(m)\in\Z_p$ and $B_{a+1}(m)-\varepsilon B_a(m)\in p^{2a+2}\Z_p$ for all $a,m\ge0$.
\end{enumerate}
\end{proposition}
\begin{proof}
Since $\omega\equiv w\pmod p$, the point $\omega$ is regular and $\omega^p=\omega$.

\emph{Step 1: an eigenrow of $\Fr(\omega)$.} By \ref{F:eigen}, $\mathcal R_\omega(\widetilde f)=(\lambda_0,\lambda_1,0)\mathcal P(w,\omega)$. By \ref{F:closed}, $F_{\rm cl}(w)\mathcal P(w,\omega)=\mathcal P(w,\omega)\Fr(\omega)\mathcal P(\omega,w)\mathcal P(w,\omega)=\mathcal P(w,\omega)\Fr(\omega)$. Hence
\[
 \mathcal R_\omega(\widetilde f)\,\Fr(\omega)=(\lambda_0,\lambda_1,0)\,F_{\rm cl}(w)\,\mathcal P(w,\omega)=\gamma\,\mathcal R_\omega(\widetilde f).
\]

\emph{Step 2: divisibility by $p^3$.} Put $\mathcal Z=(T_\omega-\gamma)\widetilde f\in\A$. By \eqref{eq:row} at the point $\omega$,
\[
 \mathcal R_\omega(\mathcal Z)=\mathcal R_\omega(\widetilde f)\Fr(\omega)-\gamma\,\mathcal R_\omega(\widetilde f)=0 .
\]
The coefficients of $T_\omega\widetilde f$ in degrees $j\ge3$ lie in $p^3\Z_p$ by \ref{F:blocks}. Put $\Lambda=\log(w/\omega)\in p\Z_p$. The coefficient of $x^j$ in $\widetilde f=\exp(\Lambda x)(\lambda_1x+\lambda_0)$ is $\lambda_0\Lambda^j/j!+\lambda_1\Lambda^{j-1}/(j-1)!$. For $i\ge2$ one has $v_p(\Lambda^i/i!)\ge i-v_p(i!)\ge i-(i-1)/(p-1)>1$, hence $v_p(\Lambda^i/i!)\ge2$. So for $j\ge3$ the coefficient of $x^j$ in $\widetilde f$ lies in $p^2\Z_p$, and its product with $\gamma\in p\Z_p$ lies in $p^3\Z_p$. Thus every coefficient of $\mathcal Z$ in degree at least three belongs to $p^3\Z_p$. Write $\mathcal Z=\mathcal Z_{<3}+\mathcal Z_{\ge3}$ for the splitting into the terms of degree less than three and the rest. By \ref{F:kernel}, $\mathcal R_\omega$ fixes $\mathcal Z_{<3}$ and has norm at most one, so $0=\mathcal R_\omega(\mathcal Z)$ shows that the coefficient row of $\mathcal Z_{<3}$ is $-\mathcal R_\omega(\mathcal Z_{\ge3})\in p^3\Z_p^3$. Therefore $\mathcal Z\in p^3\A$ and $\mathcal R_\omega(\mathcal Z/p^3)=0$, that is, $\mathcal Z/p^3\in K_\omega\A$. This is (1).

\emph{Step 3: height one.} By \ref{F:blocks} the constant term of $T_\omega\widetilde f$ is
\[
 \sum_{r=0}^{p-1}\omega^rg_r\widetilde f(r)=\sum_{r=0}^{p-1}\omega^rg_r\Big(\frac w\omega\Big)^{r}f(r)=\sum_{r=0}^{p-1}g_rw^rf(r)=I_{1,0},
\]
because $(U_{w/\omega}f)(r)=(w/\omega)^rf(r)$ for integers $r\ge0$; and $\widetilde f(0)=\lambda_0$. Hence $\mathcal Z(0)=I_{1,0}-\gamma\lambda_0$, and $\mathcal Z(0)\in p^3\Z_p$ by Step~2. This is (2).

\emph{Step 4: all heights.} By \ref{F:kernel} write $\mathcal Z=p^3K_\omega[D_0Q]$ with $Q\in\A$. Iterating the conjugation formula of \ref{F:kernel},
\[
 T_\omega^a\mathcal Z=p^{3a+3}K_\omega\big[D_0Q(p^ax)\big]\in p^{3a+3}\A\qquad(a\ge0).
\]
By \ref{F:blocks}, $B_a(m)=p^{-a}(T_\omega^a\widetilde f)(m)$ in $\Q_p$. Therefore
\[
 B_{a+1}(m)-\varepsilon B_a(m)=p^{-a-1}\big(T_\omega^{a+1}\widetilde f-\gamma\,T_\omega^{a}\widetilde f\big)(m)=p^{-a-1}\,(T_\omega^a\mathcal Z)(m)\in p^{2a+2}\Z_p .
\]
Since $B_0(m)=\widetilde f(m)\in\Z_p$ and $\varepsilon\in\Z_p$, induction on $a$ gives $B_a(m)\in\Z_p$ for all $a$. This is (3).
\end{proof}

\subsection{Inert primes}
At inert primes the three parameters are double Hasse roots, and the sign of the eigenvalue is read off from the reduction of the operator.
\begin{lemma}\label{lem:hasse}
Let $p>7$ be inert. For each $\beta\in\{1,4096,81\}$ the residue of $w=1/\beta$ is a double Hasse root of the signature in \eqref{eq:table}, and $\chi_{\rm H}=\chi_\beta$.
\end{lemma}
\begin{proof}
By \cite[Theorem~3.2]{SunII}, for $p\ne2,7$ inert,
\[
 \sum_{k=0}^{(p-1)/2}\binom{2k}{k}^{3}\equiv\sum_{k=0}^{(p-1)/2}\frac{\binom{2k}{k}^{3}}{4096^{k}}\equiv0\pmod{p^2},
\]
and by \cite[Theorem~5.2]{SunII}, for $p\ne2,3,7$ inert, $\sum_{k=0}^{p-1}\binom{2k}{k}^{2}\binom{4k}{2k}/81^{k}\equiv0\pmod{p^2}$. The terms with $(p-1)/2<k<p$ of the first two sums are divisible by $p^3$, so $\mathsf H_p(1/\beta)\equiv0\pmod p$ in the three cases. Each $w=1/\beta$ is a regular unit, and \ref{F:hasse} shows that its residue is a double Hasse root. For the sign, $\chi_{\rm H}=-\leg{1-z}{p}$ with $1-z=-63$, $63/64$, $-175/81$. At inert primes $\leg{-7}{p}=\leg p7=-1$ by quadratic reciprocity. Hence $\leg{-63}{p}=\leg{-175}{p}=\leg{-7}{p}=-1$, which gives $\chi_{\rm H}=1$ for $\beta=1$ and $\beta=81$, and $\leg{63}{p}=\leg7p=\leg{-1}{p}\leg{-7}{p}=-\leg{-1}{p}$, which gives $\chi_{\rm H}=\leg{-1}{p}$ for $\beta=4096$.
\end{proof}
For $\beta=1$ the first assertion is also \cite[Lemma~9.1]{SDT}, where it is deduced from the supersingular reduction of the fibre.
\begin{proof}[Proof of Theorem~\ref{th:onestep} at inert primes]
Write $f_\beta(x)=\lambda_1x+\lambda_0$, so $(\lambda_0,\lambda_1)=(8,21)$, $(5,42)$, $(8,35)$. By the last column but one of \eqref{eq:data}, $\lambda_0=-2\mathfrak l\lambda_1$, so by Lemma~\ref{lem:rows} the row $(\lambda_0,\lambda_1,0)$ is a multiple of $\mathrm r_\tau(\mathsf M)$ and by Lemma~\ref{lem:marked} it is an eigenrow of $F_{\rm cl}(w)$. The slope $\lambda_1\in\{21,42,35\}$ is a unit because $p>7$, and $\bar w$ is a double Hasse root by Lemma~\ref{lem:hasse}. Now \ref{F:eigen} gives $B_{a+1}(m)-\chi_{\rm H}B_a(m)\in p^{2a+2}\Z_p$ for all $a,m\ge0$, and $\chi_{\rm H}=\chi_\beta$ by Lemma~\ref{lem:hasse}. The integrality of $B_a(m)$ follows by induction from $B_0(m)=\widetilde f(m)\in\Z_p$.
\end{proof}
The same argument shows that the eigenvalue of Lemma~\ref{lem:marked} is
\begin{equation}\label{eq:gamma-inert}
 \gamma=\chi_\beta\,p\qquad(p\text{ inert}),
\end{equation}
since \ref{F:eigen} identifies the eigenvalue of the row $(\lambda_0,\lambda_1,0)$ as $\chi_{\rm H}\,p$.

\subsection{Split primes}
At split primes the eigenvalue is first shown to be $p$ times a sixth root of unity, and the root of unity is then fixed by the known congruences of height one modulo $p^2$.
\begin{proof}[Proof of Theorem~\ref{th:onestep} at split primes]
Let $p>7$ be split and $w=1/\beta$, a regular unit. As in the inert case, $(\lambda_0,\lambda_1,0)$ is an eigenrow of $F_{\rm cl}(w)$, with eigenvalue $\gamma\in\Q_p^\times$.

\emph{Step 1: $\gamma^6=p^6$.} By Lemma~\ref{lem:marked}(2), $\det F_{\rm cl}(w)=\gamma^3$. By \ref{F:closed}, $F_{\rm cl}(w)$ is conjugate to $\Fr(\omega)$, and \eqref{eq:row} at $\omega^p=\omega$ gives $(\det\Fr(\omega))^2=p^6$. Hence $\gamma^6=p^6$, so $\varepsilon=\gamma/p$ is a sixth root of unity in $\Q_p$, and in particular $\gamma\in p\Z_p$ and $\varepsilon\in\Z_p^\times$.

\emph{Step 2: height one.} Proposition~\ref{prop:regular}(2) gives $I_{1,0}\equiv\lambda_0\,p\,\varepsilon\pmod{p^3}$.

\emph{Step 3: the root of unity.} The sum $I_{1,0}=\sum_{n<p}f_\beta(n)g_n\beta^{-n}$ is known modulo $p^2$:
\[
 I_{1,0}\equiv8p\ \ (\beta=1),\qquad I_{1,0}\equiv5\leg{-1}{p}p\ \ (\beta=4096),\qquad I_{1,0}\equiv8p\ \ (\beta=81).
\]
For $\beta=1$ this is the congruence of Z.-W. Sun \cite{ZWSun} in the form $\sum_{k\le(p-1)/2}(21k+8)\binom{2k}k^3\equiv8p\pmod{p^3}$ recorded in \cite[proof of Theorem~3.1]{SunSplit}. For $\beta=4096$ it is the supercongruence $\sum_{k\le(p-1)/2}(42k+5)\binom{2k}k^3/4096^k\equiv5p(-1)^{(p-1)/2}$ of Osburn and Zudilin \cite{OZ}, which holds modulo $p^4$. For $\beta=81$ and $p$ split it is \cite[Theorem~5.2]{SunSplit}, which holds modulo $p^3$. In the first two cases the terms with $(p-1)/2<k<p$ are divisible by $p^3$, so the truncation at $(p-1)/2$ agrees with $I_{1,0}$ modulo $p^3$. In all cases $I_{1,0}\equiv\lambda_0\chi_\beta\,p\pmod{p^2}$. Comparing with Step~2 gives $\lambda_0(\varepsilon-\chi_\beta)\equiv0\pmod p$, and $\lambda_0\in\{8,5\}$ is a unit, so $\varepsilon\equiv\chi_\beta\pmod p$. The quotient $\varepsilon/\chi_\beta$ is a sixth root of unity congruent to $1$ modulo $p$. A sixth root of unity $u\ne1$ satisfies $1+u+\dots+u^5=0$, whereas for $u\equiv1\pmod p$ this sum is congruent to $6\not\equiv0$. Hence $\varepsilon=\chi_\beta$ and $\gamma=\chi_\beta\,p$.

\emph{Step 4: all heights.} Proposition~\ref{prop:regular}(3) with $\varepsilon=\chi_\beta$ is the assertion of the theorem.
\end{proof}
\begin{proof}[Proof of \eqref{eq:dwork}]
For $m=0$ one has $g_0\omega^0=1$ and $I_{a,0}=p^aB_a(0)$. Multiplying \eqref{eq:step} with $m=0$ by $p^{a+1}$ gives $I_{a+1,0}\equiv\chi_\beta\,p\,I_{a,0}\pmod{p^{3a+3}}$, which is the first congruence. Reducing \eqref{eq:step} modulo $p^2$ and iterating from $B_0(0)=\widetilde f(0)=f_\beta(0)$ gives $B_a(0)\equiv\chi_\beta^af_\beta(0)\pmod{p^2}$, that is, $I_{a,0}\equiv f_\beta(0)\chi_\beta^ap^a\pmod{p^{a+2}}$.
\end{proof}
\begin{remark}\label{rem:height-one}
Step~2 returns the height-one congruence modulo $p^3$ from its form modulo $p^2$. For $\beta=81$ at inert primes no input from the literature is used beyond the vanishing of $\mathsf H_p(1/81)$ modulo $p$, and the outcome $\sum_{n<p}(35n+8)\binom{2n}n^2\binom{4n}{2n}/81^n\equiv8p\pmod{p^3}$ is the case $a=m=0$ of \eqref{eq:step}.
\end{remark}

\section{The inert moments}\label{sec:moments}
The constant, linear and quadratic moments are the entries of index zero of the rows of the closed Frobenius matrix, up to an error of order $p^2$. Lemma~\ref{lem:marked} then expresses them through $\vartheta_p$, and the cubic moment follows from a finite-difference identity. The two auxiliary statements, Lemmas~\ref{lem:firstcol} and~\ref{lem:findiff}, are those of \cite[Lemma~9.3 and Section~9.2]{SDT}, stated for an arbitrary regular unit; their proofs are repeated for that generality.

\subsection{Two auxiliary statements}
For a row $v=(v_0,v_1,v_2)$ write $\operatorname{pr}_0(v)=v_0$, and let $\mathbf r_j$ denote the unit row of index $j$ for $j=0,1,2$. For a unit $w$ put $S_j(w)=\sum_{k=0}^{p-1}k^jg_kw^k$, so that $S_{\beta,j}=S_j(1/\beta)$.
\begin{lemma}[The column of index zero]\label{lem:firstcol}
Let $p>7$, take one of the four signatures, and let $w$ be a regular unit. For $0\le j\le2$,
\[
 S_j(w)\equiv\operatorname{pr}_0\big(\mathbf r_j\,F_{\rm cl}(w)\big)\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
By \ref{F:blocks}, the constant term of $T_wx^j$ is $\sum_{r<p}w^rg_rr^j=S_j(w)$, its coefficient of $x^2$ lies in $p^2\Z_p$, and its coefficients in degrees at least three lie in $p^3\Z_p$. Row $j$ of $\Fr(w)$ is $\mathcal R_{w^p}(T_wx^j)$. By \ref{F:kernel}, $\mathcal R_{w^p}$ fixes polynomials of degree less than three and has norm at most one, so this row differs from the coefficient row of the quadratic truncation of $T_wx^j$ by a row in $p^3\Z_p^3$. Hence
\[
 \Fr(w)_{j0}\equiv S_j(w)\pmod{p^3},\qquad\Fr(w)_{j2}\in p^2\Z_p .
\]
By \ref{F:closed}, $\mathcal P(w^p,w)\in I+(\delta/w)A(Nw)+p^2\mathrm M_3(\Z_p)$ with $\delta\in p\Z_p$, and by \ref{F:frob} the column of index zero of $A(Nw)$ is $(0,0,A_{2,0}(Nw))^{\mathsf t}$, with $A_{2,0}(Nw)\in\Z_p$ because $1-Nw$ is a unit. Since $\Fr(w)$ is integral,
\[
 \big(\Fr(w)\mathcal P(w^p,w)\big)_{j0}\equiv\Fr(w)_{j0}+\Fr(w)_{j2}\,\frac{\delta}{w}\,A_{2,0}(Nw)\equiv\Fr(w)_{j0}\pmod{p^2},
\]
and the left side is $\operatorname{pr}_0(\mathbf r_jF_{\rm cl}(w))$.
\end{proof}
\begin{lemma}[Finite-difference identities]\label{lem:findiff}
Let $d\in\{2,4\}$, let $w\in\Z_p^\times$ be regular, $z=Nw$ and $\sigma=\sigma_d$. Put $\Omega(w)=\sum_{k=0}^{p-2}g_kw^k/(k+1)$. Then, modulo $p^3$,
\begin{align}
 (1-z)S_2(w)&\equiv z\Big(\sigma S_0(w)+\tfrac12S_1(w)-\tfrac\sigma2\,\Omega(w)\Big),\label{eq:fd2}\\
 (1-z)S_3(w)&\equiv z\Big(\tfrac\sigma2S_0(w)+\big(\tfrac12+\sigma\big)S_1(w)+\tfrac32S_2(w)\Big).\label{eq:fd3}
\end{align}
\end{lemma}
\begin{proof}
Put $\mathsf s_k=g_kw^k$. The ratio $g_{k+1}/g_k=N(k+\tfrac12)(k^2+k+\sigma)/(k+1)^3$ gives
\[
 (k+1)^3\mathsf s_{k+1}=z\,(k+\tfrac12)(k^2+k+\sigma)\,\mathsf s_k\qquad(k\ge0).
\]
Indeed, for $d=2$, $\binom{2k+2}{k+1}/\binom{2k}{k}=4(k+\tfrac12)/(k+1)$ and $(k+\tfrac12)^3=(k+\tfrac12)(k^2+k+\tfrac14)$; for $d=4$, $(4k+1)(4k+2)(4k+3)(4k+4)=256(k+\tfrac14)(k+\tfrac12)(k+\tfrac34)(k+1)$ and $(k+\tfrac14)(k+\tfrac34)=k^2+k+\tfrac3{16}$. Expand
\[
 (k+\tfrac12)(k^2+k+\sigma)=k^3+\tfrac32k^2+(\tfrac12+\sigma)k+\tfrac\sigma2=(k+1)\big(k^2+\tfrac12k+\sigma\big)-\tfrac\sigma2 .
\]
The second form is checked by multiplying out: $(k+1)(k^2+\tfrac12k+\sigma)=k^3+\tfrac32k^2+(\tfrac12+\sigma)k+\sigma$. Hence
\begin{align*}
 (k+1)^3\mathsf s_{k+1}-k^3\mathsf s_k&=\Big(-(1-z)k^3+z\big(\tfrac32k^2+(\tfrac12+\sigma)k+\tfrac\sigma2\big)\Big)\mathsf s_k,\\
 (k+1)^2\mathsf s_{k+1}-k^2\mathsf s_k&=\Big(-(1-z)k^2+z\big(\tfrac12k+\sigma-\frac{\sigma}{2(k+1)}\big)\Big)\mathsf s_k ,
\end{align*}
the second line after division of the recurrence by $k+1$. Sum the first line over $0\le k\le p-1$ and the second over $0\le k\le p-2$. The left sides telescope to $p^3\mathsf s_p$ and $(p-1)^2\mathsf s_{p-1}$. The first is in $p^3\Z_p$. For the second, the $p$-adic valuation of $g_{p-1}$ is $3$: for $d=2$, $\binom{2p-2}{p-1}$ has valuation $1$; for $d=4$, $(4p-4)!/((p-1)!)^4$ has valuation $\lfloor(4p-4)/p\rfloor=3$. So both boundary terms vanish modulo $p^3$, and so does the term $k=p-1$ that is missing from the sums $\sum_{k\le p-2}k^j\mathsf s_k$ on the right of the second line. This gives
\[
 0\equiv-(1-z)S_3+z\big(\tfrac32S_2+(\tfrac12+\sigma)S_1+\tfrac\sigma2S_0\big),\qquad
 0\equiv-(1-z)S_2+z\big(\tfrac12S_1+\sigma S_0-\tfrac\sigma2\,\Omega\big)\pmod{p^3},
\]
which are \eqref{eq:fd3} and \eqref{eq:fd2}.
\end{proof}
These are the specializations of \cite[equation~(2.2) of Theorem~2.2 and equation~(2.8)]{SunSplit}, as explained in \cite[Section~9.2]{SDT}. For $d=2$ and $w=1$ the terms of $\Omega(1)$ with $(p-1)/2<k\le p-2$ are divisible by $p^3$, so
\begin{equation}\label{eq:OmegaR7}
 \Omega(1)\equiv R_7(p)\pmod{p^3}.
\end{equation}

\subsection{The general formula}
The next proposition is the common source of the three rows of \eqref{eq:inert-table}.
\begin{proposition}\label{prop:inert-general}
Let $p>7$ be inert, $\beta\in\{1,4096,81\}$ and $w=1/\beta$, with the data $\mathfrak l,\mathfrak m,G_1$ of \eqref{eq:data}. Then, modulo $p^2$,
\begin{equation}\label{eq:general}
 S_{\beta,0}\equiv0,\qquad
 \chi_\beta S_{\beta,1}\equiv-2\mathfrak l\,p,\qquad
 \chi_\beta S_{\beta,2}\equiv2\mathfrak m\mathfrak m^\flat\,\Theta_\beta-\big(4\mathfrak l^2+2G_1\mathfrak l\big)\,p .
\end{equation}
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:hasse} the residue of $w$ is a double Hasse root, so $S_{\beta,0}=\mathsf H_p(w)\in p^2\Z_p$ by \ref{F:hasse}. By Lemma~\ref{lem:firstcol} with $j=0$, and since $\mathbf r_0=\mathrm r_\tau(\mathsf H)$,
\begin{equation}\label{eq:prH}
 \operatorname{pr}_0\big(\mathrm r_\tau(\mathsf H)F_{\rm cl}(w)\big)\equiv S_{\beta,0}\equiv0\pmod{p^2}.
\end{equation}
By the proof of Lemma~\ref{lem:rows}, the unit rows are
\[
 \mathbf r_1=2\mathfrak l\,\mathrm r_\tau(\mathsf H)+2\mathfrak m\,\mathrm r_\tau(\mathsf M),\qquad
 \mathbf r_2=(2\mathfrak l^2+2G_1\mathfrak l+2G_0)\,\mathrm r_\tau(\mathsf H)+(4\mathfrak l+2G_1)\mathfrak m\,\mathrm r_\tau(\mathsf M)+2\mathfrak m^2\,\mathrm r_\tau(\mathsf J).
\]
The numbers $\mathfrak l$, $G_0$, $G_1$ are rational with denominators prime to $p$: the denominators of $\mathfrak l$ are $21$, $84$, $35$, and $G_0=\sigma_dz/(4(1-z))$, $G_1=z/(2(1-z))$ are $p$-adic integers because $z$ and $1-z$ are $p$-adic units and $p>3$. By Lemma~\ref{lem:marked}(1) and \eqref{eq:gamma-inert}, with $\gamma=\chi_\beta p$,
\[
 \mathrm r_\tau(\mathsf M)F_{\rm cl}(w)=\chi_\beta\,p\,\mathrm r_\tau(\mathsf M),\qquad
 \mathrm r_\tau(\mathsf J)F_{\rm cl}(w)=\chi_\beta\,\Theta_\beta\,\frac{\mathfrak m^\flat}{\mathfrak m}\,\mathrm r_\tau(\mathsf H).
\]
Also $\operatorname{pr}_0(\mathrm r_\tau(\mathsf H))=1$ and $\operatorname{pr}_0(\mathrm r_\tau(\mathsf M))=-\mathfrak l/\mathfrak m$ by Lemma~\ref{lem:rows}.

\emph{The linear moment.} By Lemma~\ref{lem:firstcol} and the expansion of $\mathbf r_1$,
\[
 S_{\beta,1}\equiv2\mathfrak l\operatorname{pr}_0\big(\mathrm r_\tau(\mathsf H)F_{\rm cl}(w)\big)+2\mathfrak m\cdot\chi_\beta\,p\cdot\Big(-\frac{\mathfrak l}{\mathfrak m}\Big)\equiv-2\mathfrak l\,\chi_\beta\,p\pmod{p^2},
\]
where the first term vanishes modulo $p^2$ by \eqref{eq:prH}.

\emph{The quadratic moment.} In the same way, the three terms of $\mathbf r_2$ contribute to $\operatorname{pr}_0(\mathbf r_2F_{\rm cl}(w))$, respectively, a multiple of $p^2$ by \eqref{eq:prH}; the number $(4\mathfrak l+2G_1)\mathfrak m\cdot\chi_\beta\,p\cdot(-\mathfrak l/\mathfrak m)=-\chi_\beta(4\mathfrak l^2+2G_1\mathfrak l)p$; and $2\mathfrak m^2\cdot\chi_\beta\Theta_\beta(\mathfrak m^\flat/\mathfrak m)\cdot1=2\chi_\beta\mathfrak m\mathfrak m^\flat\Theta_\beta$. Thus
\[
 S_{\beta,2}\equiv\chi_\beta\Big(2\mathfrak m\mathfrak m^\flat\,\Theta_\beta-(4\mathfrak l^2+2G_1\mathfrak l)\,p\Big)\pmod{p^2}.
\]
Multiplying the two congruences by $\chi_\beta=\chi_\beta^{-1}$ gives \eqref{eq:general}. The number $2\mathfrak m\mathfrak m^\flat\Theta_\beta$ is a rational multiple of $\vartheta_p\in\Z_p$ with denominator prime to $p$, by \eqref{eq:2mmTheta}, so all terms are $p$-adic integers.
\end{proof}

\subsection{Proof of Theorem~\ref{th:inert} and of Corollary~\ref{cor:omega}}
The table \eqref{eq:inert-table} is obtained by inserting the values of \eqref{eq:data}, \eqref{eq:2mmTheta} and \eqref{eq:theta} in \eqref{eq:general} and then applying \eqref{eq:fd3}.
\begin{proof}[Proof of Theorem~\ref{th:inert}]
The congruence $S_{\beta,0}\equiv0$ and the column of $S_{\beta,1}$ are \eqref{eq:general} with the values $-2\mathfrak l=8/21$, $5/42$, $8/35$ of \eqref{eq:data}.

\emph{The quadratic moments.} By \eqref{eq:general}, \eqref{eq:2mmTheta}, the last column of \eqref{eq:data} and \eqref{eq:theta}, modulo $p^2$:
\begin{align*}
 \chi_1S_{1,2}&\equiv\frac{\vartheta_p}{882}-\frac{448}{1323}\,p\equiv\frac{8}{63}R_7(p)+\Big(\frac{64}{441}-\frac{448}{1323}\Big)p=\frac{8}{63}R_7(p)+\frac{192-448}{1323}\,p,\\
 \chi_{4096}S_{4096,2}&\equiv\frac{\vartheta_p}{882}-\frac{5}{378}\,p\equiv\frac{8}{63}R_7(p)+\Big(\frac{64}{441}-\frac{5}{378}\Big)p=\frac{8}{63}R_7(p)+\frac{384-35}{2646}\,p,\\
 \chi_{81}S_{81,2}&\equiv\frac{9\,\vartheta_p}{4900}-\frac{1344}{6125}\,p\equiv\frac{36}{175}R_7(p)+\Big(\frac{288}{1225}-\frac{1344}{6125}\Big)p\\
 &=\frac{36}{175}R_7(p)+\frac{1440-1344}{6125}\,p .
\end{align*}
Here $112/882=8/63$, $128/882=64/441=192/1323$, $9\cdot112/4900=36/175$ and $9\cdot128/4900=288/1225$. These are the entries $-256/1323$, $349/2646$ and $96/6125$ of \eqref{eq:inert-table}.

\emph{The cubic moments.} Since $S_{\beta,0}\equiv0\pmod{p^2}$, \eqref{eq:fd3} gives, modulo $p^2$,
\[
 S_{\beta,3}\equiv\frac{z}{1-z}\Big(\big(\tfrac12+\sigma\big)S_{\beta,1}+\tfrac32S_{\beta,2}\Big),
 \qquad
 \Big(\frac{z}{1-z},\ \tfrac12+\sigma\Big)=\Big(-\frac{64}{63},\frac34\Big),\ \Big(\frac{1}{63},\frac34\Big),\ \Big(-\frac{256}{175},\frac{11}{16}\Big)
\]
for $\beta=1,4096,81$. For $\beta=1$:
\begin{align*}
 S_{1,3}&\equiv-\frac{64}{63}\Big(\frac34\cdot\frac{8}{21}\,p+\frac32\Big(\frac{8}{63}R_7(p)-\frac{256}{1323}\,p\Big)\Big)\\
 &=-\frac{64}{63}\Big(\frac{4}{21}R_7(p)+\frac{126-128}{441}\,p\Big)=-\frac{256}{1323}R_7(p)+\frac{128}{27783}\,p .
\end{align*}
For $\beta=4096$:
\begin{align*}
 \chi_{4096}S_{4096,3}&\equiv\frac{1}{63}\Big(\frac34\cdot\frac{5}{42}\,p+\frac32\Big(\frac{8}{63}R_7(p)+\frac{349}{2646}\,p\Big)\Big)\\
 &=\frac{1}{63}\Big(\frac{4}{21}R_7(p)+\frac{315+698}{3528}\,p\Big)=\frac{4}{1323}R_7(p)+\frac{1013}{222264}\,p ,
\end{align*}
where $\tfrac{15}{168}=\tfrac{315}{3528}$ and $\tfrac32\cdot\tfrac{349}{2646}=\tfrac{349}{1764}=\tfrac{698}{3528}$. For $\beta=81$:
\[
 S_{81,3}\equiv-\frac{256}{175}\Big(\frac{11}{16}\cdot\frac{8}{35}\,p+\frac32\Big(\frac{36}{175}R_7(p)+\frac{96}{6125}\,p\Big)\Big)
 =-\frac{256}{175}\Big(\frac{54}{175}R_7(p)+\frac{1925+288}{12250}\,p\Big),
\]
where $\tfrac{11}{70}=\tfrac{1925}{12250}$ and $\tfrac{144}{6125}=\tfrac{288}{12250}$; since $256\cdot54/175^2=13824/30625$ and $256\cdot2213/(175\cdot12250)=283264/1071875$, this is the last entry of \eqref{eq:inert-table}.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{cor:omega}]
Solving \eqref{eq:fd2} for $\Omega$ gives, modulo $p^3$,
\[
 \Omega(w)\equiv2S_0(w)+\frac{1}{\sigma}S_1(w)-\frac{2(1-z)}{\sigma z}S_2(w).
\]
For $\beta=4096$ one has $\sigma=1/4$ and $(1-z)/z=63$, so $\Omega\equiv4S_{4096,1}-504\,S_{4096,2}\pmod{p^2}$, and by \eqref{eq:inert-table}
\[
 \chi_{4096}\,\Omega(1/4096)\equiv\frac{10}{21}\,p-64R_7(p)-\frac{504\cdot349}{2646}\,p=-64R_7(p)+\frac{10-1396}{21}\,p=-64R_7(p)-66\,p .
\]
For $\beta=81$ one has $\sigma=3/16$ and $(1-z)/z=-175/256$, so $\Omega\equiv\tfrac{16}{3}S_{81,1}+\tfrac{175}{24}S_{81,2}\pmod{p^2}$, and
\[
 \Omega(1/81)\equiv\frac{128}{105}\,p+\frac32R_7(p)+\frac{175\cdot96}{24\cdot6125}\,p=\frac32R_7(p)+\Big(\frac{128}{105}+\frac{12}{105}\Big)p=\frac32R_7(p)+\frac43\,p .
\]
\end{proof}
For $\beta=1$ the same computation returns \eqref{eq:OmegaR7}: with $\sigma=1/4$ and $(1-z)/z=-63/64$ one finds $4\cdot\tfrac{8}{21}p+\tfrac{63}{8}\big(\tfrac{8}{63}R_7(p)-\tfrac{256}{1323}p\big)=R_7(p)$. This is the consistency underlying \eqref{eq:theta}: in \cite[Proposition~9.4]{SDT} the value of $\vartheta_p$ is obtained from this row.

\section{The split clauses of Conjecture~2.22 and the proof of Corollary~\ref{cor:sunconj}}\label{sec:split}
At split primes the three inputs of the finite-difference identities at base $81$ are known modulo $p^3$ from the work of Sun and of Sun and Ye, and the quadratic and cubic moments follow by the mechanism that Sun describes for the other parameters \cite[Remarks~4.1 and~5.1]{SunSplit}. The computation is carried out in full, because the resulting cubic clause corrects a misprint in the statement of the conjecture.

For completeness, the representation of a split prime used below follows from a short norm argument. Put $\lambda=(1+\sqrt{-7})/2$ and $\mathfrak O=\Z[\lambda]$. The norm $|u+v\lambda|^2=u^2+uv+2v^2$ is Euclidean. Indeed, for any complex quotient choose $v\in\Z$ so that its imaginary part differs from $v\sqrt7/2$ by at most $\sqrt7/4$, then choose $u\in\Z$ so that its real part differs from $u+v/2$ by at most $1/2$. The squared distance is at most $7/16+1/4=11/16<1$. For a split prime, quadratic reciprocity gives $\leg{-7}{p}=\leg{p}{7}=1$, so $X^2-X+2$ has a root in $\F_p$. Sending $\lambda$ to that root gives a surjection $\mathfrak O\to\F_p$. Its kernel has index $p$ and is principal by the Euclidean algorithm. Multiplication by a generator $u+v\lambda$ has columns $(u,v)^{\mathsf t}$ and $(-2v,u+v)^{\mathsf t}$ in the integral basis, so the index is $u^2+uv+2v^2$. This is odd only if $v$ is even. Taking $x_7=u+v/2$ and $y_7=v/2$ gives $p=x_7^2+7y_7^2$.
\begin{proposition}[Split clauses at base $81$]\label{prop:split222}
Let $p>7$ be a prime with $p\bmod7\in\{1,2,4\}$, and write $p=x_7^2+7y_7^2$. Then, modulo $p^3$,
\begin{align*}
 S_{81,2}&\equiv\frac{1376}{6125}\,x_7^2-\frac{2032}{6125}\,p+\frac{164}{6125}\,\frac{p^2}{x_7^2},\\
 S_{81,3}&\equiv\frac{1}{1071875}\Big(-130784\,x_7^2+335088\,p-87826\,\frac{p^2}{x_7^2}\Big).
\end{align*}
\end{proposition}
\begin{proof}
Write $\mathsf q=p^2/x_7^2$. Three congruences modulo $p^3$ are used:
\[
 S_{81,0}\equiv4x_7^2-2p-\frac{\mathsf q}{4},\qquad
 35\,S_{81,1}+8\,S_{81,0}\equiv8p,\qquad
 \Omega(1/81)\equiv-\frac{100}{3}\,y_7^2+2p .
\]
The first is \cite[Theorem~1.8]{SunYeSplit}; the second and the third are the two congruences of \cite[Theorem~5.2]{SunSplit}. From the first two,
\[
 S_{81,1}\equiv\frac{8}{35}\Big(3p-4x_7^2+\frac{\mathsf q}{4}\Big)=-\frac{32}{35}\,x_7^2+\frac{24}{35}\,p+\frac{2}{35}\,\mathsf q ,
\]
and from $y_7^2=(p-x_7^2)/7$,
\[
 \Omega(1/81)\equiv\frac{100}{21}\,x_7^2-\frac{58}{21}\,p .
\]
Here $z=256/81$, $\sigma=3/16$ and $z/(1-z)=-256/175$, so \eqref{eq:fd2} reads
\[
 S_{81,2}\equiv-\frac{256}{175}\Big(\frac{3}{16}S_{81,0}+\frac12S_{81,1}-\frac{3}{32}\,\Omega(1/81)\Big)\pmod{p^3}.
\]
The coefficients of $x_7^2$, $p$ and $\mathsf q$ in the bracket are
\[
 \frac34-\frac{16}{35}-\frac{25}{56}=-\frac{43}{280},\qquad
 -\frac38+\frac{12}{35}+\frac{29}{112}=\frac{127}{560},\qquad
 -\frac{3}{64}+\frac{1}{35}=-\frac{41}{2240},
\]
and multiplication by $-256/175$ gives $\tfrac{11008}{49000}=\tfrac{1376}{6125}$, $-\tfrac{32512}{98000}=-\tfrac{2032}{6125}$ and $\tfrac{10496}{392000}=\tfrac{164}{6125}$. This is the first congruence. Next, \eqref{eq:fd3} reads
\[
 S_{81,3}\equiv-\frac{256}{175}\Big(\frac{3}{32}S_{81,0}+\frac{11}{16}S_{81,1}+\frac32S_{81,2}\Big)\pmod{p^3}.
\]
The coefficients of $x_7^2$, $p$ and $\mathsf q$ in the bracket are
\begin{align*}
 \frac38-\frac{22}{35}+\frac{2064}{6125}&=\frac{18375-30800+16512}{49000}=\frac{4087}{49000},\\
 -\frac{3}{16}+\frac{33}{70}-\frac{3048}{6125}&=\frac{-18375+46200-48768}{98000}=-\frac{20943}{98000},\\
 -\frac{3}{128}+\frac{11}{280}+\frac{246}{6125}&=\frac{-18375+30800+31488}{784000}=\frac{43913}{784000},
\end{align*}
and multiplication by $-256/175$ gives $-\tfrac{1046272}{8575000}=-\tfrac{130784}{1071875}$, $\tfrac{5361408}{17150000}=\tfrac{335088}{1071875}$ and $-\tfrac{11241728}{137200000}=-\tfrac{87826}{1071875}$.
\end{proof}
The first congruence is the quadratic split clause of \cite[Conjecture~2.22]{Sun}. The second has the three numerators of the cubic split clause as printed there, with the denominator $1071875=5^5\cdot7^3$ in place of the printed $1071785$. At $p=23=4^2+7$, both denominators are units. Compute $t_0=1$ and, modulo $23^3=12167$,
\[
 t_{k+1}=t_k\frac{(4k+1)(4k+2)(4k+3)(4k+4)}{81(k+1)^4},\qquad 0\le k<22 .
\]
In the ranges $0$--$5$, $6$--$11$, $12$--$17$, $18$--$22$, the subtotals of $k^3t_k$ are respectively $5067$, $1357$, $8464$, $0$ modulo $12167$. Their sum is $14888\equiv2721$. The last range contributes zero since $\lfloor4k/23\rfloor=3$ there. The numerator of the prediction at $x_7=4$ reduces to $8138$, and the two inverse denominators reduce to $3430$ and $1775$. This gives $8138\cdot3430\equiv2242$ as printed and $8138\cdot1775\equiv2721$ after correction. More generally, with $\mathsf n_p=-130784x_7^2+335088p-87826p^2/x_7^2$, the two predictions differ by $90\,\mathsf n_p/(1071785\cdot1071875)$, because $1/1071785-1/1071875=90/(1071785\cdot1071875)$. The denominators factor as $5\cdot11\cdot13\cdot1499$ and $5^5\cdot7^3$. The integer $x_7$ is prime to $p$, so $\mathsf n_p\equiv-130784x_7^2\pmod p$, and for $p>7$ the number $\mathsf n_p$ is a unit unless $p\mid 130784=2^5\cdot61\cdot67$. The prime $61$ is inert. At $67=2^2+7\cdot3^2$ one finds $\mathsf n_{67}=-153269937/2$, and $153269937=67\cdot2287611$ with $67\nmid2287611$, so the valuation is one. Since $90=2\cdot3^2\cdot5$ is a unit, the difference has valuation at most one at every split prime $p>7$, and negative valuation at split primes dividing the printed denominator. The two predictions therefore differ modulo $p^3$ at every split prime, and the printed clause fails wherever the corrected one holds. This is also the argument of \cite[Theorem~2]{Counter}.
\begin{proof}[Proof of Corollary~\ref{cor:sunconj}]
\emph{Conjecture~2.22}, for $p>7$. The inert clauses are the entries $S_{81,2}$ and $S_{81,3}$ of \eqref{eq:inert-table}, and the split clauses are Proposition~\ref{prop:split222}.

\emph{Conjectures~2.20 and~2.21}, for $p\ne2,3,7$. Conjecture~2.20 ends at $p-1$ and uses $S_{1,j}$. Conjecture~2.21 ends at $(p-1)/2$ and agrees with $S_{4096,j}$ modulo $p^3$ by the tail valuation in Section~\ref{sec:intro}; in Conjecture~2.21 the sums carry the factor $(-1)^{(p-1)/2}=\chi_{4096}$. For inert $p>7$ the clauses are the rows $\beta=1$ and $\beta=4096$ of \eqref{eq:inert-table}. For split $p$ they are \cite[Theorem~3.1]{SunSplit}. The remaining prime of the domain is $p=5$, which is inert. There $R_7(5)=1+\tfrac82+\tfrac{216}{3}=77$, and modulo $25$
\[
 \sum_{k=0}^{2}k^2\binom{2k}{k}^{3}=872\equiv22,\qquad\sum_{k=0}^{2}k^3\binom{2k}{k}^{3}=1736\equiv11,
\]
while $\tfrac{8}{63}\cdot77-\tfrac{256}{1323}\cdot5\equiv7-10\equiv22$ and $-\tfrac{256}{1323}\cdot77+\tfrac{128}{27783}\cdot5\equiv6+5=11$. For base $4096$, with $4096\equiv21$ and $21^{-1}\equiv6\pmod{25}$ and $(-1)^{(5-1)/2}=1$,
\[
 \sum_{k=0}^{2}\frac{k^2\binom{2k}{k}^{3}}{4096^{k}}\equiv8\cdot6+864\cdot36\equiv23+4\equiv2,\qquad
 \sum_{k=0}^{2}\frac{k^3\binom{2k}{k}^{3}}{4096^{k}}\equiv8\cdot6+1728\cdot36\equiv23+8\equiv6,
\]
while $\tfrac{8}{63}\cdot77+\tfrac{349}{2646}\cdot5\equiv7+20\equiv2$ and $\tfrac{4}{1323}\cdot77+\tfrac{1013}{222264}\cdot5\equiv21+10\equiv6$.
\end{proof}
The status of the three conjectures is therefore as follows. The split clauses of 2.20, 2.21 and corrected 2.22 follow from the cited split evaluations and finite-difference identities; the inert clauses of Conjectures~2.21 and~2.22 are Theorem~\ref{th:inert}; and the inert clauses of Conjecture~2.20 follow from \eqref{eq:fd2}, \eqref{eq:fd3} and \eqref{eq:OmegaR7} as soon as $S_{1,0}$ and $S_{1,1}$ are known modulo $p^2$, which is the case by \cite[Theorem~3.2]{SunII} and \cite{ZWSun}.

\section{Numerical verification}\label{sec:numerics}
The following checks use modular arithmetic for congruences and symbolic arithmetic for identities. In the computational archive~\cite{Certificates}, check~17 runs \texttt{verify\_three\_parameters.py} for the first four groups. Check~48 implements the separate recurrence below for the last group.

\smallskip\noindent\emph{Symbolic checks.} The two rows of Lemma~\ref{lem:gm} were verified as identities of rational functions of $\tau$. The tables of Lemma~\ref{lem:a-c-fibres}, Lemma~\ref{lem:b-fibre} and \eqref{eq:data} were recomputed from the general formulas of \ref{F:gm}, including the $j$-invariants of the three quotients of the fibre of base $4096$ by its points of order two. The identity $\widehat Y^2=\hat\xi^3+\widehat{\mathsf P}\hat\xi+\widehat{\mathsf Q}$ of Lemma~\ref{lem:velu} was verified with $\mathsf Q=-\xi_0^3-\mathsf P\xi_0$ for indeterminates $\xi_0,\mathsf P$. The coefficients of Proposition~\ref{prop:split222} were recomputed from \eqref{eq:fd2} and \eqref{eq:fd3}.

\smallskip\noindent\emph{Theorem~\ref{th:onestep}.} For $\beta\in\{1,4096,81\}$, the primes $p\in\{11,13,17,19,23,29\}$ (inert: $13,17,19$; split: $11,23,29$), the heights $a\in\{0,1\}$ and the offsets $m\in\{0,1,2\}$, the $p$-adic valuation of $B_{a+1}(m)-\chi_\beta B_a(m)$ was computed from the definition \eqref{eq:block}. It is at least $2a+2$ in every case. The minimum over the tested primes and offsets is $2a+2$ for $\beta=4096$, so the exponent of \eqref{eq:step} is attained, and it is $3a+3$ for $\beta=1$ and $\beta=81$.

\smallskip\noindent\emph{Theorem~\ref{th:inert} and Corollary~\ref{cor:omega}.} For each $\beta$, the four moments $S_{\beta,0},\dots,S_{\beta,3}$ were compared with \eqref{eq:inert-table} modulo $p^2$ at the $17$ inert primes $13\le p\le157$, and for $\beta\in\{4096,81\}$ the sum $\Omega(1/\beta)$ was compared with Corollary~\ref{cor:omega} at the same primes. The quadratic and cubic clauses for $\beta\in\{1,4096\}$ were also checked at $p=5$. All comparisons agree.

\smallskip\noindent\emph{Proposition~\ref{prop:split222}.} At the $21$ split primes $11\le p\le197$, with $p=x_7^2+7y_7^2$, the two congruences of the proposition, the three input congruences of its proof, and the congruence $35S_{81,1}+8S_{81,0}\equiv8p$ were verified modulo $p^3$. With the denominator $1071785$ in place of $1071875$ the cubic congruence fails at every split prime $23\le p\le197$.

\smallskip\noindent\emph{Two height-one predictions.} An independent calculation at the $166$ primes $5\le p\le997$ compares the base-$648$ Euler prediction modulo $p^4$ and the original, unnormalized base-$81$ Bernoulli prediction modulo $p^5$. For reproducibility, for $\beta=648,81$ respectively take $(u,v,s)=(7,1,4),(35,8,5)$. Set $t_0=1$ and compute in $\Z/p^s\Z$
\[
 t_k=t_{k-1}\frac{(4k-3)(4k-2)(4k-1)(4k)}{\beta k^4}\quad(1\le k<p),
 \qquad \sum_{k=0}^{p-1}(uk+v)t_k .
\]
All divisors are units. For the comparison values take the rational Bernoulli numbers from the generating function in Section~\ref{sec:intro} and compute the Euler numbers over $\Z$ by $E_0=1$, $E_{2m}=-\sum_{j=0}^{m-1}\binom{2m}{2j}E_{2j}$, obtained by multiplying their generating function by $\cosh t$. The respective residues were
\[
 (-1)^{(p-1)/2}p-\tfrac53p^3 E_{p-3}\pmod{p^4},
 \qquad 8p+\tfrac{416}{27}p^4\mathcal B_{p-3}\pmod{p^5}
\]
in all $332$ comparisons, including the simplified base-$648$ coefficient at $p=149$. These tests concern the initial sums only.

\section{Sharper block laws and descent of the error scalar}\label{sec:open}
The one-step law of Theorem~\ref{th:onestep} gains a digit at bases one and eighty-one. The additional digit is governed by one scalar of the finite quotient, the value $Q(0)$ of the series $Q$ of \eqref{eq:qdef}. At base one this scalar vanishes by a theorem of Zhang, Zhang and Wu (Theorem~\ref{conj:digit}); at base $81$ it vanishes because the two quartic transformations of the Legendre parameter relate it to the scalar of base one (Theorem~\ref{th:exact81}). Exponents always refer to the normalized blocks $B_a(m)$ unless an unnormalized sum is displayed.

\subsection{The additional digit at bases 1 and 81}
The one-step law gains a digit exactly when one restricted series of the finite quotient vanishes at zero. Theorem~\ref{conj:digit} states this equivalence for an affine eigenweight at a regular point and applies it at base one.

Throughout this section $\mathcal H(x)=(x+\tfrac12)(x^2+x+\sigma_d)=(x+\tfrac12)(x+\tfrac1d)(x+1-\tfrac1d)$, so that the operator of \ref{F:kernel} is
\begin{equation}\label{eq:Kexplicit}
 K_tP(x)=x^3P(x)-Nt\,\mathcal H(x)P(x+1),
\end{equation}
as in \cite[Section~4]{SDT}. The coefficient of $x^{j+3}$ in $K_tx^j$ is $1-Nt$.
\begin{theorem}[Obstruction and the base-one law]\label{conj:digit}
Under the hypotheses of Proposition~\ref{prop:regular} there is a unique $Q\in\A$ with
\begin{equation}\label{eq:qdef}
 (T_\omega-\gamma)\widetilde f=p^3 K_\omega[D_0 Q],
\end{equation}
and $Q$ is congruent modulo $p\A$ to a constant. Write $\varepsilon=\gamma/p$. For all $a,m\ge0$,
\begin{equation}\label{eq:obstruction}
 \frac{B_{a+1}(m)-\varepsilon B_a(m)}{p^{2a+2}}
 =\big(K_\omega[D_0(x)Q(p^ax)]\big)(m),
\end{equation}
and the following conditions are equivalent:
\begin{enumerate}
\item $B_{a+1}(m)-\varepsilon B_a(m)\in p^{3a+3}\Z_p$ for all $a,m\ge0$;
\item $B_{a+1}(0)-\varepsilon B_a(0)\in p^{3a+3}\Z_p$ for all $a\ge0$;
\item $Q(0)=0$.
\end{enumerate}
For $\beta=1$ and $f(x)=21x+8$ the three conditions hold at every prime $p>7$.
\end{theorem}
\begin{proof}
\emph{Existence and uniqueness of $Q$.} By Proposition~\ref{prop:regular}(1) and \ref{F:kernel}, $(T_\omega-\gamma)\widetilde f=p^3K_\omega[D_0Q]$ for some $Q\in\A$. The operator $K_\omega$ is injective: if $K_\omega P=0$ with $P\ne0$, divide $P$ by the largest power of $p$ dividing all its coefficients; the reduction $\bar P$ is then a nonzero polynomial over $\F_p$, of some degree $j$, and by \eqref{eq:Kexplicit} the reduction of $K_\omega P$ has the nonzero coefficient $(1-N\bar\omega)$ times the leading coefficient of $\bar P$ in degree $j+3$, a contradiction. Since $D_0$ is a unit of $\A$, the series $Q$ is unique.

\emph{The reduction of $Q$ is constant.} By \ref{F:small} with $s=4$, the series $T_\omega\widetilde f$ is congruent modulo $p^4\A$ to a polynomial of degree at most three. The coefficient of $x^j$ in $\gamma\widetilde f=\gamma e^{\Lambda x}(\lambda_1x+\lambda_0)$ is $\gamma(\lambda_0\Lambda^j/j!+\lambda_1\Lambda^{j-1}/(j-1)!)$; for $i\ge3$ one has $v_p(\Lambda^i/i!)\ge i-(i-1)/(p-1)>2$, hence $v_p(\Lambda^i/i!)\ge3$, and $\gamma\in p\Z_p$, so the coefficients of $\gamma\widetilde f$ in degrees $j\ge4$ lie in $p^4\Z_p$. Thus $(T_\omega-\gamma)\widetilde f$ is congruent modulo $p^4\A$ to a polynomial of degree at most three, and by \eqref{eq:qdef} the reduction modulo $p$ of $K_\omega[D_0Q]$ is a polynomial of degree at most three. Since $D_0\equiv1\pmod{p\A}$ by \ref{F:kernel}, this reduction is $\bar K_\omega\bar Q$, which has degree $3+\deg\bar Q$ if $\bar Q\ne0$. Hence $\bar Q$ is a constant, possibly zero.

\emph{The identity \eqref{eq:obstruction}.} Put $\mathcal Z=(T_\omega-\gamma)\widetilde f=p^3K_\omega[D_0Q]$. By Step~4 of the proof of Proposition~\ref{prop:regular}, $T_\omega^a\mathcal Z=p^{3a+3}K_\omega[D_0(x)Q(p^ax)]$ and $B_{a+1}(m)-\varepsilon B_a(m)=p^{-a-1}(T_\omega^a\mathcal Z)(m)$. Division by $p^{2a+2}$ gives \eqref{eq:obstruction}.

\emph{The equivalence.} At $m=0$ the term $x^3D_0(x)Q(p^ax)$ of \eqref{eq:Kexplicit} vanishes, so the right side of \eqref{eq:obstruction} is
\begin{equation}\label{eq:obstruction-zero}
 \frac{B_{a+1}(0)-\varepsilon B_a(0)}{p^{2a+2}}=-N\omega\,\mathcal H(0)\,D_0(1)\,Q(p^a).
\end{equation}
Here $N\omega$ is a unit, $\mathcal H(0)=\sigma_d/2$ is a unit because $p>7$, and $D_0(1)\in1+p^3\Z_p$. Hence (2) holds if and only if $Q(p^a)\in p^{a+1}\Z_p$ for every $a\ge0$. If this is the case, then $Q(0)=\lim_aQ(p^a)=0$ by the continuity of $Q$ on $\Z_p$, which is (3). Conversely assume (3). The constant $\bar Q$ is then $\bar Q(0)=0$, so $Q\in p\A$, and $Q/p$ has constant term zero; thus $Q(x)=px\,R_{\rm div}(x)$ with $R_{\rm div}\in\A$, and $Q(p^ax)=p^{a+1}x\,R_{\rm div}(p^ax)$. Since $K_\omega$ and multiplication by $D_0$ preserve $\A$, the right side of \eqref{eq:obstruction} lies in $p^{a+1}\Z_p$ for every $m$, which is (1). Finally (1) contains (2).

\emph{Base one.} Here $w=\omega=1$, $\widetilde f=f$, $\gamma=p$ and $\varepsilon=1$ by Theorem~\ref{th:onestep} and its proof. Put $W_a(M)=\sum_{0\le n<Mp^a}(21n+8)\binom{2n}{n}^3$ for $M\ge1$ and $a\ge0$, and $H_{p-1}=\sum_{i=1}^{p-1}1/i$. Since $g_0=1$, \eqref{eq:block} gives $B_a(0)=W_a(1)/p^a$. The theorem of Zhang, Zhang and Wu \cite[Theorem~1]{ZZW}, applied with their multiplier equal to $1$ and their exponent equal to $a+1$, states that
\[
 \frac{W_{a+1}(1)-pW_a(1)}{p^{4a+4}\binom{2p^a}{p^a}^{3}}\equiv-\frac{6H_{p-1}}{p^2}\pmod{p^2}.
\]
The number $H_{p-1}/p^2$ is a $p$-adic integer: pairing $i$ with $p-i$ gives $2H_{p-1}=\sum_{i=1}^{p-1}p/(i(p-i))\equiv-p\sum_{i=1}^{p-1}i^{-2}\pmod{p^2}$, and $\sum_{i=1}^{p-1}i^{-2}\equiv\sum_{i=1}^{p-1}i^2=(p-1)p(2p-1)/6\equiv0\pmod p$ because $p>3$. Hence $W_{a+1}(1)-pW_a(1)\in p^{4a+4}\Z_p$, and division by $p^{a+1}$ gives $B_{a+1}(0)-B_a(0)\in p^{3a+3}\Z_p$ for every $a\ge0$. This is condition (2), and the equivalence gives (1) and (3); condition (1) includes the offsets $m$ with $p\mid\binom{2m}{m}$.
\end{proof}
The proof shows more: if $v_p(Q(0))=\mathsf v<\infty$, then $Q(p^a)-Q(0)\in p^{a+1}\Z_p$, because the nonconstant coefficients of $Q$ lie in $p\Z_p$, and by \eqref{eq:obstruction-zero} the valuation of $B_{a+1}(0)-\varepsilon B_a(0)$ is exactly $2a+2+\mathsf v$ for every $a\ge\mathsf v$.

At base one the leading term of the error is explicit. Write $h_p=H_{p-1}/p^2\in\Z_p$.
\begin{corollary}[Leading error at base one]\label{cor:lead-one}
Let $p>7$, $\beta=1$ and $f(x)=21x+8$. For all $a,m\ge0$,
\[
 \frac{B_{a+1}(m)-B_a(m)}{p^{3a+3}}
 \equiv 6h_p\big(m^4-64(m+\tfrac12)^3(m+1)\big)\pmod p .
\]
In particular, if $h_p$ is a unit, the difference $B_{a+1}(0)-B_a(0)$ has valuation exactly $3a+3$ at every height.
\end{corollary}
\begin{proof}
By Theorem~\ref{conj:digit}, $Q=px\,R_{\rm div}$ with $R_{\rm div}\in\A$, and $(T_1-p)f=p^4K_1[D_0\,x\,R_{\rm div}]$. By \ref{F:small} with $s=5$, $T_1f$ is congruent modulo $p^5\A$ to a polynomial of degree at most four, and $pf$ has degree one. Hence the reduction modulo $p$ of $K_1[D_0xR_{\rm div}]$, which is $\bar K_1[x\bar R_{\rm div}]$, has degree at most four. If $\bar R_{\rm div}\ne0$ this degree is $4+\deg\bar R_{\rm div}$, so $\bar R_{\rm div}$ is a constant $\mathsf c_{\rm div}\in\F_p$. By \eqref{eq:obstruction},
\[
 \frac{B_{a+1}(m)-B_a(m)}{p^{3a+3}}=\big(K_1[D_0(x)\,x\,R_{\rm div}(p^ax)]\big)(m)\equiv\mathsf c_{\rm div}\,\big(K_1x\big)(m)\pmod p,
\]
because $D_0\equiv1$ and $R_{\rm div}(p^ax)\equiv\mathsf c_{\rm div}$ modulo $p\A$ for every $a\ge0$. For $d=2$ one has $N=64$ and $\mathcal H(x)=(x+\tfrac12)^3$, so $(K_1x)(m)=m^4-64(m+\tfrac12)^3(m+1)$, with value $-8$ at $m=0$. The congruence of Zhang, Zhang and Wu quoted in the proof of Theorem~\ref{conj:digit} gives at $m=0$ the value $-6h_p\binom{2p^a}{p^a}^3\equiv-48h_p\pmod p$, because $\binom{2p^a}{p^a}\equiv2\pmod p$: this is the coefficient of $X^{p^a}$ in $(1+X)^{2p^a}\equiv(1+X^{p^a})^2\pmod p$. Hence $-8\mathsf c_{\rm div}=-48h_p$ and $\mathsf c_{\rm div}=6h_p$ in $\F_p$.
\end{proof}
For $\beta=81$ and $f(x)=35x+8$ the exponent $3a+3$ is equivalent to $Q(0)=0$ by Theorem~\ref{conj:digit}; Theorem~\ref{th:exact81} proves this vanishing. For $\beta=4096$ direct reduction of the sum in \eqref{eq:block} gives
\[
 \begin{array}{c|rrrrrr}
 p&11&13&17&19&23&29\\\hline
 (I_{1,0}-5\chi_{4096}p)/p^3\bmod p&1&3&9&12&1&3
 \end{array}
\]
Each entry is obtained by summing $(42k+5)\binom{2k}k^3(4096^{-1})^k$ modulo $p^4$ for $0\le k<p$, subtracting $5\chi_{4096}p$, then dividing by $p^3$. By \eqref{eq:obstruction-zero} at $a=0$, $Q(1)$ is a unit at each of these six primes. Since $Q\bmod p$ is constant, $Q(0)$ is a unit there as well. This checks sharpness at the six primes without asserting it at other primes.

\begin{remark}[Two forms of the Bernoulli prediction at base $81$]\label{rem:two-bernoulli}
Z.-W. Sun \cite[Conjecture~5.3]{ZWSun} conjectures that $S(p^a)/p^a\equiv8+\tfrac{416}{27}p^3\mathcal B_{p-3}\pmod{p^4}$ for every $a\ge1$ and $p>3$; at $a=1$ the unnormalized form is $S(p)\equiv8p+\tfrac{416}{27}p^4\mathcal B_{p-3}\pmod{p^5}$. The version printed in \cite[Remark~2.10]{Sun} has $p^3\mathcal B_{p-3}$ in the unnormalized sum modulo $p^4$ and is not correct: at $p=11$ direct summation gives $S(11)\equiv88\pmod{11^4}$, whereas that version gives $6743$; here $\mathcal B_8=-1/30$. The prediction of 2011 and the actual sum both give $73293$ modulo $11^5$. In the notation of \eqref{eq:qdef}, the case $a=1$ of the prediction of 2011 is equivalent to
\[
 Q(1)\equiv-52\,p\,\mathcal B_{p-3}\pmod{p^2},
\]
because \eqref{eq:obstruction-zero} at $a=0$ reads $(S(p)-8p)/p^3=-N\omega\mathcal H(0)D_0(1)Q(1)$, with $N\omega\mathcal H(0)\equiv\tfrac{256}{81}\cdot\tfrac{3}{32}=\tfrac8{27}\pmod p$ and $D_0(1)\equiv1\pmod{p^3}$, and $\tfrac{27}{8}\cdot\tfrac{416}{27}=52$. This congruence fixes a residue of $Q$ at $x=1$, whereas the exponent $3a+3$ requires the exact vanishing at $x=0$. Both are proved below: the vanishing in Theorem~\ref{th:exact81} and the residue in Theorem~\ref{th:quartic-complete-wz-five}.
\end{remark}

\subsection{Descent of the quartic obstruction to base one}\label{sec:base81exact}
The scalar $Q(0)$ is the entry of the transfer operator in the quotient of rank four of $\A$ by $K_t[x\A]$ that the quotient of rank three does not see. The Legendre parameter $\tau$ carries three hypergeometric systems: that of signature two at $z=4\tau(1-\tau)$ and those of signature four at $z=\mathsf L(\tau)$ and $z=\mathsf L(1-\tau)$, where $\mathsf L(y)=16y(1-y)^2/(1+y)^4$. An explicit gauge identifies the three systems of rank three, and one identity between logarithmic derivatives relates their extensions of rank four. The relation is proved near $\tau=0$, where all three operators are explicit, and then specialized at the complex multiplication point $\tau_1$ of base one, where the two quartic parameters equal $256/81$.

\begin{theorem}\label{th:exact81}
For $\beta=81$, $f(x)=35x+8$ and every prime $p>7$, the scalar $Q(0)$ of \eqref{eq:qdef} is zero. Consequently $B_{a+1}(m)\equiv B_a(m)\pmod{p^{3a+3}}$ for all $a,m\ge0$.
\end{theorem}
The proof occupies the rest of this subsection. The specialization to $\tau_1$ uses $p>7$. For later use, the division, the differential equations and the identities through Proposition~\ref{prop:trace} on the localized parameter ring also hold for $p=5,7$ in signatures two and four. We give the details for these primes as we go. No specialization at a zero of a denominator is implicit in these identities.

\subsubsection*{Division over a base ring}
Let $\mathcal O$ be a commutative $\Z_p$-algebra that is $p$-adically complete and separated and has no $p$-torsion, and let $\A_{\mathcal O}=\mathcal O\langle x\rangle$ be the ring of power series $\sum_ja_jx^j$ with $a_j\in\mathcal O$ tending $p$-adically to zero. For $t\in\mathcal O$ the formulas of \cite{SDT} define $\mathcal O$-linear operators on $\A_{\mathcal O}$: the operator $K_t$ of \eqref{eq:Kexplicit}, of signature $d\in\{2,3,4,6\}$ for $p>7$, or $d\in\{2,4\}$ for $p=5,7$, and
\[
 T_tf(x)=\sum_{r=0}^{p-1}t^r\Phi_r(x)f(px+r),
\]
where $\Phi_0,\dots,\Phi_{p-1}\in\A$ are the digit interpolants of \cite[Section~2]{SDT}. For $\varkappa\in1+p\mathcal O$ the series $\log\varkappa=\sum_{n\ge1}(-1)^{n-1}(\varkappa-1)^n/n$ converges in $p\mathcal O$, and $\varkappa^x=\exp(x\log\varkappa)$ lies in $\A_{\mathcal O}$, because $v_p(i!)\le(i-1)/(p-1)$; multiplication by it is denoted by $U_\varkappa$, and $\varkappa^{x+1}=\varkappa\cdot\varkappa^x$. For $\mathcal O=\Z_p$ these are the operators of Section~\ref{sec:facts}.
For $p=5,7$ integrality of the digits follows from the odd-prime test in \cite[Section~2]{SDT}. In signature two the only nonzero exponent of a reduced denominator $b\ge2$ is $c_2=3$, and in signature four $c_2=c_4=1$ with all other $c_b=0$, where $c_b=\sum_{b\mid\ell}e_\ell$ in the notation of \ref{F:odd}. Since $p>4$, no fraction in the digit products has numerator or denominator divisible by $p$. Thus the products have no poles, and their norms are at most one.
\begin{lemma}[Division and the extension coordinate]\label{lem:rel-division}
Let $t\in\mathcal O$ with $1-Nt\in\mathcal O^\times$.
\begin{enumerate}
\item The operator $K_t$ is injective on $\A_{\mathcal O}$, and $\A_{\mathcal O}=\mathcal O[x]_{<3}\oplus K_t\A_{\mathcal O}$. Thus every $f\in\A_{\mathcal O}$ has a unique expression
\[
 f=v_0+v_1x+v_2x^2+K_t[P],\qquad v_j\in\mathcal O,\ P\in\A_{\mathcal O}.
\]
Write $\mathcal R_t(f)=(v_0,v_1,v_2)$ and $\mathfrak q_t(f)=P(0)$.
\item If $\mathcal O\to\mathcal O'$ is a homomorphism of $\Z_p$-algebras of this kind, carrying $t$ to $t'$, the induced map $\A_{\mathcal O}\to\A_{\mathcal O'}$ carries $\mathcal R_t$ and $\mathfrak q_t$ to $\mathcal R_{t'}$ and $\mathfrak q_{t'}$.
\item For $\varkappa\in1+p\mathcal O$ and $P\in\A_{\mathcal O}$ one has $K_t[\varkappa^xP]=\varkappa^xK_{t\varkappa}[P]$, and for $P\in\A_{\mathcal O}$,
\begin{equation}\label{eq:rel-telescope}
 T_tK_t[P]=p^3K_{t^p}\big[\Phi_0(x)P(px)\big].
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Reduction modulo $p$ maps $\A_{\mathcal O}$ onto the polynomial ring $(\mathcal O/p)[x]$. By \eqref{eq:Kexplicit} the reduction $\bar K_t$ sends a polynomial of degree $j$ with leading coefficient $\mathsf u$ to a polynomial of degree $j+3$ with leading coefficient $(1-N\bar t)\mathsf u$, and $1-N\bar t$ is a unit of $\mathcal O/p$. Hence every polynomial $\bar G$ over $\mathcal O/p$ is $\bar r+\bar K_t\bar P$ with $\deg\bar r<3$: if $\deg\bar G=n\ge3$ with leading coefficient $\mathsf u$, subtract $\bar K_t[(1-N\bar t)^{-1}\mathsf u\,x^{n-3}]$ and use induction on $n$. Let $G\in\A_{\mathcal O}$. Lifting $\bar r,\bar P$ to polynomials $r_0,P_0$ over $\mathcal O$ gives $G-r_0-K_tP_0=pG_1$ with $G_1\in\A_{\mathcal O}$; repeating with $G_1$ and summing, $G=\sum_ip^ir_i+K_t[\sum_ip^iP_i]$, with convergent sums. For uniqueness let $r+K_tP=0$ with $r\in\mathcal O[x]_{<3}$, $P\in\A_{\mathcal O}$, not both zero. Since $\mathcal O$ is separated and has no $p$-torsion, one may divide by the largest power of $p$ dividing all coefficients of $r$ and $P$, so that $(\bar r,\bar P)\ne(0,0)$. If $\bar P\ne0$, then $\bar K_t\bar P$ has degree at least three and cannot equal $-\bar r$; so $\bar P=0$ and then $\bar r=0$, a contradiction.

(2) The image of the expression in (1) is an expression of the same form over $\mathcal O'$, and such an expression is unique.

(3) By \eqref{eq:Kexplicit}, $K_t[\varkappa^xP]=x^3\varkappa^xP-Nt\mathcal H(x)\varkappa^{x+1}P(x+1)=\varkappa^x\big(x^3P-Nt\varkappa\mathcal H(x)P(x+1)\big)$. For \eqref{eq:rel-telescope}, use the two digit identities
\begin{align*}
 N\mathcal H(px+r)\Phi_r(x)&=(px+r+1)^3\Phi_{r+1}(x)\qquad (0\le r<p-1),\\
 N\mathcal H(px+p-1)\Phi_{p-1}(x)&=p^3N\mathcal H(x)\Phi_0(x+1).
\end{align*}
At $x=n\ge0$ the first equality is the consecutive ratio for $g_{pn+r}$ divided by $g_n$, and the second uses
\[
 (pn+p)^3\frac{g_{p(n+1)}}{g_n}
 =p^3(n+1)^3\Phi_0(n+1)\frac{g_{n+1}}{g_n}
 =p^3N\mathcal H(n)\Phi_0(n+1).
\]
The identities therefore hold in $\A$ since $p^k\to0$ and a nonzero power series converging on the closed disc cannot have zeros accumulating at zero. They persist after extension of scalars. In $T_tK_t[P]$ the negative term of digit $r$ cancels the positive term of digit $r+1$ for $r<p-1$. The two boundary terms are
\[
 p^3x^3\Phi_0(x)P(px)-p^3Nt^p\mathcal H(x)\Phi_0(x+1)P(p(x+1)),
\]
which give \eqref{eq:rel-telescope}.
\end{proof}
For $1-Nt\in\mathcal O^\times$, since $N^p\equiv N\pmod p$, one has $1-Nt^p\equiv(1-Nt)^p\pmod{p\mathcal O}$; hence $1-Nt'$ is a unit for every $t'\in\mathcal O$ with $t'\equiv t^p\pmod{p\mathcal O}$. Let $\mathsf A_d(z)$ be the companion matrix $A(z)$ of \ref{F:frob} in signature $d$, whose last row is
\[
 \Big(\frac{\sigma_dz}{2(1-z)},\ \frac{(\tfrac12+\sigma_d)z}{1-z},\ \frac{3z}{2(1-z)}\Big),
 \qquad\text{and put}\qquad\mathbf e(z)=\Big(0,0,\frac1{1-z}\Big)^{\mathsf t}.
\]
Here $\mathbf e(z)$ is a column in the quotient calculation. By \eqref{eq:Kexplicit} and $\mathcal H(x)=x^3+\tfrac32x^2+(\tfrac12+\sigma_d)x+\tfrac{\sigma_d}2$, with $z=Nt$,
\begin{equation}\label{eq:x-cubed}
 x^3=\frac{\sigma_dz}{2(1-z)}+\frac{(\tfrac12+\sigma_d)z}{1-z}\,x+\frac{3z}{2(1-z)}\,x^2+\frac1{1-z}\,K_t[1].
\end{equation}
\begin{lemma}[The transfer in the quotient of rank four]\label{lem:rank-four}
Let $t,t'\in\mathcal O$ and $\varkappa\in1+p\mathcal O$ with $t^p=\varkappa t'$ and $1-Nt\in\mathcal O^\times$, and put $\mathbb T=U_\varkappa\circ T_t$. Let $\Fr^{\mathbb T}\in\mathrm M_3(\mathcal O)$ be the matrix with rows $\mathcal R_{t'}(\mathbb Tx^j)$ and $\mathbf k^{\mathbb T}\in\mathcal O^3$ the column with entries $\mathfrak q_{t'}(\mathbb Tx^j)$, for $j=0,1,2$.
\begin{enumerate}
\item For every $f\in\A_{\mathcal O}$,
\[
 \mathcal R_{t'}(\mathbb Tf)=\mathcal R_t(f)\,\Fr^{\mathbb T},\qquad
 \mathfrak q_{t'}(\mathbb Tf)=\mathcal R_t(f)\,\mathbf k^{\mathbb T}+p^3\,\mathfrak q_t(f).
\]
\item Let $\partial$ be a continuous $\Z_p$-linear derivation of $\mathcal O$, extended to $\A_{\mathcal O}$ coefficientwise, and suppose that $\partial t=\nu t$, $\partial t'=\nu't'$ and $\partial\varkappa=(p\nu-\nu')\varkappa$ with $\nu,\nu'\in\mathcal O$. Then, with $z=Nt$ and $z'=Nt'$,
\begin{align}
 \partial\Fr^{\mathbb T}&=\nu \mathsf A_d(z)\Fr^{\mathbb T}-\nu'\Fr^{\mathbb T}\mathsf A_d(z'),\label{eq:ode-F}\\
 \partial\mathbf k^{\mathbb T}&=\nu\big(\mathsf A_d(z)\mathbf k^{\mathbb T}+p^3\mathbf e(z)\big)-\nu'\Fr^{\mathbb T}\mathbf e(z').\label{eq:ode-k}
\end{align}
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Write $f=\sum_{j<3}v_jx^j+K_t[P]$. By Lemma~\ref{lem:rel-division}(3), applied to $t^p=t'\varkappa$,
\[
 \mathbb TK_t[P]=p^3\varkappa^xK_{t^p}\big[\Phi_0(x)P(px)\big]=p^3K_{t'}\big[\varkappa^x\Phi_0(x)P(px)\big].
\]
The series $\varkappa^x\Phi_0(x)P(px)$ has constant term $P(0)$, since $\Phi_0(0)=1$. Hence $\mathcal R_{t'}(\mathbb TK_t[P])=0$ and $\mathfrak q_{t'}(\mathbb TK_t[P])=p^3P(0)$, and the two formulas follow by linearity from the definitions of $\Fr^{\mathbb T}$ and $\mathbf k^{\mathbb T}$.

(2) Three identities are needed. First, for $f\in\A_{\mathcal O}$,
\begin{equation}\label{eq:nabla-T}
 (\partial+\nu'x)\,\mathbb Tf=\mathbb T\big((\partial+\nu x)f\big).
\end{equation}
Indeed $\partial(\varkappa^x)=x(\partial\varkappa/\varkappa)\varkappa^x=(p\nu-\nu')x\varkappa^x$, and
\[
 \partial(T_tf)=\nu\sum_{r<p}r\,t^r\Phi_r(x)f(px+r)+T_t(\partial f)=\nu\big(T_t[xf]-px\,T_tf\big)+T_t(\partial f),
\]
because $(px+r)f(px+r)$ is the value of $xf$ at $px+r$. Therefore $\partial(\mathbb Tf)=(p\nu-\nu')x\mathbb Tf+\nu\mathbb T[xf]-p\nu x\mathbb Tf+\mathbb T(\partial f)$, which is \eqref{eq:nabla-T}. Second, for $P\in\A_{\mathcal O}$,
\[
 (\partial+\nu x)K_t[P]=K_t\big[(\partial+\nu x)P\big],
\]
and the same with $(t',\nu')$. Indeed $\partial(K_tP)=K_t[\partial P]-N\nu t\,\mathcal H(x)P(x+1)$ and $xK_tP=K_t[xP]+Nt\,\mathcal H(x)P(x+1)$, the latter because $K_t[xP]=x^4P-Nt\mathcal H(x)(x+1)P(x+1)$. Third, for $f=\sum_{j<3}v_jx^j+K_t[P]$ these two facts and \eqref{eq:x-cubed} give
\begin{equation}\label{eq:nabla-coords}
 \mathcal R_t\big((\partial+\nu x)f\big)=\partial\mathcal R_t(f)+\nu\,\mathcal R_t(f)\mathsf A_d(z),\qquad
 \mathfrak q_t\big((\partial+\nu x)f\big)=\partial\mathfrak q_t(f)+\nu\,\mathcal R_t(f)\,\mathbf e(z),
\end{equation}
and the same at $t'$ with $\nu'$: multiplication by $x$ sends $1,x$ to $x,x^2$ and $x^2$ to the right side of \eqref{eq:x-cubed}, whose polynomial part is the last row of $\mathsf A_d(z)$ and whose remaining term contributes $v_2/(1-z)$ to the constant term of the quotient; and $(\partial+\nu x)P$ has constant term $\partial(P(0))$.

Now apply \eqref{eq:nabla-T} to $f=x^j$, for which $\partial f=0$: $(\partial+\nu'x)\mathbb Tx^j=\nu\,\mathbb Tx^{j+1}$. By \eqref{eq:nabla-coords} at $t'$, the left side has coordinates $\partial\Fr^{\mathbb T}_j+\nu'\Fr^{\mathbb T}_j\mathsf A_d(z')$ and $\partial\mathbf k^{\mathbb T}_j+\nu'\Fr^{\mathbb T}_j\mathbf e(z')$, where $\Fr^{\mathbb T}_j$ is the row of index $j$. By (1), the right side has coordinates $\nu\mathcal R_t(x^{j+1})\Fr^{\mathbb T}$ and $\nu(\mathcal R_t(x^{j+1})\mathbf k^{\mathbb T}+p^3\mathfrak q_t(x^{j+1}))$. For $j=0,1$ the row $\mathcal R_t(x^{j+1})$ is the unit row of index $j+1$ and $\mathfrak q_t(x^{j+1})=0$; for $j=2$, \eqref{eq:x-cubed} gives the last row of $\mathsf A_d(z)$ and $\mathfrak q_t(x^3)=1/(1-z)$. In all three cases $\mathcal R_t(x^{j+1})$ is the row of index $j$ of $\mathsf A_d(z)$ and $\mathfrak q_t(x^{j+1})$ is the entry of index $j$ of $\mathbf e(z)$. Comparing the two sides gives \eqref{eq:ode-F} and \eqref{eq:ode-k}.
\end{proof}
\begin{lemma}[The scalar $Q(0)$ as an entry of the closed operator]\label{lem:Q0}
Under the hypotheses of Proposition~\ref{prop:regular}, let $\mathbb T_{\rm cl}=U_{w^{p-1}}\circ T_w$, which is the operator of Lemma~\ref{lem:rank-four} for $\mathcal O=\Z_p$, $t=t'=w$ and $\varkappa=w^{p-1}$, and let $\mathbf k_{\rm cl}(w)\in\Z_p^3$ be its column. Then
\[
 p^3\,Q(0)=(\lambda_0,\lambda_1,0)\,\mathbf k_{\rm cl}(w).
\]
\end{lemma}
\begin{proof}
Put $u=w/\omega\in1+p\Z_p$, so that $\widetilde f=U_uf$. For $g\in\A$,
\[
 T_\omega(U_ug)(x)=\sum_{r<p}\omega^r\Phi_r(x)u^{px+r}g(px+r)=u^{px}\,T_wg(x),
\]
that is, $T_\omega U_u=U_{u^p}T_w$. Since $w^{p-1}u^{-p}=\omega^p/w=1/u$, this gives $\mathbb T_{\rm cl}f=U_{w^{p-1}}U_{u^{-p}}T_\omega\widetilde f=U_{1/u}T_\omega\widetilde f$. By \eqref{eq:qdef} and Lemma~\ref{lem:rel-division}(3) with $t=w$ and $\varkappa=1/u$, so that $t\varkappa=\omega$,
\[
 \mathbb T_{\rm cl}f=U_{1/u}\big(\gamma\widetilde f+p^3K_\omega[D_0Q]\big)=\gamma f+p^3K_w\big[u^{-x}D_0Q\big].
\]
The polynomial $\gamma f$ has degree at most one, and $u^{-x}D_0Q$ has constant term $Q(0)$. Hence $\mathfrak q_w(\mathbb T_{\rm cl}f)=p^3Q(0)$. On the other hand $\mathcal R_w(f)=(\lambda_0,\lambda_1,0)$ and $\mathfrak q_w(f)=0$, so Lemma~\ref{lem:rank-four}(1) gives $\mathfrak q_w(\mathbb T_{\rm cl}f)=(\lambda_0,\lambda_1,0)\mathbf k_{\rm cl}(w)$.
\end{proof}

\subsubsection*{The Legendre line}
Let $\tau$ be an indeterminate, put
\[
 \mathsf h(\tau)=(1-\tau)(1-2\tau)(1+\tau)(2-\tau)(\tau^2-6\tau+1)(\tau^2+4\tau-4)\in\Z[\tau],
\]
and let $\mathcal O$ now denote the $p$-adic completion of $R_*=\Z_p[\tau,1/\mathsf h]$. In the inverse limit $\mathcal O=\varprojlim_n R_*/p^nR_*$, an element whose reduction modulo $p^k$ vanishes is a multiple of $p^k$. Indeed its component modulo $p^{n+k}$ can be divided by $p^k$ to give a unique class modulo $p^n$, since $R_*$ has no $p$-torsion. These classes are compatible. Also, if $pF=0$, reducing modulo $p^{n+1}$ gives $F=0$ modulo $p^n$ for each $n$, so $F=0$. Thus the completion is separated, has no $p$-torsion and has reduction $\F_p[\tau,1/\bar{\mathsf h}]$. The latter is a domain. For two nonzero factors, dividing each by its largest power of $p$ leaves factors with nonzero product modulo $p$, so their original product is nonzero as well. We will use the following properties.
\begin{enumerate}[label=\textup{(O\arabic*)},ref=\textup{(O\arabic*)},leftmargin=3.2em]
\item\label{O:taylor}\emph{Expansion at zero.} Since $\mathsf h(0)=-8$ is a unit, $1/\mathsf h\in\Z_p[[\tau]]$, and the inclusion $\Z_p[\tau,1/\mathsf h]\subset\Z_p[[\tau]]$ extends to a continuous homomorphism $\mathcal O\to\Z_p[[\tau]]$, $F\mapsto F|_0$. It is injective: if $F|_0=0$, then $\bar F\in\F_p[\tau,1/\bar{\mathsf h}]\subset\F_p((\tau))$ is zero, so $F=pF_1$ with $F_1|_0=0$; by induction $F\in\bigcap_np^n\mathcal O=0$. The constant term of $F|_0$ is written $F(0)$.
\item\label{O:der}\emph{The derivation.} The derivation $\vartheta=\tau\,\dd/\dd\tau$ of $\Z_p[\tau,1/\mathsf h]$ is $p$-adically continuous and extends to $\mathcal O$; it is compatible with $\vartheta$ on $\Z_p[[\tau]]$, and $(\vartheta F)(0)=0$ for every $F\in\mathcal O$.
\item\label{O:eval}\emph{Evaluation.} If $\tau_*$ lies in the ring of integers $\mathcal O_{\mathcal K}$ of a finite unramified extension $\mathcal K$ of $\Q_p$ and $\mathsf h(\tau_*)$ is a unit, then $\tau\mapsto\tau_*$ extends to a continuous homomorphism $\mathcal O\to\mathcal O_{\mathcal K}$, $F\mapsto F(\tau_*)$.
\item\label{O:frob}\emph{Frobenius lifts.} Let $\varphi\in\Z_p[\tau]$ with $\varphi\equiv\tau^p\pmod{p\Z_p[\tau]}$. Then $\mathsf h(\varphi)\equiv\mathsf h(\tau^p)\equiv\mathsf h(\tau)^p\pmod p$ is a unit of $\mathcal O$, so $\tau\mapsto\varphi$ extends to a continuous endomorphism $F\mapsto F^\varphi$ of $\mathcal O$, with $F^\varphi\equiv F^p\pmod{p\mathcal O}$ for $F\in\Z_p[\tau,1/\mathsf h]$. If moreover $\vartheta\varphi=\nu_\varphi\varphi$ with $\nu_\varphi\in\mathcal O$, then $\vartheta(F^\varphi)=\nu_\varphi(\vartheta F)^\varphi$ for all $F\in\mathcal O$: this is the chain rule for $F\in\Z_p[\tau,1/\mathsf h]$, and both sides are continuous.
\end{enumerate}
The three parameters are, with $y_1=\tau$ and $y_2=1-\tau$,
\[
 w^{(0)}=\frac{\tau(1-\tau)}{16},\qquad w^{(1)}=\frac{\mathsf L(y_1)}{256}=\frac{\tau(1-\tau)^2}{16(1+\tau)^4},\qquad w^{(2)}=\frac{\mathsf L(y_2)}{256}=\frac{\tau^2(1-\tau)}{16(2-\tau)^4},
\]
of signatures $d_0=2$ and $d_1=d_2=4$, with scales $N_0=64$ and $N_1=N_2=256$. Put $z_\iota=N_\iota w^{(\iota)}$, so that $z_0=4\tau(1-\tau)$, $z_1=\mathsf L(\tau)$ and $z_2=\mathsf L(1-\tau)$. They lie in $\mathcal O$, and
\begin{equation}\label{eq:one-minus-z}
 1-z_0=(1-2\tau)^2,\qquad 1-z_1=\frac{(\tau^2-6\tau+1)^2}{(1+\tau)^4},\qquad 1-z_2=\frac{(\tau^2+4\tau-4)^2}{(2-\tau)^4}
\end{equation}
are units of $\mathcal O$. The first follows by expanding $1-4\tau(1-\tau)=1-4\tau+4\tau^2$. For the second, $(1+y)^4-16y(1-y)^2=y^4-12y^3+38y^2-12y+1=(y^2-6y+1)^2$; the third is the second at $y=1-\tau$, where $y^2-6y+1=\tau^2+4\tau-4$ and $1+y=2-\tau$. Write $w^{(\iota)}=\tau^{e_\iota}\mathsf u_\iota$ with $(e_0,e_1,e_2)=(1,1,2)$ and
\[
 \mathsf u_0=\frac{1-\tau}{16},\qquad\mathsf u_1=\frac{(1-\tau)^2}{16(1+\tau)^4},\qquad\mathsf u_2=\frac{1-\tau}{16(2-\tau)^4},
\]
which are units of $\mathcal O$ with $\mathsf u_0(0)=\mathsf u_1(0)=1/16$ and $\mathsf u_2(0)=1/256$. The logarithmic derivatives $\nu_\iota=\vartheta w^{(\iota)}/w^{(\iota)}=e_\iota+\vartheta\mathsf u_\iota/\mathsf u_\iota$ are
\begin{equation}\label{eq:nus}
 \nu_0=\frac{1-2\tau}{1-\tau},\qquad\nu_1=\frac{\tau^2-6\tau+1}{(1-\tau)(1+\tau)},\qquad\nu_2=\frac{4-4\tau-\tau^2}{(1-\tau)(2-\tau)} .
\end{equation}
Indeed $\nu_0=1-\tfrac{\tau}{1-\tau}$; $\nu_1=1-\tfrac{2\tau}{1-\tau}-\tfrac{4\tau}{1+\tau}$, with numerator $(1-\tau)(1+\tau)-2\tau(1+\tau)-4\tau(1-\tau)=\tau^2-6\tau+1$; and $\nu_2=2-\tfrac{\tau}{1-\tau}+\tfrac{4\tau}{2-\tau}$, with numerator $2(1-\tau)(2-\tau)-\tau(2-\tau)+4\tau(1-\tau)=4-4\tau-\tau^2$. All three are units of $\mathcal O$, with $\nu_\iota(0)=e_\iota$, and they satisfy
\begin{equation}\label{eq:five}
 (1+\tau)\,\nu_1+(2-\tau)\,\nu_2=\frac{(\tau^2-6\tau+1)+(4-4\tau-\tau^2)}{1-\tau}=5\,\nu_0 .
\end{equation}

\emph{The lift.} Fix any polynomial $\mathsf D\in p\Z_p[\tau]$ and put
\begin{equation}\label{eq:lift}
 \varphi(\tau)=\tau^p\,\mathsf d(\tau),\qquad\mathsf d(\tau)=16^{1-p}+\tau\,\mathsf D(\tau).
\end{equation}
Since $16^{p-1}\equiv1\pmod p$, one has $\mathsf d\equiv1$ and $\varphi\equiv\tau^p$ modulo $p$, so \ref{O:frob} applies; $\mathsf d$ is a unit of $\mathcal O$, and $\nu_\varphi=\vartheta\varphi/\varphi=p+\vartheta\mathsf d/\mathsf d\in\mathcal O$ has $\nu_\varphi(0)=p$. For $\iota=0,1,2$ put
\[
 \varkappa_\iota=\mathsf d^{-e_\iota}\,\frac{\mathsf u_\iota^{\,p}}{\mathsf u_\iota^{\varphi}}\in1+p\mathcal O,\qquad\text{so that}\qquad\big(w^{(\iota)}\big)^p=\varkappa_\iota\cdot\big(w^{(\iota)}\big)^{\varphi},
\]
because $(w^{(\iota)})^\varphi=\varphi^{e_\iota}\mathsf u_\iota^\varphi=\tau^{pe_\iota}\mathsf d^{e_\iota}\mathsf u_\iota^\varphi$; the membership in $1+p\mathcal O$ follows from $\mathsf d\equiv1$ and $\mathsf u_\iota^\varphi\equiv\mathsf u_\iota^p$ modulo $p$. At $\tau=0$,
\begin{equation}\label{eq:kappa-zero}
 \varkappa_\iota(0)=16^{(p-1)e_\iota}\,\mathsf u_\iota(0)^{p-1}=1\qquad(\iota=0,1,2),
\end{equation}
since $\mathsf u_\iota(0)=16^{-e_\iota}$. The lift enters the differential identities only through the chain rule in \ref{O:frob} and the relations just proved. These use $\mathsf d\equiv1\pmod p$, $\mathsf d(0)=16^{1-p}$ and $\vartheta\mathsf d(0)=0$. None requires a bound on $\deg\mathsf D$. Let
\[
 \mathbb T_\iota=U_{\varkappa_\iota}\circ T_{w^{(\iota)}},\qquad\Fr_\iota=\Fr^{\mathbb T_\iota}\in\mathrm M_3(\mathcal O),\qquad\mathbf k_\iota=\mathbf k^{\mathbb T_\iota}\in\mathcal O^3
\]
be the operator, matrix and column of Lemma~\ref{lem:rank-four} in signature $d_\iota$, for $t=w^{(\iota)}$, $t'=(w^{(\iota)})^\varphi$ and $\varkappa=\varkappa_\iota$. The hypotheses of part (2) of that lemma hold for $\partial=\vartheta$, with $\nu=\nu_\iota$ and $\nu'=\nu_\varphi\nu_\iota^\varphi$ by \ref{O:frob}; the relation $\vartheta\varkappa_\iota=(p\nu_\iota-\nu_\iota')\varkappa_\iota$ follows by applying $\vartheta$ to $(w^{(\iota)})^p=\varkappa_\iota(w^{(\iota)})^\varphi$ and cancelling the nonzero element $(w^{(\iota)})^\varphi$ of the integral domain $\mathcal O$. Write $A_\iota=\mathsf A_{d_\iota}(z_\iota)$ and $\mathbf e_\iota=\mathbf e(z_\iota)$; their entries lie in $\mathcal O$ by \eqref{eq:one-minus-z}, and $\mathsf A_{d_\iota}(z_\iota^\varphi)=A_\iota^\varphi$, $\mathbf e(z_\iota^\varphi)=\mathbf e_\iota^\varphi$. Then \eqref{eq:ode-F} and \eqref{eq:ode-k} read
\begin{equation}\label{eq:ode-branches}
 \vartheta\Fr_\iota=\nu_\iota A_\iota\Fr_\iota-\nu_\varphi\nu_\iota^\varphi\,\Fr_\iota A_\iota^\varphi,\qquad
 \vartheta\mathbf k_\iota=\nu_\iota\big(A_\iota\mathbf k_\iota+p^3\mathbf e_\iota\big)-\nu_\varphi\nu_\iota^\varphi\,\Fr_\iota\mathbf e_\iota^\varphi .
\end{equation}
\begin{lemma}[Values at $\tau=0$]\label{lem:cusp}
Let $\kappa_*\in\Z_p$ be the coefficient of $y^3$ in the series $\Lambda_1(y)$ of \ref{F:odd}. Then
\begin{gather*}
 \Fr_\iota(0)=\operatorname{diag}(1,p,p^2)\quad(\iota=0,1,2),\\
 \mathbf k_0(0)=(18\kappa_*,0,0)^{\mathsf t},\qquad\mathbf k_1(0)=\mathbf k_2(0)=(60\kappa_*,0,0)^{\mathsf t}.
\end{gather*}
\end{lemma}
\begin{proof}
For $p=5,7$ we first verify the part of \ref{F:odd} used here. For $s\ge1$ let $\Pi_s(y)$ be the polynomial with $\Pi_s(n)=\sum_{j=0}^{n-1}j^s$ on nonnegative integers. Writing $j^s$ as an integral combination of $i!\binom ji$, $0\le i\le s$, gives an integral combination of $i!\binom y{i+1}$ for $\Pi_s$. The denominators of its coefficients thus have $p$-adic order at most $\lfloor\log_p(s+1)\rfloor$. Set
\[
 \Lambda_1(y)=\sum_{s\ge1}\frac{(-1)^{s-1}p^s}{s}
 \left(\sum_{i=1}^{p-1}i^{-s}\right)\Pi_s(y),\qquad
 \mathsf m(y)=\prod_{i=1}^{p-1}(1+py/i).
\]
The coefficient orders of summand $s$ are at least $s-v_p(s)-\lfloor\log_p(s+1)\rfloor$, positive and tending to infinity since $p^j\ge5j$ for $j\ge1$. Thus $\Lambda_1\in py\Z_p\langle y\rangle$, with $\Lambda_1(y+1)-\Lambda_1(y)=\log\mathsf m(y)$. Replacing $i$ by $p-i$ gives $\mathsf m(-1-y)=\mathsf m(y)$, as $p-1$ is even. Summing the difference equation from $-n$ to $-1$ and from $0$ to $n-1$ shows $-\Lambda_1(-n)=\Lambda_1(n)$, hence oddness by the identity principle at zero. In $(p\ell n)!/(\ell n)!$ the multiples of $p$ contribute $p^{\ell n}$ and the others contribute $((p-1)!)^{\ell n}\prod_{j=0}^{\ell n-1}\mathsf m(j)$. Balance cancels both constant powers in the product with exponents $e_\ell$. Consequently $\Phi_0(x)=\exp(\sum_\ell e_\ell\Lambda_1(\ell x))$ first at every $x=n\ge0$ and then as a series. The exponent has zero linear term and cubic coefficient $(3\cdot2^3-6)\kappa_*=18\kappa_*$ or $(4^3-4)\kappa_*=60\kappa_*$, respectively. Its square starts in degree at least six. This proves the required expansion at both additional primes.

By \ref{O:taylor}, $F\mapsto F(0)$ is a homomorphism $\mathcal O\to\Z_p$. It carries $w^{(\iota)}$ and $(w^{(\iota)})^\varphi$ to $0$ and $\varkappa_\iota$ to $1$, by \eqref{eq:kappa-zero}. By Lemma~\ref{lem:rel-division}(2), $\Fr_\iota(0)$ and $\mathbf k_\iota(0)$ are therefore the matrix and the column of the operator $T_0$ with respect to $\mathcal R_0$ and $\mathfrak q_0$. Now $T_0f(x)=\Phi_0(x)f(px)$ and $K_0P=x^3P$, so $\mathcal R_0(f)$ is the row of the coefficients of $1,x,x^2$ in $f$ and $\mathfrak q_0(f)$ is the coefficient of $x^3$. By \ref{F:odd}, $\Phi_0=1+\kappa_dx^3+O(x^5)$ with $\kappa_2=18\kappa_*$ and $\kappa_4=60\kappa_*$. Hence $T_0x^j=p^jx^j+\kappa_dp^jx^{j+3}+O(x^{j+5})$, which gives the rows $p^j$ times the unit rows and the coefficients of $x^3$ equal to $\kappa_d,0,0$ for $j=0,1,2$.
\end{proof}

\subsubsection*{The gauge between the quartic and the Legendre systems}
For $\iota\in\{1,2\}$ put $\mathsf g_\iota=1+y_\iota$, that is, $\mathsf g_1=1+\tau$ and $\mathsf g_2=2-\tau$, and
\[
 \delta_\iota=\nu_\iota^{-1}\vartheta,\qquad a_\iota=\frac{\nu_0}{\nu_\iota},\qquad
 \mathsf G_\iota=\begin{pmatrix}
 \mathsf g_\iota&0&0\\
 \delta_\iota \mathsf g_\iota&\mathsf g_\iota a_\iota&0\\
 \delta_\iota^2\mathsf g_\iota&2a_\iota\delta_\iota \mathsf g_\iota+\mathsf g_\iota\delta_\iota a_\iota&\mathsf g_\iota a_\iota^2
 \end{pmatrix}\in\mathrm M_3(\mathcal O).
\]
Its determinant $\mathsf g_\iota^3a_\iota^3$ is a unit, so $\mathsf G_\iota\in\mathrm{GL}_3(\mathcal O)$. In terms of $y=y_\iota$ one has $\delta_\iota=\frac{\mathsf L(y)}{\mathsf L'(y)}\frac{\dd}{\dd y}=\frac{y(1-y)(1+y)}{y^2-6y+1}\frac{\dd}{\dd y}$ and, with $\mathsf q(y)=y^2-6y+1$,
\begin{gather*}
 a_\iota=-\frac{(1+y)(2y-1)}{\mathsf q},\qquad\delta_\iota \mathsf g_\iota=\frac{y(1-y)(1+y)}{\mathsf q},\\
 \delta_\iota a_\iota=\frac{y(1-y)(1+y)(13y^2-6y+5)}{\mathsf q^3},\qquad
 \delta_\iota^2\mathsf g_\iota=-\frac{y(1-y)(1+y)(y^4-12y^3+4y^2-1)}{\mathsf q^3},
\end{gather*}
and the other two entries of the last row of $\mathsf G_\iota$ are
\[
 2a_\iota\delta_\iota \mathsf g_\iota+\mathsf g_\iota\delta_\iota a_\iota=-\frac{y(1-y)(1+y)^2(4y^3-39y^2+22y-7)}{\mathsf q^3},\qquad \mathsf g_\iota a_\iota^2=\frac{(1+y)^3(2y-1)^2}{\mathsf q^2}.
\]
Indeed, for $\iota=1$ one has $y=\tau$, $\vartheta=y\,\dd/\dd y$, and \eqref{eq:nus} reads $\nu_1=\mathsf q/((1-y)(1+y))$, $\nu_0=(1-2y)/(1-y)$. For $\iota=2$ one has $\tau=1-y$, $\vartheta=-(1-y)\,\dd/\dd y$, and \eqref{eq:nus} reads $\nu_2=-\mathsf q/(y(1+y))$, $\nu_0=(2y-1)/y$, because $4-4\tau-\tau^2=-\mathsf q(y)$, $1-\tau=y$ and $2-\tau=1+y$. In both cases $\nu_\iota^{-1}\vartheta$ and $\nu_0/\nu_\iota$ are the displayed expressions; the derivatives $\delta_\iota a_\iota$ and $\delta_\iota^2\mathsf g_\iota$ are then computed from $\mathsf q'=2y-6$.
\begin{lemma}[Gauge identities]\label{lem:gauge}
For $\iota\in\{1,2\}$:
\begin{enumerate}
\item $\vartheta\mathsf G_\iota=\nu_\iota A_\iota\mathsf G_\iota-\nu_0\,\mathsf G_\iota A_0$;
\item $\mathsf G_\iota^{-1}\mathbf e_\iota=\mathsf g_\iota\,\mathbf e_0$;
\item $(8,35,0)\,\mathsf G_\iota+9\,(8,21,0)=-\dfrac{y_\iota^2-y_\iota+16}{y_\iota^2-6y_\iota+1}\,\big(27y_\iota-5,\ 14(5y_\iota-1),\ 0\big)$;
\item $\mathsf G_1(0)=I$ and $\mathsf G_2(0)=\operatorname{diag}(2,1,\tfrac12)$.
\end{enumerate}
\end{lemma}
\begin{proof}
All assertions are identities between rational functions of $y=y_\iota$.

(1) Dividing by $\nu_\iota$, the assertion is $\delta_\iota\mathsf G_\iota+a_\iota\mathsf G_\iota A_0=A_\iota\mathsf G_\iota$. The rows of index $0$ and $1$ of $A_0$ and $A_\iota$ are $(0,1,0)$ and $(0,0,1)$. The row of index zero of the left side is $(\delta_\iota \mathsf g_\iota,0,0)+a_\iota(0,\mathsf g_\iota,0)$, which is the row of index one of $\mathsf G_\iota$, as required. The row of index one of the left side is $(\delta_\iota^2\mathsf g_\iota,\delta_\iota(\mathsf g_\iota a_\iota),0)+a_\iota(0,\delta_\iota \mathsf g_\iota,\mathsf g_\iota a_\iota)$, which is the row of index two of $\mathsf G_\iota$. For the row of index two, the last rows of $A_0$ and $A_\iota$ are
\[
 \frac{y(1-y)}{(2y-1)^2}\Big(\frac12,\,3,\,6\Big),\qquad\frac{y(1-y)^2}{\mathsf q^2}\Big(\frac32,\,11,\,24\Big),
\]
by $z_0=4y(1-y)$, $\sigma_2=\tfrac14$, $z_\iota=\mathsf L(y)$, $\sigma_4=\tfrac3{16}$ and \eqref{eq:one-minus-z}. Both sides of the row of index two are then equal to
\[
 \frac{y(1-y)^2(1+y)}{\mathsf q^5}\Big(\frac{\mathsf p_0}{2},\ (1+y)\,\mathsf p_1,\ 24(1+y)^2(2y-1)^2\,\mathsf q\Big),
\]
with $\mathsf p_0=29y^6-392y^5+y^4+152y^3-y^2+16y+3$ and $\mathsf p_1=74y^5-757y^4+496y^3-14y^2+14y+11$. On the right side the row is $y(1-y)^2\mathsf q^{-2}$ times $\tfrac32$ times the row of index zero of $\mathsf G_\iota$, plus $11$ times its row of index one, plus $24$ times its row of index two. For the last entry this is $24y(1-y)^2\mathsf q^{-2}\cdot(1+y)^3(2y-1)^2\mathsf q^{-2}$, and for the first two entries the displayed entries of $\mathsf G_\iota$ give
\begin{align*}
 \mathsf p_0&=3\mathsf q^3+22y(1-y)\mathsf q^2-48y(1-y)(y^4-12y^3+4y^2-1),\\
 \mathsf p_1&=-11(2y-1)\mathsf q^2-24y(1-y)(4y^3-39y^2+22y-7),
\end{align*}
which are the two polynomials above after expansion. For the left side put $b=y(1-y)(1+y)$, $r=2y-1$ and
\begin{align*}
 n_0&=-b(y^4-12y^3+4y^2-1),\\
 n_1&=-b(1+y)(4y^3-39y^2+22y-7),\\
 n_2&=(1+y)^3r^2\mathsf q .
\end{align*}
The last row of $\mathsf G_\iota$ is $(n_0,n_1,n_2)/\mathsf q^3$. Write $n_{-1}=0$, $(c_0,c_1,c_2)=(1/2,3,6)$ and let $\mathfrak d_j$ be the entry of index $j$ of the last row on the left multiplied by $\mathsf q^5$. Differentiation of $n_j/\mathsf q^3$ contributes $b(\mathsf q n_j'-3\mathsf q'n_j)$. The first two rows of $A_0$ contribute the shifted entry $n_{j-1}$ in the matrix product, and $n_2/r^2=(1+y)^3\mathsf q$ cancels the only other denominator. Hence
\[
 \mathfrak d_j=b(\mathsf q n_j'-3\mathsf q'n_j)
 -(1+y)r\mathsf q\big(n_{j-1}+(1+y)^3\mathsf q\,y(1-y)c_j\big).
\]
Substituting $b'=1-3y^2$, $r'=2$ and $\mathsf q'=2y-6$, and collecting powers after removing the displayed common factors, gives
\begin{align*}
 \frac{2\mathfrak d_0}{y(1-y)^2(1+y)}&=29y^6-392y^5+y^4+152y^3-y^2+16y+3,\\
 \frac{\mathfrak d_1}{y(1-y)^2(1+y)^2}&=74y^5-757y^4+496y^3-14y^2+14y+11,\\
 \frac{\mathfrak d_2}{y(1-y)^2(1+y)^3}&=24(4y^4-28y^3+29y^2-10y+1)
 =24r^2\mathsf q.
\end{align*}
These are the same three entries after clearing the common denominator. All cancellations in this calculation are polynomial identities before specialization. Check~18 of the archive~\cite{Certificates} verifies these cancellations independently over the rational function field.

(2) Since $\mathsf G_\iota$ is lower triangular, $\mathsf G_\iota\,\mathsf g_\iota\mathbf e_0=(0,0,\mathsf g_\iota^2a_\iota^2/(1-z_0))^{\mathsf t}$, and by \eqref{eq:one-minus-z}
\[
 \mathsf g_\iota^2a_\iota^2\,(1-z_\iota)=(1+y)^2\cdot\frac{(1+y)^2(2y-1)^2}{\mathsf q^2}\cdot\frac{\mathsf q^2}{(1+y)^4}=(2y-1)^2=1-z_0 .
\]
(3) The rows of index $0$ and $1$ of $\mathsf G_\iota$ give $(8,35,0)\mathsf G_\iota=(8\mathsf g_\iota+35\delta_\iota \mathsf g_\iota,\ 35\mathsf g_\iota a_\iota,\ 0)$. The second entry plus $189$ is
\[
 \frac{-35(1+y)^2(2y-1)+189\,\mathsf q}{\mathsf q}=\frac{-70y^3+84y^2-1134y+224}{\mathsf q}=-\frac{14(5y-1)(y^2-y+16)}{\mathsf q},
\]
since $(1+y)^2(2y-1)=2y^3+3y^2-1$ and $(5y-1)(y^2-y+16)=5y^3-6y^2+81y-16$. The first entry plus $72$ is
\[
 \frac{(8y+80)\mathsf q+35y(1-y^2)}{\mathsf q}=\frac{-27y^3+32y^2-437y+80}{\mathsf q}=-\frac{(27y-5)(y^2-y+16)}{\mathsf q},
\]
since $(8y+80)(y^2-6y+1)=8y^3+32y^2-472y+80$ and $(27y-5)(y^2-y+16)=27y^3-32y^2+437y-80$.

(4) By \ref{O:der} the entries $\delta_\iota \mathsf g_\iota$, $\delta_\iota^2\mathsf g_\iota$ and $\delta_\iota a_\iota$ vanish at $\tau=0$, so $\mathsf G_\iota(0)=\operatorname{diag}(\mathsf g_\iota,\mathsf g_\iota a_\iota,\mathsf g_\iota a_\iota^2)(0)$, with $\mathsf g_1(0)=1$, $\mathsf g_2(0)=2$ and $a_\iota(0)=\nu_0(0)/\nu_\iota(0)=1/e_\iota$.
\end{proof}
The uniqueness statement used twice below is the following. Let $\mathcal N=\mathsf A_2(0)$ be the matrix with rows $(0,1,0)$, $(0,0,1)$, $(0,0,0)$; it is nilpotent, and $A_0(0)=A_0^\varphi(0)=\mathcal N$ because $z_0(0)=0$.
\begin{lemma}\label{lem:unique}
\begin{enumerate}
\item If $X\in\mathrm M_3(\mathcal O)$ satisfies $\vartheta X=\nu_0A_0X-\nu_\varphi\nu_0^\varphi XA_0^\varphi$ and $X(0)=0$, then $X=0$.
\item If $\mathbf x\in\mathcal O^3$ satisfies $\vartheta\mathbf x=\nu_0A_0\mathbf x$ and $\mathbf x(0)=0$, then $\mathbf x=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
By \ref{O:taylor} it suffices to show that the expansions at zero vanish. Suppose that $X|_0=\sum_{j\ge j_0}X_j\tau^j$ with $X_{j_0}\ne0$; then $j_0\ge1$. The coefficient of $\tau^{j_0}$ in the equation is $j_0X_{j_0}=\mathcal NX_{j_0}-pX_{j_0}\mathcal N$, because $\nu_0(0)=1$ and $(\nu_\varphi\nu_0^\varphi)(0)=p$. Left multiplication by $\mathcal N$ and right multiplication by $p\mathcal N$ are commuting nilpotent endomorphisms of $\mathrm M_3(\Q_p)$, and each has cube zero. In the binomial expansion of the fifth power of their difference $\mathcal M$ each term contains a third power of one of them. Thus $\mathcal M^5=0$ and
\[
 (j_0-\mathcal M)^{-1}=\sum_{i=0}^4j_0^{-i-1}\mathcal M^i
 \quad\text{over }\Q_p .
\] Hence $X_{j_0}=0$, a contradiction. In (2) the coefficient of $\tau^{j_0}$ gives $(j_0-\mathcal N)\mathbf x_{j_0}=0$, and $j_0-\mathcal N$ is invertible.
\end{proof}
\begin{lemma}[The gauge commutes with the transfer]\label{lem:intertwine}
For $\iota\in\{1,2\}$ one has $\Fr_\iota\,\mathsf G_\iota^\varphi=\mathsf G_\iota\,\Fr_0$ in $\mathrm M_3(\mathcal O)$.
\end{lemma}
\begin{proof}
Put $\Psi=\mathsf G_\iota^{-1}\Fr_\iota\mathsf G_\iota^\varphi$. By \ref{O:frob} and Lemma~\ref{lem:gauge}(1), $\vartheta(\mathsf G_\iota^\varphi)=\nu_\varphi(\vartheta\mathsf G_\iota)^\varphi=\nu_\varphi\nu_\iota^\varphi A_\iota^\varphi\mathsf G_\iota^\varphi-\nu_\varphi\nu_0^\varphi\mathsf G_\iota^\varphi A_0^\varphi$. With \eqref{eq:ode-branches} and Lemma~\ref{lem:gauge}(1),
\begin{align*}
 \vartheta\Psi&=-\mathsf G_\iota^{-1}(\vartheta\mathsf G_\iota)\Psi+\mathsf G_\iota^{-1}(\vartheta\Fr_\iota)\mathsf G_\iota^\varphi+\mathsf G_\iota^{-1}\Fr_\iota\,\vartheta(\mathsf G_\iota^\varphi)\\
 &=\big(-\nu_\iota\mathsf G_\iota^{-1}A_\iota\mathsf G_\iota+\nu_0A_0\big)\Psi
   +\mathsf G_\iota^{-1}\big(\nu_\iota A_\iota\Fr_\iota-\nu_\varphi\nu_\iota^\varphi\Fr_\iota A_\iota^\varphi\big)\mathsf G_\iota^\varphi\\
 &\qquad+\mathsf G_\iota^{-1}\Fr_\iota\big(\nu_\varphi\nu_\iota^\varphi A_\iota^\varphi\mathsf G_\iota^\varphi-\nu_\varphi\nu_0^\varphi\mathsf G_\iota^\varphi A_0^\varphi\big)\\
 &=\nu_0A_0\Psi-\nu_\varphi\nu_0^\varphi\,\Psi A_0^\varphi ,
\end{align*}
since $\mathsf G_\iota^{-1}A_\iota\mathsf G_\iota\Psi=\mathsf G_\iota^{-1}A_\iota\Fr_\iota\mathsf G_\iota^\varphi$ and the two terms containing $\Fr_\iota A_\iota^\varphi\mathsf G_\iota^\varphi$ cancel. By \eqref{eq:ode-branches}, $\Fr_0$ satisfies the same equation. By Lemmas~\ref{lem:cusp} and~\ref{lem:gauge}(4), and because $\mathsf G_\iota^\varphi(0)=\mathsf G_\iota(0)$ is diagonal, $\Psi(0)=\operatorname{diag}(1,p,p^2)=\Fr_0(0)$. Lemma~\ref{lem:unique}(1) gives $\Psi=\Fr_0$.
\end{proof}
\begin{proposition}[The relation between the three extensions]\label{prop:trace}
For every prime $p\ge5$ and every polynomial $\mathsf D\in p\Z_p[\tau]$ in \eqref{eq:lift}, the following identity holds in $\mathcal O^3$.
\begin{equation}\label{eq:primitive-sum}
 \mathsf G_1^{-1}\,\mathbf k_1+\mathsf G_2^{-1}\,\mathbf k_2=5\,\mathbf k_0 .
\end{equation}
\end{proposition}
\begin{proof}
For $\iota\in\{1,2\}$ put $\mathbf x_\iota=\mathsf G_\iota^{-1}\mathbf k_\iota$. By \eqref{eq:ode-branches} and Lemma~\ref{lem:gauge}(1),
\begin{align*}
 \vartheta\mathbf x_\iota&=-\mathsf G_\iota^{-1}\big(\nu_\iota A_\iota\mathsf G_\iota-\nu_0\mathsf G_\iota A_0\big)\mathbf x_\iota+\mathsf G_\iota^{-1}\Big(\nu_\iota\big(A_\iota\mathbf k_\iota+p^3\mathbf e_\iota\big)-\nu_\varphi\nu_\iota^\varphi\Fr_\iota\mathbf e_\iota^\varphi\Big)\\
 &=\nu_0A_0\mathbf x_\iota+p^3\nu_\iota\,\mathsf G_\iota^{-1}\mathbf e_\iota-\nu_\varphi\nu_\iota^\varphi\,\mathsf G_\iota^{-1}\Fr_\iota\mathbf e_\iota^\varphi .
\end{align*}
By Lemma~\ref{lem:gauge}(2), $\mathsf G_\iota^{-1}\mathbf e_\iota=\mathsf g_\iota\mathbf e_0$, and applying $\varphi$, $(\mathsf G_\iota^\varphi)^{-1}\mathbf e_\iota^\varphi=\mathsf g_\iota^\varphi\mathbf e_0^\varphi$. By Lemma~\ref{lem:intertwine}, $\mathsf G_\iota^{-1}\Fr_\iota=\Fr_0(\mathsf G_\iota^\varphi)^{-1}$. Hence
\[
 \vartheta\mathbf x_\iota=\nu_0A_0\mathbf x_\iota+p^3\,\nu_\iota \mathsf g_\iota\,\mathbf e_0-\nu_\varphi\,(\nu_\iota \mathsf g_\iota)^\varphi\,\Fr_0\mathbf e_0^\varphi\qquad(\iota=1,2),
\]
and by \eqref{eq:ode-branches}, $\vartheta\mathbf k_0=\nu_0A_0\mathbf k_0+p^3\nu_0\mathbf e_0-\nu_\varphi\nu_0^\varphi\Fr_0\mathbf e_0^\varphi$. Put $\mathbf x=\mathbf x_1+\mathbf x_2-5\mathbf k_0$. By \eqref{eq:five}, $\nu_1\mathsf g_1+\nu_2\mathsf g_2-5\nu_0=0$, and the same holds after applying $\varphi$. Therefore $\vartheta\mathbf x=\nu_0A_0\mathbf x$. By Lemmas~\ref{lem:cusp} and~\ref{lem:gauge}(4),
\[
 \mathbf x(0)=\Big(\frac{60\kappa_*}{1}+\frac{60\kappa_*}{2}-5\cdot18\kappa_*\Big)(1,0,0)^{\mathsf t}=0 ,
\]
and Lemma~\ref{lem:unique}(2) gives $\mathbf x=0$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:exact81}]
Let $\tau_1=(1+3\sqrt{-7})/2$ be the parameter of Lemma~\ref{lem:a-c-fibres}, a root of $\tau^2-\tau+16$, in the ring of integers of $\mathcal K=\Q_p(\sqrt{-7})$, which is unramified. Then $\tau_1(1-\tau_1)=16$, and reducing modulo $\tau^2=\tau-16$,
\[
 \tau_1(1-\tau_1)^2=16(1-\tau_1),\qquad(1+\tau_1)^2=3(\tau_1-5),\qquad(1+\tau_1)^4=9(\tau_1-5)^2=81(1-\tau_1),
\]
so that $\mathsf L(\tau_1)=256/81$. The other root $1-\tau_1$ satisfies the same equation, so $\mathsf L(1-\tau_1)=256/81$ as well. Hence
\begin{equation}\label{eq:values-tau1}
 w^{(0)}(\tau_1)=1,\qquad w^{(1)}(\tau_1)=w^{(2)}(\tau_1)=\frac1{81},
\end{equation}
and the same values are taken at $1-\tau_1$. The number $\mathsf h(\tau_1)$ is a unit. Indeed the quadratic norms from $\Q(\sqrt{-7})$ to $\Q$ of $1-\tau_1$, $1-2\tau_1$, $1+\tau_1$, $2-\tau_1$ are $16$, $63$, $18$, $18$, and $\tau_1^2-6\tau_1+1=-5(\tau_1+3)$, $\tau_1^2+4\tau_1-4=5(\tau_1-4)$, where $\tau_1+3$ and $\tau_1-4$ have norm $28$; all these numbers are prime to $p>7$. By \ref{O:eval} there is the evaluation $F\mapsto F(\tau_1)$.

\emph{Choice of the lift.} Let $\tau_1^\flat$ be the image of $\tau_1$ under the automorphism $\flat$ of \ref{F:xi}; it is $\tau_1$ or $1-\tau_1$, and $\tau_1^\flat\equiv\tau_1^p\pmod p$. The number $\tau_1^{-p-1}(\tau_1^\flat-16^{1-p}\tau_1^p)$ lies in $p\mathcal O_{\mathcal K}$, and $1,\tau_1$ generate $\mathcal O_{\mathcal K}$ over $\Z_p$ when $\mathcal K\ne\Q_p$, because the discriminant $-63$ of $\tau^2-\tau+16$ is a unit. Hence there is $\mathsf D\in p\Z_p[\tau]$ of degree at most one with $\mathsf D(\tau_1)=\tau_1^{-p-1}(\tau_1^\flat-16^{1-p}\tau_1^p)$. For the lift \eqref{eq:lift} defined by this $\mathsf D$,
\[
 \varphi(\tau_1)=16^{1-p}\tau_1^p+\tau_1^{p+1}\mathsf D(\tau_1)=\tau_1^\flat .
\]
By \eqref{eq:values-tau1}, $(w^{(\iota)})^\varphi(\tau_1)=w^{(\iota)}(\tau_1^\flat)=w^{(\iota)}(\tau_1)$. Write $w_\iota$ for this rational number, $1$ or $1/81$. Evaluating $(w^{(\iota)})^p=\varkappa_\iota(w^{(\iota)})^\varphi$ at $\tau_1$ gives $\varkappa_\iota(\tau_1)=w_\iota^{p-1}$. By Lemma~\ref{lem:rel-division}(2), applied to the evaluation at $\tau_1$ and to the inclusion $\Z_p\subset\mathcal O_{\mathcal K}$, the column $\mathbf k_\iota(\tau_1)$ is the column of the operator $U_{w_\iota^{p-1}}\circ T_{w_\iota}$ at $t=t'=w_\iota$, that is,
\[
 \mathbf k_0(\tau_1)=\mathbf k_{\rm cl}(1)\ \ (d=2),\qquad\mathbf k_1(\tau_1)=\mathbf k_2(\tau_1)=\mathbf k_{\rm cl}(1/81)\ \ (d=4),
\]
in the notation of Lemma~\ref{lem:Q0}.

\emph{Evaluation.} Evaluate \eqref{eq:primitive-sum} at $\tau_1$ and multiply on the left by the row $(8,21,0)$. Both $y_1(\tau_1)=\tau_1$ and $y_2(\tau_1)=1-\tau_1$ are roots of $y^2-y+16$, so Lemma~\ref{lem:gauge}(3) gives $(8,35,0)\mathsf G_\iota(\tau_1)=-9(8,21,0)$, that is, $(8,21,0)\mathsf G_\iota(\tau_1)^{-1}=-\tfrac19(8,35,0)$ for $\iota=1,2$. Therefore
\[
 -\frac29\,(8,35,0)\,\mathbf k_{\rm cl}(1/81)=5\,(8,21,0)\,\mathbf k_{\rm cl}(1).
\]
The weights $35x+8$ at $w=1/81$ and $21x+8$ at $w=1$ satisfy the hypotheses of Proposition~\ref{prop:regular} with $\gamma=p$, by Section~\ref{sec:onestep}. Write $Q_{81}$ and $Q_1$ for their series \eqref{eq:qdef}. Lemma~\ref{lem:Q0} turns the last identity into
\[
 -\frac29\,p^3\,Q_{81}(0)=5\,p^3\,Q_1(0).
\]
By Theorem~\ref{conj:digit}, $Q_1(0)=0$. Hence $Q_{81}(0)=0$, and the congruence modulo $p^{3a+3}$ follows from the equivalence in Theorem~\ref{conj:digit}.
\end{proof}
\begin{remark}[Dual formulation]\label{rem:dual}
The column $\mathbf k^{\mathbb T}$ of Lemma~\ref{lem:rank-four} has the following interpretation, which is the form used in Sections~\ref{sec:endpoints-new} and~\ref{sec:exceptional-closures}. Use the corresponding coefficient ring of Lemma~\ref{lem:rank-four}, assume $1-Nt$ is a unit, and put $M_d=\A_{\mathcal O}/K_t\A_{\mathcal O}$ and $D_d=\A_{\mathcal O}/K_t[x\A_{\mathcal O}]$, with bases $1,x,x^2$ and $1,x,x^2,[K_t1]$; the kernel of $D_d\to M_d$ is spanned by $b=[K_t1]$, and $[K_tP]=P(0)\,b$ in $D_d$. The functional $\xi_d=\mathfrak q_t$ on $D_d$ is the coordinate on $b$, and \eqref{eq:nabla-coords} says that $\nabla\xi_d=-h_d\,\dd\log z$ for the functional $h_d(v)=v_2/(1-z)$ on rows, whose column is $\mathbf e(z)$. After inverting $p$, the functional $U_d=p^{-3}\,\mathbf k^{\mathbb T}$ on rows is the difference between the pullback of $\xi_d$ by the transfer, divided by $p^3$, and $\xi_d$; it is called the \emph{primitive defect}. In this language $J_y=\mathsf G_\iota^{-1}$, the parameter $\tau$ is written $s$, and \eqref{eq:primitive-sum} reads $J_sU_{4,s}+J_{1-s}U_{4,1-s}=5U_2$; Lemma~\ref{lem:Q0} says that the closed primitive defect takes the value $Q(0)$ on an affine eigenrow.
\end{remark}

\section{All-order block recurrences and unrestricted harmonic congruences}\label{sec:height-expansions}
There are two sources of height recurrences: the finite quotient and the explicit dilation on its kernel. Keeping every power of the dilation gives a recurrence for arbitrary analytic weights. For affine eigenweights it determines the growth in precision and transfers two digits of a known harmonic evaluation to every multiplier.

\subsection{A recurrence for every analytic weight}
Fix a positive integer $L$ and integers $e_1,\ldots,e_L$. Take a balanced factorial ratio $g_n=\prod_{\ell=1}^L((\ell n)!)^{e_\ell}$ with $\sum_\ell\ell e_\ell=0$, and assume $c_b=\sum_{b\mid\ell}e_\ell\ge0$ for every $2\le b\le L$. Form the multiset $\mathcal S$ containing $c_b$ copies of every reduced $i/b$ with $0<i<b$. Let $q=\#\mathcal S\ge1$, $N=\prod_\ell\ell^{\ell e_\ell}$, $p>\max(7,L)$, and choose $w\in\Z_p^\times$ with $1-Nw\in\Z_p^\times$. Let $\omega$ be its Teichm\"uller representative. For $\mathcal V\in\A$ put
\[
 \mathcal H(x)=\prod_{\alpha\in\mathcal S}(x+\alpha),\qquad
 K_\omega \mathcal V(x)=x^q\mathcal V(x)-N\omega \mathcal H(x)\mathcal V(x+1).
\]
Here $\mathcal H$ and $K_\omega$ generalize the cubic notation. To see the consecutive ratio, write
\begin{align*}
 \frac{g_{n+1}}{g_n}
 &=\prod_{\ell=1}^L\left(\ell^\ell
     \prod_{i=1}^\ell(n+i/\ell)\right)^{e_\ell}
 =N(n+1)^{\sum_\ell e_\ell}\mathcal H(n).
\end{align*}
Each reduced fraction with denominator $b>1$ appears once for each multiple $\ell$ of $b$, hence with exponent $c_b$. The fraction $1$ occurs once for each $\ell$. Counting all factors with multiplicities gives $q+\sum_\ell e_\ell=\sum_\ell\ell e_\ell=0$, so the ratio is $N\mathcal H(n)/(n+1)^q$. The nonnegative $c_b$ and $p>L$ ensure the integral digit interpolation of \cite[Theorem~A]{SDT}. Use $\Phi_r$ and $T_t$ as in \ref{F:blocks} with these $g_n$.
Let $f\in\A=\Z_p\langle x\rangle$. For $a,m\ge0$ use the block sum $I_{a,m}$ of \eqref{eq:block} with this $g_n,w,f$, and write $\mathsf Y_a(m)=I_{a,m}/(g_m\omega^m)$. For a sequence $Y=(Y_a)_{a\ge0}$ let $\mathsf S_{\rm ht}$ shift its height, so $(\mathsf S_{\rm ht}Y)_a=Y_{a+1}$. By \cite[Proposition~4.1]{SDT}, $T_\omega$ acts on the free rank-$q$ quotient $\A/K_\omega\A$. Write $\mathsf Y(m)=(\mathsf Y_a(m))_{a\ge0}$. Let $\mathsf c_{\rm ht}(X)\in\Z_p[X]$ be the monic characteristic polynomial of the induced operator on this quotient.

\begin{theorem}[Higher height recurrences]\label{th:height-recurrences}
For every $r,a,m\ge0$,
\[
 \left[\prod_{i=0}^{r-1}(\mathsf S_{\rm ht}-p^{q+i})\mathsf c_{\rm ht}(\mathsf S_{\rm ht})\mathsf Y(m)\right]_a
 \in p^{(q+r)a+qr+\binom r2}\Z_p .
\]
The empty product is the identity. These recurrences include analytic weights with no eigenrow hypothesis.
\end{theorem}
\begin{proof}
Put $h(x)=\exp(x\log(w/\omega))f(x)$. The digit identity gives $T_\omega^a h(m)=\mathsf Y_a(m)$: expanding the $a$ transfer steps generates the integers $n=mp^a,\ldots,(m+1)p^a-1$, the factorial quotients telescope to $g_n/g_m$, and if $n=mp^a+\sum_{i=0}^{a-1}r_ip^i$ then $n-m\equiv\sum_i r_i\pmod{p-1}$. Thus the product of digit powers is $\omega^{n-m}$. Multiplication by $h(n)$ converts the resulting factor to $w^n/\omega^m$. By Cayley--Hamilton, $\mathsf c_{\rm ht}(T_\omega)h$ is in $K_\omega\A$. Write it uniquely as $K_\omega[D_0\mathcal V]$ by \cite[Proposition~4.1]{SDT}, where $D_0(x)=\prod_{b\ge0}\Phi_0(p^b x)$ is the unit associated with the zero digit. Indeed $\Phi_0\in1+p^3x\A$ by \cite[Lemma~2.2]{SDT}, so the $b$th factor differs from one by an element of $p^{3+b}x\A$. The products and their inverses converge in $\A$, with $D_0(x)=\Phi_0(x)D_0(px)$. For $j\ge0$ put
\[
 \mathcal L_j(x)=K_\omega[D_0(x)x^j],\qquad \mathcal V(x)=\sum_{j\ge0}v_jx^j.
\]
Applying the kernel identity of \cite[Proposition~4.1]{SDT} and $\omega^p=\omega$ gives
\[
 T_\omega K_\omega[D_0\mathcal V]
 =p^q K_\omega[\Phi_0(x)D_0(px)\mathcal V(px)]
 =p^q K_\omega[D_0(x)\mathcal V(px)].
\]
Iteration yields $T_\omega^a K_\omega[D_0\mathcal V]=p^{qa}K_\omega[D_0(x)\mathcal V(p^ax)]$. Hence the following expansion converges uniformly in $m$:
\[
 [\mathsf c_{\rm ht}(\mathsf S_{\rm ht})\mathsf Y(m)]_a=\sum_{j\ge0}v_j p^{(q+j)a} \mathcal L_j(m).
\]
Indeed $v_j\to0$ and $\mathcal L_j$ has Gauss norm at most one. The factor $\mathsf S_{\rm ht}-p^{q+i}$ multiplies the $j$th summand by $p^{q+j}-p^{q+i}$. For $j<r$ the factor with $i=j$ vanishes. For $j\ge r$ each difference is $p^{q+i}(p^{j-i}-1)$ with unit second factor, so the product has valuation $\sum_{i=0}^{r-1}(q+i)=qr+\binom r2$. Finally $(q+j)a\ge(q+r)a$. This gives the stated modulus.
\end{proof}

\subsection{Jets of the affine error}
Return to the four elliptic signatures and the hypotheses of Proposition~\ref{prop:regular}. Put $\mathsf Z_a(m)=B_{a+1}(m)-\varepsilon B_a(m)$ and $\mathsf Z(m)=(\mathsf Z_a(m))_{a\ge0}$. Write $Q(x)=\sum_{j\ge0}u_jx^j$ for \eqref{eq:qdef}; retain $\mathcal L_j$ with $q=3$.
\begin{theorem}[Vanishing order and precision]\label{th:height-jets}
For every $j\ge0$ one has $u_j\in p^{\min(j,p-5)}\Z_p$. For $0\le r\le p-5$, the following conditions are equivalent:
\begin{enumerate}
\item $u_0=\cdots=u_{r-1}=0$;
\item $\mathsf Z_a(m)\in p^{(2+r)(a+1)}\Z_p$ for all $a,m\ge0$;
\item $\mathsf Z_a(0)\in p^{(2+r)(a+1)}\Z_p$ for an unbounded set of heights $a$.
\end{enumerate}
For unrestricted $r\ge0$ the same equivalence holds with exponent $(2+r)a+2+\min(r,p-5)$. In particular if the first nonzero coefficient is $u_k$, then for every $a>v_p(u_k)$,
\[
 v_p(\mathsf Z_a(0))=(2+k)a+2+v_p(u_k).
\]
For every offset $m$ and every $r,a\ge0$ one also has the unconditional recurrence
\[
 \left[\prod_{i=0}^{r-1}(\mathsf S_{\rm ht}-p^{2+i})\mathsf Z(m)\right]_a
 \in p^{(2+r)a+2+2r+\binom r2+\min(r,p-5)}\Z_p .
\]
In particular $\mathsf Z_{a+1}(m)-p^2\mathsf Z_a(m)\in p^{3a+5}\Z_p$ even in base $81$.
\end{theorem}
\begin{proof}
Fix $1\le k\le p-5$ and put $s=k+3\le p-2$. The small-precision estimate \ref{F:small} gives $\deg (T_\omega h\bmod p^s)<s$ for $h\in\A$ at a regular unit: in each digit product the degree-$j$ coefficient is divisible by $p^{\min(j,s)}$, and the coefficient in $h(px+r)$ is divisible by $p^j$. The same estimate holds for $\gamma\widetilde f$. In fact $v_p(\gamma)\ge1$ and the degree-$j$ coefficient of $\widetilde f$ is a sum of multiples of $\Lambda^j/j!$ and $\Lambda^{j-1}/(j-1)!$, where $\Lambda\in p\Z_p$. For $i<p$ the denominator $i!$ is a unit. For $i\ge p$ one has $i-v_p(i!)\ge i-(i-1)/(p-1)\ge p-1$. Thus all terms of degree $j\ge s$ disappear in $\gamma\widetilde f\bmod p^s$. It follows that $K_\omega[D_0Q]$ has degree at most $k+2$ modulo $p^k$.

Reduce $D_0Q$ modulo $p^k$. This leaves a polynomial since the coefficients tend to zero. If its degree is $d_*$ and its leading coefficient is $b_*\ne0$ in $\Z/p^k\Z$, the coefficient of $x^{d_*+3}$ in $K_\omega[D_0Q]$ is $(1-N\omega)b_*$. This is nonzero even when $b_*$ is a zero divisor, since $1-N\omega$ is a unit. Thus $d_*+3\le k+2$, or $d_*<k$. For the zero polynomial all coefficients vanish modulo $p^k$. Taking $k=\min(j,p-5)$ for $j\ge1$ gives $v_p([x^j]D_0Q)\ge\min(j,p-5)$.

For each $s\le p-2$ the series $\Phi_0$ also satisfies $v_p([x^j]\Phi_0)\ge\min(j,s)$ by the same digit estimate. These inequalities are preserved by products and limits. They are preserved by inversion of a unit with constant term one: the coefficient recursion for its reciprocal uses products in degrees $i,j-i$, and $\min(i,s)+\min(j-i,s)\ge\min(j,s)$. They therefore hold for $D_0^{-1}$. In the coefficient of $x^j$ in $(D_0Q)D_0^{-1}$, each product with indices $i,j-i$ has order at least $\min(i,p-5)+\min(j-i,p-5)\ge\min(j,p-5)$. This gives $v_p(u_j)\ge\min(j,p-5)$.

By \eqref{eq:obstruction}, $\mathsf Z_a(m)=p^{2a+2}\sum_{j\ge0}u_jp^{aj}\mathcal L_j(m)$. Under the first condition only $j\ge r$ occur. Each summand has order at least $2a+2+aj+\min(j,p-5)\ge(2+r)a+2+\min(r,p-5)$, which equals $(2+r)(a+1)$ for $r\le p-5$. This proves the second condition. The second gives the third. At $m=0$ every $\mathcal L_j(0)$ takes the same unit value $-N\omega \mathcal H(0)D_0(1)$. If $u_k$ is the first nonzero coefficient, then $u_kp^{ak}$ has strictly smaller valuation than every later term of $Q(p^a)$ as soon as $a>v_p(u_k)$. Indeed $aj\ge ak+a>ak+v_p(u_k)$ for $j>k$. This proves the exact valuation. If $k<r$, the desired lower bound minus the exact valuation is $(r-k)a+\min(r,p-5)-v_p(u_k)$, positive for all sufficiently large $a$, contrary to the third condition. For $Q=0$ all conditions hold at once. Applying the height shifts to the expansion as in Theorem~\ref{th:height-recurrences} kills its first $r$ terms. In the surviving terms $v_p(u_j)\ge\min(r,p-5)$ and the valuations of the $r$ factors total $2r+\binom r2$, as claimed.
\end{proof}
More precisely, at a fixed offset $m$ with at least one $u_j\mathcal L_j(m)\ne0$, let $k_m$ be the least such index. The same comparison gives
$v_p(\mathsf Z_a(m))=(2+k_m)a+2+v_p(u_{k_m}\mathcal L_{k_m}(m))$
whenever $a>v_p(u_{k_m}\mathcal L_{k_m}(m))$. When all these products vanish, the exact series gives $\mathsf Z_a(m)=0$ for every $a$.

\subsection{A two-digit formula for every multiplier in base one}
For $M\ge1$ and $a\ge0$ put $W_a(M)=\sum_{0\le n<Mp^a}(21n+8)\binom{2n}{n}^3$. As before $h_p=H_{p-1}/p^2$. The following result removes the central-binomial unit hypothesis in \cite[Theorem~1]{ZZW} at every $p>7$.
\begin{theorem}[All multipliers]\label{th:all-multipliers}
For every $p>7$, $M\ge1$ and $a\ge0$,
\begin{equation}\label{eq:all-multipliers}
 \frac{W_{a+1}(M)-pW_a(M)}
 {M^4p^{4a+4}\binom{2Mp^a}{Mp^a}^{3}}
 \equiv-6h_p\pmod{p^2}.
\end{equation}
For each individual offset $m\ge0$ the corresponding formula is
\[
 \frac{B_{a+1}(m)-B_a(m)}{p^{3a+3}}
 \equiv6h_p\big[m^4-64(m+\tfrac12)^3(m+1)\big]\pmod{p^2}.
\]
\end{theorem}
\begin{proof}
Theorem~\ref{conj:digit} gives $Q=pxR$ with $R\in\A$. By Theorem~\ref{th:height-jets}, $[x^j]R=u_{j+1}/p$ has order at least $\min(j+1,p-5)-1$. Since $p\ge11$, this gives order at least one for $j=1$ and at least two for $j\ge2$. Equation~\eqref{eq:obstruction} gives
\[
 \frac{\mathsf Z_a(m)}{p^{3a+3}}=K_1[D_0(x)xR(p^ax)](m).
\]
At $m=0$ this is $-8D_0(1)R(p^a)$. Use $C_n=\binom{2n}n$ as in Section~\ref{sec:intro}. For $a=0$ one has $C_{p^a}=2$. For $a\ge1$ use $C_{p^a}=2\prod_{i=1}^{p^a-1}(1+p^a/i)$. If $v_p(i)\le a-2$ then $p^a/i\in p^2\Z_p$. Thus modulo $p^2$ only $i=p^{a-1}u$ with $1\le u<p$ can affect the product. Their contribution is $1+p\sum_{u=1}^{p-1}u^{-1}\equiv1\pmod{p^2}$ because $1/u+1/(p-u)=p/(u(p-u))\in p\Z_p$. Thus $C_{p^a}\equiv2\pmod{p^2}$ for every $a$. By \cite[Theorem~1]{ZZW} with multiplier one, the left side at $m=0$ is $-6C_{p^a}^3 h_p\bmod p^2$. Since $D_0\in1+p^3x\A$ by \cite[Proposition~4.1]{SDT}, we obtain $R(p^a)\equiv6h_p\pmod{p^2}$. At $a=2$, $R(p^2)-R(0)\in p^2\Z_p$, so this implies $R(0)\equiv6h_p$. At $a=0$, it gives $R(1)\equiv6h_p$. As the coefficients of degrees at least two vanish modulo $p^2$, subtraction shows that the linear coefficient also vanishes modulo $p^2$. Thus $R\equiv6h_p\bmod p^2\A$. Substitution in the exact block formula now gives the individual-offset result because $K_1x(m)=m^4-64(m+1/2)^3(m+1)$.

For initial sums, sum the exact expression before any reduction in precision. For any $\mathcal V\in\A$ the defining ratio of $g_n=\binom{2n}{n}^3$ yields
\[
 g_m K_1\mathcal V(m)=m^3g_m\mathcal V(m)-(m+1)^3g_{m+1}\mathcal V(m+1).
\]
In the exact block identity put $\mathcal V(x)=D_0(x)xR(p^ax)$. Then
\begin{align*}
 I_{a+1,m}-pI_{a,m}
 &=p^{a+1}g_m \mathsf Z_a(m)=p^{4a+4}g_m K_1\mathcal V(m).
\end{align*}
Summing over $0\le m<M$, consecutive terms cancel and only $-M^3g_M\mathcal V(M)$ survives on the right after the common power of $p$ is removed. On the left the blocks partition the two initial ranges. This yields
\[
 W_{a+1}(M)-pW_a(M)=-p^{4a+4}M^4 g_M D_0(M)R(p^aM).
\]
Finally $D_0(x)=\Phi_0(x)D_0(px)$ and $\Phi_0(n)=g_{pn}/g_n$ give
\[
 \frac{g_{p^aM}}{g_M}=\prod_{i=0}^{a-1}\Phi_0(p^iM)
 =\prod_{i=0}^{a-1}\frac{D_0(p^iM)}{D_0(p^{i+1}M)}
 =\frac{D_0(M)}{D_0(p^aM)}.
\] Thus the quotient on the left of \eqref{eq:all-multipliers} equals $-D_0(p^aM)R(p^aM)$ exactly in $\Q_p$. It is integral and is $-6h_p$ modulo $p^2$, including when $p$ divides $M$ or the central binomial coefficient.
\end{proof}
In \cite[Conjecture~21(i), p.~17]{SunOpen2019}, Z.-W. Sun states the assertion with truncations $pn$ and $n$, denominator $(pn)^4\binom{2n}{n}^3$ and any positive integer $n$. Taking $a=0$ and $M=n$ in \eqref{eq:all-multipliers} gives exactly that statement for every $p>7$. Conversely, taking $n=p^aM$ gives the displayed all-height form. This covers the carry cases isolated in \cite[Remark~1 following Conjecture~1]{ZZW}. For the two remaining primes of Sun's stated domain, $p\mid 1-64$. The cases $3$ and $7$, including the carries, are treated separately in Theorem~\ref{th:cubic-three} and Section~\ref{sec:exceptional-bernoulli-digits}. At $5$ the latter section gives a separate corrected formula.

\section{Complete sums, half truncations and singular primes}
\label{sec:endpoints-new}
The endpoint of a telescoped block determines the complete and the half truncations at once. The subsections below evaluate the base-$648$ residue (Theorem~\ref{th:euler-cusp}), reduce the full-multiplier Bernoulli prediction in base $81$ to height one, and treat the half truncations at every odd starting index and the exceptional primes $5$ and $7$.

\subsection{The common endpoint formula and the Euler prediction}
Fix a regular parameter $w=1/\beta$ and an affine eigenweight $f$ as in Theorem~\ref{conj:digit}, with eigenvalue $\gamma$. Write $g_k$ for the factorial ratio of the chosen signature, $\omega$ for the Teichm\"uller lift of $w$ and $Q$ for the series in \eqref{eq:qdef}. For $n\ge1$ define $W(n)=\sum_{k=0}^{n-1}g_kw^k f(k)$. We shall use the following exact formula for $p>7$.
\begin{equation}\label{eq:single-multiplier}
 W(pn)-\gamma W(n)=-p^3n^3g_n\omega^nD_0(n)Q(n)\qquad(n\ge1).
\end{equation}
In fact \eqref{eq:qdef} evaluated at successive $m$ is the normalized difference between a length-$p$ block and $\gamma$ times a singleton. After multiplication by $g_m\omega^m$, its right-hand side is $p^3$ times
\[
 m^3g_m\omega^m D_0(m)Q(m)
 -(m+1)^3g_{m+1}\omega^{m+1}D_0(m+1)Q(m+1).
\]
This uses $(m+1)^3 g_{m+1}=N\mathcal H(m)g_m$. Summing from $m=0$ to $n-1$ leaves the upper endpoint and proves the identity.

For the Euler prediction take $g_k=(4k)!/(k!)^4$, $w=1/648$, $f(x)=7x+1$ and $\gamma=(-1)^{(p-1)/2}p$ by \cite[Theorem~9.7]{SDT}. Define the Euler numbers by $\operatorname{sech} t=\sum_{j\ge0} E_jt^j/j!$.

\begin{corollary}[The Euler prediction for all multipliers]\label{cor:sun-mult}
For $p>7$ the base-$648$ congruence of \cite[Conjecture~23, Eq.~(2.24)]{SunOpen2019} for all positive multipliers is equivalent to its specialization at multiplier one.
\end{corollary}
\begin{proof}
The left-hand side of (2.24) is
\[
 \frac{648^{n-1}(W(pn)-\gamma W(n))}{(pn)^3g_n}
 =-w(\omega/w)^nD_0(n)Q(n).
\]
This is integral. Since $\omega/w\equiv D_0(n)\equiv1\bmod p$ and $Q$ reduces to a constant, its residue is the same at every $n$. The common target is $-5E_{p-3}/72$. At $n=1$, $g_1=24$, so multiplication by $24p^3$ gives the correction $-(5/3)p^3E_{p-3}$ for the raw sum. As a reduced rational number this target makes sense at $149$ as well.

\end{proof}

\subsection{The Euler coefficient from the quartic point at infinity}
\label{sec:euler-cusp}
For the quartic ratio write $Q_{648}$ for the series of \eqref{eq:qdef} at $w=1/648$ and $f(x)=7x+1$, and for the ratio $\binom{2n}n^3$ of signature two write $Q_{-8}$ for the same series at $w=-1/8$ and $f(x)=3x+1$. Throughout this subsection $p>7$ and $\chi=(-1)^{(p-1)/2}$. Both weights satisfy the hypotheses of Proposition~\ref{prop:regular} with $\gamma=\chi p$: the rows $(1,7,0)$ and $(1,3,0)$ span the mixed lines of the automorphisms of order four of the fibres at $\tau=8/9$ and $\tau=2$, and the eigenvalues are identified in \cite[Section~9.9]{SDT}, for the second weight by the congruence of Chen, Xie and He \cite{CXH} modulo $p^2$. Hence $Q_{648}$ and $Q_{-8}$ are defined by Theorem~\ref{conj:digit}, they are congruent to constants modulo $p$, and Lemma~\ref{lem:Q0} applies to both.

\begin{theorem}\label{th:euler-cusp}
For every prime $p>7$ one has the identity of $p$-adic numbers
\[
                     Q_{648}(0)=45\, Q_{-8}(0).
\]
Consequently, with $g_n=(4n)!/(n!)^4$ and $W(n)=\sum_{j=0}^{n-1}(7j+1)g_j/648^j$, for all $n\ge1$,
\[
 \frac{648^{n-1}(W(pn)-\chi p W(n))}{(pn)^3g_n}
        \equiv-\frac{5}{72}E_{p-3}\pmod p,
\]
with the Euler numbers defined above.
\end{theorem}

\begin{proof}
The proof has three steps. The first reduces the identity to the vanishing at $\tau=2$ of an explicit column; the second proves this vanishing; the third evaluates the residue.

\emph{Step 1: reduction to a vanishing at $\tau=2$.} Use the notation of Section~\ref{sec:base81exact}. Put $\mathsf h_2(\tau)=(1-\tau)(1-2\tau)(1+\tau)(\tau^2-6\tau+1)$ and let $\mathcal O_2$ be the $p$-adic completion of $\Z_p[\tau,1/\mathsf h_2]$; there is a natural homomorphism $\mathcal O_2\to\mathcal O$. Properties \ref{O:taylor}--\ref{O:frob} hold for $\mathcal O_2$ with the same proofs, since $\mathsf h_2(0)=1$. The parameters $w^{(0)}$, $w^{(1)}$, the units $\mathsf u_0,\mathsf u_1$, $1-z_0$, $1-z_1$, $\nu_0$, $\nu_1$, and the gauge $\mathsf G_1$ involve only the factors of $\mathsf h_2$, so the matrices $\Fr_0,\Fr_1$ and the columns $\mathbf k_0,\mathbf k_1$ are defined over $\mathcal O_2$, and by Lemma~\ref{lem:rel-division}(2) they map to the objects of the same name over $\mathcal O$. We choose a lift \eqref{eq:lift} for which $\varphi(2+t)-2$ has order $p$ in the local coordinate $t=\tau-2$. More precisely, take $\mathsf D(2+t)$ to be the truncation in degrees $0,\ldots,p-1$ of
\[
 \frac{2-16^{1-p}(2+t)^p}{(2+t)^{p+1}}\in\Z_p[[t]].
\]
The denominator has invertible constant term. The numerator reduces to $-t^p$ modulo $p$, so every retained coefficient belongs to $p\Z_p$. Substituting $t=\tau-2$ gives $\mathsf D\in p\Z_p[\tau]$. Multiplication by $(2+t)^{p+1}$ in the truncation identity gives
\[
 \varphi(2+t)=16^{1-p}(2+t)^p+(2+t)^{p+1}\mathsf D(2+t)
             =2+t^p b(t),\qquad b(t)\in1+p\Z_p[t],
\]
where the last assertion follows by reduction modulo $p$. In particular $\varphi(2)=2$, while the prescribed leading term $16^{1-p}\tau^p$ at zero is unchanged.
Put
\[
 \mathbf X=5\,\mathbf k_0-\mathsf G_1^{-1}\mathbf k_1\in\mathcal O_2^3 .
\]
By Proposition~\ref{prop:trace} the image of $\mathbf X$ in $\mathcal O^3$ is $\mathsf G_2^{-1}\mathbf k_2$. Since $\mathsf h_2(2)=(-1)(-3)(3)(-7)=-63$ is a unit, \ref{O:eval} gives the evaluation $F\mapsto F(2)$ on $\mathcal O_2$. One has
\[
 w^{(0)}(2)=\frac{2\cdot(-1)}{16}=-\frac18,\qquad w^{(1)}(2)=\frac{2\cdot1}{16\cdot81}=\frac1{648},
\]
and, for $\iota=0,1$ only, $(w^{(\iota)})^\varphi(2)=w^{(\iota)}(\varphi(2))=w^{(\iota)}(2)$. As in the proof of Theorem~\ref{th:exact81}, $\varkappa_\iota(2)=w^{(\iota)}(2)^{p-1}$ and
\[
 \mathbf k_0(2)=\mathbf k_{\rm cl}(-1/8)\ \ (d=2),\qquad\mathbf k_1(2)=\mathbf k_{\rm cl}(1/648)\ \ (d=4).
\]
At $y=2$ one has $\mathsf g_1=3$, $\mathsf q(2)=-7$, $\delta_1\mathsf g_1=2\cdot(-1)\cdot3/(-7)=6/7$ and $a_1=-3\cdot3/(-7)=9/7$, so the rows of index $0$ and $1$ of $\mathsf G_1(2)$ are $(3,0,0)$ and $(6/7,27/7,0)$, and
\[
 (1,7,0)\,\mathsf G_1(2)=(9,27,0)=9\,(1,3,0),\qquad\text{that is,}\qquad(1,3,0)\,\mathsf G_1(2)^{-1}=\tfrac19\,(1,7,0).
\]
By Lemma~\ref{lem:Q0}, applied to the weight $3x+1$ at $w=-1/8$ and to the weight $7x+1$ at $w=1/648$,
\begin{equation}\label{eq:X-at-two}
 (1,3,0)\,\mathbf X(2)=5\,(1,3,0)\,\mathbf k_{\rm cl}(-1/8)-\tfrac19\,(1,7,0)\,\mathbf k_{\rm cl}(1/648)=p^3\Big(5\,Q_{-8}(0)-\tfrac19\,Q_{648}(0)\Big).
\end{equation}
The identity of the theorem is therefore equivalent to $(1,3,0)\mathbf X(2)=0$.

\emph{Step 2: the vanishing $\mathbf X(2)=0$.}
We compute in the formal parameter $t$. The two regular branches give a power series for $\mathbf X$, whereas the third branch first gives an expression with $t$ inverted. We compare the two expressions before setting $t=0$. Put
\[
 R=\Z_p[[t]],\qquad
 R_{\rm L}=\varprojlim_{m\ge1}\big((\Z/p^m\Z)[[t]][1/t]\big).
\]
An element of $R_{\rm L}$ is a formal sum $\sum_{i\in\Z}c_i t^i$ with $c_i\in\Z_p$ and $c_i\to0$ $p$-adically as $i\to-\infty$. Indeed, at each precision the negative exponents have a lower bound, and compatibility determines each coefficient in $\Z_p$. Conversely such coefficients define a compatible family. Coefficientwise division by $p^m$ identifies the kernel of reduction at precision $m$ with $p^mR_{\rm L}$. Thus $R_{\rm L}$ is $p$-adically complete and separated, has no $p$-torsion and contains $R$ injectively. Both rings meet the hypotheses of Lemma~\ref{lem:rel-division}.

The substitution $\tau=2+t$ defines compatible maps $\mathcal O_2\to R$ and $\mathcal O\to R_{\rm L}$. In fact $\mathsf h_2(2)=-63$ is a unit and the two extra factors of $\mathsf h(2+t)$ are $-t$ and $8+8t+t^2$, both invertible in $R_{\rm L}$. This gives the maps on the respective localizations, and completeness extends them to the completions. We retain the symbols for the images of the columns and matrices. The identity of Proposition~\ref{prop:trace} gives
\[
       \mathbf X(2+t)=\mathsf G_2^{-1}\mathbf k_2\qquad\text{in }R_{\rm L}^3.
\]

For this calculation abbreviate $w=w^{(2)}(2+t)$ and $w'=(w^{(2)})^\varphi(2+t)$. With $A(t)=(2+t)^2(-1-t)/16\in R^\times$ the choice of lift gives
\[
 w=t^{-4}A(t),\qquad w'=t^{-4p}b(t)^{-4}A(t^pb(t)),\qquad
 v'=\frac1{w'}=t^{4p}\frac{b(t)^4}{A(t^pb(t))}\in t^{4p}R^\times .
\]
In particular
\[
 \varkappa_2=\frac{w^p}{w'}=\frac{A(t)^p b(t)^4}{A(t^pb(t))}\in1+pR,
\]
because $A(t)^p\equiv A(t^p)$ and $b(t)\equiv1$ modulo $p$. The exponential $\varkappa_2^x=\exp(x\log\varkappa_2)$ lies in $R\langle x\rangle$, since the coefficient of $x^i$ has valuation at least $i-v_p(i!)$. For $j=0,1,2$ put $F_j=U_{\varkappa_2}T_w(x^j)$. The digit sum has at most a pole of order $4(p-1)$, in the precise sense that
\[
 t^{4(p-1)}F_j=\varkappa_2^x
  \sum_{r=0}^{p-1} t^{4(p-1-r)}A(t)^r\Phi_r(x)(px+r)^j
                  \in R\langle x\rangle .
\]

For the quartic signature put $\mathcal H(x)=(x+1/4)(x+1/2)(x+3/4)$. On $R\langle x\rangle$ consider the operator
\[
 \widetilde K[P]=v'x^3P(x)-256\mathcal H(x)P(x+1).
\]
Its leading coefficient on $x^i$ in degree $i+3$ is $v'-256$, a unit of $R$ since $v'(0)=0$. Thus there is a unique decomposition
\[
 t^{4(p-1)}F_j=r_j+\widetilde K[P_j],\qquad
 r_j\in R[x]_{<3},\quad P_j\in R\langle x\rangle.
\]
Indeed, modulo $p$ a restricted series is a polynomial. To remove a term $c x^n$ of highest degree $n\ge3$, subtract $\widetilde K[c(v'-256)^{-1}x^{n-3}]$ modulo $p$. Iterate until the remainder has degree less than three. Lift the two polynomials to $R$, divide the error by $p$ and repeat. Summing the successive lifts with factors $p^i$ converges in $R\langle x\rangle$. For the difference of any two decompositions the leading coefficient test forces both reductions to be zero, and iteration gives uniqueness by separatedness.

In $R_{\rm L}$ we have $\widetilde K=v'K_{w'}$, with $v'$ invertible and $1-256w'=(v'-256)/v'$ invertible. Dividing the decomposition by $t^{4(p-1)}$ and using Lemma~\ref{lem:rel-division}(1),(2), we find
\[
 (\mathbf k_2)_j=\mathfrak q_{w'}(F_j)
    = t^{-4(p-1)}v' P_j(0)\in t^4R .
\]
Here $P_j(0)$ means evaluation at $x=0$. The gain of four powers of $t$ comes from $4p-4(p-1)=4$.

It remains to bound the loss from the inverse gauge. At $y=1-\tau=-1-t$ one has $\mathsf g_2=-t$ and $a_2=-(1+y)(2y-1)/\mathsf q(y)\in tR^\times$, since $\mathsf q(-1)=8$ and $2(-1)-1=-3$. The derivation $\delta_2=y(1-y)(1+y)\mathsf q(y)^{-1}\dd/\dd y$ maps $tR$ into $tR$. Thus the first column of $\mathsf G_2$ is divisible by $t$, the second by $t^2$ (including $2a_2\delta_2\mathsf g_2+\mathsf g_2\delta_2 a_2$), and the third by $t^3$. The diagonal entries are $\mathsf g_2,\mathsf g_2a_2,\mathsf g_2a_2^2$, each of the indicated exact order. Consequently
\[
 \mathsf G_2=C(t)\operatorname{diag}(t,t^2,t^3),\quad C(t)\in\mathrm{GL}_3(R),
 \qquad
 \mathsf G_2^{-1}\mathbf k_2
       \in t^3R\times t^2R\times tR.
\]
Since $R\hookrightarrow R_{\rm L}$ is injective, the same inclusion holds for $\mathbf X(2+t)$ in $R^3$. Its constant term is $\mathbf X(2)=0$. Equation~\eqref{eq:X-at-two} now gives $Q_{648}(0)=45Q_{-8}(0)$.

\emph{Step 3: the residue.} Chen--Xie--He \cite{CXH} prove for
$p>3$ that
\[
 \sum_{j=0}^{p-1}\frac{\binom{2j}{j}^3}{(-8)^j}(1+3j)
            \equiv\chi p+p^3E_{p-3}\pmod{p^4}.
\]
For this cubic $\omega\equiv-1/8$, $g_1=8$ and $D_0(1)\equiv1\pmod p$.
The exact endpoint identity \eqref{eq:single-multiplier} is valid by
the same telescoping for this cubic. At $n=1$ the resulting calculation is
\[
 E_{p-3}\equiv-8\omega D_0(1)Q_{-8}(1)
      \equiv -8(-1/8)Q_{-8}(0)=Q_{-8}(0)\pmod p.
\] Hence
$Q_{648}(n)\equiv Q_{648}(0)\equiv45E_{p-3}\pmod p$.
For base $648$, formula \eqref{eq:single-multiplier} gives
\[
 \frac{648^{n-1}(W(pn)-\chi pW(n))}{(pn)^3g_n}
 =-\frac1{648}(\omega/w)^nD_0(n)Q_{648}(n)
 \equiv-\frac{45}{648}E_{p-3}\pmod p.
\]
The middle expression is integral even if $p\mid ng_n$, and $45/648=5/72$.
\end{proof}
\begin{corollary}\label{cor:euler-all-primes}
For every prime $p>3$, including $149$, one has
\[
 \sum_{k=0}^{p-1}(7k+1)\frac{(4k)!}{648^k(k!)^4}
 \equiv(-1)^{(p-1)/2}p-\frac53p^3 E_{p-3}\pmod{p^4}.
\]
In particular this proves \cite[Conjecture~1.1, Eq.~(1.4)]{EulerSun} and the affine clause of \cite[Conjecture~2.6]{Sun} throughout its stated domain. The full-multiplier prediction \cite[Conjecture~23, Eq.~(2.24)]{SunOpen2019} holds for every prime $p>3$ and every positive integer $n$. With $W(n)=\sum_{k=0}^{n-1}(7k+1)g_k/648^k$, $g_n=(4n)!/(n!)^4$ and $\chi=(-1)^{(p-1)/2}$, its exact statement is
\[
 \frac{648^{n-1}\big(W(pn)-\chi pW(n)\big)}{(pn)^3g_n}
 \equiv-\frac{5}{72}E_{p-3}\pmod p .
\]
In particular, the left side belongs to $\Z_p$ even when $p\mid ng_n$.
\end{corollary}
\begin{proof}
At $n=1$ the denominator in Theorem~\ref{th:euler-cusp} is $24p^3$ and $W(1)=1$, giving $24(-5/72)=-5/3$. For $p=5$ the summands reduce to $(1,579,75,475,125)$ with sum $5\bmod625$. At $p=7$ they reduce to $(1,356,525,777,1470,2352,2058)$ with sum $336\bmod2401$. These agree with $E_2=-1$ and $E_4=5$. The simplified formulation has coefficient $-5/3$ also at $149$. The printed version in \cite[Conjecture~2.6]{Sun} uses $-745/447$ and expressly omits $149$. The full-multiplier assertion follows from Theorem~\ref{th:euler-cusp} for $p>7$; for $p=5$ and $p=7$ it is \cite[Theorem~9.7(3) and Proposition~A.1]{SDT}. The two calculations that follow give these two cases in the form used in Section~\ref{sec:exceptional-closures}.
\end{proof}

\paragraph{Every multiplier at the prime five in base $648$.}
By \cite[Proposition~A.1(1)]{SDT}, for every $n\ge1$ there is $a_n\in\Z_5$ with $W(5n)-5W(n)=5^4n^3g_n a_n$. Hence the normalized quotient is $5\cdot648^{n-1}a_n\equiv0\equiv-5E_2/72\pmod5$. Cancellation takes place in $\Q_5$ before reduction, so it is valid also when $5\mid ng_n$.

\subsection{The Euler congruence with arbitrary multiplier at seven}
\label{sec:euler-seven}
Here $p=7$, $g_k=(4k)!/(k!)^4$, $N=256$, $w=1/648$,
$f(x)=1+7x$ and $W(n)=\sum_{k=0}^{n-1}g_kw^k f(k)$.
The argument $z=Nw=32/81$ satisfies $1-z=(7/9)^2$.
The point $\tau=8/9$ has smooth elliptic reduction even though
the coordinate $z$ ramifies in its residue disc.

We prove that for every positive integer $n$,
\[
 \frac{648^{n-1}(W(7n)+7W(n))}{(7n)^3g_n}
    \equiv-\frac5{72}E_4\pmod7 .
\]

\begin{proof}
\emph{The singular quotient.}
Set $w_*=1/N$ and $\mathcal H(x)=(x+1/2)(x+1/4)(x+3/4)$.
Write $K_*q=x^3q(x)-\mathcal H(x)q(x+1)$. If $j\ge0$, then
$K_*x^j$ has degree $j+2$ and leading coefficient $-(j+3/2)$.
Polynomial division thus gives $G=K_*q+R_0+R_1 x$ uniquely for every
polynomial $G$. In dividing $x^m$ we lose at most
\[
 L_m=\sum_{j=0}^{m-2}v_7(2j+3)
     =v_7((2m)!)-v_7(m!)\le m/3 .
\]
The sum is empty if $m<2$. Each possible leading divisor appears at most
once on any descending path in the division, and all other coefficients
of $K_*x^j$ are integral. The identity follows by separating even and odd
factors of $(2m)!$. Therefore division extends by summation to every
restricted series whose coefficients $a_m$ satisfy
$v_7(a_m)\ge m/2-O(1)$. In this case both the quotient and remainder of
its $m$th monomial have coefficients of valuations at least $m/6-O(1)$.
The sum $G=K_*q+R_0+R_1x$ is exact by continuity. Denote this particular
remainder column of coefficients by $\mathcal P_*G=(R_0,R_1)$.

\emph{The two geometric functionals.}
We record how the two coordinates above are recovered from the elliptic solutions, as used again in Section~\ref{sec:exceptional-closures}. We use the local solution construction of \cite[Lemmas~8.4--8.6]{SDT}.
Write $t=1-2\tau$, so that $z=1-t^2$ and
$t_*=-7/9$ is the arithmetic point. On $|t|_7<1$ the quartic elliptic
family is smooth and has good reduction, since $\tau$ and $1-\tau$ are
units. The Taylor isomorphism of its convergent Gauss--Manin connection
gives a full horizontal dual basis on this residue disc. Pairing the
cyclic section $\eta^2$ with a horizontal functional produces an analytic
function of $t$. The three resulting functions are linearly independent
away from $t=0$ by the cyclic-basis calculation. They span the local
solutions of the third-order equation there. Its coefficients are
invariant under $t\mapsto-t$; reflection preserves the full analytic
solution space. At $z=1$ the indicial exponents of
$\theta^3-z(\theta+1/2)(\theta+1/4)(\theta+3/4)$ are $0,1/2,1$
(substitution of $(1-z)^a$ gives $a(a-1)(a-1/2)=0$).
Accordingly the possible initial orders in $t$ are $0,1,2$.
Row elimination on the three independent Taylor expansions gives one
of each order. Taking their even or odd parts yields two even solutions
$y_0,y_1$ with independent values of $(y,\theta y)$ at $z=1$;
normalize these pairs to $(1,0)$ and $(0,1)$.
Their even Taylor expansions in $t$ are analytic as functions of $z$
throughout $|z-1|_7<1$.

For each $i$ put $\mathbf y_i(z)=(y_i,\theta y_i,\theta^2y_i)^{\mathsf t}$
and for a polynomial $P$ write
$\mathcal Y_i(z;P)=P(\theta)y_i(z)$. The hypergeometric equation gives
\[
 \theta^j\big(\theta^3-z\mathcal H(\theta)\big)y_i
     =\big(\theta^{j+3}-z\mathcal H(\theta)(\theta+1)^j\big)y_i=0 .
\]
Consequently $\mathcal Y_i(1;K_*P)=0$ and
$\mathcal Y_i(1;G)=(\mathcal P_*G)_i$ for polynomials. These equalities
extend to the convergent monomial division above. For a direct bound, on
a closed disc $|z-1|_7\le \rho<1$ the operator $\theta$ has norm at most
$\rho^{-1}$ by termwise differentiation. Choosing $\rho$ sufficiently
close to one makes the derivative sums for both $G$ and $q$ converge.
In particular, for $z_0$ with $v_7(z_0-1)\ge1$ and the coefficient
bounds used below, one has
\[
      \mathcal Y_i(1;z_0^xP)=\mathcal Y_i(z_0;P)
\]
by exponentiating $\log(z_0)\theta$ on a sufficiently large closed subdisc.
This is Taylor transport in the multiplicative coordinate. It also follows
first for a polynomial $P$, using $e^{\lambda\theta}y_i(z)=y_i(e^\lambda z)$,
and then by the same coefficient bounds for the series occurring below.

\emph{The digit bound and the endpoint.}
At $7$ the digit series $\Phi_r(x)$ have
$v_7([x^j]\Phi_r)\ge j/2$. To verify the estimate at this prime in the
construction of \cite[Section~2]{SDT}, the summand of index $b$ in the
zero-digit logarithm has degree at most $b+1$ and valuation at least
$b+v_7(\Sigma_b)-v_7(b)-\lfloor\log_7(b+1)\rfloor$,
$\Sigma_b=\sum_{i=1}^6i^{-b}$. For $b=1,2$ the bound is at least
three. For $3\le b\le5$ it is at least $b+1$ and for $b=6,7$ it is at least
five. For $b\ge8$ it is at least $(5b-1)/7\ge1+(b+1)/2$.
Exponentiating and adjoining the finite digit factors gives the claim:
$g_r$ pays one factor $7$ for each of the $\lfloor4r/7\rfloor$ factors
with unit linear coefficient, and the other linear factors have their
degree-$j$ coefficients in $7^j\mathbb Z_7$. For the exponential in this estimate, a product of $i$ logarithmic coefficients of total degree $j$ has valuation at least $i+j/2$ before division by $i!$, and $v_7(i!)\le i/6$.

The exact projected remainder calculation is \cite[Proposition~A.1(2)]{SDT}, based on \cite[Proposition~8.7]{SDT}. In the notation just fixed it yields a restricted series $q_7\in343+7^4\Z_7\langle x\rangle$ with
\[
 (w^7/w_*)^x T_w f+7(w/w_*)^x f=K_*[q_7].
\]
Indeed each side is expressed relative to the common factor $g_mw_*^m$ at $x=m$. The first term then contributes the seven consecutive summands with indices $7m,\ldots,7m+6$, and the second contributes $7g_mw^mf(m)$. Since $g_{m+1}(m+1)^3w_*=g_m\mathcal H(m)$, the right side contributes
\[
 m^3g_mw_*^m q_7(m)-(m+1)^3g_{m+1}w_*^{m+1}q_7(m+1).
\]
Summing over $0\le m<n$ gives $W(7n)+7W(n)=-n^3g_n256^{-n}q_7(n)$. Thus the normalized quotient equals
\[
 -\frac1{648}\left(\frac{648}{256}\right)^n\frac{q_7(n)}{343}
 \equiv -\frac1{648}\equiv-\frac5{72}E_4\pmod7.
\]
Here $648/256=81/32\equiv1$, $q_7(n)/343\equiv1$ and $1/9\equiv4\equiv25=5E_4\pmod7$.
\end{proof}

\subsection{The full-multiplier Bernoulli prediction in base 81}
Fix $p>7$, put $w=1/81$, $g_n=(4n)!/(n!)^4$, $f(x)=35x+8$,
and $S(n)=\sum_{j=0}^{n-1}g_jw^jf(j)$ for $n\ge1$.
With $Q$ as in \eqref{eq:qdef} put $\mathfrak q_{81,p}=Q(0)$.
Sun's 2019 survey \cite[Conjecture 29(ii), Eq.~(2.30)]{SunOpen2019} asks whether,
for every positive integer $n$,
\begin{equation}\label{eq:sun-mult}
 U_p(n):=\frac{S(pn)-pS(n)}{p^4n^4g_nw^n}
 \equiv52\mathcal B_{p-3}\pmod p.
\end{equation}
The congruence includes the integrality of $U_p(n)$ even when $p\mid n g_n$.
The printed survey has prime domain $p>3$. Section~\ref{sec:exceptional-bernoulli-digits} proves it at $5$ and $7$ with two additional digits.

\begin{proposition}\label{prop:equiv-mult}
For each $p>7$, equation \eqref{eq:sun-mult} at every $n$ is equivalent to
the conjunction of the following two conditions:
\begin{enumerate}
\item the enhanced exponent $3a+3$ at every height and every offset in base $81$;
\item $S(p)\equiv8p+(416/27)p^4\mathcal B_{p-3}\pmod{p^5}$.
\end{enumerate}
Theorem~\ref{th:exact81} proves condition (1), and Theorem~\ref{th:quartic-complete-wz-five} proves condition (2). Thus \eqref{eq:sun-mult} holds for every positive multiplier. Moreover, the exact identity
\begin{equation}\label{eq:exact-mult}
 U_p(n)=-\left(\frac\omega w\right)^nD_0(n)\frac{Q(n)}{pn}
\end{equation}
holds in $\Q_p$ for every positive integer $n$.
\end{proposition}
\begin{proof}
Taking $W=S$ and $\gamma=p$ in \eqref{eq:single-multiplier} gives \eqref{eq:exact-mult} by division in $\Q_p$. Set $\mathcal H(x)=(x+1/2)(x+1/4)(x+3/4)$. The degree argument in Theorem~\ref{conj:digit} gives
$Q(x)=\mathfrak q_{81,p}+px\mathcal C_{81}(x)$ with $\mathcal C_{81}\in\A$. In fact $\overline{\mathcal C}_{81}$ is constant. Indeed
$(T_\omega-p)\widetilde f$ has degree at most four modulo $p^5$ by the same
digit bound with $5<p-1$. In $p\widetilde f$, every coefficient of degree
$j\ge5$ is divisible by $p^5$: the index in the exponential is at least
$j-1\ge4$ and $i-v_p(i!)\ge4$ for $i\ge4$ and $p\ge11$.
Also $D_0\in1+p^3x\A$, so $p^3\mathfrak q_{81,p} K_\omega[D_0]$ has degree at most
three modulo $p^5$. Subtract this from \eqref{eq:qdef}, divide by $p^4$,
and reduce modulo $p$. The right side becomes $K_{\bar\omega}[x\overline{\mathcal C}_{81}]$.
For a nonzero polynomial $P$, its image under $K_{\bar\omega}$ has degree
$3+\deg P$, because $1-256\bar\omega\ne0$. It follows that $\overline{\mathcal C}_{81}$
is a constant $c_p\in\mathbb F_p$, possibly zero.

If \eqref{eq:sun-mult} holds, taking $n=p^a$ in \eqref{eq:exact-mult}
gives $Q(p^a)\in p^{a+1}\Z_p$, since $D_0$ and $\omega/w$ are units.
Continuity gives $\mathfrak q_{81,p}=0$ and hence condition~(1) by Theorem~\ref{conj:digit}.
Taking $n=1$ gives (2), since $g_1w=24/81=8/27$ and $S(1)=8$.
Conversely, (1) gives $\mathfrak q_{81,p}=0$. By \eqref{eq:exact-mult},
$U_p(n)=-(\omega/w)^nD_0(n)\mathcal C_{81}(n)\equiv-c_p\bmod p$,
including all $p$-divisible multipliers. Its value at $n=1$ is fixed by (2).
\end{proof}

\paragraph{Finite depth and the leading block digit.}
The next calculations give two independent finite tests of the descent and identify the leading block digit used in Corollary~\ref{cor:quartic-complete-all-heights}. We first isolate what follows from a finite precision bound alone.
For any integer $t\ge2$, suppose $\mathfrak q_{81,p}\in p^t\Z_p$.
Since $Q(x)=\mathfrak q_{81,p}+px\mathcal C_{81}(x)$, identity~\eqref{eq:obstruction} gives, for every
$a,m\ge0$,
\[
 B_{a+1}(m)-B_a(m)\in p^{2a+2+\min(t,a+1)}\Z_p.
\]
If $0\le a\le t-2$, substitute $Q(p^ax)/p^{a+1}$ into that identity
and reduce modulo $p$. Its reduction is $xc_p$, whence
\[
 \frac{B_{a+1}(m)-B_a(m)}{p^{3a+3}}
 \equiv c_p\{m^4-(256/81)\mathcal H(m)(m+1)\}\pmod p.
\]
This finite-depth implication can also be used before invoking the exact vanishing theorem. Similarly \eqref{eq:exact-mult} gives $U_p(n)\equiv-c_p\bmod p$ for
every positive $n$ with $v_p(n)\le t-2$. Thus a finite certificate
$(\mathfrak q_{81,p}\bmod p^t,c_p)$ controls infinitely many multipliers and offsets.
If $\mathfrak q_{81,p}\ne0$ and $v_p(n)\ge v_p(\mathfrak q_{81,p})$, then $v_p(Q(n))=v_p(\mathfrak q_{81,p})$ and
$v_p(U_p(n))=v_p(\mathfrak q_{81,p})-1-v_p(n)<0$, by the same identity.

\paragraph{Recovering a certificate from finitely many integer sums.}
Let $t\ge2$, $b=t+3$ and $L=2b+4$. Write $G=(T_\omega-p)\widetilde f$.
Its transfer term has coefficient valuation at least $j/2$ in degree $j$
by \cite[Section~3]{SDT}. The coefficient of $p\widetilde f$ in degree
$j\ge1$ has valuation at least $1+(j-1)-v_p((j-1)!)\ge j/2$.
Consequently $G\bmod p^b$ is represented by a polynomial of degree $<L$.
At $k=0,\dots,L-1$, compute
\[
 G(k)=\left(\frac w\omega\right)^{pk}\sum_{r=0}^{p-1}
 w^r\frac{g_{pk+r}}{g_k}f(pk+r)
 -p\left(\frac w\omega\right)^kf(k)
\]
modulo $p^{b+v_p((L-1)!)}$. Compute each ratio by stripping the powers of
$p$ from factorials before division. In the Newton basis
$1,x,x(x-1),\ldots$ the interpolation coefficient of degree $j$ is
$\Delta^jG(0)/j!$, where $\Delta G(x)=G(x+1)-G(x)$ and
$\Delta^jG(0)=\sum_{i=0}^j(-1)^{j-i}\binom jiG(i)$ by the binomial theorem. The input precision compensates for every such division.
For completeness, polynomial interpolation in this argument computes the
remainder modulo the monic polynomial $\prod_{i=0}^{L-1}(x-i)$.
The remainder map is integral on polynomials, since division by a monic
polynomial is integral; the images of monomials are bounded in the
coefficient norm. It therefore extends continuously to restricted series.
Contributions of degrees $\ge L$ are divisible by $p^b$ coefficientwise,
so the interpolated polynomial represents $G\bmod p^b$ as claimed.

Recover $P=p^3D_0Q\bmod p^b$ from $K_\omega P=G\bmod p^b$ by
eliminating the top term successively. The coefficient of $x^{j+3}$ in
$K_\omega[x^j]$ is the unit $1-256\omega$.
Modulo $p^b$, a restricted series is a polynomial; if its leading
coefficient is nonzero, multiplication by this unit preserves it. Thus
the procedure recovers $P$ uniquely, including when the leading
coefficient is divisible by $p$. Since $D_0(0)=1$ and
$D_0'(0)\in p^3\Z_p$, $P(0)/p^3$ gives $\mathfrak q_{81,p}\bmod p^t$ and
$[x]P/p^4$ gives $c_p\bmod p$. For an independent comparison with the
predicted slope, Faulhaber's formula yields
$\sum_{k=1}^{p-1}k^{p-3}\equiv p\mathcal B_{p-3}\bmod p^2$:
expand $(\mathcal B_{p-2}(p)-\mathcal B_{p-2}(0))/(p-2)$ using the
Bernoulli polynomials, where $\mathcal B_j(X)=\sum_{i=0}^j\binom ji\mathcal B_i X^{j-i}$.
All coefficients after the linear term have integral denominators at $p$
by the defining Bernoulli recurrence (their indices are $<p-1$).

The exact computation at precision $t=40$ for the first one hundred primes
$p>7$ (from $11$ through $569$) gives $\mathfrak q_{81,p}\equiv0\bmod p^{40}$ and
$c_p=-52\mathcal B_{p-3}\bmod p$ at every one. In conjunction with Theorem~\ref{th:exact81}, this proves
\eqref{eq:sun-mult} for those primes and every positive $n$, and the displayed
leading block digit at all heights and offsets. The finite certificate alone
also implies the claim for multipliers of valuation at most $38$. At $p=11$ the computed slope is $1$ and at $p=13$ it is
$0$, as predicted. As controls the same calculation at $p=11$ for
bases $1,4096,648$ gives obstruction residues $0,5,10$ modulo $11$,
respectively. Check~49 of the archive~\cite{Certificates} reconstructs these records from prefix sums by the method below. These values independently check Theorem~\ref{th:exact81} at finite precision.

\paragraph{A second certificate from prefix sums.}
For $p>7$ and a regular parameter with affine eigenweight satisfying Theorem~\ref{conj:digit}, put
$W(n)=\sum_{k<n}g_kw^kf(k)$, with the sum starting at zero, and put
$V(x)=(\omega/w)^xD_0(x)Q(x)$, using the integral exponential for this power. The identity proved in the preceding endpoint calculation gives
\[
 V(n)=-\frac{W(pn)-\gamma W(n)}{p^3 n^3 g_n w^n}\quad(n\ge1),
 \qquad V(0)=Q(0).
\]
For $h\ge1$ let $L=2h+3$. Then
\[
 Q(0)\equiv\sum_{n=1}^{L}(-1)^{n-1}\binom Ln V(n)\pmod{p^h}.
\]
Here is a coefficient proof of the cutoff. In degree $j$ the transfer and $\gamma\widetilde f$ each have valuation at least $j/2$ by the digit bound and the estimate for the exponential. Inverting $K_\omega$ on their difference divided by $p^3$ is integral long division with leading multiplier $1-N\omega$. Only degrees $i\ge j+3$ of the dividend can contribute to degree $j$ of its quotient. Thus $[x^j]D_0Q$ has valuation at least $(j-3)/2$. Multiplication by $(\omega/w)^x$ preserves the bound, since its coefficient in degree $i$ has valuation at least $i/2$. Hence $V\bmod p^h$ has degree $<L$. Its $L$th forward difference at zero vanishes modulo $p^h$, which proves the formula even for $L\ge p$. In evaluating $V(n)$ it suffices to keep $h+3+3v_p(n)+v_p(g_n)$ digits of each prefix sum and to divide out the full power of $p$ before inverting the unit denominator.

The two independent computations give the following ranges for base $81$. We use the largest certified depth $t$ available from the two reconstructions.
\[
\begin{array}{c|r|c|c|c}
\text{prime range}&\#p&Q(0)\bmod p^t&
 \text{heights}&\text{multipliers}\\\hline
 11\le p\le569&100&0\ (t=40)&0\le a\le39&v_p(n)\le38\\
 569<p\le997&64&0\ (t=16)&0\le a\le15&v_p(n)\le14\\
 997<p\le6000&615&0\ (t=4)&0\le a\le3&v_p(n)\le2
\end{array}
\]
Every height in the fourth column has exponent $3a+3$ and allows \emph{all} offsets. At larger heights the exponent $2a+2+t$ is certified. The last column uses the independent check of the height-one Bernoulli formula at the same primes. For the first 100 primes, both the derivative and the value at zero were reconstructed to the precision needed for that column. The table states what finite computation alone implies. By Theorem~\ref{th:exact81} the enhanced height column extends to every height at every regular prime. At the primes in the table the independently verified Bernoulli coefficient combined with Proposition~\ref{prop:equiv-mult} also extends the last column to every multiplier.

\paragraph{The next extension and its boundary data.}
The preceding certificates recover both a value and a derivative. To explain why Proposition~\ref{prop:trace} supplies the value while the derivative requires another calculation, we work over the coefficient ring of Section~\ref{sec:base81exact} with $p$ inverted. Use the dual notation of Remark~\ref{rem:dual}, so $s=\tau$, $Z(s)=4s(1-s)$, $L(y)=\mathsf L(y)$, and $J_y=\mathsf G_\iota^{-1}$ for $y=y_\iota$. Write $f_2=(8,21,0)$ and $f_4=(8,35,0)$ for the coefficient rows at bases one and $81$, respectively. In this paragraph $Q_1$ and $Q_{81}$ denote the two series of \eqref{eq:qdef} for these rows.
The next coefficient of $Q$ has a different transformation law. At a regular parameter take $\A/K_w[x^2\A]$, where $\A$ in this paragraph denotes $\A_{\mathcal O}[1/p]$ and write $b_0=[K_w1]$, $b_1=[K_wx]$. These classes span the kernel of the map to $\A/K_w\A$, since $[K_wV]=V(0)b_0+V'(0)b_1$. Thus $1,x,x^2,b_0,b_1$ form a basis. Put $\ell=d\log z$ and extend $\xi_d$ from the rank-four construction by $\xi_d(b_1)=0$. Let $\xi_{d,1}$ take the value $1$ on $b_1$ and vanish on the other basis elements. The connection satisfies
\[
 \nabla b_0=b_1\ell,\qquad \nabla b_1=0,\qquad
 \nabla\xi_d=-h_d\ell,\qquad \nabla\xi_{d,1}=-\xi_d\ell .
\]
Indeed the connection on representatives is $\dd+x\ell$ and it commutes with $K_w$ by the differentiation rule for $K_w$ in the proof of Lemma~\ref{lem:rank-four}. Applying it to $K_w[1]$ and $K_w[x]$ gives $[K_w x]\ell$ and $[K_w x^2]\ell=0$. By \eqref{eq:x-cubed} the only component along $b_0$ in the derivatives of $1,x,x^2$ comes from $x^3\ell$, with coefficient $\ell/(1-z)$. The only component along $b_1$ in the derivatives of the five basis elements is the one in $\nabla b_0$. Taking negative transposes gives the two dual formulas. Write $\lambda=\log(w(s)^p/w(\varphi(s)))$ and $F$ for the row Frobenius followed by the Taylor transport of Section~\ref{sec:base81exact}. By \ref{F:odd}, $\Phi_0(0)=1$ and $\Phi_0'(0)=0$. The series inside the transported kernel is $p^3\exp(\lambda x)\Phi_0(x)V(px)$, by Lemma~\ref{lem:rel-division}(3). Its first two coefficients for $V=1,x$ give $Fb_0=p^3(b'_0+\lambda b'_1)$ and $Fb_1=p^4b'_1$, where primes denote the target basis. Let
\[
 V_d=p^{-4}F^\vee\varphi^*\xi_{d,1}-\xi_{d,1}-(\lambda/p)\xi_d .
\]
Evaluation on $b_0,b_1$ shows that $V_d\in M_d^\vee$. To differentiate, use horizontality of $F$ from the operator identity \eqref{eq:nabla-T}, which descends since the connection preserves $K_w[x^2\A]$. The identity $p^{-3}F^\vee\varphi^*\xi_d=\xi_d+U_d$ gives
\[
 \nabla V_d=-\frac{\xi_d+U_d}{p}\varphi^*\ell
           +\xi_d\ell-\frac{\dd\lambda}{p}\xi_d
           +\frac{\lambda}{p}h_d\ell.
\]
Since $\dd\lambda=p\ell-\varphi^*\ell$, the terms in $\xi_d$ cancel, giving
\[
 \nabla V_d=\frac{\lambda h_d\ell-U_d\varphi^*\ell}{p}.
\]
At a closed arithmetic fibre with $Q(0)=0$ and eigenvalue $p$, the computation of Lemma~\ref{lem:Q0} gives $Ff-pf=p^3K_w[(\omega/w)^xD_0Q]$ on representatives. The series inside the kernel has constant term zero and linear coefficient $Q'(0)$ because $D_0(0)=1$. Therefore its class after multiplication by $p^3K_w$ is $p^3Q'(0)b_1$. Pairing with $\xi_{d,1}$ now gives $V_d(f)=Q'(0)/p$. The jet estimate makes this integral. For base one Corollary~\ref{cor:lead-one} gives $6h_p\bmod p$, equivalently $-2\mathcal B_{p-3}\bmod p$ by Glaisher's congruence $H_{p-1}\equiv-p^2\mathcal B_{p-3}/3\bmod p^3$ (see \cite[Eq.~(1.2)]{ZZW}). Thus the Bernoulli prediction for base $81$ is equivalent to
\[
 \big(9J_s V_{4,s}+9J_{1-s}V_{4,1-s}+52 V_2\big)(f_2)\equiv0\pmod p
\]
at $s^2-s+16=0$. In fact $f_4\mathsf G_\iota=-9f_2$ by Lemma~\ref{lem:gauge}(3), hence $f_2 J_y=-f_4/9$ on both branches. The expression on the left is $-2Q'_{81}(0)/p+52Q'_1(0)/p$. Using $Q'_1(0)/p\equiv-2\mathcal B_{p-3}$ gives $-2(Q'_{81}(0)/p+52\mathcal B_{p-3})$ modulo $p$. In this additional extension even the kernel connections carry distinct logarithmic classes. In the order $d\log Z,d\log L(s),d\log L(1-s)$ their residues at $s=-1,2,0$ are the rows of
\[
 \begin{pmatrix}0&-4&0\\0&0&-4\\1&1&2\end{pmatrix}.
\]
The determinant $16$ is a unit for every $p>7$, and an exact rational differential has zero residue. Consequently the three logarithmic classes are linearly independent in characteristic zero and after reduction modulo these primes. In particular the three coefficients of $U_d$ in the differentiated identity cannot all be matched by the constant weights of the rank-four trace, since that would require proportional logarithmic differentials. The displayed congruence is therefore equivalent to the Bernoulli prediction, which Theorem~\ref{th:quartic-complete-wz-five} proves by a terminating summation.
The same obstruction persists for all six anharmonic substitutions. The orbit of $Z$ consists of $Z(s),Z(1/s),Z(1/(1-s))$, whose zeros and poles are contained in $\{0,1,\infty\}$. From $L(1/s)=L(s)$ the other orbit is $L(s),L(1-s),L(s/(s-1))$. Each of these has a single pole of order four, respectively at $-1,2,1/2$. At each such pole the remaining five functions have nonzero finite values, also modulo $p>7$. Thus, in any constant linear combination of the six logarithmic differentials that is an exact rational differential, its residues at the three poles force the three coefficients of the quartic forms to vanish. The third quartic pullback has value $16s(s-1)/(2s-1)^4=-256/3969$ at the quadratic fibre. This argument addresses constant combinations of logarithmic forms.

The Bernoulli prediction requires only the congruence $Q'_{81}(0)/p\equiv-52\mathcal B_{p-3}\bmod p$, by the order bound on the higher coefficients and Theorem~\ref{th:exact81}. Its height-one case is Theorem~\ref{th:quartic-complete-wz-five}, and Corollary~\ref{cor:quartic-complete-all-heights} draws the consequence for every multiplier and height.

\subsection{Four terminating specializations and a reciprocal congruence}

\label{sec:quarter-specializations}
These evaluations give independent finite expressions for the slope $c_p$ and for $\mathcal B_{p-3}$ modulo $p$. The zero-digit calculation in the proof is also used in the appendix. Retain $Q=Q_{81}$, $G=(T_\omega-p)\widetilde f$ with $f(x)=35x+8$, and $c_p=Q'(0)/p\bmod p$ as in the proof of Proposition~\ref{prop:equiv-mult}.
Write $g_k=(4k)!/(k!)^4$, $z=256/81$, $B=\mathcal B_{p-3}$
and assume $p>7$. For $r\ge0$ set
\[
 R_r(v)=\prod_{h=1}^3\frac{(v+h/4)_r}{(1+v)_r},
 \quad (b)_r=\prod_{i=0}^{r-1}(b+i),\qquad (b)_0=1 .
\]
For $1\le j\le4$ put $t_j=j/4$, $n_j=\lfloor(jp-1)/4\rfloor$,
$e_j=jp/4-n_j\in\{1/4,1/2,3/4,1\}$, and define rational numbers
\[
 F_j=3^{j(p-1)}\sum_{r=0}^{n_j} z^r
 R_r(-pt_j)\bigl(35(r-pt_j)+8\bigr),\qquad
 \mathfrak r_j=\frac{F_j-p(8-35t_j)}{p^4}.
\]
All factors $1-pt_j+i$ in the terms with $r<p$ are $p$-adic units.

\begin{proposition}\label{prop:four-quarters}
The numbers $\mathfrak r_j$ are $p$-integral and satisfy
\[
 \mathfrak r_j\equiv t_j^4 c_p-\frac{20}3B t_j^3(8-35t_j)\pmod p .
\]
In particular, without an assumption on $c_p$,
\[
 \frac{\mathfrak r_j}{t_j^4}-\frac{\mathfrak r_k}{t_k^4}
 \equiv-\frac{160}3\left(\frac1{t_j}-\frac1{t_k}\right)B\pmod p .
\]
For $j\ne k$ they determine $B$ at every $p>7$, since $160/3$ and $1/t_j-1/t_k=4(k-j)/(jk)$ are units.
The Bernoulli prediction $c_p\equiv-52B$ is equivalent to any
one of the following four congruences:
\[
\begin{aligned}
 F_1&\equiv-3p/4-p^4 B/8, &
 F_2&\equiv-19p/2+14p^4 B/3,\\
 F_3&\equiv-73p/4+279p^4 B/8, &
 F_4&\equiv-27p+128p^4 B\pmod {p^5}.
\end{aligned}
\]
\end{proposition}
\begin{proof}
We first compute the zero digit without evaluating a $p$-adic gamma
function. Set $H_{p-1}^{(d)}=\sum_{i=1}^{p-1}i^{-d}$ and
$P(a)=\prod_{i=1}^{p-1}(1+ap/i)$. The involution $i\mapsto p-i$
gives $2H_{p-1}^{(1)}\equiv-pH_{p-1}^{(2)}-p^2H_{p-1}^{(3)}\pmod {p^3}$, and
$H_{p-1}^{(3)}\equiv0\pmod p$ by summation over $\mathbb F_p^\times$. The
congruence $H_{p-1}^{(1)}\equiv-p^2 B/3\bmod p^3$ of Glaisher
\cite[Eq.~(1.2)]{ZZW} therefore gives $H_{p-1}^{(2)}\equiv(2/3)pB\pmod {p^2}$. Consequently
\[
 \log P(a)\equiv pa H_{p-1}^{(1)}-\tfrac12p^2a^2H_{p-1}^{(2)}+
 \tfrac13p^3a^3H_{p-1}^{(3)}\equiv-\tfrac12p^2H_{p-1}^{(2)}a(a+1)\pmod {p^4}.
\]
At a nonnegative integer $m$, grouping the factors in $(4pm)!$ and
$(pm)!$ whose indices are prime to $p$ gives exactly
$\Phi_0(m)=g_{pm}/g_m=
\prod_{a=0}^{4m-1}P(a)/\prod_{a=0}^{m-1}P(a)^4$.
Since $\sum_{a=0}^{M-1}a(a+1)=(M^3-M)/3$,
\[
 \log\Phi_0(m)\equiv-10p^2H_{p-1}^{(2)} m^3
 \equiv-\tfrac{20}3p^3B m^3\pmod {p^4}.
\]
Exponentiation and continuity extend the resulting congruence for
$\Phi_0(x)$ to every $x\in\mathbb Z_p$.

Let $u=w/\omega$ for $w=3^{-4}$ and its Teichm\"uller lift $\omega$.
The transfer formula at $x=-t_j$, divided by $u^{-t_j}$, gives
\[
 u^{t_j}G(-t_j)=\Phi_0(-t_j)F_j-p(8-35t_j).
\]
For detail, let $[3]$ denote the Teichm\"uller representative of $3$. Then $u=(3/[3])^{-4}$ and $[3]^{p-1}=1$. In the transfer sum $\omega^r u^{r-pt_j}u^{t_j}=w^r u^{-(p-1)t_j}=w^r3^{j(p-1)}$. The digit quotient is $\Phi_r(-t_j)/\Phi_0(-t_j)=256^r R_r(-pt_j)$, by grouping the four factors at each step of the factorial ratio and cancelling the factor with shift $1$.
For $j=1,2,3$ the factor $(-n_j)_r$ terminates the sum, since
$e_j$ is one of the upper shifts $1/4,1/2,3/4$. For $j=4$ the
entire digit already has $n_j=p-1$. In the formula
$G=p^3 K_\omega[D_0 Q]$ the shifted term vanishes: $\mathcal H(-t_j)=0$
for $j=1,2,3$, and $Q(0)=0$ for $j=4$. Since $Q(x)=px\mathcal C_{81}(x)$,
$\mathcal C_{81}\equiv c_p\pmod p$, and $D_0\equiv u^{t_j}\equiv1\pmod p$, we
obtain $\Phi_0(-t_j)F_j-p(8-35t_j)\equiv p^4t_j^4c_p\pmod {p^5}$.
In particular $F_j\equiv p(8-35t_j)\pmod {p^4}$. Inverting
$\Phi_0(-t_j)\equiv1+(20/3)p^3Bt_j^3\pmod {p^4}$ now suffices
modulo $p^5$, because $F_j$ is divisible by $p$.
Subtraction gives the second claim, and substitution of $-52B$ gives
the last four congruences. More explicitly, the coefficient of $B$ in each defect is
$-52t_j^4-(20/3)t_j^3(8-35t_j)=16t_j^3(34t_j-10)/3$, giving $-1/8,14/3,279/8,128$ in order. Each congruence determines $c_p$ because $t_j$ is a unit.
\end{proof}

Reversal of the summation provides an additional presentation which is
independent of any shift by $p$ inside the summands. Set $n=n_j$,
$e=e_j$, and $a=4e$. As
$(c-n)_{n-k}=(-1)^{n-k}(1-c)_n/(1-c)_k$, for $0\le k\le n$,
\[
 z^{n-k} R_{n-k}(-n-e)=
 z^n \mathsf C_{a,n}\frac{81^k(e)_k^4}{(a)_{4k}},
 \qquad \mathsf C_{a,n}=\frac{(a)_{4n}}{256^n(e)_n^4}.
\]
Indeed $\prod_{i=0}^3(e+i/4)_k=(a)_{4k}/256^k$. The linear
weight becomes $8-35e-35k$, so that
\[
 F_j=3^{j(p-1)}z^n \mathsf C_{a,n}
  \sum_{k=0}^n\frac{81^k(e)_k^4}{(a)_{4k}}(8-35e-35k).
\]
In particular let $V_p=\sum_{l=1}^p(35l-8)81^l/(l^3g_l)$.
For $j=4$, $n=p-1$, $e=1$ and
$3^{4(p-1)}z^n \mathsf C_{4,n}=p^3g_p/24$, so that
\[
 F_4=-\frac{p^3g_p}{4}\sum_{k=0}^{p-1}
 \frac{(35k+27)81^k}{g_k(4k+1)(4k+2)(4k+3)}
 =-\frac{p^3g_p}{81}V_p.
\]
The last equality uses
$g_{k+1}/g_k=4(4k+1)(4k+2)(4k+3)/(k+1)^3$.
The zero digit satisfies $\Phi_0(-1)=1/\Phi_0(1)=24/g_p$:
the balanced logarithm is odd, as proved in the zero-digit
construction in \ref{F:odd}. For $j=4$ the transfer congruence thus becomes
\[
 p^4 c_p\equiv \frac{24}{g_p}F_4+27p
       =-\frac8{27}p^3V_p+27p\pmod{p^5}.
\]
Subtracting $27p$ and multiplying by $-27/(8p^3)$ gives
\[
 V_p-\frac{729}{8p^2}\in p\mathbb Z_p,\qquad
 V_p\equiv\frac{729}{8p^2}-\frac{27}8p c_p\pmod {p^2}.
\]
Thus the required absolute evaluation is also equivalent to the
coefficient $351 B/2$ of $p$ in this reciprocal sum. Individual
summands of $V_p$ can have negative valuation.

\subsection{Odd multipliers and half truncations}
For odd $n\ge1$ and $\beta\in\{1,81\}$ put $m=(n-1)/2$ and
\[
 V_\beta(n)=\sum_{k=0}^{m}f_\beta(k)\frac{g_k}{\beta^k},
\]
with the signatures of \eqref{eq:table}. Write $g_m^{(2)}=\binom{2m}{m}^3$ and $g_m^{(4)}=(4m)!/(m!)^4$ for the factorial ratios of these two rows.

\begin{theorem}[Half truncations at all odd multipliers]\label{th:odd-half}
For every prime $p>3$ and every odd $n\ge1$,
\[
 \frac{V_1(pn)-pV_1(n)}{(pn)^3g_m^{(2)}}
 \equiv 32\leg{-1}{p} E_{p-3}\pmod p .
\]
This gives \cite[Conjecture~21(ii)]{SunOpen2019} at every such prime. In base $81$ put $d_p=(V_{81}(p)-8p)/p^2$. This number is integral, and
\[
 \frac{V_{81}(pn)-pV_{81}(n)}{p^2n g_m^{(4)}}
 \equiv81^{-m}(4m+1)d_p\pmod p.
\]
This proves the half-truncation integrality clause of \cite[Conjecture~29(ii)]{SunOpen2019} for every $p>3$. Its further prediction $V_{81}(p^a)/p^a\equiv8\cdot3^{p-1}\bmod p^2$ at all positive heights is equivalent to its case $a=1$, which is evaluated in Corollary~\ref{cor:wz-half-all-odd-towers}.
\end{theorem}
\begin{proof}
Put $t=(p-1)/2$, so $(pn-1)/2=pm+t$. Split $V_\beta(pn)$ into all the first $m+1$ full digit blocks, with the digits $r=t+1,\ldots,p-1$ of the last block removed. Thus $V_\beta(pn)-pV_\beta(n)$ equals the full prefix difference $W(p(m+1))-pW(m+1)$ minus
\[
 g_m w^{pm}\sum_{r=t+1}^{p-1} w^r\Phi_r(m) f_\beta(pm+r),\qquad
 w=1/\beta,\quad \Phi_r(m)=g_{pm+r}/g_m .
\]

In base one Theorem~\ref{th:all-multipliers} for $p>7$ and Section~\ref{sec:exceptional-bernoulli-digits} for $p=5,7$ make the full prefix difference a multiple of $p^4(m+1)^4g_{m+1}^{(2)}$. The ratio $(m+1)^3g_{m+1}^{(2)}/g_m^{(2)}=8(2m+1)^3$ shows that dividing by $(pn)^3g_m^{(2)}$ still leaves a multiple of $p$. For $r>t$, $v_p(g_r^{(2)})=3$. The digit product in \cite[Eq.~(2.2)]{SDT} is
\[
 \Phi_r(x)=g_r^{(2)}(1+2x)^3 U_r(x),\qquad U_r\in1+p\A .
\]
Indeed the only reduced fraction included is $1/2$ with multiplicity three, the zero digit is $1\bmod p$, and each remaining factor has coefficient of its linear term divisible by $p$. Every tail term is therefore divisible by $p^3n^3g_m^{(2)}$ even when $p\mid n g_m^{(2)}$. After this factor is removed, the tail residue is independent of $m$, as $U_r(m)\equiv1$ and $f_1(pm+r)\equiv f_1(r)\bmod p$. The normalized half difference consequently equals its $n=1$ value modulo $p$. The explicit evaluation there is \cite[Theorem~1.4, Eq.~(1.13)]{SunPi3}. For the two small primes one can also check it directly: $(V_1(p)-8p)/p^3$ is $88$ at $p=5$ and $1688$ at $p=7$. Their respective residues $3$ and $1$ equal $32(\frac{-1}{p})E_{p-3}$.

For the quartic case, the stronger Theorem~\ref{th:sharp-half-tower} below proves the displayed assertion by removing the additional factor $2n-1=4m+1$ from each tail term. Its formula with starting index $1$ gives $p^{-a}V_{81}(p^a)\equiv p^{-1}V_{81}(p)\bmod p^2$ for every $a\ge1$, proving the height-one equivalence.
\end{proof}

\subsection{The sharp quartic half-tower at every starting index}
\label{sec:sharp-half-tower}
In this subsection $p>3$, $g_j=(4j)!/(j!)^4$, $w=1/81$,
$f(x)=35x+8$, and $V=V_{81}$ is the half sum defined above.
Write $W(\mathfrak n)=\sum_{k=0}^{\mathfrak n-1}g_kw^kf(k)$ and
$d_p=(V(p)-8p)/p^2$. We first strengthen the divisor in the
odd-multiplier theorem, including the case when the extra factor
itself vanishes modulo $p$.
\begin{theorem}\label{th:sharp-half-tower}
For every odd positive integer $n$ put $m=(n-1)/2$. Then
\begin{equation}\label{eq:sharp-half-one}
 \frac{V(pn)-pV(n)}{p^2n(2n-1)g_m}\in\mathbb Z_p,\qquad
 \frac{V(pn)-pV(n)}{p^2n(2n-1)g_m}\equiv w^m d_p\pmod p.
\end{equation}
More generally, let $M$ be any positive odd integer, $T=(M-1)/2$,
$J_a(M)=p^{-a}V(Mp^a)$ for $a\ge0$, and $D_M=M(2M-1)g_T$.
All $J_a(M)$ belong to $\mathbb Z_p$ and converge to a limit $J_\infty(M)$.
At every $a\ge0$, both
\[
 \frac{J_{a+1}(M)-J_a(M)}{p^{a+1}D_M},\qquad
 \frac{J_\infty(M)-J_a(M)}{p^{a+1}D_M}
\]
belong to $\mathbb Z_p$ and are congruent to $w^Td_p$ modulo $p$.
In particular, if $p\nmid d_p$ (that is, $d_p\in\mathbb Z_p^\times$),
both differences have valuation exactly $a+1+v_p(D_M)$.
\end{theorem}
\begin{proof}
Put $h=(p-1)/2$. The endpoint identity above gives
$W(p(m+1))-pW(m+1)\in p^3(m+1)^3g_{m+1}\mathbb Z_p$ at $p>7$,
and Section~\ref{sec:exceptional-bernoulli-digits} gives the stronger inclusion in $p^4(m+1)^4g_{m+1}\Z_p$ at $5,7$. From the literal factorial ratio,
\[
 (m+1)^3g_{m+1}=8(2m+1)(4m+1)(4m+3)g_m.
\]
Thus the full prefix difference divided by $p^2n(2n-1)g_m$ is in
$p\mathbb Z_p$, even if $p$ divides $n(2n-1)g_m$.
The half difference is this full prefix difference minus the upper
tail of its last digit block. For $h<r<p$ write
\[
 \Phi_r(m)=g_r(1+4m)(1+2m)\mathcal U_r(m)
 \begin{cases}1,&4r<3p,\\ 1+4m/3,&4r>3p,\end{cases}
 \qquad \mathcal U_r(m)\equiv1\pmod p .
\]
Indeed strip the multiples of $p$ from
$\prod_{i=1}^{4r}(4pm+i)/\prod_{i=1}^r(pm+i)^4$ and multiply by
$\Phi_0(m)=g_{pm}/g_m\equiv1\bmod p$. The latter congruence follows
also by grouping the factorial factors prime to $p$ in complete blocks:
their unit products in numerator and denominator have the same reduction.
All denominators used here are $p$-adic units. The tail has the
additional factor $g_m w^{pm}w^r f(pm+r)$ at each digit. After the
integer factors $1+2m=n$ and $1+4m=2n-1$ have been removed, the
digits with $4r>3p$ vanish modulo $p$, since $v_p(g_r)=3$;
the other digits have $v_p(g_r)=2$. Their normalized sum is $w^m$
times its value at $m=0$ modulo $p$, since $w^{pm}\equiv w^m$ and
$f(pm+r)\equiv f(r)$. The negative of this sum at $m=0$ is $d_p$
modulo $p$, which proves \eqref{eq:sharp-half-one} including its integrality.

For any odd $\mathfrak n$ put $m_{\mathfrak n}=(\mathfrak n-1)/2$ and $C(\mathfrak n)=\binom{2\mathfrak n}{\mathfrak n}$,
$A(\mathfrak n)=\binom{\mathfrak n-1}{m_{\mathfrak n}}$. Indeed $4m_{\mathfrak n}=2\mathfrak n-2$ and $\mathfrak n!=\mathfrak n(\mathfrak n-1)!$, so
\[
 \frac{\mathfrak n}{2} A(\mathfrak n)^2C(\mathfrak n)
 =\frac{\mathfrak n}{2}\frac{(\mathfrak n-1)!^2}{m_{\mathfrak n}!^4}
   \frac{(2\mathfrak n)!}{\mathfrak n!^2}
 =\frac{(2\mathfrak n-1)!}{m_{\mathfrak n}!^4}.
\]
This gives
\[
 (2\mathfrak n-1)g_{m_{\mathfrak n}}=\tfrac{\mathfrak n}{2}\, A(\mathfrak n)^2 C(\mathfrak n).
\]
Write $A(\mathfrak n)=(-1)^{m_{\mathfrak n}}\prod_{j=1}^{m_{\mathfrak n}}(1-\mathfrak n/j)$ and
$C(\mathfrak n)=2\prod_{j=1}^{\mathfrak n-1}(1+\mathfrak n/j)$. In both products for $p\mathfrak n$,
the factors indexed by multiples of $p$ reproduce the product for $\mathfrak n$;
every remaining factor is a unit congruent to one modulo $p$.
Consequently $A(p\mathfrak n)^2/A(\mathfrak n)^2$ and $C(p\mathfrak n)/C(\mathfrak n)$ are both
in $1+p\mathbb Z_p$, even if $A(\mathfrak n)$ or $C(\mathfrak n)$ is divisible by $p$.
For $\mathfrak n=Mp^a$ this yields
\[
 \frac{(2\mathfrak n-1)g_{m_{\mathfrak n}}}{p^a(2M-1)g_T}
       =\frac{A(\mathfrak n)^2 C(\mathfrak n)}{A(M)^2 C(M)}\equiv1\pmod p.
\]
Also $w^{m_{\mathfrak n}-T}=\left((1/9)^{p^a-1}\right)^M\equiv1\bmod p$.
Now $J_{a+1}(M)-J_a(M)=p^{-a-1}(V(p\mathfrak n)-pV(\mathfrak n))$.
Substitution of \eqref{eq:sharp-half-one} proves the assertion for
each successive difference. Starting at $J_0(M)=V(M)\in\mathbb Z_p$
proves integrality inductively. The differences tend to zero $p$-adically.
In the tail beginning at $a$ each term beyond the first is divisible by
$p^{a+2}D_M$, which gives the limit assertion and the valuation formula.
\end{proof}

\paragraph{An explicit finite expression for the half-sum residue.}
Define $h=(p-1)/2$, $b=(p+1)/2$, $u=\lfloor(3p-1)/4\rfloor-b$ and
$q_p(3)=(3^{p-1}-1)/p$. With $(c)_j=\prod_{i=0}^{j-1}(c+i)$,
the preceding proof at $m=0$ gives the single terminating test
\begin{equation}\label{eq:half-fermat-criterion}
 d_p\equiv -\frac{64}{81}
 \sum_{j=0}^u\left(35j+\frac{51}{2}\right)
 \left(\frac{256}{81}\right)^j
 \frac{(3/4)_j(1)_j(5/4)_j}{(3/2)_j^3}\pmod p .
\end{equation}
To verify the prefactor, $4b=2p+2$ gives $(4b)!/p^2\equiv4\bmod p$
by stripping the two multiples $p,2p$ and using Wilson's theorem.
The same theorem gives $(h!)^4\equiv1$ and hence $(b!)^4\equiv1/16$.
Thus $g_b/p^2\equiv64$, while $w^b\equiv1/81$.
From $b\equiv1/2\bmod p$, the ratio
$g_{b+j}/g_b$ contributes the three numerator and three denominator
factors in \eqref{eq:half-fermat-criterion} and the power $256^j$.
All denominators are units since $b+j<p$. The half prediction of
\cite[Conjecture~5.3]{ZWSun} at every positive height is therefore
equivalent to this explicit residue equalling $8q_p(3)$. Theorem~\ref{th:quartic-inverse-wz-half} proves the equality for $p>7$.
For $p=5,7$ the direct half sums satisfy $V(5)\equiv115\pmod{125}$ and $V(7)\equiv7\pmod{343}$, respectively. Subtracting $8p$ and dividing by $p^2$ gives $d_p\equiv3,6$;
both equal $8q_p(3)$. The prediction follows at all heights for these
two primes by the tower formula with $M=1$.

\paragraph{A Chebyshev-polynomial expression.}
For both congruence classes modulo four, let $u=\lfloor(p-3)/4\rfloor$,
$\lambda=256/81$, and $\mathsf U_u$ be the Chebyshev polynomial of the second kind,
defined by $\mathsf U_0(Y)=1$, $\mathsf U_1(Y)=2Y$ and
$\mathsf U_{d+1}(Y)=2Y\mathsf U_d(Y)-\mathsf U_{d-1}(Y)$. Define the functional
$\mathcal I(t^k)=1/(k+1)$ on polynomials of degree below $p-1$ over
$\mathbb F_p$. Then the half residue can equivalently be computed as
\[
 d_p=-\frac{64}{81(u+1)}
 \mathcal I_t\mathcal I_s\!
  \left(\left[\left(35X\frac{d}{dX}+\frac{51}{2}\right)
    \mathsf U_u(1-2X)\right]_{X=\lambda(1-t^2)(1-s^2)}\right)
 \quad\hbox{in }\mathbb F_p.
\]
For $p=4k+1$ the vanishing upper parameter is $5/4=-(k-1)$ in
$\mathbb F_p$, and for $p=4k+3$ it is $3/4=-k$. The second parameter
is $u+2$ in both cases. The recurrence, multiplied by successive powers of an indeterminate $v$ and summed, gives
\[
 \sum_{i\ge0}\mathsf U_i(1-2X)v^i
   =\frac1{(1-v)^2+4Xv}
   =\sum_{j\ge0}\frac{(-4X)^jv^j}{(1-v)^{2j+2}}.
\]
The coefficient of $v^u$ is $\sum_{j=0}^u(-4X)^j\binom{u+j+1}{2j+1}$. Its constant coefficient in $X$ is $u+1$, and its consecutive coefficient ratio is
\[
 -4\frac{(u+j+2)(u-j)}{(2j+3)(2j+2)}
 =\frac{(-u+j)(u+2+j)}{(3/2+j)(j+1)}.
\]
Hence $\mathsf U_u(1-2X)/(u+1)$ has coefficient $(-u)_j(u+2)_j/((3/2)_j j!)$ in degree $j$. For $1\le j\le u$ the polynomial $t(1-t^2)^j$ vanishes at both endpoints. Applying $\mathcal I$ to its derivative gives
\[
 0=\mathcal I((1-t^2)^j)-2j\mathcal I(t^2(1-t^2)^{j-1})
   =(2j+1)\mathcal I((1-t^2)^j)-2j\mathcal I((1-t^2)^{j-1}).
\]
Starting with $\mathcal I(1)=1$ yields
$\mathcal I((1-t^2)^j)=2j\mathcal I((1-t^2)^{j-1})/(2j+1)
=(1)_j/(3/2)_j$. The denominator of every integrated monomial is
a unit since $2u+1<p$. Applying these two moment factors to the
Chebyshev polynomial gives the claimed finite expression.
With $H_i=\sum_{r=1}^i1/r$ and $H_0=0$, Lehmer's congruence $H_{\lfloor p/3\rfloor}\equiv
-(3/2)q_p(3)\bmod p$ \cite[Lemma~2.2]{LiuTruncated} makes the required value
of $d_p$ equal to $-16H_{\lfloor p/3\rfloor}/3$.

There is a precise limitation to one possible method of summation.
Over $\mathbb Q$, the successive-term quotient for the weighted summand
in the half criterion has Gosper normal form
$a(j)c(j+1)/(b(j)c(j))$, where
\[
 a(j)=\lambda(j+3/4)(j+1)(j+5/4),\quad b(j)=(j+3/2)^3,
 \quad c(j)=j+51/70.
\]
The first and second factors remain relatively prime under every
nonnegative integral shift of the second. Gosper's criterion \cite{GosperSum} for a
hypergeometric antidifference would require a polynomial $Y$ satisfying
$a(j)Y(j+1)-b(j-1)Y(j)=c(j)$.
The leading coefficient of the left side is $(\lambda-1)\operatorname{lc}Y$
for each nonzero $Y$, and its degree is $\deg Y+3$. This proves the
nonexistence of a single hypergeometric antidifference over $\mathbb Q$.
Theorem~\ref{th:quartic-inverse-wz-half} evaluates the residue by a two-variable summation over a finite triangle.

\subsection{The second half-sum digit and exact valuations at eleven}
Let $p>7$ be prime, $w=1/81$, $g_j=(4j)!/(j!)^4$,
$f(x)=35x+8$, and, for odd $\mathfrak n>0$, let
$V(\mathfrak n)=\sum_{0\leq j\leq (\mathfrak n-1)/2}g_jw^jf(j)$.
For $m\geq0$ define
\[
 \mathfrak d_p(m)=\frac{V(p(2m+1))-pV(2m+1)}
 {p^2 (2m+1)(4m+1)g_m w^m},\qquad d_p=\mathfrak d_p(0).
\]
Write $\mathcal A=\mathbb Z_p\langle X\rangle$ for the algebra of restricted
power series (integral coefficients tending to zero).
For $(p+1)/2\leq r<p$, set
\[
 j_r=\lfloor4r/p\rfloor,\quad
 z_r=p^{-j_r}g_rw^r\pmod p,\quad
 h_r=\sum_{\substack{1\leq i\leq4r\\p\nmid i}}i^{-1}
       -\sum_{i=1}^r i^{-1}\quad\text{in }\mathbb F_p.
\]
Here $j_r=2$ or $3$, and $v_p(g_r)=j_r$ follows from $4r<p^2$ and $r<p$.
The Fermat quotient of $w$ is $q=(w^{p-1}-1)/p\bmod p$.

\begin{theorem}[Two digits at every offset]\label{th:half-second-general}
The values $\mathfrak d_p(m)$ extend to an element of $\mathcal A$, and there is a
coefficientwise congruence
\[
 \mathfrak d_p(X)\equiv d_p+p e_p X\pmod {p^2\mathcal A}.
\]
The slope is the finite-field sum
\[
 e_p=-\sum_{j_r=2} z_r\big(35+f(r)(q+4h_r)\big)
     -\tfrac43\sum_{j_r=3}z_rf(r)\qquad(\bmod p).
\]
\end{theorem}
\begin{proof}
Let $W(\mathfrak n)=\sum_{k<\mathfrak n,\ k\ge0}g_kw^kf(k)$ and $n=2m+1$.
The uppermost digit block gives the exact identity
\[
 V(pn)-pV(n)
 =W(p(m+1))-pW(m+1)
  -\sum_{r=(p+1)/2}^{p-1}g_{pm+r}w^{pm+r}f(pm+r).
\]
Define $U_p(\mathfrak n)$ by $W(p\mathfrak n)-pW(\mathfrak n)=p^4 \mathfrak n^4 g_{\mathfrak n} w^{\mathfrak n} U_p(\mathfrak n)$.
Proposition~\ref{prop:equiv-mult} and Theorem~\ref{th:exact81} give
\[
 U_p(X)=-(\omega/w)^X D_0(X)\mathcal C_{81}(X),\qquad \mathcal C_{81}=Q/(pX)\in\mathcal A .
\]
Here $\omega$ is the Teichm\"uller lift of $w$ and $D_0$ is the zero-digit unit.
The powers of $1+p\mathbb Z_p$ are interpreted by their binomial series.
The identity
\[
 (m+1)^3g_{m+1}=8(2m+1)(4m+1)(4m+3)g_m
\]
shows that the contribution of the first difference to $\mathfrak d_p(m)$ is
$8p^2w(m+1)(4m+3)U_p(m+1)$. This belongs to $p^2\mathcal A$ as a function of $m$.

To handle the tail let $\Phi_0(m)=g_{pm}/g_m$ and put
\[
 \mathsf R_r(X)=
 \frac{\prod_{1\leq i\leq4r,\ p\nmid i}(1+4pX/i)}
      {\prod_{i=1}^r(1+pX/i)^4}.
\]
The numerator factors with $i=p,2p$ in the unstripped product are
$1+4m,1+2m$ respectively. A third excluded factor, $1+4m/3$,
occurs precisely at $j_r=3$. Hence the contribution of this tail digit
\emph{before} taking its negative is the value at $X=m$ of
\[
 \frac{g_rw^r}{p^2}\,
 (w^{p-1})^X\Phi_0(X)\mathsf R_r(X)\big(f(r)+35pX\big)
 \begin{cases}1,&j_r=2,\\1+4X/3,&j_r=3.\end{cases}
\]
This identity holds after exact cancellation, including offsets at which
$g_m$, $2m+1$ or $4m+1$ is a nonunit.
The factor $\Phi_0(X)=D_0(X)/D_0(pX)$ belongs to $1+p^3\mathcal A$ by
the zero-digit estimate. The finite products give
$\mathsf R_r(X)\equiv1+4pXh_r\pmod {p^2\mathcal A}$.
Also $(w^{p-1})^X\equiv1+pqX\pmod {p^2\mathcal A}$ by the exponential
series since $p\ge11$. The terms $j_r=2$ give the first sum for the
slope. Those with $j_r=3$ already have a factor $p$, so only the
linear factor $1+4X/3$ contributes to the slope modulo $p^2$.
The constant is $\mathfrak d_p(0)=d_p$. This proves the congruence in the
restricted series algebra.
\end{proof}

\begin{corollary}[All offsets at the exceptional prime eleven]\label{cor:half-eleven}
There is a unique $\alpha\in\mathbb Z_{11}$ with
$\mathfrak d_{11}(\alpha)=0$ and $\alpha\equiv36\pmod {121}$.
For every $m\ge0$, with $v_{11}(0)=+\infty$, one has
\[
 v_{11}\big(V(11(2m+1))-11V(2m+1)\big)
 =3+v_{11}\big((2m+1)(4m+1)g_m\big)+v_{11}(m-\alpha).
\]
In particular, for every odd $M\ge1$, set $T=(M-1)/2$,
$D_M=M(2M-1)g_T$ and $J_a(M)=11^{-a}V(M11^a)$.
For all $a\ge1$ the tower and its limit satisfy
\[
 v_{11}\big(J_{a+1}(M)-J_a(M)\big)
 =v_{11}\big(J_\infty(M)-J_a(M)\big)
 =a+2+v_{11}(D_M).
\]
\end{corollary}
\begin{proof}
For direct reproducibility the following entries give the data
needed for the roots. Each residue uses the displayed definition of $\mathfrak d_p$
and exact cancellation. A short integer computation is
$g_0=1$,
$g_{k+1}=g_k\prod_{i=1}^4(4k+i)/(k+1)^4$.
For each $m$ let $v=v_{11}(11^2(2m+1)(4m+1)g_m)$, compute both finite sums
modulo $11^{3+v}$ using $81^{-1}$ in this ring, multiply the difference
by $81^m$, divide by $11^v$, and invert the residual unit of the denominator.
This gives
\[
\begin{array}{c|ccc}
m&0&1&3\\ \hline
\mathfrak d_{11}(m)\bmod 1331&319&737&847.
\end{array}
\]
In particular $\mathfrak d_{11}(0)\equiv77\pmod {121}$ and
$\mathfrak d_{11}(1)\equiv11\pmod {121}$. The preceding theorem gives
$G=\mathfrak d_{11}/11\in\mathbb Z_{11}\langle X\rangle$ with
$G(X)\equiv7+5X\bmod 11$. Its unique zero modulo $11$ is $3$ and
$G'(X)\equiv5\bmod11$. For a lift $x_j$ with $G(x_j)\equiv0\pmod{11^j}$, $j\ge1$, expand $G(x_j+11^jt)\equiv G(x_j)+11^jtG'(x_j)\pmod{11^{j+1}}$. Thus the unique next digit is $t\equiv-5^{-1}G(x_j)/11^j\pmod{11}$. Completeness and continuity give the unique zero $\alpha$.
Since $G(3)=77\bmod121$, putting $\alpha=3+11t$ gives
$0\equiv7+5t\pmod{11}$, or $t\equiv3$. This gives the stated lift.
For $x\ne y$ in $\mathbb Z_{11}$, the difference quotient
$(G(x)-G(y))/(x-y)$ is $5\bmod11$ by termwise factorization of
$X^k-Y^k$. Taking $y=\alpha$ proves the exact valuation, including the
zero case by convention.

Write $\mathfrak n=M11^a$ and $m=(\mathfrak n-1)/2$. The product identity in
Theorem~\ref{th:sharp-half-tower} gives
$v_{11}((2\mathfrak n-1)g_m)=a+v_{11}((2M-1)g_T)$.
For $a\ge1$ one has $m\equiv5\bmod11$ whereas $\alpha\equiv3\bmod11$.
After dividing $V(11\mathfrak n)-11V(\mathfrak n)$ by $11^{a+1}$ this gives exactly
$a+2+v_{11}(D_M)$. Each further difference acquires one more factor
of $11$, so their convergent sum starting at height $a$ has the
valuation of its first term.
\end{proof}

\begin{corollary}[A uniform criterion and the prime $1\,006\,003$]\label{cor:half-simple-criterion}
Suppose $p>7$, $d_p\in p\mathbb Z_p$ and $e_p\ne0$ in $\mathbb F_p$.
Then $\mathfrak d_p$ has just one zero $\alpha_p$ in $\mathbb Z_p$, and
\[
 \begin{aligned}
 \alpha_p&\equiv- (d_p/p)e_p^{-1}\pmod p,\\
 v_p\big(V(p(2m+1))-pV(2m+1)\big)
 &=3+v_p((2m+1)(4m+1)g_m)+v_p(m-\alpha_p).
 \end{aligned}
\]
If $2\alpha_p+1\ne0\bmod p$, the valuations of the normalized tower
step and its limit difference are $a+2+v_p(D_M)$ for every $a\ge1$
and all positive odd $M$ (now using $J_a=p^{-a}V(Mp^a)$).
These conclusions apply in particular to $p=1\,006\,003$, with
$\alpha_p\equiv3485\bmod p$. At this prime the proposed Fermat
quotient evaluation of $V$ holds at every positive height.
\end{corollary}
\begin{proof}
In Theorem~\ref{th:half-second-general} the reduction of $\mathfrak d_p/p$ is
the linear polynomial $d_p/p+e_p X$. Apply Hensel's lemma and the
difference-quotient argument from Corollary~\ref{cor:half-eleven}.
For positive heights $a$, the input $(Mp^a-1)/2$ belongs to the
residue class $-1/2$; the additional term $v_p((Mp^a-1)/2-\alpha_p)$
therefore vanishes under the stated condition. The normalization
and the limit valuation follow exactly as at eleven.

For $p=1\,006\,003$ the computations required are
\[
 \begin{aligned}
 d_p&\equiv689388705825\pmod {p^2},& d_p/p&\equiv685275\pmod p,\\
 e_p&\equiv93620\pmod p,&3^{p-1}&\equiv1\pmod {p^2}.
 \end{aligned}
\]
The certificate uses the following finite recurrences.
For $0\le r<p$ write
$u_r=g_rw^r/p^{\lfloor4r/p\rfloor}\bmod p^2$.
Start at $u_0=1$ and multiply by
\[
 \frac{w}{(r+1)^4}\prod_{i=1}^4
 \frac{4r+i}{p^{[p\mid4r+i]}},\qquad 0\le r<p-1,
\]
where $[P]=1$ or $0$ according as $P$ holds or fails.
For the range $(p+1)/2\le r<p$, accumulate
$-p^{j_r-2}u_r f(r)$ modulo $p^2$.
This gives $d_p\bmod p^2$ by the tail proof of
Theorem~\ref{th:half-second-general} at zero. In the same range
substitute $u_r\bmod p$ for $z_r$ in the finite formula for $e_p$;
the omitted multiples have unit-block harmonic sum zero modulo $p$,
so $h_r=H_{4r\bmod p}-H_r$ for $H_i=\sum_{j=1}^i j^{-1}\bmod p$.
Check~21 in the archive~\cite{Certificates} executes these recurrences, tests
primality by trial division up to the integer square root, and computes
the last modular power by repeated squaring. Substitution gives
$-685275/93620\equiv3485\pmod p$. This differs from $-1/2$.
Finally $d_p\equiv0\equiv8q_p(3)\pmod p$, giving the height-one
Fermat evaluation. Theorem~\ref{th:sharp-half-tower} propagates it to
every positive height.
\end{proof}

\begin{proposition}[The initial height and the limit]\label{prop:half-limit-root}
Retain the simple-zero hypotheses of Corollary~\ref{cor:half-simple-criterion}
and its notation. There exists a unique root $\beta_p$ of the analytic
normalized limit difference defined below, and
\[
 \beta_p\equiv\alpha_p+p(\alpha_p+1/2)\pmod {p^2}.
\]
For every odd $M\ge1$ and every $a\ge0$, including the initial height, set
$T=(M-1)/2$, $m_a=(Mp^a-1)/2$. Then
\[
\begin{aligned}
 v_p(J_{a+1}(M)-J_a(M))
    &=a+2+v_p(D_M)+v_p(m_a-\alpha_p),\\
 v_p(J_{\infty}(M)-J_a(M))
    &=a+2+v_p(D_M)+v_p(m_a-\beta_p).
\end{aligned}
\]
In particular $\beta_{11}\equiv14\pmod {121}$ while
$\alpha_{11}\equiv36\pmod{121}$.
\end{proposition}
\begin{proof}
Put $h=(p-1)/2$, $\psi(X)=pX+h$ and $n=2m+1$. Thus
$(pn-1)/2=\psi(m)$. Write $D_n=n(2n-1)g_m$.
There is a unit $A(X)\in1+p\mathcal A$ with
\[
 A(m)=\frac{D_{pn}\,w^{\psi(m)}}{p^2 D_n\,w^m}.
\]
Indeed $4h=2p-2$, so the single multiple of $p$ removed from the
numerator of $g_{pm+h}/g_{pm}$ gives $1+4m=2n-1$.
With $\mathsf R_h$ defined by the same finite product as in
Theorem~\ref{th:half-second-general}, direct cancellation gives
\[
 A(X)=\big(2p(2X+1)-1\big)\frac{g_h}{p}
 \Phi_0(X)\mathsf R_h(X)\,w^h(w^{p-1})^X.
\]
Its reduction is a constant: $\Phi_0,\mathsf R_h,(w^{p-1})^X$ all reduce to one.
Moreover $w^h=(1/9)^{p-1}\equiv1\bmod p$; stripping the single
multiple $p$ from $(4h)!=(2p-2)!$ gives
$(2p-2)!/p\equiv(p-1)!(p-2)!\equiv-1\bmod p$.
Wilson's theorem also gives $(h!)^4\equiv1\bmod p$.
Therefore $g_h/p\equiv-1\bmod p$ and $A\equiv1\bmod p\mathcal A$.

Define $P_0(X)=1$, $P_j(X)=\prod_{i=0}^{j-1}A(\psi^i(X))$ for $j\ge1$,
and set
\[
 \mathcal J(X)=\sum_{j=0}^{\infty}p^jP_j(X)\mathfrak d_p(\psi^j(X)).
\]
Each composition has integral Gauss norm, so this series converges in
$\mathcal A$. At $m_a=\psi^a(T)$ the product identity is
$D_{Mp^a}w^{m_a}=p^{2a}D_M w^T P_a(T)$.
By the definition of $\mathfrak d_p$ it follows that
\[
 J_{a+1}(M)-J_a(M)=p^{a+1}D_Mw^T P_a(T) \mathfrak d_p(m_a).
\]
Summing over successive heights and using
$P_{a+j}(T)=P_a(T)P_j(m_a)$ gives
$J_{\infty}(M)-J_a(M)=p^{a+1}D_Mw^T P_a(T)\mathcal J(m_a)$.
In particular $\mathcal J(T)=(J_\infty(M)-J_0(M))/(pD_Mw^T)$.

Put $G=\mathfrak d_p/p$ and $K=\mathcal J/p$. Both lie in $\mathcal A$,
and $K(X)\equiv G(X)\equiv d_p/p+e_p X\bmod p\mathcal A$.
The same Hensel and difference-quotient argument yields one
simple zero $\beta_p$ of $K$ and $v_p(K(x))=v_p(x-\beta_p)$
for every $x\in\mathbb Z_p$. Since $P_a(T)$ and $w^T$ are units, substituting $\mathfrak d_p=pG$ and $\mathcal J=pK$ in the two identities above proves the valuation formulas.
For the second digit of the zero, reduce
$K(X)\equiv G(X)+pA(X)G(\psi(X))\bmod p^2\mathcal A$.
Here $A\equiv1$ and $\psi(X)\equiv-1/2\bmod p$. Put
$\beta_p=\alpha_p+pt$. Taylor expansion gives
$0\equiv e_p t+e_p(-1/2-\alpha_p)\bmod p$,
whence $t\equiv\alpha_p+1/2\bmod p$. In particular at $p=11$,
$t\equiv9\bmod11$ and $36+11\cdot9\equiv14\bmod121$.
\end{proof}

\subsection{The exceptional primes 5 and 7 at every height in base 81}
\label{sec:small-81-lattice}
Here $g_n=(4n)!/(n!)^4$, $w=1/81$, and $f(x)=35x+8$.
Write $\omega$ for the Teichm\"uller representative of $w$, $u=w/\omega$, and form the normalized block
$B_a(m)=\sum_{mp^a\le k<(m+1)p^a}g_kw^kf(k)/(p^ag_m\omega^m)$.
These definitions make sense at $p=5,7$, where $1-256w$ is a nonunit. For every $a\ge1$ and $m\ge0$ the following exact congruences hold:
\[
\begin{aligned}
p=5:\quad B_a(m)&\equiv383+495m+550m^2+375m^3\pmod{625},\\
p=7:\quad B_a(m)&\equiv1723+1085m+1470m^2+1372m^3\pmod{2401}.
\end{aligned}
\]
These are direct values of the blocks. Their successive differences to three digits beyond $p^{3a+3}$ are given in Section~\ref{sec:exceptional-bernoulli-digits}. At $m=0$ the constants agree with the Bernoulli prediction in Z.-W. Sun's Conjecture~5.3 at every positive height. Indeed $(416/27)\mathcal B_2=416/162\equiv3\pmod5$ and $(416/27)\mathcal B_4=-416/810\equiv5\pmod7$, giving $8+3\cdot125=383$ and $8+5\cdot343=1723$.

\begin{proof}
Work in $A=\Z_p\langle x\rangle$ and $L=\Z_p+pA$, with lattice basis $1,px,px^2,\ldots$. Put $C=T_\omega/p$. The exact digit expansion gives $B_a(m)=(C^a\widetilde f)(m)$ with $\widetilde f=u^xf(x)$. We show directly that $CL\subset L$ and $C^2\widetilde f=C\widetilde f\bmod p^4L$. Once established, these two facts imply $C^a\widetilde f=C\widetilde f\bmod p^4L$ for every $a\ge1$.

Here are finite rational operations that give the certificate. They also justify the precision of all computations at these small primes. Set $\Sigma_s=\sum_{i=1}^{p-1}i^{-s}$ and define $\Pi_s(y)$ by $\Pi_s(y)=\sum_{v=0}^{y-1}v^s$ on integers $y\ge0$. For $p=5,7$ the zero digit is
\[
 \Phi_0(x)\equiv1+
 \sum_{s=1}^{8}\frac{(-1)^{s-1}p^s\Sigma_s}{s}
 \big(\Pi_s(4x)-4\Pi_s(x)\big)\pmod{p^6 A}.
\]
Indeed the same series summed over all $s$ is $\log\Phi_0$, by grouping units in consecutive factorial blocks. The coefficients of $\Pi_s$ have valuation at least $-\lfloor\log_p(s+1)\rfloor$, by summing falling factorials. For $s\ge9$ the valuation of a summand is at least $s-(2s+1)/5>5$. In the range $1\le s\le8$ every summand belongs to $p^3A$: for $s=1,2$ use $v_p(\Sigma_1)\ge2$, $v_p(\Sigma_2)\ge1$, and for $s=3,\ldots,8$ use $s-v_p(s)-\lfloor\log_p(s+1)\rfloor\ge3$. Thus exponentiation modulo $p^6$ requires only the linear term in the logarithm.

For $r=0,\ldots,p-1$ compute $A_r$ as the product below truncated after degree five:
\[
 A_r=g_r\prod_{i=1}^{4r}(1+4px/i)
             \prod_{i=1}^r(1+px/i)^{-4}.
\]
Here $4p/i=4/(i/p)$ is taken exactly when $p\mid i$. Each coefficient of degree $j$ in this product is divisible by $p^j$: the number $t=\lfloor4r/p\rfloor$ of factors with unit linear term equals $v_p(g_r)$, so their product times $g_r$ pays for each of the at most $t$ degrees they contribute. Hence $\Phi_r\equiv\Phi_0 A_r\bmod p^6A$ and $\Phi_r\equiv g_r\bmod pA$.
Writing $\omega=w^{p^5}\bmod p^6$, evaluate
\[
 T_\omega h\equiv\sum_{r=0}^{p-1}\omega^r\Phi_0 A_r\,h(px+r)\pmod{p^6A}.
\]
One may discard degrees above five in $h(px+r)$ because each of its degree-$j$ coefficients is divisible by $p^j$. Thus all products here have degree at most $9+5+5=19$ modulo $p^6$. For any $h\in A$, $T_\omega h\bmod p$ is constant, since $h(px+r)\equiv h(r)\bmod p$. The calculation of $C1$ in the following table, in the stated lattice basis, shows that $C1\in L$. For $c\in\Z_p$ and $h\in A$, $C(c+ph)=cC1+T_\omega h\in L$ because the reduction of $T_\omega h$ is constant. This proves $CL\subset L$. Furthermore $\widetilde f\in L$ since $u\equiv1$ and $35\equiv0\pmod p$. Therefore applying $C$ to a lift of any computed row modulo $p^4L$ gives the next row independently of the lift.

For reproducibility the rows in the table are the respective lattice coordinates modulo $p^4$, starting at degree zero, with trailing zeroes suppressed. All entries in the two rows for $C\widetilde f$ also give $C^2\widetilde f$. To repeat the table one can compute $\Pi_s(y)=(\mathcal B_{s+1}(y)-\mathcal B_{s+1})/(s+1)$; here $\mathcal B_j(y)$ are defined by $te^{yt}/(e^t-1)=\sum \mathcal B_j(y)t^j/j!$. For $\lambda=\log u\bmod p^6$ use its first eight terms in $u-1$ and replace $u^x$ by $\sum_{j=0}^7\lambda^jx^j/j!$. For logarithmic indices $i\ge9$ the lower bound $i-v_p(i)\ge4i/5$ exceeds six. For exponential indices $j\ge8$ one has $j-v_p(j!)\ge3j/4\ge6$. In the transfer formula divide the constant coefficient by $p$ and each positive-degree coefficient by $p^2$ to obtain the coordinates of $Ch$. Thus modulus $p^6$ suffices throughout.
\[
\begin{array}{c|r|l}
p& u\bmod p^6&\text{lattice coordinates}\\\hline
5&13696&C1=(154,0,115,75,250,500)\\
 &&\widetilde f=(8,349,235,575,0,375)\\
 &&C\widetilde f=C^2\widetilde f=(383,99,110,75,500,375)\\[2pt]
7&43142&C1=(520,1711,1008,1519,1029)\\
 &&\widetilde f=(8,2115,210,2009,1372)\\
 &&C\widetilde f=C^2\widetilde f=(1723,1870,1582,1568)
\end{array}
\]
At $5$ the positive-degree coordinates give $5(99,110,75,500,375)\equiv(495,550,375,0,0)\pmod{625}$. At $7$ they give $7(1870,1582,1568)\equiv(1085,1470,1372)\pmod{2401}$. This proves the claims at every offset and height.
\end{proof}

\section{Primitive traces and exceptional Bernoulli coefficients}
\label{sec:exceptional-closures}
In base one the argument $64$ is singular modulo $3$ and $7$ and regular modulo $5$. In base $81$ the argument $256/81$ is singular modulo $5$ and $7$, and the weight is not a unit at $3$. At $2$ the digit bounds require a separate proof. The arguments below evaluate the base-$81$ obstruction at the exceptional primes through primitive traces, prove the integrality assertion of Theorem~\ref{th:intro81}(4), and determine the exact binary valuations.

\paragraph{A height estimate for the cubic at primes at least five.}
Let $p\ge5$ be a prime, $C_m=\binom{2m}{m}$ and
$W_c(m)=\sum_{0\leq k<m}(21k+8)C_k^3$. Then for every $r\ge0$,
\begin{equation}\label{eq:elementary-cubic-height}
             W_c(p^{r+1})-p W_c(p^r)\in p^{4r+4}\mathbb Z_p.
\end{equation}
This estimate includes $p=5$, which is outside the hypotheses of
\cite[Theorem~1]{ZZW}.
The Andersen identity \cite[Eq.~(2.44)]{ZZW} is
\begin{align*}
 W_c(n)&=4n C_n A(n),\qquad
 A(n)=\sum_{k=0}^{n-1}\binom{-n}{k}^{2},\\
 A(n)&=1+n^2\sum_{k=1}^{n-1}\frac{F_n(k)}{k^2},\qquad
 F_n(k)=\prod_{1\le i<k}(1+n/i)^2 .
\end{align*}
The last equality follows from
$\binom{n+k-1}{k}=(n/k)\binom{n+k-1}{k-1}$.

Put $n=p^r$ and $N=pn$. For $1\le j\le n$ put $s=v_p(j)$
and $M=pj$. The integers $1\le i<M$ prime to $p$ form
$M/p^{s+1}$ complete systems of units modulo $p^{s+1}$.
Because $\mathbb F_p^\times$ contains an element whose square is
different from $1$, multiplication by any integral lift of it gives
\[
 \sum_{\substack{i<M\\p\nmid i}}i^{-2}\equiv0\pmod{p^{s+1}}.
\]
Writing $I=\{i:1\le i<M,\ p\nmid i\}$ and using $M-I=I$ gives
\[
 2\sum_{i\in I}\frac1i=\sum_{i\in I}\left(\frac1i+\frac1{M-i}\right)
 =-M\sum_{i\in I}\frac{1}{i^2(1-M/i)}
 \equiv-M\sum_{i\in I}i^{-2}\equiv0\pmod{p^{2s+2}} .
\]
Here the first error contains $M^2$, and $2$ is a unit.
We obtain
\begin{equation}\label{eq:unit-factor}
 \prod_{\substack{1\le i<M\\p\nmid i}}(1+N/i)
                 \equiv1\pmod{p^{r+3+2s}} .
\end{equation}
Indeed the terms of degrees one and two in its logarithm have
valuations at least $r+1+2s+2$ and $2(r+1)+s+1$, respectively;
the latter is at least $r+3+2s$. For $d\ge3$ the lower bound
$d(r+1)-v_p(d)$ is at least $3(r+1)\ge r+3+2s$, since
$v_p(d)\le d-3$ for $d\ge3$, $p\ge5$. Exponentiation preserves
the stated ideal. Taking $j=n$ and separating the multiples of $p$
in $C_N=\prod_{1\le i\le N}(1+N/i)$ shows
$C_N/C_n\equiv1\bmod p^{3r+3}$.
For $j<n$ the ratio $F_N(pj)/F_n(j)$ is the square of the product
in \eqref{eq:unit-factor}. Every factor in $F_n(j)$ is a unit because
$i<n=p^r$; hence
\[
 \frac{n^2}{j^2}\big(F_N(pj)-F_n(j)\big)\equiv0\pmod{p^{3r+3}} .
\]
This deals with all terms at multiples of $p$ in $A(N)-A(n)$.

For the remaining terms we prove
$\sum_{1\le k<N,\,p\nmid k}k^{-2}F_N(k)\equiv0\bmod p^{r+1}$.
Write $F_N(k)=1+\sum_{i=1}^{k-1}(F_N(i+1)-F_N(i))$.
For the constant term use the complete unit sum with $M=N$.
Let $s=v_p(i)$ with $1\le i<N$. The jump at $i$ is
$F_N(i)(2N/i+(N/i)^2)$ and belongs to $p^{r+1-s}\mathbb Z_p$.
Its multiplying tail $\sum_{i<k<N,\,p\nmid k} k^{-2}$ belongs to
$p^s\mathbb Z_p$: if $s=0$ each summand is integral, and otherwise the
two endpoints are multiples of $p^s$, so complete unit blocks of
length $p^s$ give the same cancellation as before. The claim follows
by interchanging the two finite sums. Multiplication by $N^2$ proves
$A(N)-A(n)\in p^{3r+3}\mathbb Z_p$. Finally
\[
 W_c(N)-pW_c(n)=4N\{C_N(A(N)-A(n))+(C_N-C_n)A(n)\},
\]
which proves \eqref{eq:elementary-cubic-height}.

\subsection{The primitive trace at the two exceptional primes}
\label{sec:ramprimitive}
Fix $p\in\{5,7\}$. The subscript $d$ below denotes the signature. To distinguish it from
the branch index $\iota$ in Section~\ref{sec:base81exact}, use
\[
\begin{array}{c|cccc}
 d& \ell_{[d]}(x)& w_{[d]} & \mathsf N_d & g_{d,n} \\\hline
 2&21x+8&1&64&\binom{2n}{n}^3\\
 4&35x+8&1/81&256&(4n)!/(n!)^4
\end{array}
\]
and put $Z_d=\mathsf N_d w_{[d]}$, $W_{[d]}(n)=\sum_{m=0}^{n-1}g_{d,m}w_{[d]}^m\ell_{[d]}(m)$,
$\Phi_{r,d}(m)=g_{d,pm+r}/g_{d,m}$ for $m\ge0$ and $0\le r<p$, and
$\mathcal H_d(x)=(x+1/2)(x+1/d)(x+1-1/d)$.
We identify a polynomial of degree at most two with the row of its
three coefficients in increasing order. When $Z_d\equiv1\bmod p$ set $w_{*,d}=1/\mathsf N_d$.
In the remaining case $(d,p)=(2,5)$ set $w_{*,2}=w_{[2]}=1$.
In each signature let $K_*=K_{w_{*,d}}$ and, for a scalar $\gamma$, put
\[
 G_{d,\gamma}(x)=(w_{[d]}^p/w_{*,d})^x
       \sum_{r=0}^{p-1}w_{[d]}^r\Phi_{r,d}(x) \ell_{[d]}(px+r)
                -\gamma(w_{[d]}/w_{*,d})^x \ell_{[d]}(x).
\]
Both exponential bases are in $1+p\Z_p$. Write
$G_{d,\gamma}=K_*q_{d,\gamma}+R_{d,\gamma}$ by descending monomial
division. In the regular case the remainder has degree less than three
by Lemma~\ref{lem:rel-division}. In each singular case it has degree
less than two. Indeed the leading coefficient of $K_*x^j$ is
$-(2j+3)/2$ in degree $j+2$. The loss on a monomial of degree $m$
is at most $L_m=v_p((2m)!)-v_p(m!)$, the valuation of the product
of the odd numbers up to $2m-1$. As $L_m=m/(p-1)+O(\log(m+1))$,
the coefficient bound $m/2-O(1)$ of \cite[Lemmas~A.2 and~A.3]{SDT} and the
Taylor factors give convergence. The estimates and a finite calculation
independent of the next proposition are detailed in
Section~\ref{sec:exceptional-bernoulli-digits}.
\begin{proposition}\label{prop:small-primitive-zero}
With the notation above one has
\begin{equation}\label{eq:exceptional-zero}
        R_{d,p}=0,\qquad q_{2,p}(0)=q_{4,p}(0)=0 .
\end{equation}
The division concerns $G_{d,p}$ itself, before removing any factor $p^3$.
\end{proposition}
\begin{proof}
\emph{Step 1. The comparison away from the branch points.}
Use the three parameters, scales, matrices and columns of
Section~\ref{sec:base81exact}, indexed by $\iota=0,1,2$. Let
$\tau_*=(1+3\sqrt{-7})/2$, and let $\mathcal K=\Q_p(\sqrt{-7})$.
At five this is unramified quadratic, since $-7\equiv3\pmod5$ is a
nonsquare. Take $\sigma$ to be its arithmetic Frobenius. At seven
the quadratic is Eisenstein, the residue field is $\F_7$, and we
take $\sigma=1$. If $\pi$ is a uniformizer, put
$\delta=v_p(\pi)$, respectively $1$ and $1/2$. The two points
$\tau_*,\sigma\tau_*$ have the same three weights by
\eqref{eq:values-tau1}. In \eqref{eq:lift} choose the constant
\[
 c=\frac{\sigma\tau_*-16^{1-p}\tau_*^p}{\tau_*^{p+1}},
 \qquad \varphi(\tau)=\tau^p(16^{1-p}+c\tau).
\]
The norm of $\tau_*$ is $16$, so $\tau_*$ is a unit.
Reduction of the numerator gives $0$ modulo $\pi$, hence
$v_p(c)\ge\delta$ and $\varphi(\tau_*)=\sigma\tau_*$.

On the completion of $\mathcal O_{\mathcal K}[\tau,1/\mathsf h]$
at $\pi$, use substitution by $\varphi$ with coefficients fixed.
For the rational functions over $\Z_p$ of Section~\ref{sec:base81exact}
this is the $p$th power modulo $\pi$. In particular
$\varkappa_\iota-1\in\pi\mathcal O$ in this completed ring $\mathcal O$,
and $\varkappa_\iota(0)=1$. The valuation of the $x^j$ coefficient of
$\varkappa_\iota^x$ is at least $j(\delta-1/(p-1))$.
The digit coefficients have the lower bound $j/2$ in both signatures
by \cite[Lemmas~A.2 and~A.3]{SDT}. Thus the rows $\mathbb T_\iota x^i$,
$0\le i\le2$, have coefficient valuations at least $\lambda j-O(1)$
with $\lambda=\min(1/2,\delta-1/(p-1))>0$.
The proof of \ref{O:taylor} uses reduction modulo $\pi$ here, since
$\mathsf h(0)=-8$ is a unit. Consequently the derivation, cusp
calculation and uniqueness proof in Lemmas~\ref{lem:rank-four},
\ref{lem:cusp} and~\ref{lem:unique} give
\eqref{eq:ode-branches}, Lemma~\ref{lem:intertwine} and
\eqref{eq:primitive-sum} over $\mathcal O$. In the cusp calculation
the cubic coefficients remain $18\kappa_*$ and $60\kappa_*$,
from $3(2^3-2)$ and $4^3-4$, respectively.

We record why these identities hold on an outer annulus of the
residue disc $D=\{|\tau-\tau_*|_p<1\}$. Take a sufficiently small
positive rational $\varepsilon$ and consider
\[
 |\tau|_p\le1,\qquad |\mathsf h(\tau)|_p\ge p^{-\varepsilon}.
\]
Here $|\mathsf h(\varphi)|_p=|\mathsf h|_p^p$ if $p\varepsilon<\delta$,
by reduction of the polynomial difference modulo $\pi$.
Every denominator in the weights, gauges and inverses, including
$1-z_\iota^\varphi$ in the reduction, is a product of factors of
$\mathsf h$ or $\mathsf h(\varphi)$ up to units and cancellation,
by \eqref{eq:one-minus-z} and \eqref{eq:nus}. Each inverse factor
therefore costs at most $p^{p\varepsilon}$ in norm.
The extra factor $16^{1-p}+c\tau$ is a unit. Clearing these fixed
denominators shows that $|\varkappa_\iota-1|_p\le p^{-\delta+C\varepsilon}$
for a fixed $C$. Reduction of $x^j$ uses at most $j$ descending
steps, each involving one division by $1-z_\iota^\varphi$ and
multiplication by integral binomial coefficients and by at most one
power of $z_\iota^\varphi$. Thus the norm of each reduced coordinate
is at most $p^{C\varepsilon(j+1)}$ after increasing $C$.
Taking $2C\varepsilon<\lambda$ gives uniform convergence of the
reduced series. To pass the identities to the outer annulus we give a coefficient
argument. Enlarge the ground field to split $\mathsf h$ and put
$u=\tau-\tau_*$. All roots of $\mathsf h$ are integral since
its leading coefficient is a unit. For $|u|_p=r<1$ sufficiently
close to one, $|\mathsf h(\tau_*+u)|_p=r^l$, where $l$ is the
number of roots in $D$, counted with multiplicities: the distances
to those roots are $r$, and the other distances are one. Thus an
outer annulus lies in our domain even when several roots reduce to
the same point.

Every difference of the two sides in question is a limit of
$P_n(\tau)/\mathsf h(\tau)^{m_n}$, $P_n$ polynomials, both uniformly
on the displayed domain and in the completed ring. To see this,
truncate the convergent series and the monomial reductions, expand
$\mathsf h(\varphi)^{-1}$ as
\[
 \mathsf h^{-p}\sum_{j\ge0}
 \left(1-\frac{\mathsf h(\varphi)}{\mathsf h^p}\right)^j ,
\]
and expand $(16^{1-p}+c\tau)^{-1}$ at its unit constant term.
The ratios have norms at most $p^{-\delta+p\varepsilon}$ and
$p^{-\delta}$ respectively. The limit in the completed ring is zero.
Consequently the coefficient norm $\|P_n\|_1$ tends to zero:
localizing by $\mathsf h$ does not change the minimum coefficient
valuation of a polynomial, since its reduction after scaling and the
reduction of $\mathsf h$ are nonzero in a polynomial domain.
For any fixed integer $j$, the Laurent coefficient $a_{n,j}$ of the
approximant in $u$ satisfies
\[
 |a_{n,j}|_p r^j\le
 \|P_n(\tau_*+u)\|_r\,r^{-lm_n}
 \le\|P_n\|_1\,r^{-lm_n},
\]
by the Gauss norm on a circle of radius $r$ and the factorization
just given. Letting $r$ increase to one at fixed $n$ gives
$|a_{n,j}|_p\le\|P_n\|_1$. On each fixed circle uniform convergence
passes Laurent coefficients to the limit, so all coefficients of
the difference vanish there. This proves the required identities on
the outer annulus without any specialization of $1/\mathsf h$ at a
point where it is not integral.

\emph{Step 2. Continuation of the matrices of rank three.}
On $D$ and its target disc $\sigma D$ the factors $\tau,1-\tau,1+\tau,2-\tau$
are units, since their norms at the centre are $16,16,18,18$.
Write $t=1-2\tau$ for the cubic sheet. At five, $1-z_0$ is a unit
on $D$ and the cubic matrix is analytic there by direct division.
At seven, $|t|_7<1$ and $t_*=-3\sqrt{-7}\ne0$.
We use the comparison on the smooth sheet of
\cite[Section~8.4, paragraph on quadratic lifts in signatures two and four following Proposition~8.7]{SDT}.
Here are the details identifying the lift used in that comparison
with the one in Step~1. On a sufficiently thin outer annulus the
target above $(w^{(0)})^p$ has sheet coordinate $t^\sharp$ given by
\[
 t^\sharp=t^p(1+\Delta_t)^{1/2},\qquad
 \Delta_t=\frac{1-64^{1-p}(1-t^2)^p-t^{2p}}{t^{2p}} .
\]
The numerator is zero modulo $p$ by the binomial theorem. Choose
$|t|_p^{2p}>p^{-1}$ and $|t|_p^p>p^{-\delta}$. The binomial root
with constant one then gives $|t^\sharp/t^p-1|_p<1$.
For $t'=1-2\varphi(\tau)$ we have $|t'-t^p|_p\le p^{-\delta}$
since $\varphi\equiv\tau^p\bmod\pi$, so $|t'/t^p-1|_p<1$ too.
Thus $|t^\sharp-t'|_p<|t'|_p=|t|_p^p$, which places both targets
in the same open disc of radius $|t'|_p$ on the chosen sheet.
Taylor transport between their $z$-coordinates is
multiplication of a digit row by $\varkappa_0^x$.
Indeed on a horizontal solution $Y$ it evaluates the series
$\exp((\log\varkappa_0)\theta)Y$ at $z_0^\varphi$, with
$\theta=z\,\dd/\dd z$, giving $Y(\varkappa_0 z_0^\varphi)$.
For convergence, the inverse branch of $t^2=1-z$ is analytic on
$|z-z_0^\varphi|_p<|t'|_p^2$ by the binomial expansion.
On an outer annulus $|t'|_p^2=|t|_p^{2p}$ can be taken larger than
$p^{-(\delta-1/(p-1))}$. A closed radius $\rho$ strictly between
these bounds gives $\|\theta^jY\|_\rho\le\rho^{-j}\|Y\|_\rho$
and justifies the exponential term by term.
The same computation for the three independent solution columns
identifies the entire matrix, including the odd solution on this sheet.

To specify the direction of transport, write $\mathrm{PT}(b\to a)$
for parallel transport of classes from $b$ to $a$ on the smooth
sheet. Let $\mathcal F_{\rm nat}(t)$ be the geometric symmetric-square
map from the fibre at $t^p$ to that at $t$. The map from $t'$ to $t$
is
\[
 \mathcal F_{\rm nat}(t)\circ
 \mathrm{PT}(t^\sharp\to t^p)\circ\mathrm{PT}(t'\to t^\sharp)
 =\mathcal F_{\rm nat}(t)\circ\mathrm{PT}(t'\to t^p).
\]
The matrix on digit rows is the comparison constant times its
inverse. The right side exists throughout the smooth disc, since
$t'$ and $t^p$ take values there. In particular the construction
uses the lift $t\mapsto t^p$ of the crystal and ordinary parallel
transport. It requires only $c\in\pi\mathcal O_{\mathcal K}$, which
allows $v_7(c)=1/2$. In the cyclic frames this matrix is meromorphic:
the smooth frames and their transport are analytic, and the changes
to cyclic frames and their inverses are rational and invertible away
from $t=0$ and $t'=0$ here.
At $\tau_*$ the target of the digit map is $\sigma\tau_*$ in the $\tau$ coordinate. The cubic row $\ell_{[2]}$
spans the mixed line by \eqref{eq:data} and Lemma~\ref{lem:rows};
the two eigenvalues and the endomorphism are defined over $\mathcal K$.
The quadratic-lift comparison of \cite[Section~8.4]{SDT} at seven
therefore gives
\[
 \ell_{[2]}\Fr_0(\tau_*)=\gamma \ell_{[2]},\qquad \gamma^{12}=p^{12}.
\]
At five the same assertion follows from the regular mixed-line
comparison of \cite[Sections~7--8 and Lemma~A.3]{SDT}. Explicitly,
the two conjugate steps act on the mixed line with scalar
$\gamma^2=\mathsf c^2/(\pm p^2)$, since the product of the multipliers
on the two eigenlines is the determinant up to their permutation,
and the two-step determinant on first cohomology is $p^2$.
The two digit matrices at this regular weight are identical because
$w^{(0)}=1$ at both points. The comparison constant satisfies
$\mathsf c^6=p^{12}$, giving the asserted twelfth power.

For $\iota=1,2$ define the continuation of $\Fr_\iota$ on $D$ by
$\mathsf G_\iota\Fr_0(\mathsf G_\iota^\varphi)^{-1}$.
This agrees on the outer annulus by Lemma~\ref{lem:intertwine}.
At both end points all the gauge denominators and determinants are
nonzero in characteristic zero by \eqref{eq:one-minus-z} and
\eqref{eq:values-tau1}. By Lemma~\ref{lem:gauge}(3),
$\ell_{[4]}\mathsf G_\iota=-9\ell_{[2]}$ at both points, so
\[
 \ell_{[4]}\Fr_\iota(\tau_*)=-9\gamma \ell_{[2]}\mathsf G_\iota(\sigma\tau_*)^{-1}
 =\gamma \ell_{[4]} .
\]

\emph{Step 3. Continuation of the extension column.}
For each singular signature write $z=1-t^2$ in its own sheet variable.
For the quartics one may take $t=(y^2-6y+1)/(1+y)^2$,
$y=\tau,1-\tau$; for the cubic use $1-2\tau$. Thus $|z-1|_p<1$
on both residue discs. Put $\mathcal L_d=\theta^3-z\mathcal H_d(\theta)$.
The smooth-sheet argument of \cite[Section~8.4]{SDT} gives three
independent homogeneous solutions analytic on $|t|_p<1$, of orders
$0,1,2$. In both signatures the Gauss equation has an ordinary
point at the sheet centre and a basis of analytic solutions there by
smooth elliptic transport. Taking products of a solution of order
zero and one of order one gives the three stated orders. Reflection
$t\mapsto-t$ preserves the equation. Taking the even parts of the
solutions of orders zero and two and normalizing their first two
jets gives $Y_0,Y_1$ with
$(Y_i(1),\theta Y_i(1))=(1,0),(0,1)$, respectively, in $z$.

There is also an even solution $Y$ of $\mathcal L_dY=1$ analytic on
the same disc. The leading coefficient in $t$ is $-(1-t^2)^3/(8t)$,
whose reciprocal is analytic. The Wronskian in $t$ of the three
solutions is nonzero at zero by their orders, and at every other
point by uniqueness at ordinary points. If $\mathsf Y$ is the matrix with
their values and first two $t$-derivatives as columns, variation of
constants integrates $\mathsf Y^{-1}(0,0,-8t/(1-t^2)^3)^{\mathsf t}$.
These primitives converge on the open unit disc because
$|1/(j+1)|_p^{1/j}\to1$. Averaging the solution at $t$ and $-t$
gives $Y$. Each even solution is analytic in $z$ on $|z-1|_p<1$.

For $H=Y_0,Y_1,Y$ put $B_H(z;P)=P(\theta)H(z)$, treating the
coefficients of $P$ as scalars at the evaluation point, and write
$\mathbf u_H=(H,\theta H,\theta^2H)^{\mathsf t}$,
$\epsilon_H=\mathcal L_d H\in\{0,1\}$. Since
$\theta^j z=z(\theta+1)^j$ as operators,
\[
 B_H(z;K_{z/\mathsf N_d}x^j)=\theta^j\mathcal L_d H
 =\begin{cases}\epsilon_H&j=0,\\0&j>0.\end{cases}
\]
For a row $P$ of degree at most two, on the outer annulus this gives
\[
 B_H(z_\iota^\varphi;\mathbb T_\iota P)=
 P\Fr_\iota\mathbf u_H(z_\iota^\varphi)+\epsilon_H P\mathbf k_\iota .
\]
Indeed the equality holds for each reduced monomial and passes to
the sum by Step~1 and the bound
$\|\theta^jH\|_\rho\le\rho^{-j}\|H\|_\rho$ on $|z-1|_p\le\rho<1$.
On each closed subdisc of $D$ one can take $\rho$ arbitrarily close
to one, containing the target image and satisfying $\rho>p^{-\lambda}$.
The unreduced left side is analytic there by the digit bound and the
Taylor factor of Step~1, since the weights and their unit factors
have unit denominators everywhere on $D$.

With $H=Y$ and $P=1,x,x^2$, subtraction of the first term on the
right now gives a meromorphic continuation of all three entries of
$\mathbf k_\iota$, regular at $\tau_*$. The two homogeneous identities
extend as well, by equality on the annulus. In the regular cubic case
at five use direct division for the column. Thus
\eqref{eq:primitive-sum} holds at $\tau_*$: after clearing the
meromorphic denominators both sides are analytic on $D$ and equal on
its outer annulus.

\emph{Step 4. Evaluation, scalar and endpoints.}
At $\tau_*$ the singular expression $G_{d,\gamma}$ equals
$Z_d^x(\mathbb T_\iota \ell_{[d]}-\gamma \ell_{[d]})$, where $d=d_\iota$.
Taylor expansion at $1$ gives
$B_H(1;G_{d,\gamma})=B_H(Z_d;\mathbb T_\iota \ell_{[d]}-\gamma \ell_{[d]})$.
Here $v_p(Z_d-1)\ge1$, so the norm estimate in Step~3 justifies
this translation. Applying the same functionals at $1$ to the
descending division is valid by truncation: the bound on its tails
is $m/2-L_m-O(1)$, which grows linearly. For $H=Y_0,Y_1$ the two
values are the coefficients of $R_{d,\gamma}$ and vanish by Step~2.
For $H=Y$ the remaining value is $q_{d,\gamma}(0)$, so
\[
 R_{d,\gamma}=0,\qquad q_{d,\gamma}(0)=\ell_{[d]}\mathbf k_\iota(\tau_*).
\]
For the regular cubic at five these equalities follow directly from
the definition of the matrix and column. In particular the two
quartic values agree, being obtained by the same division.

The finite calculation of Section~\ref{sec:exceptional-bernoulli-digits}
gives $R_{4,p}\equiv0\pmod{p^2}$ without using the exact vanishing.
The remainder of $Z_4^x\ell_{[4]}$ is $(8,0)$ modulo $p$.
Indeed $v_p(35)\ge1$ and $v_p(Z_4-1)\ge1$, so degree $j\ge1$
has valuation at least $j-v_p(j!)$ before division and at least
$j-v_p((2j)!)\ge j(1-2/(p-1))>0$ afterwards.
As $G_{4,p}-G_{4,\gamma}=(\gamma-p)Z_4^x\ell_{[4]}$, the constant
coordinate gives $v_p(\gamma-p)\ge2$. Now $\gamma/p$ is a twelfth
root of unity congruent to $1$ modulo the maximal ideal. The factor
$1+\gamma/p+\cdots+(\gamma/p)^{11}$ reduces to $12$, a unit.
Thus $\gamma=p$. Put $q_d=q_{d,p}$. Multiplying
\eqref{eq:primitive-sum} by $\ell_{[2]}$ and using
$\ell_{[2]}\mathsf G_\iota^{-1}=-\ell_{[4]}/9$ gives $-2q_4(0)/9=5q_2(0)$.

Finally multiply $G_{d,p}(m)=K_*q_d(m)$ by $g_{d,m}w_{*,d}^m$.
The two terms of the left side become the digit block and
$-p g_{d,m}w_{[d]}^m\ell_{[d]}(m)$. The right side is the difference of
$m^3g_{d,m}w_{*,d}^m q_d(m)$ and the same expression at $m+1$,
since $\mathsf N_d\mathcal H_d(m)g_{d,m}=(m+1)^3g_{d,m+1}$.
Summing from $0$ to $n-1$ gives
\[
 W_{[d]}(pn)-pW_{[d]}(n)=-n^3g_{d,n}w_{*,d}^n q_d(n).
\]
At $n=p^r$ the coefficient $\binom{2p^r}{p^r}$ is $2$ modulo $p$,
by comparing the middle coefficients of $(1+X)^{2p^r}$ and
$(1+X^{p^r})^2$. Thus \eqref{eq:elementary-cubic-height} gives
$q_2(p^r)\in p^{r+4}\Z_p$. Continuity gives $q_2(0)=0$, and
the trace gives $q_4(0)=0$ in characteristic zero, also at five.
\end{proof}

\subsection{Three digits at the exceptional quartic parameters}
\label{sec:exceptional-bernoulli-digits}
In the quartic case let $p\in\{5,7\}$, $N=256$, $\beta=81$,
$w=1/\beta$, $g_n=(4n)!/(n!)^4$ and $f(x)=35x+8$.
We also use the cubic case $p=7$, $N=64$, $\beta=w=1$,
$g_n=\binom{2n}{n}^3$ and $f(x)=21x+8$. In either case
write $\mathcal H(x)=(x+1/2)(x+1/d)(x+1-1/d)$ with $d=4$ or $2$ respectively,
and write $W(n)=\sum_{k=0}^{n-1}g_kw^kf(k)$.
For $n\ge1$ set
\[
 \mathcal U_{\beta,p}(n)=\frac{W(pn)-pW(n)}{p^4n^4g_nw^n}.
\]
These quotients, including those with $p\mid ng_n$, are integral and satisfy
\[
\begin{array}{c|c|l}
 (p,\beta)&\text{modulus}&\mathcal U_{\beta,p}(n)\\\hline
 (5,81)&125&82+20n+100n^2\\
 (7,81)&343&149+294n\\
 (7,1)&343&230+294n^2
\end{array}
\]
In particular the two quartic rows prove the full-multiplier Bernoulli
formula of Sun's Conjecture~29(ii) at the two singular primes, because
$82\equiv52\mathcal B_2\bmod5$ and $149\equiv52\mathcal B_4\bmod7$.
The cubic row closes Conjecture~21(i) at $7$ even when $7\mid g_n$:
$230\equiv34\equiv-6H_6/49\bmod49$, since $H_6=49/20$.

\begin{proof}
Write $w_*=1/N$, $K_* q=x^3q(x)-\mathcal H(x)q(x+1)$ and
$\Phi_r=\Phi_{r,d}$. First perform the division
\begin{gather*}
 G(x)=(w^p/w_*)^x\sum_{r=0}^{p-1}w^r\Phi_r(x)f(px+r)
                 -p(w/w_*)^x f(x)= K_*q(x)+R(x),\qquad \deg R<2 .
\end{gather*}
The calculation through the quotient table uses only this definition.
In particular its remainder check is independent of
Proposition~\ref{prop:small-primitive-zero}.

For clarity, the coefficient of $x^m$ in $G$ has valuation at least $m/2$.
It suffices to check the digit bound at five, since the corresponding
argument at seven was given in Section~\ref{sec:euler-seven}. For the
zero-digit logarithm the summand of index $j$ has degree at most $j+1$
and coefficient valuations bounded below by
$j+v_5(\sum_{i=1}^4i^{-j})-v_5(j)-\lfloor\log_5(j+1)\rfloor$.
For $j=1,2$ this is at least $3$. For $j=3,4$ it is at least $4,3$;
for $j=5$ it is at least $4$. For $6\le j\le9$ even the lower bound
$j-v_5(j)-\lfloor\log_5(j+1)\rfloor$ suffices. Indeed the harmonic sums at $j=1,2$ are $25/12$ and $205/144$.
For $j=3,5$ the sum reduces to zero by multiplication of the summation
index by $2$ modulo five, since $2^j\ne1\bmod5$.
In each case the
valuation is at least $(j+1)/2+1/4$. For $j\ge10$ it is at least
$(3j-1)/5\ge(j+1)/2+1/4$: use
$\log_5(j)\le j/5$ and $\log_5(j+1)\le(j+1)/5$, valid at ten
and thereafter by differentiation. Thus every coefficient in degree $m>0$ of
the logarithm has valuation at least $m/2+1/4$. For the $i$th term
in its exponential the product contributes at least $m/2+i/4$ before
division by $i!$, with $v_5(i!)\le i/4$. This yields the $m/2$ bound
for $\Phi_0$. The finite factor $\Phi_r/\Phi_0$ satisfies the sharper
bound $m$ in degree $m$ by the digit product formula. The exponential
twists have base in $1+p\Z_p$, so their degree-$m$ coefficients have
valuation at least $m-v_p(m!)\ge m/2$. The linear coefficients of
$f(px+r)$ and $pf(x)$ are divisible by $p$; in the last case the
extra initial factor $p$ supplies the bound also after a shift of
degree by one. These estimates give the assertion for $G$.

Since the leading coefficient of $K_*x^j$ in degree $j+2$ is
$-(2j+3)/2$, elimination in descending degree on the monomial $x^m$
loses at most
\[
 L_m=v_p((2m)!)-v_p(m!)\le \frac{m}{p-1}+\log_p(2m) \qquad(m\ge1).
\]
Indeed the odd factors $1,3,\ldots,2m-1$ contain at most
$m/p^a+1$ multiples of $p^a$ for each $1\le a\le\log_p(2m)$.
In particular the quotient and the two remainder coordinates converge
for our infinite series. For $m\ge54$ the lower bound
$m/2-m/(p-1)-\log_p(2m)$ exceeds seven for both primes and is increasing.
Thus these terms affect neither quotient nor remainder modulo $p^7$.
For $m<54$ the loss is at most $L_{53}$.

Here are all operations needed to reproduce the short coefficient table.
Set $h=7+L_{53}$, $b=h+v_p(53!)$. At each $m=0,\ldots,53$ evaluate
$G(m)\bmod p^b$ by the displayed formula and
$\Phi_r(m)=g_{pm+r}/g_m$, removing the common power of $p$ before
inverting a factorial unit. Recover the polynomial modulo $p^h$ using
the Newton basis $x^{\underline j}$ and coefficients
$\Delta^j G(0)/j!$. This computes the remainder on division by the
monic node polynomial $\prod_{i=0}^{53}(x-i)$. Since $m/2\ge h$ for
$m\ge54$, discarded true coefficients are zero modulo $p^h$ before
the singular division. The extra $v_p(53!)$ input digits pay for all
interpolation divisions. Finally for $j=51,50,\ldots,0$, divide the
current coefficient of $x^{j+2}$ by $-(2j+3)/2$ and subtract this
multiple of $K_*x^j$. In each row the two remainders and the constant
term of $q$ are zero modulo $p^7$. The three quotient coefficients
listed are those of $q/p^4$ modulo $p^3$ in degrees $1,2,3$; every
coefficient of higher degree vanishes at this precision.
\[
\begin{array}{c|r|r|r|rrr}
(p,\beta)&L_{53}&h&b&[x]&[x^2]&[x^3]\\\hline
(5,81)&13&20&32&43&5&25\\
(7,81)&9&16&24&194&280&294\\
(7,1)&9&16&24&113&161&147
\end{array}
\]
We now use Proposition~\ref{prop:small-primitive-zero} to replace the
two finite congruences by $R=0$ and $q(0)=0$ exactly.
Multiply $G(m)=K_*q(m)$ by $g_mw_*^m$ and sum for $0\le m<n$.
Since $N \mathcal H(m)g_m=(m+1)^3g_{m+1}$, the difference telescopes to
$W(pn)-pW(n)=-n^3g_nw_*^n q(n)$. From the exact $q(0)=0$ and the
coefficient table we have $q(x)\in p^4x\Z_p\langle x\rangle$ and hence
\[
 \mathcal U_{\beta,p}(n)=- (w_*/w)^n\frac{q(n)}{p^4 n}.
\]
For $r=w_*/w\in1+p\Z_p$ substitute
$r^n\equiv1+n(r-1)+n(n-1)(r-1)^2/2\bmod p^3$ for integers $n\ge1$.
For example, putting $a_j=[x^j](q/p^4)$ and $b=r-1$, the product is
\[
 -a_1-\big(a_2+(b-b^2/2)a_1\big)n
 -\big(a_3+ba_2+b^2a_1/2\big)n^2\pmod{p^3},
\]
since $p\mid a_2$, $p^2\mid a_3$ in each row. The residues of $b$
are $-175/256$ for the first two rows and $-63/64$ for the third.
Substitution gives the three polynomials in the statement.
\end{proof}

There is a corresponding three-digit formula at every height and
offset. Let $U(x)$ be the polynomial in the applicable row of the
first table. With $\omega$ the Teichm\"uller representative of $w$ and
$u=w/\omega$, write
$B_a(m)=\sum_{mp^a\le k<(m+1)p^a}g_kw^kf(k)/(p^ag_m\omega^m)$.
For every $a,m\ge0$ one has
\begin{align*}
 \frac{B_{a+1}(m)-B_a(m)}{p^{3a+3}}\equiv{}&
 N\omega (m+1)\mathcal H(m)\,u^{p^a(m+1)}U(p^a(m+1))\\
 &{}-m^4 u^{p^a m} U(p^a m)\pmod{p^3}.
\end{align*}
In fact, subtract the two prefix identities for endpoints
$n=p^a(m+1)$ and $p^am$; the zero endpoint contributes zero.
The factor $g_{p^a j}/g_j=\prod_{i=0}^{a-1}\Phi_0(p^i j)$ is $1$
modulo $p^3$ for every $j\ge0$, by the zero-digit logarithm estimate.
In the upper term eliminate $(m+1)^3g_{m+1}/g_m=N\mathcal H(m)$ before
reducing; hence no restriction on the carries in $g_m$ is needed.
This gives the displayed congruence and in particular the exponent
$3a+3$ at every exceptional quartic height and offset.

\paragraph{The regular cubic at five.}
For $p=5$ and $\beta=1$, Proposition~\ref{prop:small-primitive-zero} gives $R=0$ and $q(0)=0$ with $w=w_*=1$. Here
$G(x)=\sum_{r=0}^4\Phi_r(x)f(5x+r)-5f(x)$ and
$K_1P=x^3P-(8+48x+96x^2+64x^3)P(x+1)$.
The same $m/2$ coefficient bound applies. For output modulo $5^7$, use $16$ nodes $m=0,\ldots,15$ with input modulo $5^{7+v_5(15!)}=5^{10}$. The monic degree reduction has leading divisor $1-64=-63$, a unit, so no precision is lost after interpolation. Elimination gives
\[
 q(x)/5^4\equiv93x+105x^3\pmod{125}.
\]
The endpoint formula therefore gives $\mathcal U_{1,5}(n)\equiv32+20n^2\bmod125$ for every $n\ge1$. For example its residue at $n=1$ is $2\bmod25$, whereas $-6H_4/25\equiv12\bmod25$. This is the prime omitted in Sun's Conjecture~21(i). In particular $W(5n)-5W(n)\in5^4n^4g_n\mathbb Z_5$ for all positive $n$, as used in the proof of Theorem~\ref{th:odd-half}.

\emph{A finite comparison of the two slopes.}
This tests the factor $26$ at the exceptional primes to higher
precision than the three-digit formulas. It does not assert equality
of the two $p$-adic numbers. If $q_4$ denotes the unscaled quartic quotient and $q_2$
its cubic counterpart, then
\[
 q_4'(0)/p^4\equiv26q_2'(0)/p^4\pmod{p^{40}}
 \qquad(p=5,7).
\]
In the cubic calculation at five, $w=1$ is regular and the leading
divisor in the degree-three reduction is $1-64=-63$, a unit. Thus
$2h+2$ nodes suffice for the cubic coefficient modulo $5^h$; the same
Newton interpolation gives the ordinary quotient. For each singular
argument use the loss bound above with $6h+24$ nodes and $h=44$
before removing $p^4$. In detail, $288$ nodes give degree loss
$L_{287}$ and require inputs modulo $p^{44+L_{287}+v_p(287!)}$.
Here $144\ge44+L_{287}$ for both primes, and the degree-$m$ tail
bound $m/2-m/(p-1)-\log_p(2m)$ is greater than $44$ for $m\ge288$.
Check~23 in the archive~\cite{Certificates} gives the following
least nonnegative residues of $q_2'(0)/p^4$ and $q_4'(0)/p^4$
modulo $p^{40}$:
\[
\begin{array}{c|r|r}
p & q_2'(0)/p^4 & q_4'(0)/p^4\\\hline
5&5715430377243950518285765093&3082037524674195409023642418\\
7&4711047526653084372860561060107540&1517926235708661965287319917540021
\end{array}
\]

\subsection{The last cubic singular prime}
\label{sec:cubic-three}
Let $p=3$, $C_n=\binom{2n}{n}$, $g_n=C_n^3$,
$f(x)=21x+8$, $W_c(n)=\sum_{0\le k<n}g_kf(k)$ and
$\Delta(n)=W_c(3n)-3W_c(n)$, with $W_c(0)=\Delta(0)=0$. All valuations in this subsection are
normalized by $v(3)=1$.
\begin{theorem}\label{th:cubic-three}
For every positive integer $n$,
\[
 \frac{\Delta(n)}{(3n)^4C_n^3}\equiv-10\pmod {27}.
\]
In particular its reduction modulo $9$ is $-1=-6H_2/9$, where $H_2=1+1/2$,
as predicted by Sun's Conjecture~21(i).
\end{theorem}
\begin{proof}
\emph{An estimate at multiples of high powers of three.}
The finite identity of Andersen, recorded in \cite[Eq.~(2.44)]{ZZW},
is $W_c(n)=4nC_n A_n$ with
$A_n=\sum_{0\le j<n}\binom{n+j-1}{j}^2$.
We claim that for $a=v(n)$,
\begin{equation}\label{eq:three-andersen}
 A_{3n}-A_n\in 3^{3a+2}\mathbb Z_3,\qquad
 \Delta(n)\in 3^{4a+3}C_n\mathbb Z_3.
\end{equation}
For positive $b,c$ use the binomial congruence
\begin{equation}\label{eq:three-jacob}
 \binom{3(b+c)}{3b}\big/\binom{b+c}{b}\in1+9bc(b+c)\mathbb Z_3 .
\end{equation}
For completeness set
$P(k)=(1+3k)(1+3k/2)=1+(9/2)k(k+1)$ and let
$U(x)$ interpolate $\sum_{k=0}^{x-1}\log P(k)$.
In its logarithmic series the term of index $h$ has degree at most
$2h+1$ and all its coefficients have valuation at least
$2h-v(h)-\lfloor\log_3(2h+1)\rfloor$. Indeed the sum of the
falling factorial $k(k-1)\cdots(k-d+1)$ is
$x(x-1)\cdots(x-d)/(d+1)$, and these monic falling factorials
form an integral polynomial basis. This bound tends to infinity.
Every term is odd in $x$. If $V_h(0)=0$ and
$V_h(x+1)-V_h(x)=(x(x+1))^h$, then $-V_h(-x)$ satisfies the
same difference equation and initial condition, since
$(-x-1)(-x)=x(x+1)$. The difference is a periodic polynomial with
zero constant term, hence zero. The first term is $(3/2)(x^3-x)$, and all the
others belong to $9\mathbb Z_3[x]$. For any odd $d\ge3$ the
integer polynomial $(b+c)^d-b^d-c^d$ is divisible by $bc(b+c)$,
and for $d=3$ its quotient is $3$. Hence
$U(b+c)-U(b)-U(c)\in9bc(b+c)\mathbb Z_3$.
Exponentiation gives \eqref{eq:three-jacob} by the product of the
$3$-free factorial blocks.

In $A_{3n}$ first take the terms of index $3j$. At $j=0$ the term is
unchanged. For $0<j<n$ its unsquared quotient over the corresponding
term of $A_n$ is precisely the ratio in \eqref{eq:three-jacob}
with $(b,c)=(n,j)$, because the common factor $n/(n+j)$ cancels.
Since $\binom{n+j-1}{j}=(n/j)\binom{n+j-1}{j-1}$, the difference
of the squared terms has valuation at least
\[
 2+a+v(j)+\min(a,v(j))+2\max(0,a-v(j))\ge3a+2.
\]
For the other indices $1\le k<3n$ sum
$(3n)^2k^{-2}D(k)^2$ over $3\nmid k$, where
$D(k)=\binom{3n+k-1}{k-1}$.
Writing $J(k)=\sum_{1\le l\le k,\,3\nmid l}l^{-2}$, we have
$v(J(k))\ge v(k)-1$ for $3\mid k$. In fact, on each full
block of length $3^u$, inversion permutes the unit residues, whose
squares have sum divisible by $3^{u-1}$. The latter follows by
induction on $u$, lifting each unit $b$ to
$b,b+3^{u-1},b+2\cdot3^{u-1}$.
Further, $D(k+1)=(1+3n/k)D(k)$ implies
$v(D(k+1)^2-D(k)^2)\ge a+1-v(k)$ when $v(k)\le a+1$.
For larger $v(k)$ integrality already implies this inequality.
With $M=3n-1$, the exact summation formula is
\[
 \sum_{\substack{1\le k\le M\\3\nmid k}}k^{-2}D(k)^2
 =J(M)D(M)^2-\sum_{k=1}^{M-1}J(k)\big(D(k+1)^2-D(k)^2\big).
\]
When $3\nmid k$ the two factors of the summand have valuations at
least $0$ and $a+1$; otherwise their bounds sum to
$(v(k)-1)+(a+1-v(k))=a$.
The end term in summation by parts does also, because
$J(3n-1)=J(3n)$ has valuation at least $a$.
Multiplication by $(3n)^2$ gives the first part of
\eqref{eq:three-andersen}. The second follows from
\eqref{eq:three-jacob} with $b=c=n$, since
$\Delta(n)=12n(C_{3n}A_{3n}-C_n A_n)$.

\emph{Division and the stationary transfer at the singular argument.}
Put $w_*=1/64$, $\mathcal H(x)=(x+1/2)^3$ and
$Kq=x^3q(x)-\mathcal H(x)q(x+1)$.
The zero digit $\Phi_0(x)$ interpolating $g_{3m}/g_m$ satisfies
$\log\Phi_0(x)=3(U(2x)-2U(x))$.
Its $h=1$ summand is exactly $27x^3$.
For $h\ge2$ the coefficient bound for the logarithmic summand is
\[
 2h+1-v(h)-\lfloor\log_3(2h+1)\rfloor
 \ \ge\ \tfrac12+\tfrac35(2h+1).
\]
For $2\le h\le8$ the left sides are $4,5,7,9,10,13,15$,
respectively. For $h\ge9$ use
$\log_3(2h+1)\le(2h+1)/5$ and
$\log_3 h\le(2h+1)/5-1/2$, first checked at $9$ and
then by differentiation. As $v(l!)\le l/2$, exponentiation gives
$v([x^i]\Phi_0)\ge3i/5$. For $r=1,2$ the other digits, interpolating
$g_{3m+r}/g_m$, are
\[
 \Phi_r=\Phi_0\prod_{b=1}^r
       \left(\frac{2(6x+2b-1)}{3x+b}\right)^3 .
\]
The factors multiplied onto $\Phi_0$ have degree-$i$ coefficients
in $3^i\mathbb Z_3$. All the digits therefore satisfy the same
$3i/5$ bound.

Use the stationary transfer
\[
 (Th)(x)=64^{-2x}\sum_{r=0}^2 w_*^r\Phi_r(x)h(3x+r),\qquad
 G(x)=64^x\left(\sum_{r=0}^2\Phi_r(x)f(3x+r)-3f(x)\right).
\]
Here $v(\log64)=2$, so that the coefficients of the exponentials have
valuation at least $3i/2$. In particular $G$, $T1$ and $Tx$ have
degree-$i$ coefficients of valuation at least $3i/5$:
the coefficient $3$ of $x$ in $3x+r$ and the slope $21$ of $f$
each pay for their linear degree.
For any such series $h$, and also with any fixed constant subtracted
from the coefficient bounds, write $h=Kq+R$ by descending division,
where $R$ has degree at most one. Write $\Pi h=R$ for this specified
division. The leading coefficient of $Kx^j$ is $-(j+3/2)$ in degree
$j+2$. Dividing a monomial of degree $i$ loses at most
\[
 L_i=v((2i)!)-v(i!)\le i/2+\log_3(2i)\qquad(i\ge1)
\]
by subtracting the two Legendre floor sums termwise. A monomial of
degree $i$ thus contributes coefficients of valuation at least
$i/10-\log_3(2i)-O(1)$ to the quotient and remainder. Both
converge, and the resulting $q$ is a restricted series. If $b$ itself
has coefficient bounds $3i/5-O(1)$, then $\Pi Kb=0$ by applying
polynomial division to its truncations; the same tail estimate applies
to $Kx^j$, whose degree is at most $j+2$.

\emph{A finite matrix and an exact vanishing.}
Let $E$ be the two-dimensional space of affine polynomials, and
$L=\Pi T|_E$, acting on coefficient columns. Define $B:E\to
\mathbb Q_3\langle x\rangle$ by $Tv=Lv+KBv$.
The finite computation below gives
\[
 L\equiv\begin{pmatrix}1233&2159\\558&954\end{pmatrix}\pmod{3^7},
 \qquad
 \Pi G\equiv(0,0),\qquad q_G\equiv810x+729x^2\pmod{3^7}.
 \tag{*}
\]
In particular $v(\det L)=2$ and $v(\operatorname{tr}L)\ge1$.
Indeed $1233+954=2187$ and $1233\cdot954-2159\cdot558\equiv18\pmod{27}$.
For $M=L/3$ put $t=\operatorname{tr}M\in\Z_3$ and
$u=\det M\in\Z_3^\times$. Cayley--Hamilton gives
$M^2=tM-uI$ and $M^{-1}=u^{-1}(tI-M)$. Thus all positive and negative
powers belong to $\Z_3 I+\Z_3 M$, a bounded set in the fixed basis. Thus
$\|L^{-a}\|=O(3^a)$, with $|3|_3=1/3$.

Here are precise guards for the small computation (*). Interpolate each
of $G,T1,Tx$ at $0,\ldots,149$ using 154 base-three digits.
At these nodes use integer binomial coefficients, cancel the common
power of $3$ in $g_{3m+r}/g_m$ before inversion, and evaluate the
displayed finite transfer. Newton interpolation divides its $j$th
forward difference by $j!$, so loses at most $v(149!)=71$ digits,
leaving $83$. The monic node polynomial has integral coefficients;
the interpolation of every monomial, as its remainder by this
polynomial, therefore has integral coefficients even in degrees
at least $150$. Those input terms have valuation at least $90$,
so do not change the recovered $83$ digits of the lower coefficients.
In singular division the additional loss is at most $L_{149}=76$,
leaving seven digits. The omitted terms of degree $i\ge150$ have
$i/10-\log_3(2i)>7$, first at $150$ and increasing thereafter.
Check~24 in the archive~\cite{Certificates} implements this interpolation and
descending division, including all coefficients of $q_G$ in (*).

For any restricted $b$, direct telescoping of the three digits gives
\[
 T(Kb)=27K\bigl[D(x)b(3x)\bigr],\qquad D(x)=64^{-2x}\Phi_0(x).
\]
Indeed at integer $m$ multiply by $g_mw_*^m$ and use
$g_kw_*^kKb(k)=k^3g_kw_*^kb(k)-(k+1)^3g_{k+1}w_*^{k+1}b(k+1)$.
As the integers are dense the identity holds in the algebra.
Put $\mathcal D^*_a(x)=\prod_{i=0}^{a-1}D(3^ix)$ and $\mathcal D^*_0=1$ in the following
calculation. These products have valuation at least $3j/5$ in degree
$j$, uniformly in $a$. Define
\[
 S(v)=\lim_{a\to\infty}T^a L^{-a}v
     = v+ K\sum_{a\ge0}27^a\mathcal D^*_a(x)\bigl(BL^{-a-1}v\bigr)(3^a x).
\]
Subtracting successive terms of the limit gives the series on the
right. It converges in the restricted-series norm since $B$ is a
bounded linear map on the finite-dimensional space $E$,
$\|\mathcal D^*_a\|\le1$, and $|27^a|_3\|L^{-a-1}\|=O(3^{-2a})$.
Passing the continuous operator $T$ through the limit gives
$TS(v)=\lim_{a}T^{a+1}L^{-(a+1)}Lv=S(Lv)$.
Moreover $\Pi S(v)=v$. For the $a=0$ term this is the defining
division identity $KB(L^{-1}v)=TL^{-1}v-v$. For $a\ge1$,
substitution $x\mapsto3^a x$ gives the unscaled restricted quotient
at least $aj$ extra digits in degree $j$. With the prefactor $27^a$
and $\mathcal D^*_a$, the term inside $K$ has degree-$j$ valuation at least
$2a+3j/5-O_v(1)$. The sum for $a\ge1$ consequently has the
$3j/5-O_v(1)$ bound and is killed by $\Pi K$.
This proves injectivity of $S$. Its two images of the basis vectors
are independent analytic functions, so evaluation at two fixed
nonnegative integers gives an invertible two-by-two matrix.
Indeed if every pair of evaluation columns were dependent, density of
the nonnegative integers would give a linear dependence of the functions.

For any restricted $h$ the definition of $T$ gives
\[
 g_m w_*^m(Th)(m)=\sum_{r=0}^2g_{3m+r}w_*^{3m+r}h(3m+r).
\]
The identity follows by cancelling $g_m$ and using
$w_*^m64^{-2m}=w_*^{3m}$. Iterating partitions the interval
$[3^am,3^a(m+1))$ into consecutive triples.
Since $g_j w_*^jG(j)=\Delta(j+1)-\Delta(j)$, for fixed $m\ge0$ this gives
\[
 g_m w_*^m(T^aG)(m)=\Delta(3^a(m+1))-\Delta(3^a m).
\]
It follows from \eqref{eq:three-andersen} that
$|(T^aG)(m)|_3=O_m(3^{-4a})$.
Write $G=Kq_G+R$. Since $S(R)-R$ is $K$ of a restricted series,
the telescoping identity for $T^aK$ shows
$|(T^aG)(m)-S(L^aR)(m)|_3=O_m(3^{-3a})$.
Evaluate at the two fixed integers and invert the evaluation matrix
to obtain $\|L^aR\|=O(3^{-3a})$. After multiplying by $L^{-a}$
this gives $\|R\|=O(3^{-2a})$, hence $R=0$ exactly.

\emph{The constant term and all multipliers.}
Summing $G=Kq_G$ over the offsets yields $\Delta(n)=-n^3g_n64^{-n}q_G(n)$. For $n=3^a$ the central binomial coefficient $C_n$ is a $3$-adic unit by Lucas' theorem. Equation \eqref{eq:three-andersen} implies $v(q_G(3^a))\ge a+3$, and continuity then gives $q_G(0)=0$ exactly. We may now divide
$q_G(x)$ by $x$ in the restricted series algebra without losing any
digits in (*), even when $3\mid n$. Consequently
\[
 \frac{\Delta(n)}{(3n)^4 C_n^3}\equiv-64^{-n}(10+9n)
 \equiv-(1-9n)(10+9n)\equiv-10\pmod {27}.
\]
Here $64\equiv1+9\bmod27$. This proves the theorem.
\end{proof}

\subsection{The odd part of the integer prediction}
\label{sec:odd-integrality}
Write $g_k=(4k)!/(k!)^4$, $C_n=\binom{2n}{n}$ and
\[
 \mathsf T_n=\frac{\sum_{k=0}^{n-1}(35k+8)g_k81^{n-1-k}}
              {4n(2n+1)C_n}\qquad(n\ge1).
\]
Let $\delta(m)=1$ when $m$ is a power of $3$ and $\delta(m)=0$
otherwise. The last assertion of \cite[Conjecture~5.3]{ZWSun}
predicts $3^{\delta(2n+1)}\mathsf T_n\in\mathbb Z$.
We prove its full odd part,
\begin{equation}\label{eq:odd-part-integrality}
                  3^{\delta(2n+1)}\mathsf T_n\in\mathbb Z[1/2]
                     \qquad(n\ge1).
\end{equation}
The $3$-adic valuation is exactly $-1$ whenever $2n+1$ is a power of $3$.

\emph{Primes $p\ge5$.} Let $c(n)=v_p(C_n)$,
$w=1/81$ and $S(n)=\sum_{k<n}(35k+8)g_kw^k$, starting at $k=0$.
We show by strong induction
\[
             v_p(S(n))\ge v_p(n)+v_p(2n+1)+c(n).
\]
Our exact endpoint at $5,7$ and at all regular primes implies
$S(pN)-pS(N)\in p^4N^4g_N\mathbb Z_p$ for $N\ge1$.
One has $g_N=C_N^2C_{2N}$ and $v_p(C_{2N})\ge v_p(2N+1)$:
if $2N$ has $b$ terminal digits $p-1$, its doubling creates at
least $b$ carries. Thus if the asserted inequality holds at $N$,
the full prefix $S(pN)$ has valuation at least $1+v_p(N)+c(N)$.
This proves the induction step at multiples of $p$, since
$c(pN)=c(N)$ and $2pN+1$ is a unit. Use $S(0)=0$ for empty prefixes.

For $n=pN+r$ with $0<r<t=(p-1)/2$, the target valuation is $c(N)$.
Separate the prefix $S(pN)$ from the remaining terms. All the digit
quotients $g_{pN+j}/g_N$ are integral, as follows by factoring
off $g_r$ and the linear carry factors in the digit product.
Hence all those terms are divisible by $p^{c(N)}$.
For $t\le r<p$ the target is $1+c(N)+v_p(2N+1)$. For $r=t$
this follows from $2n+1=p(2N+1)$ and $c(n)=c(N)$. For $r>t$
the extra digit produces the multiplier $p(2N+1)$ in $C_n/C_N$
up to a $p$-adic unit, and $2n+1$ is a unit. This follows by
separating the multiples of $p$ in the factorials, with the two
central-binomial denominator factorials ending at $N$.
Now subtract the digits $r,\ldots,p-1$ from $S(p(N+1))$.
The full prefix has valuation at least $1+v_p(N+1)+c(N+1)$
by applying the multiple-of-$p$ estimate already derived from the
induction hypothesis at $N+1$. That hypothesis is available because
$n-(N+1)=(p-1)N+r-1\ge1$ here. No hypothesis at $p(N+1)$ is needed. This is the claimed bound since
$C_{N+1}/C_N=2(2N+1)/(N+1)$.
For every removed $j\ge t$ the digit product has
$v_p(g_{pN+j}/g_N)\ge1$: $4j\ge2p-2\ge p$ and the
corresponding integral carry factors introduce no denominators.
Since $v_p(g_N)\ge c(N)+v_p(2N+1)$, each such term satisfies
the required valuation. The initial case $n=1$ follows from $S(1)=8$.

\emph{The prime $3$.} We work directly on each term in the integer
numerator of $\mathsf T_n$. Put $j=n-1-k$. For each $q=3^i$ with $i\ge1$
write $s\in[0,q-1]$ for $n\bmod q$ and $t\in[0,q-1]$ for $k\bmod q$.
The contribution of this $q$ to $v_3(n(2n+1)C_n)$ is
\[
 I_q=\boldsymbol1_{\{s=0\ \text{or}\ s\ge(q-1)/2\}},
\]
by the factorial formula for $C_n$, because $q\mid 2n+1$ exactly
when $s=(q-1)/2$. Its contribution to $v_3(g_k)$ is
$\lfloor 4t/q\rfloor$. If $q\ge4j+6$ and $I_q=1$, then
$t\ge q/4$. Indeed for $s=0$ we have $t=q-j-1$; otherwise
$t=s-j-1\ge(q-1)/2-j-1\ge q/4$. For $j\ge1$ the number of
powers $3^i<4j+6$ with $i\ge1$ is at most $4j$: the inequality
$3^{4j+1}\ge4j+6$ holds at $j=1$ and then by induction.
Each possible deficit is at most one. The $4j$ factors of $3$ in
$81^j$ therefore cover all deficits for $j\ge1$.

When $j=0$ the only possible deficit occurs at $q=3$, and occurs
precisely when $n\equiv1\bmod3$. In that case let $e=v_3(2n+1)$.
The lowest $e$ ternary digits of $n$ are all $1$.
If $n=(3^e-1)/2$, the single exceptional factor allowed in
\eqref{eq:odd-part-integrality} suffices. Otherwise the digit at
position $e$ is $2$ or $0$, since $e$ is maximal. In the first
case put $q=3^{e+1}$. The residue of $n-1$ modulo $q$ is
$2\cdot3^e+(3^e-3)/2\ge2\cdot3^e$, whence
$\lfloor4t/q\rfloor\ge2>I_q$.
In the second case let $b>e$ be the first subsequent position
with nonzero digit $c=1$ or $2$, and put $q=3^{b+1}$. Then
$s=c3^b+(3^e-1)/2$ and $t=s-1\ge c3^b$.
If $c=1$ we have $s<(q-1)/2$, so $I_q=0$ and
$\lfloor4t/q\rfloor\ge1$. If $c=2$, then
$\lfloor4t/q\rfloor\ge2>I_q$. Either surplus pays the possible
deficit at $q=3$, proving \eqref{eq:odd-part-integrality}.
Finally suppose $n=(3^e-1)/2$. Then $v_3(n)=v_3(C_n)=0$. In the
last term $k=n-1$ the contribution from $q=3$ is zero; for
$2\le i\le e$, its residue is $t=(3^i-3)/2$ and
$\lfloor4t/3^i\rfloor=1$. Higher powers contribute zero.
As $35(n-1)+8\equiv2n\not\equiv0\bmod3$, this term has valuation
exactly $e-1$, and the terms $j\ge1$ each have valuation at least $e$.
Their sum retains valuation $e-1$, giving $v_3(\mathsf T_n)=-1$.
\subsection{The binary prime and the full integer prediction}
\label{sec:binary-integrality}
Write $s_2(n)$ for the sum of the binary digits of $n$ and put
\[
 S(n)=\sum_{k=0}^{n-1}(35k+8)g_k81^{-k},\qquad g_k=(4k)!/(k!)^4.
\]
Use $\mathsf T_n$ and the indicator $\delta$ defined in Section~\ref{sec:odd-integrality}.
\begin{theorem}[Sun's integer prediction]\label{th:integer-all}
For every $n\ge1$,
\[
 3^{\delta(2n+1)}\mathsf T_n\in\mathbb Z.
\]
In lowest terms the denominator of $\mathsf T_n$ is $3$ if $2n+1$ is a power of $3$ and $1$ otherwise. The binary estimate
$v_2(S(n))\ge2+v_2(n)+s_2(n)$ is exact at every $n=2^r$, $r\ge0$.
\end{theorem}
\begin{proof}
Section~\ref{sec:odd-integrality} proves the odd-prime claims. Since $2n+1$ and $81$ are odd and $v_2(\binom{2n}{n})=s_2(n)$, the binary estimate completes the integer assertion.

\emph{The binary digits.} In this subsection coefficients are
$2$-adic. The analytic functions
$\Phi_j(m)=g_{2m+j}/g_m$ for $j=0,1$ may be constructed directly.
Write $\Pi_h(y)=\sum_{i=0}^{y-1}i^h$ for its polynomial extension and put
\[
 L(x)=\sum_{h\ge1}\frac{(-1)^{h-1}2^h}{h}\Pi_h(x),\qquad
 A(x)=L(4x)-4L(x).
\]
The denominator bound $v_2([x^i]\Pi_h)\ge-\lfloor\log_2(h+1)\rfloor$
follows by summing falling factorials. The degree is at most $h+1$,
so $L$ converges on a disc of radius greater than one. It satisfies
$L(0)=0$ and $L(x+1)-L(x)=\log(1+2x)$. At integers the $2$-adic
logarithm of $-1$ is zero. Thus
$\log(1+2(-1-x))=\log(1+2x)$ on the integers, and summing these
equalities gives $L(-x)=-L(x)$ first at integers and then as power
series. In $A$ all linear terms cancel. In degree $i\ge2$ the factor
$4^i-4$ has valuation two, giving for the summand of index $h$ a lower
bound $h+2-v_2(h)-\lfloor\log_2(h+1)\rfloor$.
At $h=1,2,3,4,5$ this bound is $2,2,3,2,5$, respectively.
For $h\ge6$ it is at least $h+2-2\log_2(h+1)\ge2$.
Indeed $7^2<2^6$, and $(h+2)^2/(h+1)^2\le64/49<2$
propagates $(h+1)^2\le2^h$ by induction.
The bounds also grow linearly with the degree. Thus $A\in4\mathbb
Z_2\langle x\rangle$; after slightly enlarging the disc its norm stays
strictly below $1/2$. Define $\Phi_0=\exp A$. It is overconvergent
and $\Phi_0=1+O(x^3)$ since $A$ is odd with zero linear term.
On integer $m$ the log of the ratio
$(8m-1)!!/((2m-1)!!)^4$ is $A(m)$. That ratio belongs to
$1+4\mathbb Z_2$, since among the first $4m$ positive odd numbers
exactly $2m$ are $3$ modulo four. The inverse relation between log
and exp gives $\Phi_0(m)=g_{2m}/g_m$. The other digit follows exactly
from the factorial recurrence:
\[
 \Phi_1(x)=8\,\Phi_0(x)
    \frac{(8x+1)(4x+1)(8x+3)}{(2x+1)^3}
                       \ \in 8\mathbb Z_2\langle x\rangle .
\]

\emph{A degree-two isogeny over the binary parameter disc.}
We vary the unnormalized weight $w$ in a disc $|w|_2\le1$ and a
slightly larger neighborhood. The equation $b(1-64b)=w$ has there
the solution $b=w+O(64w^2)$ obtained by the ordinary Catalan series.
The quartic sheet can be written $\tau=64b$ since
$4\tau(1-\tau)=256w$. In the original model
$Y^2=X(X^2+X+\tau/4)$ substitute $X=4x$, $Y=8y+4x$. This yields
\[
 E_b:\ y^2+xy=x^3+bx,\qquad \eta=dx/(2y+x),\qquad
                 \Delta=b^2(1-64b).
\]
Thus the fibre is smooth with good reduction whenever $b$ is a binary
unit. To describe the isogeny, complete the square with $y+x/2$.
The completed cubic has roots $0,r,R$ where
\[
 \rho=(1-64b)^{1/2},\quad
 r=(-1+\rho)/8=-4b\,\frac2{1+\rho},\qquad R=(-1-\rho)/8.
\]
Use the analytic root $\rho=1+32b\,\mathbb Z_2\langle b\rangle$.
Translated by $R$ the polynomial has form $x(x^2+a x+d)$ with
$a=3R+1/4$, $d=R(R-r)$.
In the translated coordinates $(X_0,Y_0)$ set
$x'=X_0+a+d/X_0$, $y'=Y_0(1-d/X_0^2)$. Then
\[
 (y')^2=x'(X_0-d/X_0)^2
 =x'\big((x'-a)^2-4d\big),\qquad
 \frac{\dd x'}{2y'}=\frac{\dd X_0}{2Y_0}.
\]
The quadratic $X_0^2+(a-x')X_0+d=0$ gives degree two for generic
$x'$, and the two poles of $x'$ give the identity and $(0,0)$
as kernel, as in Lemma~\ref{lem:velu}.
The discriminant of the two other roots before quotienting gives
$a^2-4d=r^2$. Put
\[
 U^2=(1+3\rho)/4,\quad U(0)=1,\quad u=2U,\qquad
 b'=r^2/u^4,\qquad \varphi(w)=b'(1-64b').
\]
As $U^2\in1+8b\mathbb Z_2\langle b\rangle$, its displayed analytic
square root exists. The substitutions $x'=u^2x''$, $y'=u^3y''$
give the completed polynomial of $E_{b'}$, since
$-2a/u^2=1/4$. We have exhibited an isogeny
$\psi:E_b\to E_{b'}$ with $\psi^*\eta_{b'}=u\eta_b$.
Here $2/(1+\rho)\in1+16b\mathbb Z_2\langle b\rangle$ and
$U^4\in1+16b\mathbb Z_2\langle b\rangle$. It follows that
$b'/b^2$ and $\varphi(w)/w^2$ belong to
$1+16w\mathbb Z_2\langle w\rangle$ and both have constant one.
All these analytic series converge on a slightly larger disc by the
binomial expansions and the strict factors of $2$ in their arguments.

\emph{Identification of the Frobenius matrix.}
Use $\theta=w\,d/dw$ and the three cyclic rows
$e_j=\nabla_\theta^j\eta^2$, $j=0,1,2$, over $\mathbb Q_2(w,\tau)$
in the smooth family. On these rows the horizontal map
$\mathcal F_{\rm alg}=4\,\operatorname{Sym}^2(\psi^*)^{-1}$
has first row $(U^{-2},0,0)$.
Obtain the other two rows by covariant differentiation. If
$a=\theta\log\varphi$ and $g=U^{-2}$, they are
$(\theta g,ga,0)$ and
$(\theta^2g,2a\theta g+g\theta a,ga^2)$.
In particular the matrix extends at $w=0$ with diagonal
$(1,2,4)$ and zero off-diagonal entries because $a(0)=2$.

The binary digit transfer on rows at varying $w$ is
\[
 T_wP=\sum_{r=0}^1 w^r\Phi_r(x)P(2x+r),\qquad
 K_wP=x^3P(x)-8w(4x+1)(2x+1)(4x+3)P(x+1).
\]
As $1-256w$ is a unit, division by $K_w$ on monomials leaves a
remainder of degree less than three with integral coefficients on the
closed parameter disc. The same is true after reducing restricted
series by continuity. The reduced transfer, followed by Taylor
multiplication by $(w^2/\varphi(w))^x$, defines a matrix
$\mathcal F_{\rm dig}$ in the same source and target bases.
It is analytic on the whole closed disc: the raw transfer and its
Taylor factor both have positive linear decay in the $x$-degree
and all the reduced monomial rows have norm at most one there.
The monomial reduction recurrence and its denominator $(1-256w)^j$
are the same as in the ordinary construction; shrinking a strict
neighborhood if necessary also justifies differentiation termwise.
The digit identity
$(\theta+2x)T_w=T_w(\theta+x)$ on parameter-dependent input and the
Taylor gauge identity for $K$ give horizontality for the lift $\varphi$.
At $w=0$ its matrix is $\operatorname{diag}(1,2,4)$ since
the Taylor factor is $1$ there, $K_0$ is multiplication by $x^3$ and
$\Phi_0\equiv1\bmod x^3$. Thus the two horizontal matrices coincide.
Indeed in their difference the first possible nonzero coefficient
of $w^j$, $j>0$, is annihilated by $jI$ plus the difference of
two commuting nilpotent multiplications, using the nilpotent
companion residue at zero and $a(0)=2$. That endomorphism is
invertible in characteristic zero. Equality of the Taylor expansions
on the parameter disc proves the assertion.

\emph{The fixed point and the eigenrow at the arithmetic fibre.}
The chosen isogeny fixes the weight $w=1/81$ exactly. To check this
in characteristic zero, keep $\rho$ as a variable. Then
\[
 b=\frac{1-\rho^2}{64},\quad w=\frac{\rho^2(1-\rho^2)}{64},\quad
 b'=\frac{(\rho-1)^2}{64(1+3\rho)^2},\quad
 \varphi(w)=\frac{\rho(\rho-1)^2(\rho+1)}{8(1+3\rho)^4}.
\]
Write $P_\pm(\rho)=9\rho^2\pm15\rho+8$. Multiplying out gives
\[
 w-\frac1{81}=-\frac{P_+(\rho)P_-(\rho)}{5184},\qquad
 b'-b=\frac{\rho(\rho-1)P_+(\rho)}{64(1+3\rho)^2}.
\]
Our square root has $\rho\equiv1\pmod{32}$, whence
$P_-(\rho)\equiv2\pmod{32}$ and $1+3\rho\equiv4\pmod{32}$.
It follows that $P_+(\rho)=0$ at the arithmetic point, so $b'=b$
and $\varphi(w)=w$.

For the eigenrow we need only the first two rows of the matrix.
Differentiating the expressions for $w$ and $\varphi$ gives
\begin{align*}
 \theta&=\frac{\rho(1-\rho^2)}{2(1-2\rho^2)}\frac{\dd}{\dd\rho},
 & g&=\frac4{1+3\rho},\\
 a&=\frac{7\rho^2+10\rho-1}{2(1+3\rho)(2\rho^2-1)},
 & \theta g&=\frac{-6\rho(\rho-1)(\rho+1)}
 {(1+3\rho)^2(2\rho^2-1)}.
\end{align*}
In fact $a$ is obtained by multiplying the coefficient of
$\dd/\dd\rho$ by $1/\rho+2/(\rho-1)+1/(\rho+1)-12/(1+3\rho)$.
With $D=(1+3\rho)^2(2\rho^2-1)\ne0$ we obtain
\begin{align*}
 D(ga-2)&=-4\rho(\rho-1)P_+(\rho),\\
 D(8g+35\theta g-16)&=-2(16\rho^2-15\rho+1)P_+(\rho).
\end{align*}
Both vanish, and the two rows therefore give
$(8,35,0)\mathcal F_{\rm dig}=(16,70,0)$.
At this fixed point the Taylor factor defining the closed transfer
is exactly $(w^2/\varphi(w))^x=w^x$, with $w\in1+16\Z_2$.

\emph{Integer valuations.}
Transport to the Teichm\"uller weight $1$. Equivalently, set
$h(x)=81^{-x}(35x+8)$. The closed eigenrow equality shows that
$G=(T_1-2)h$ has remainder zero under division by $K_1$.
Indeed, with $f(x)=35x+8$ and $U_wP=w^xP$, one has
$T_1U_wf=U_{w^2}T_wf$ by evaluating each digit, and
$U_wK_wP=K_1[U_wP]$. Hence $(T_1-2)h=U_w(U_wT_wf-2f)$,
and the closed eigenrow makes the expression in parentheses a
multiple of $K_w$ in the sense of its image.
We in fact have $G\in8\mathbb Z_2\langle x\rangle$.
Indeed $81^{-x}\equiv1\bmod16$ coefficientwise, so $h(x)\equiv
35x+8\bmod16$. The digit $\Phi_0$ is $1\bmod4$, $70x+8$
is even coefficientwise and $\Phi_1\in8\mathbb Z_2\langle x\rangle$.
Thus $G\equiv(70x+8)-2(35x+8)=-8\equiv0\bmod8$.
Integral monomial division with leading multiplier $1-256=-255$
gives $G=8K_1q$ with $q\in\mathbb Z_2\langle x\rangle$.
Multiply at $m$ by $g_m$ and sum up to $n-1$. The upper endpoint gives
\[
 S(2n)-2S(n)=-8n^3g_nq(n),\qquad
 v_2(S(2n)-2S(n))\ge3+3v_2(n)+3s_2(n),
\]
because $v_2(g_n)=3s_2(n)$ by the factorial valuation formula.

Finally induct on $n$. For $n=1$, $S(1)=8$. For $n=2m$,
the induction bound for $2S(m)$ and the last display give
$v_2(S(2m))\ge3+v_2(m)+s_2(m)$: here
$3+3v_2(m)+3s_2(m)\ge3+v_2(m)+s_2(m)$.
For $n=2m+1$, $m\ge1$, add to $S(2m)$ the one term of index $2m$.
It has valuation at least $1+3s_2(m)\ge3+s_2(m)$ since $70m+8$ is
even. Together with the even case this yields the required
$2+s_2(2m+1)$. This proves the binary divisibility, completing the
integer prediction and the exact ternary exception above.
At $n=2^r$ the binary bound is exact. The valuation of the correction
to $2S(2^r)$ is at least $6+3r$, which exceeds $4+r$. Starting from
$S(1)=8$ gives $v_2(S(2^r))=3+r$ for all $r\ge0$.

\end{proof}

\paragraph{A cubic height estimate at two.}
We record an elementary estimate for the cubic prefix at two. Put
$C_n=\binom{2n}{n}$, $W_c(n)=\sum_{k=0}^{n-1}(21k+8)C_k^3$
and $A_n=\sum_{j=0}^{n-1}\binom{n+j-1}{j}^2$.
For every integer $n\ge1$, writing $r=v_2(n)$, we have
\begin{equation}\label{eq:andersen-binary-height}
 W_c(2n)-2W_c(n)\in 2^{4r+4}C_n\mathbb Z_2 .
\end{equation}
In particular the valuation is at least $4r+5$ at $n=2^r$.

To control binomial doubling define $O(x)=\prod_{k=0}^{x-1}(1+2k)$
at nonnegative integers and use its logarithm
\[
 L(x)=\sum_{h\ge1}\frac{(-1)^{h-1}2^h}{h}\sum_{k=0}^{x-1}k^h .
\]
This is an element of $\mathbb Z_2\langle x\rangle$. Expansion into
falling factorials shows that each coefficient of the $h$th summand
has valuation at least $h-v_2(h)-\lfloor\log_2(h+1)\rfloor$,
nonnegative for all $h$ and tending to infinity.
The relation $\log(-(1+2k))=\log(1+2k)$ and the summatory
difference equation imply $L(-x)=-L(x)$. For positive $b,c$, set
$Y=L(b+c)-L(b)-L(c)$. Each odd monomial contributes an integer
polynomial divisible by $bc(b+c)$, by its three linear factors,
so $Y\in bc(b+c)\mathbb Z_2$. Also $Y\in4\mathbb Z_2$ since
the $2$-adic logarithm of any odd unit is in $4\mathbb Z_2$.
Cancellation of the even factorial factors yields exactly
\[
 \frac{\binom{2(b+c)}{2b}}{\binom{b+c}{b}}=
 \frac{O(b+c)}{O(b)O(c)}=(-1)^{bc}\exp Y .
\]
Indeed the sign of $1+2k$ modulo $4$ is $(-1)^k$, and the
difference of the three triangular exponents is $bc$.
It follows that the square of this ratio differs from one by
a multiple of $2bc(b+c)$. Taking $b=c=n$ gives
$C_{2n}/C_n-1\in2^{3r+1}\mathbb Z_2$: at $r>0$ the sign is
positive, and at $r=0$ the ratio is $-1$ modulo $4$.

In $A_{2n}$ compare the terms of index $2j$ to those of $A_n$,
including the unchanged term at $j=0$. For $0<j<n$ the quotient
of the unsquared terms is the preceding binomial ratio for $b=n,c=j$.
Since $\binom{n+j-1}{j}=(n/j)\binom{n+j-1}{j-1}$, the difference
of the squared terms has valuation at least
\[
 2\max(r-v_2(j),0)+1+r+v_2(j)+\min(r,v_2(j))\ \ge\ 3r+1 .
\]
The odd terms have sum $(2n)^2\sum_{k<2n,\ k\text{ odd}}k^{-2}D(k)^2$,
where $D(k)=\binom{2n+k-1}{k-1}$ for $k\ge1$.
For $J(k)=\sum_{1\le l\le k,\ l\text{ odd}}l^{-2}$ we have
$v_2(J(k))\ge u-1$ at even $k$ with $u=v_2(k)$: inversion
permutes the odd residues modulo $2^u$, whose sum of squares is
divisible by $2^{u-1}$, by pairing $b,b+2^{u-1}$ and induction.
Also $D(k+1)=(1+2n/k)D(k)$ implies
$v_2(D(k+1)^2-D(k)^2)\ge r+1-v_2(k)$; when the right side is
negative this follows already from integrality. Put $M=2n-1$. Summation by parts gives
\[
 \sum_{\substack{1\le k\le M\\k\text{ odd}}}k^{-2}D(k)^2
 =J(M)D(M)^2-\sum_{k=1}^{M-1}J(k)\big(D(k+1)^2-D(k)^2\big).
\]
Here $J(M)=J(2n)\in2^r\Z_2$. For even $k$ the lower bounds add
to $v_2(k)-1+r+1-v_2(k)=r$, while for odd $k$ the difference
alone has valuation at least $r+1$. The prefactor $(2n)^2$
therefore gives valuation at least $3r+2$ for the odd terms together.
We conclude $A_{2n}-A_n\in2^{3r+1}\mathbb Z_2$. Finally
Andersen's identity $W_c(n)=4nC_n A_n$ \cite[Eq.~(2.44)]{ZZW}
and the central-ratio bound prove \eqref{eq:andersen-binary-height}.

\subsection{The exact binary step at every multiplier and height}
At $p=2$ the base $81$ is a unit and the normalized base-$81$ blocks are defined with $\omega=1$. The block differences then have exact binary valuations, which depend on the parity of the offset.
\label{sec:binary-step}

\begin{theorem}[Exact binary valuations and block residues]\label{th:binary-full-step}
For $S$ of Section~\ref{sec:binary-integrality} we have
\begin{equation}\label{eq:sharp-binary-step}
 v_2(S(2n)-2S(n))=4+4v_2(n)+3s_2(n)\qquad(n\ge1).
\end{equation}
For $a,m\ge0$ put
$B_a(m)=(S(2^a(m+1))-S(2^am))/(2^ag_m)$.
Then the normalized quartic blocks satisfy
\begin{equation}\label{eq:binary-quartic-offset}
  \frac{B_{a+1}(m)-B_a(m)}{2^{3a+3}}\in\mathbb Z_2,\qquad
  \frac{B_{a+1}(m)-B_a(m)}{2^{3a+3}}\equiv m\pmod2.
\end{equation}
More precisely, the valuation of the difference is $3a+3$ for odd $m$
and $3a+6$ for even $m$, including $m=0$.

\end{theorem}
\begin{proof}
\emph{The signed cubic transfer.}
For the cubic signature put $c_m=\binom{2m}{m}^3$ and
$\Psi_r(m)=(-1)^m c_{2m+r}/c_m$ for $r=0,1$.
With the function $L$ from Section~\ref{sec:binary-integrality},
\[
 \Psi_0(x)=\exp(3L(2x)-6L(x)),\qquad
 \Psi_1(x)=8\Psi_0(x)(4x+1)^3/(2x+1)^3 .
\]
Indeed the sign of the zero-digit factorial quotient modulo $4$ is
$(-1)^m$ by counting the odd factors modulo $4$. The odd power series
$L(x)-L'(0)x$ belongs to $2\mathbb Z_2\langle x\rangle$.
To check this coefficientwise, for $h=1,2,3,4$ in the series for $L$,
the polynomials modulo two are respectively $x^2+x,x^2+x,0,0$,
by the elementary sums of powers. For $5\le h\le9$ use the
bound $h-v_2(h)-\lfloor\log_2(h+1)\rfloor\ge1$ directly,
and for $h\ge10$ the same bound follows from
$h-2\log_2(h+1)\ge1$. In $3L(2x)-6L(x)$ the linear term
cancels and every nonlinear term acquires another factor of two.
Its exponential is therefore defined on a neighborhood of the closed
unit disc. In particular $\Psi_0=1+18L_3x^3+O(x^4)$, where
$L_3=[x^3]L$. Similarly the quartic zero digit is
$1+60L_3x^3+O(x^4)$.

In this proof put $\A_2=\Q_2\langle x\rangle$. We use $K_v$ in the
signature of the input, so in the cubic case
$K_vP=x^3P-8v(2x+1)^3P(x+1)$. Set $\theta_v=v\,\dd/\dd v$.
For a weight $v$ the cubic signed transfer on power series is
$S_vP=\Psi_0(x)P(2x)+v\Psi_1(x)P(2x+1)$, with target weight $-v^2$.
For example, multiplying the value at $m$ by $(-v^2)^mc_m$ gives
the sum of the two original terms at $2m,2m+1$ exactly.
It satisfies $S_vK_vP=8K_{-v^2}[\Psi_0(x)P(2x)]$: substitution
cancels the adjoining endpoints. More explicitly, after multiplication
by $(-v^2)^mc_m$, the two surviving terms are
$(2m)^3v^{2m}c_{2m}P(2m)$ and
$-(2m+2)^3v^{2m+2}c_{2m+2}P(2m+2)$.
Use $c_{2j}=(-1)^jc_j\Psi_0(j)$ at $j=m,m+1$ and then density of
the nonnegative integers. This proof for nonzero $v$ extends to
$v=0$ by polynomial identity. The derivative identity
$(\theta_v+2x)S_vP=S_v[(\theta_v+x)P]$ also holds.
Indeed differentiating the second summand in $v$ adds the digit
$1$, while multiplication by $2x$ supplies the remaining part of
$2x+1$. Define the rank-four quotient $D(v)=\A_2/K_v[x\A_2]$
with ordered basis $1,x,x^2,b_v$, where $b_v=[K_v1]$.
The division in Lemma~\ref{lem:rel-division} applies over $\Z_2$
before inverting two: the coefficient polynomials
$64\mathcal H_2$ and $256\mathcal H_4$ are integral and the leading
multipliers $1-64v$, $1-256v$ are units for $|v|_2\le1$.
The two identities give a horizontal matrix
$F^-(v):D(v)\to D(-v^2)$ carrying $b_v=[K_v1]$ to $8 b_{-v^2}$.
These matrices are analytic on the entire closed parameter disc,
as $1-64v$ is a unit and the digits are overconvergent.

To compare with the positive cubic lift define, in the row convention,
\[
 \mathcal J_v=F^-(-v)F^-(v)^{-1}: D(-v)\longrightarrow D(v),
 \qquad F^+(v)=F^-(v)\mathcal J_{v^2}:D(v)\longrightarrow D(v^2).
\]
The two factors defining $\mathcal J_v$ have the same original target $D(-v^2)$.
For clarity, the rank-three determinant of $F^-(v)$ is
\[
  8\left(\frac{1+64v^2}{1-64v}\right)^{3/2}.
\]
Its logarithmic derivative is the difference of the source companion
trace and twice the target companion trace, using
$\operatorname{tr}\mathsf A_2(z)=3z/(2(1-z))$. In detail,
\[
 \theta_v\log\det F^-_{[3]}=
 \frac{3\cdot64v}{2(1-64v)}+\frac{3\cdot64v^2}{1+64v^2}
 =\frac32\theta_v\log\frac{1+64v^2}{1-64v},
\]
where $F^-_{[3]}$ denotes the upper left block. This computation
is first made in formal series at zero, where the determinant has
value $8$ by $\Psi_0=1+O(x^3)$.
The quotient inside the square root belongs to
$1+64v\Z_2\langle v\rangle$. The $j$th binomial coefficient for
the square root has valuation at least $-j-v_2(j!)$, so the square
root with constant coefficient one converges on the parameter disc. On the rank-four module the remaining horizontal
line has multiplier $8$, so $F^-(v)$ is invertible everywhere
over $\mathbb Q_2$. For the horizontality of the sign change,
both $F^-(-v)$ and $F^-(v)$ have target logarithmic derivative $2$
and the same target companion matrix at $-v^2$.
On differentiating their product with the inverse, the two target
terms cancel by $\theta_v(F^{-1})=-F^{-1}(\theta_v F)F^{-1}$.
Thus $\mathcal J_v$ is horizontal and its composite with $F^-(v)$
at the indicated argument gives the horizontal matrix $F^+(v)$.
At $v=0$,
$\mathcal J_0$ is the identity and $F^+$ has diagonal $(1,2,4,8)$ and the
additional entry $18L_3$ in position $(0,3)$ in the monomial basis.
Also $\mathcal J_v$ fixes the horizontal generator $b$.

\emph{The primitive trace on a binary disc.}
Use $\tau=16t$ in Section~\ref{sec:base81exact}. On $|t|_2\le1$
the cubic weight and the two quartic weights are
\[
 v^{(0)}=t(1-16t),\qquad v^{(1)}=\frac{t(1-16t)^2}{(1+16t)^4},\qquad
 v^{(2)}=\frac{t^2(1-16t)}{(1-8t)^4}.
\]
Here the index denotes a branch. The map $t\mapsto t-16t^2-1$
has a unique simple zero modulo two, so Hensel's lemma gives a
unique $t_0\in\Z_2$ with $v^{(0)}(t_0)=1$. Its equation gives
$t_0\equiv1\pmod{16}$. Put
$\alpha=(t_0-t_0^2)/t_0^3\in16\Z_2$ and
$\phi(t)=t^2(1+\alpha t)$, so $\phi(t_0)=t_0$.
Use the superscript $\phi$ for substitution by this lift.
For each branch $v^{(\iota)}=t^{e_\iota}u_\iota$, where
$(e_0,e_1,e_2)=(1,1,2)$ and $u_\iota\in1+8t\Z_2\langle t\rangle$.
Consequently
\[
 \varkappa_\iota=\frac{(v^{(\iota)})^2}{(v^{(\iota)})^\phi}
 =\frac{u_\iota^2}{(1+\alpha t)^{e_\iota}u_\iota^\phi}
 \in1+8t\Z_2\langle t\rangle.
\]
The coefficient of $x^j$ in $\varkappa_\iota^x$ has valuation at
least $3j-v_2(j!)\ge2j$. The gauges $\mathsf G_\iota$ and their
inverses also converge on the entire disc over $\Q_2$.
Indeed $\tau^2-6\tau+1$ and $1-2\tau$ are units, while
$(1-\tau)^2-6(1-\tau)+1=-4(1-16t-64t^2)$ and
$2-\tau=2(1-8t)$. These are constant powers of two times units.
Equation~\eqref{eq:nus} shows the same for all the $\nu_\iota$.
Moreover $\vartheta=t\,\dd/\dd t$ preserves the restricted series.

Use $F^+(v^{(0)})$ on the cubic branch and the quartic digit map
$T_{v^{(\iota)}}$ on the other two, each followed by the map induced by
$U_{\varkappa_\iota}$. The latter carries $D((v^{(\iota)})^2)$ to
$D((v^{(\iota)})^\phi)$ by
$U_{\varkappa_\iota}K_{(v^{(\iota)})^2}=K_{(v^{(\iota)})^\phi}U_{\varkappa_\iota}$
and sends the generator $b$ of the kernel line to the corresponding
generator, since $\varkappa_\iota^0=1$. On the other three basis
vectors the translation can contribute a fourth coordinate. Write the resulting matrices as
\[
 \begin{pmatrix}\Fr_\iota&\mathbf k_\iota\\0&8\end{pmatrix}.
\]
Their differential equations are \eqref{eq:ode-branches} with
$p^3=8$, $\varphi=\phi$, $\nu_\phi=\vartheta\phi/\phi$.
Indeed, before translation the target logarithmic derivative is
$2\nu_\iota$ for both positive maps. Differentiating the translation
adds $(2\nu_\iota-\nu_\phi\nu_\iota^\phi)x$, giving exactly
\eqref{eq:nabla-T} on the quotients. Formula~\eqref{eq:nabla-coords}
then gives the two equations. This argument uses only the matrix on
the quotient for the corrected cubic transfer.

At zero the translation is the identity. Thus
$\Fr_\iota(0)=\operatorname{diag}(1,2,4)$ and the respective columns
are $18L_3,60L_3,60L_3$ times $(1,0,0)^{\mathsf t}$.
To check the first identity of the comparison, set
$X=\mathsf G_\iota^{-1}\Fr_\iota\mathsf G_\iota^\phi-\Fr_0$,
$\iota=1,2$. Lemma~\ref{lem:gauge}(1) and the product rule as in
Lemma~\ref{lem:intertwine} give
$\vartheta X=\nu_0A_0X-\nu_\phi\nu_0^\phi XA_0^\phi$.
The two diagonal gauge values commute with $\Fr_\iota(0)$, so
$X(0)=0$. A first nonzero coefficient of positive index $j$ would
satisfy $jX_j=\mathcal N X_j-2X_j\mathcal N$ because
$\nu_\phi(0)=2$. The right side acts by a nilpotent operator as in
Lemma~\ref{lem:unique}; hence $X_j=0$ over $\Q_2$, a contradiction.

For the extension put $\mathbf x_\iota=\mathsf G_\iota^{-1}\mathbf k_\iota$.
The identity just proved and Lemma~\ref{lem:gauge}(2) give, with
$y_1=\tau$ and $y_2=1-\tau$,
\[
 \vartheta\mathbf x_\iota=\nu_0 A_0\mathbf x_\iota
 +8\nu_\iota(1+y_\iota)\mathbf e_0
 -\nu_\phi\big(\nu_\iota(1+y_\iota)\big)^\phi\Fr_0\mathbf e_0^\phi .
\]
Adding and subtracting five times the equation for $\mathbf k_0$
cancels the last two terms by \eqref{eq:five} at $t$ and $\phi(t)$.
Thus $\mathbf x=\mathbf x_1+\mathbf x_2-5\mathbf k_0$ solves
$\vartheta\mathbf x=\nu_0 A_0\mathbf x$. Its constant term vanishes
since $60L_3+60L_3/2-5\cdot18L_3=0$. The first nonzero coefficient
would satisfy $(jI-\mathcal N)\mathbf x_j=0$ for $j>0$, so
$\mathbf x=0$ on the full disc.

At $t_0$ the equation $\tau(1-\tau)=16$ gives
$v^{(0)}=1$, $v^{(1)}=v^{(2)}=1/81$ by \eqref{eq:values-tau1}.
Write $\ell_{[4]}=(8,35,0)$ and $\ell_{[2]}=(8,21,0)$ as in
Section~\ref{sec:ramprimitive}. The quartic transfer is the closed
map computed in Section~\ref{sec:binary-integrality}, since
$\varkappa_1=\varkappa_2=1/81$ at this point. Thus
$\ell_{[4]}\Fr_\iota=2\ell_{[4]}$ for $\iota=1,2$.
Now $\ell_{[4]}\mathsf G_\iota=-9\ell_{[2]}$ by Lemma~\ref{lem:gauge}(3), and
$\mathsf G_\iota^\phi(t_0)=\mathsf G_\iota(t_0)$, so the matrix
identity gives $-9\ell_{[2]}\Fr_0=2(-9\ell_{[2]})$. Define the two scalars
$\epsilon_{\mathrm c}=\ell_{[2]}\mathbf k_0(t_0)$ and
$\epsilon_{\mathrm q}=\ell_{[4]}\mathbf k_1(t_0)=\ell_{[4]}\mathbf k_2(t_0)$.
These are the actual coefficients of $b$ in the images of the
affine rows. Multiplication of $\mathbf x(t_0)=0$ by $\ell_{[2]}$ yields
$-2\epsilon_{\mathrm q}/9=5\epsilon_{\mathrm c}$.

\emph{Evaluation without a change of sign in the arithmetic sum.}
At $v=1$ the closed cubic action is
$F^-(1)F^-(-1)F^-(1)^{-1}$. It follows, after multiplication on the
right by $F^-(1)$, that
\[
 \ell_{[2]}F^-(1)F^-(-1)-2\ell_{[2]}F^-(1)
 =\epsilon_{\mathrm c}b_1F^-(1)=8\epsilon_{\mathrm c}b_{-1}
\]
in row coordinates, where $\ell_{[2]}$ on a rank-four quotient has fourth
coordinate zero. Thus the raw power series
\[
 G_{\mathrm c}^{(2)}=S_{-1}(S_1\ell_{[2]})-2S_1\ell_{[2]}
\]
represents $8\epsilon_{\mathrm c}b_{-1}$ in $D(-1)$. Consequently $G_{\mathrm c}^{(2)}=K_{-1}P$
for a restricted series $P$ over $\mathbb Q_2$ with $P(0)=8\epsilon_{\mathrm c}$.
Summing at the actual target weight $-1$ gives exactly
\[
 W_c(4n)-2W_c(2n)=-n^3c_n(-1)^n P(n).
\]
At $n=2^r$ we have $v_2(c_n)=3$.
By \eqref{eq:andersen-binary-height} the left side has valuation
at least $4(r+1)+5$, so $P(2^r)\to0$ and $\epsilon_{\mathrm c}=0$. Hence
$\epsilon_{\mathrm q}=0$ as well. After transport to the weight $1$, which preserves
$b$, this gives $(T_1-2)h=K_1P_4$ with $P_4(0)=0$ for the
quartic $h=81^{-x}(35x+8)$.

\emph{The first surviving coefficient.}
The contributions of the summation indices $j=1,2,3,4$ in $A=L(4x)-4L(x)$, modulo
$16$, are respectively
\[
 12x^2,\quad 12x^2+8x^3,\quad 8x^2+8x^4,\quad 8x^4 .
\]
Indeed the four summands of $L(x)$ are
\[
 x^2-x,\quad -\frac23x^3+x^2-\frac{x}{3},\quad
 \frac23x^4-\frac43x^3+\frac23x^2,\quad
 -\frac45x^5+2x^4-\frac43x^3+\frac{2x}{15}.
\]
Subtracting four times each polynomial from its value at $4x$
gives $12x^2$, $-4x^2(10x-3)$, $8x^2(3x-1)(7x-1)$ and
$-8x^3(102x^2-63x+10)$, respectively.
All subsequent contributions vanish modulo $16$ by the bound
$j+2-v_2(j)-\lfloor\log_2(j+1)\rfloor\ge4$ for $j\ge5$.
The left side at $j=5,6,7,8,9$ is $5,5,6,4,8$.
For $j\ge10$ use $(j+1)^2\le 2^{j-2}$, true at $10$
and preserved under incrementing $j$ since $(12/11)^2<2$.
Thus $\Phi_0\equiv1+8x^3\bmod16$ and
$h(x)\equiv3x+8+16x^2\bmod32$ as restricted series.
Indeed $81^{-x}\equiv1+16x\bmod32$ by the $2$-adic logarithm and exponential, and $35x+8\equiv3x+8\bmod32$. Thus the even transfer term is congruent to $(1+8x^3)(6x+8)\equiv6x+8+16x^4\bmod32$;
the odd summand is $8\bmod32$, because
$\Phi_1/8\equiv h(2x+1)\equiv3+2x\bmod4$.
Subtracting $2h$ gives $(T_1-2)h\equiv16x^4\bmod32$.
Integral division and $K_1P\equiv x^3P\bmod2$ now give
$P_4/16\equiv x\bmod2$. Together with $P_4(0)=0$ this means
\[
       (T_1-2)h=16K_1[x\mathcal V_2(x)],\qquad
              \mathcal V_2\in1+2\mathbb Z_2\langle x\rangle .
\]
Telescoping yields $S(2n)-2S(n)=-16n^4g_n \mathcal V_2(n)$, proving
\eqref{eq:sharp-binary-step}.

Finally $T_1K_1P=8K_1[\Phi_0(x)P(2x)]$. To verify the identity directly, multiply its left side at $m$ by $g_m$. The adjoining digit endpoints cancel; the remaining terms are $(2m)^3g_{2m}P(2m)$ and $-(2m+2)^3g_{2m+2}P(2m+2)$. Substitution of $g_{2j}=g_j\Phi_0(j)$ and $(j+1)^3g_{j+1}=256\mathcal H_4(j)g_j$ gives the right side at every integer $m\ge0$, hence everywhere by continuity. Define
$\mathcal U_a(x)=\prod_{j=0}^{a-1}\Phi_0(2^jx)$, with empty product one.
Iteration gives
$T_1^a K_1P=2^{3a}K_1[\mathcal U_a(x)P(2^ax)]$.
Since $B_a(m)=2^{-a}(T_1^ah)(m)$ by partitioning into pairs,
$B_{a+1}(m)-B_a(m)=2^{-a-1}(T_1^a(T_1-2)h)(m)$.
The factor $16\cdot2^{3a}\cdot2^a/2^{a+1}=2^{3a+3}$ gives
\[
 \frac{B_{a+1}(m)-B_a(m)}{2^{3a+3}}
       =K_1[\mathcal U_a(x)x \mathcal V_2(2^a x)](m).
\]
The right side is integral and reduces to $m^4\equiv m\bmod2$,
since $\mathcal U_a\equiv\mathcal V_2\equiv1\bmod2$. This proves
\eqref{eq:binary-quartic-offset}. When $m$ is even the first term
of this $K_1$ expression is $m^4\mathcal U_a(m)\mathcal V_2(2^a m)$, divisible
by $16$. Its subtracted term is
$8(4m+1)(2m+1)(4m+3)(m+1)\mathcal U_a(m+1)\mathcal V_2(2^a(m+1))$,
of valuation exactly three. This gives the asserted valuation
$3a+6$ also at every even offset.
\end{proof}

\begin{corollary}[The full unit-prime domain in base $81$]\label{cor:unit-primes-81}
Let $p$ be any prime with $p\nmid81$, let $g_n=(4n)!/(n!)^4$, put $w=1/81$, and let $\omega$ be its Teichm\"uller representative (at $2$ use $\omega=1$). For $a,m\ge0$ define
\[
 B_a(m)=\frac{1}{p^a g_m\omega^m}
  \sum_{mp^a\le k<(m+1)p^a}(35k+8)g_kw^k.
\]
Then $B_a(m)\in\mathbb Z_p$ and
\[
  \boxed{\ B_{a+1}(m)\equiv B_a(m)\pmod{p^{3a+3}}\ } .
\]
In particular the originally proposed modulus $p^{2a+2}$ holds throughout the full unit-prime domain. At $p=2$ the exact valuation of the difference is $3a+3$ at every odd $m$, and $3a+6$ at every even $m$, including $m=0$. Its residue after division by $2^{3a+3}$ is $m$ modulo two.
\end{corollary}
\begin{proof}
Use Theorem~\ref{th:exact81} for $p>7$, Section~\ref{sec:exceptional-bernoulli-digits} for $p=5,7$, and Theorem~\ref{th:binary-full-step} for $p=2$. Integrality follows by induction from $B_0(m)=(w/\omega)^m(35m+8)$. The prime $3$ is outside this normalization because $v_3(1/81)=-4$.
\end{proof}

\paragraph{Independent binary calculation.}
A direct CUDA calculation checked the integer divisibility for all $1\le n\le4194304$ using summands modulo $2^{64}$. A separate C++ unit-factorial recurrence on a CPU reproduced the identical sequence of $8388608$ summands, including $k=0$, as recorded by the matching SHA-256 digests in \texttt{gpu\_binary} under \texttt{Paper\_II/repro/cierre} in~\cite{Certificates}. Formula~\eqref{eq:sharp-binary-step} could be compared exactly at all $4182430$ indices for which its right side is less than $64$; all agreed. The remaining $11874$ computed differences vanished modulo $2^{64}$, as the theorem requires. A separate $128$-bit CPU computation verified the exact prefix valuation at all $4194304$ indices, including the $11874$ outside the preceding precision, and at every one of the $8388607$ normalized blocks satisfying $2^a(m+1)\le4194304$, through height $22$. Direct prefix sums modulo $2^{96}$ independently gave the exact block valuations at all $1067$ pairs $0\le a\le10$, $0\le m\le96$.

\section{Two harmonic congruences}
\label{sec:derivatives-new}
For $n\ge1$ write $H_n=\sum_{j=1}^n1/j$ and set $H_0=0$.
Here a subscript without an argument denotes a harmonic number.
The two weights below give Conjectures~17(iii) and~27(ii) of
\cite{SunHarmonic}. The second calculation also supplies the first
derivative used in Appendix~\ref{sec:two-height-one-tests}.

For both calculations we differentiate the \emph{exact} digit identity
before reducing coefficients. For $g_n=\prod_\ell((\ell n)!)^{e_\ell}$
as in \ref{F:odd}, the zero digit satisfies
\[
 \Phi_0(0)=1,\qquad \Phi'_0(0)=\Lambda_1'(0)\sum_\ell\ell e_\ell=0.
\]
For $0\le r<p$, factoring the $\ell r$ successive factors after
$(p\ell x)!$ at nonnegative integers $x$ gives
\[
 \Phi_r(x)=\Phi_0(x)g_r
       \prod_\ell\prod_{j=1}^{\ell r}(1+p\ell x/j)^{e_\ell}.
\]
This is the digit formula of \cite[Eq.~(2.2)]{SDT}. Each factor in the
product has constant term one, so its $e_\ell$-th power has linear
coefficient $e_\ell p\ell/j$, even when $p\mid j$. Taking the coefficient
of $x$ over $\Q_p$ gives
\[
 \Phi_r(0)=g_r,\qquad
 \Phi'_r(0)=pg_r\sum_\ell \ell e_\ell H_{\ell r}.
\]
For the central binomial cube the last sum is $6(H_{2r}-H_r)$, and
for the quartic quotient it is $4(H_{4r}-H_r)$.

\begin{theorem}\label{th:harmonic-mult}
For every prime $p>5$,
\begin{equation}\label{eq:weighted-harmonic-one}
\sum_{r=1}^{p-1}\binom{2r}{r}^{3}
 \big(2(21r+8)(H_{2r}-H_r)+7\big)
 \equiv-112pH_{p-1}\pmod{p^5}.
\end{equation}
This is the entire assertion of \cite[Eq.~(42)]{SunHarmonic}.
\end{theorem}
\begin{proof}
Take $p>7$, $g_r=\binom{2r}{r}^3$, $f(x)=21x+8$ and
$G=(T_1-p)f$. The derivative of $f(px+r)$ is $21p$. Thus
\[
 G'(0)=p\sum_{r=0}^{p-1}g_r
       \big(6f(r)(H_{2r}-H_r)+21\big)-21p.
\]
The summand at $r=0$ cancels $-21p$. Dividing by $3p$ now gives the
left side of \eqref{eq:weighted-harmonic-one}.

Write $h_p=H_{p-1}/p^2$. The proof of Theorem~\ref{th:all-multipliers}
gives $Q(x)=pxR(x)$ and $R\equiv6h_p\pmod{p^2\A}$. Hence by
\eqref{eq:qdef} and \ref{F:kernel},
\[
 G=p^4K_1[xD_0R],\qquad D_0R\equiv6h_p\pmod{p^2\A}.
\]
Both $K_1$ and extraction of the linear coefficient preserve
$p^2\A$-divisibility. Since
\[
 K_1[x]=x^4-64(x+\tfrac12)^3(x+1),\qquad
 (K_1[x])'(0)=-64(3/4+1/8)=-56,
\]
we obtain $G'(0)/(3p)\equiv(p^3/3)6h_p(-56)=-112pH_{p-1}\pmod{p^5}$.
At $p=7$ the six summands in order reduce modulo $16807$ to
$288,14112,11423,14994,3528,10878$. Their sum reduces to $4802$,
as does $-112\cdot7\cdot49/20$ since $H_6=49/20$.
\end{proof}

\paragraph{The quartic harmonic sum.}
Take $w=1/81$, $g_r=(4r)!/(r!)^4$, $f(x)=35x+8$ and
$S(p)=\sum_{r=0}^{p-1}g_rw^rf(r)$. Put $\delta_p=3^{p-1}-1=pq_p(3)$ and
\[
 J_p=\sum_{r=1}^{p-1}g_rw^r\big(4(35r+8)(H_{4r}-H_r)+35\big).
\]
For $p>7$ denote by $Q_{81}$ the series in \eqref{eq:qdef}. We claim
\begin{equation}\label{eq:quartic-harmonic}
 J_p\equiv32\delta_p-16\delta_p^2-\frac{176}{81}p^2 Q_{81}(0)\pmod{p^3}.
\end{equation}
Let $\omega$ be the Teichm\"uller lift of $\bar w$,
$\Lambda=\log(w/\omega)$ and $G=(T_\omega-p)\widetilde f$, with
$\widetilde f(x)=e^{\Lambda x}f(x)$. Since
$\omega^re^{\Lambda r}=w^r$, the derivative of the $r$-th summand of
$T_\omega\widetilde f$ at zero equals
\[
 p g_r w^r\big(4f(r)(H_{4r}-H_r)+35+\Lambda f(r)\big).
\]
The derivative of $p\widetilde f$ at zero is $p(35+8\Lambda)$.
Consequently
\[
 G'(0)/p=J_p+35+\Lambda S(p)-(35+8\Lambda)
        =J_p+\Lambda(S(p)-8).
\]
Now $(p-1)\Lambda=\log(w^{p-1})=-4\log(1+\delta_p)$.
Theorem~\ref{th:onestep} at $a=m=0$ gives $S(p)\equiv8p\pmod{p^3}$.
As $\Lambda,\delta_p\in p\Z_p$, the logarithmic contribution is
\[
 -\Lambda(S(p)-8)\equiv-8(p-1)\Lambda
 =32\log(1+\delta_p)\equiv32\delta_p-16\delta_p^2\pmod{p^3}.
\]
Indeed $v_p(\delta_p^j/j)\ge j-v_p(j)\ge3$ for $j\ge3$ and $p>7$.

Put $U=D_0Q_{81}$ and
$\mathcal H(x)=(x+1/2)(x+1/4)(x+3/4)$. By \ref{F:kernel} and the
proof of Theorem~\ref{conj:digit}, $U\equiv Q_{81}(0)\pmod{p\A}$.
In particular $U'(1)\in p\Z_p$. Differentiating \eqref{eq:qdef} gives
\begin{align*}
 G'(0)/p&=-256p^2\omega
       \big(\mathcal H'(0)U(1)+\mathcal H(0)U'(1)\big)\\
 &\equiv-\frac{256}{81}p^2
      \left(\frac3{16}+\frac38+\frac18\right)Q_{81}(0)
 =-\frac{176}{81}p^2 Q_{81}(0)\pmod{p^3}.
\end{align*}
This proves \eqref{eq:quartic-harmonic}. Evaluating \eqref{eq:qdef}
at zero also gives
\[
 \frac{S(p)-8p}{p^3}\equiv-\frac{256}{81}\frac3{32}Q_{81}(0)
 =-\frac8{27}Q_{81}(0)\pmod p .
\]
Thus for $p>7$ other than $11$ the
harmonic prediction is equivalent to $S(p)\equiv8p\pmod{p^4}$.
At $11$ the coefficient $176$ already vanishes modulo $p$.
Theorem~\ref{th:exact81} gives $Q_{81}(0)=0$ throughout $p>7$.

For $p=5$ the summands of $J_p$ reduce to $27,98,85,75$ modulo $125$,
and for $p=7$ to $19,6,150,231,56,98$ modulo $343$. Their sums are
$35$ and $217$ in these rings. Substituting $\delta_5=80$ and $\delta_7=728$
in $32\delta_p-16\delta_p^2$ gives the same residues. This proves
\cite[Eq.~(76)]{SunHarmonic} for every prime $p>3$.

\section{Quartic errors at individual offsets}\label{sec:offsets}
The first error digit factors into a scalar depending on the weight and
a cubic depending on the offset. We compute the scalar over the prime
field and count the primes at which the cubic has a simple root.
A vanishing scalar can give extra precision even when the cubic has no root.

\subsection{The quartic error in characteristic \texorpdfstring{$p$}{p} and families of offsets}
Z.-W. Sun \cite[Conjecture~1.1, Eq.~(1.4)]{EulerSun} formulated the
base-$648$ Euler congruence with coefficient $-5/3$ for every prime $p>3$,
including $149$. The affine clause of Z.-H. Sun
\cite[Conjecture~2.6]{Sun} prints $-745/447$ and excludes $149$.
Cancelling $149$ in $-5\cdot149/(3\cdot149)$ gives the first coefficient.

Take $p>7$ and $(\beta,f)=(81,35x+8)$ or $(648,7x+1)$.
Write $g_r=(4r)!/(r!)^4$, $w=1/\beta$, $z=256w$ and
$\mathcal H(x)=(x+1/2)(x+1/4)(x+3/4)$. Both rows are regular since
$1-z$ is $-175/81$ or $49/81$, respectively. The eigenvalue is $p\chi$,
where $\chi=1$ or $(-1)^{(p-1)/2}$, respectively, by
Theorem~\ref{th:onestep} and \cite[Section~9.9]{SDT}.
Write $\omega$ for the Teichm\"uller lift of $\bar w$ and $Q_\beta$
for \eqref{eq:qdef}. The proof of Theorem~\ref{conj:digit} shows that
the reduction of $Q_\beta$ is the constant
$\bar q_\beta=Q_\beta(0)\bmod p\in\F_p$. An overline denotes reduction
modulo $p$ throughout this section.

\begin{proposition}[A finite-field formula for the first error digit]\label{prop:quarticjet}
Write $f(x)=\lambda_1 x+\lambda_0$ and let
$\ell=(\beta^{p-1}-1)/p\bmod p$. Define
\[
 \mathcal L^{\rm dig}_r(t)=\frac{\prod_{i=1}^{4r}(4t+i)}{\prod_{i=1}^r(t+i)^4},
 \qquad
 \mathcal J_\beta(t)=\sum_{r=0}^{p-1}\bar w^r f(r+t)\mathcal L^{\rm dig}_r(t)
       \quad\text{in }\F_p(t).
\]
For $0\le r<p$ the denominators are nonzero at zero.
In $\F_p[t]/(t^4)$ one has
\[
 \mathcal J_\beta(t)=\chi\lambda_1
       \left(t+\ell t^2+\tfrac12\ell^2t^3\right)
       +(1-\bar z)\bar q_\beta t^3.
\]
In particular, with $\ell$ evaluated at the indicated base,
\[
 [t^3]\mathcal J_{648}(t)=\tfrac72\chi\ell^2+
                  45(1-32/81)E_{p-3},\qquad
 [t^3]\mathcal J_{81}(t)=\tfrac{35}2\ell^2.
\]
\end{proposition}
\begin{proof}
Use $\Q_p[t]/(t^4)$ first. Substitution of $x=t/p$ in \eqref{eq:qdef}
requires just the first four coefficients, so no analytic continuation is
involved. In this calculation use the same product defining
$\mathcal L^{\rm dig}_r$ over $\Q_p$. The factorial decomposition in
Section~\ref{sec:derivatives-new} gives
$\Phi_r(t/p)=\Phi_0(t/p)\mathcal L^{\rm dig}_r(t)$.
The denominator has constant coefficient $(r!)^4$, a unit for $r<p$.
By \ref{F:odd} and \ref{F:kernel},
$\Phi_0(t/p)=1+(\kappa_4/p^3)t^3$ in this quotient, with
$\kappa_4/p^3\in\Z_p$.

Put $\Lambda=\log(w/\omega)\in p\Z_p$. The remaining factor in the
$r$-th summand is $\omega^r\exp(\Lambda(t+r))f(t+r)$.
Its reduction is $\bar w^r f(t+r)$ since $2$ and $6$ are units.
At $x=0$, \eqref{eq:qdef} gives
$\sum_{r<p}w^r g_r f(r)\equiv p\chi f(0)\equiv0\pmod p$.
Hence $\mathcal J_\beta(0)=0$, so multiplication by
$1+(\kappa_4/p^3)t^3$ leaves $\mathcal J_\beta(t)$ unchanged
modulo $(p,t^4)$.

For the subtracted term,
\[
 p\chi\,\widetilde f(t/p)
       =\chi(p\lambda_0+\lambda_1 t)\exp((\Lambda/p)t).
\]
Writing $b=(\beta^{p-1}-1)/p$ gives
$(p-1)\Lambda=-\log(1+pb)\equiv-pb\pmod{p^2}$ and
$\Lambda/p\equiv b\equiv\ell\pmod p$.
The surviving term is therefore
$\chi\lambda_1t(1+\ell t+\ell^2t^2/2)$.
On the right of \eqref{eq:qdef} the degree-$j$ coefficient becomes
$p^{3-j}[x^j]K_\omega[D_0Q_\beta]$. It vanishes modulo $p$ for $j<3$.
For $j=3$ the reduction is the coefficient of $x^3$ in
$\bar q_\beta(x^3-\bar z\mathcal H(x))$, namely
$(1-\bar z)\bar q_\beta$. Adding the subtracted term proves the formula.

For $\beta=648$ set $W(p)=\sum_{r=0}^{p-1}g_r(7r+1)/648^r$.
Equation~\eqref{eq:obstruction-zero} at $a=0$ and
Corollary~\ref{cor:euler-all-primes} give
\[
 -\frac1{27}\bar q_{648}
 =-\frac{256}{648}\frac3{32}\bar q_{648}
 \equiv\frac{W(p)-\chi p}{p^3}
 \equiv-\frac53 E_{p-3}\pmod p.
\]
Thus $\bar q_{648}=45E_{p-3}$ in $\F_p$. For $\beta=81$,
Theorem~\ref{th:exact81} gives $\bar q_{81}=0$. In both cases
$1-\bar z\ne0$, so the cubic coefficient recovers the scalar uniquely.
\end{proof}

The finite-field formula also satisfies an exact difference equation.
Extend $\mathcal L^{\rm dig}_r$ by its product to every integer $r\ge0$ in
$\F_p(t)$. Multiplication by $\mathcal L^{\rm dig}_1(t)$ restores the four
numerator factors and the single fourth power omitted by the shift in
$\mathcal L^{\rm dig}_r(t+1)$, giving
$\mathcal L^{\rm dig}_1(t)\mathcal L^{\rm dig}_r(t+1)=\mathcal L^{\rm dig}_{r+1}(t)$.
The numerator of $\mathcal L^{\rm dig}_p$ consists of four complete residue
systems. Since $\prod_{j=1}^{p}(Y+j)=Y^p-Y$ in $\F_p[Y]$,
\[
 \mathcal L^{\rm dig}_p(t)=\frac{((4t)^p-4t)^4}{(t^p-t)^4}
                =4^4=256.
\]
Subtracting the shifted sum cancels the indices $1,\ldots,p-1$ and leaves
\[
 \mathcal J_\beta(t)-\bar w\mathcal L^{\rm dig}_1(t)\mathcal J_\beta(t+1)
 = f(t)-\bar w^p\mathcal L^{\rm dig}_p(t)f(t+p)=(1-\bar z)f(t).
\]
If two rational functions solve this equation, their difference $Y(t)$
satisfies $Y(t)=\bar w^p\mathcal L^{\rm dig}_p(t)Y(t+p)=\bar zY(t)$ by $p$
successive shifts. Regularity forces $Y=0$.

\begin{corollary}[High precision in classes of offsets]\label{cor:quarticclasses}
Set $\mathsf C_{\beta,p}(x)=K_\omega[D_0](x)$ and let $\mu$ be a simple
zero of $\overline{\mathsf C}_{\beta,p}$ in $\F_p$. There is a unique
lift $\widehat\mu\in\Z_p$ of $\mu$ satisfying
$\mathsf C_{\beta,p}(\widehat\mu)=0$. For every $a\ge0$ and every
nonnegative integer $m\equiv\widehat\mu\pmod{p^{a+1}}$ one has
\[
   B_{a+1}(m)\equiv\chi B_a(m)\pmod{p^{3a+3}} .
\]
For each of the two quartic parameters the primes for which
$\overline{\mathsf C}_{\beta,p}$ has a simple zero have natural density
$2/3$ among primes. The joint simple-zero condition has density $4/9$.
The zeros for the two parameters may differ.
\end{corollary}
\begin{proof}
All nonconstant coefficients of $Q_\beta$ lie in $p\Z_p$.
Each term of degree $j\ge1$ in $Q_\beta(p^ax)$ thus belongs to
$p^{1+aj}\A\subseteq p^{a+1}\A$. By \eqref{eq:obstruction},
\[
 \frac{B_{a+1}(m)-\chi B_a(m)}{p^{2a+2}}
     \equiv Q_\beta(0)\mathsf C_{\beta,p}(m)\pmod{p^{a+1}},
\]
because $K_\omega$ and multiplication by $D_0$ preserve this ideal.
Write $C=\mathsf C_{\beta,p}$ for the lifting argument.
Start with an integer $x_1$ representing $\mu$. If $p^n\mid C(x_n)$
with $n\ge1$, expansion of each monomial in the restricted series gives
\[
 C(x_n+p^nt)\equiv C(x_n)+p^ntC'(x_n)\pmod{p^{n+1}},
\]
since the remaining terms are multiples of $p^{2n}$.
As $C'(x_n)\equiv C'(x_1)\ne0\bmod p$, the unique next digit is
$t\equiv-(C(x_n)/p^n)/C'(x_n)\bmod p$.
The compatible lifts $x_{n+1}=x_n+p^nt$ converge in $\Z_p$ to a zero
by continuity. Uniqueness at every step gives uniqueness of the limit.
For $m\equiv\widehat\mu\bmod p^{a+1}$ every monomial takes congruent
values, so $C(m)\equiv0\bmod p^{a+1}$. The total exponent is
$2a+2+a+1=3a+3$. No division by the residue of $g_m$ occurs.

To count the primes, expand
$\mathcal H(x)=x^3+(3/2)x^2+(11/16)x+3/32$.
Since $D_0\equiv1\bmod p$, the reduction of
$\mathsf C_{\beta,p}$ is $x^3-\bar z\mathcal H(x)$. Multiplying this by
$81$ for $\beta=648$ and by $-81$ for $\beta=81$ gives the reductions of
\[
 P_{648}=49x^3-48x^2-22x-3,\qquad
 P_{81}=175x^3+384x^2+176x+24 .
\]
The values on $0,1,\dots,4$ of the first modulo $5$, and on
$0,1,\dots,12$ of the second modulo $13$, are respectively
\[
 (2,1,3,2,2),\qquad (11,5,10,10,2,9,2,4,12,10,8,3,5).
\]
Both reductions have degree three and no linear factor. Gauss's lemma
therefore gives irreducibility over $\Q$. For the cubic
$Ax^3+Bx^2+Cx+D$, write
\[
 \operatorname{disc}(A,B,C,D)
 =B^2C^2-4AC^3-4B^3D-27A^2D^2+18ABCD.
\]
The discriminants $\Delta_\beta$ of the two polynomials are
\begin{align*}
 \Delta_{648}&=\operatorname{disc}(49,-48,-22,-3)
     =-1502579=-13^2\cdot17\cdot523,\\
 \Delta_{81}&=\operatorname{disc}(175,384,176,24)
     =-51393728=-2^6\cdot803027 .
\end{align*}
Irreducibility gives a transitive subgroup of $S_3$, hence a subgroup
of order divisible by three. The product of the three differences of
the roots, multiplied by the square of the leading coefficient, is a
square root of the discriminant and transforms by the sign character.
Negativity excludes a rational square root. Thus the subgroup contains
an odd permutation and has order six.

Away from the primes dividing the leading coefficient or discriminant,
the roots reduce to three distinct elements of $\overline{\F}_p$.
At an unramified prime the action of Frobenius on them is $y\mapsto y^p$,
whose fixed elements are precisely in $\F_p$. Omitting the finitely many
excluded primes does not change natural density. In $S_3$ the identity
fixes three letters, each of the three transpositions fixes one, and
the two three-cycles fix none. Chebotarev's density theorem
\cite[Theorem~1]{ChebSerre} gives densities $1/6$, $3/6$ and $2/6$,
respectively, hence $2/3$ for at least one simple root.

The two splitting fields have distinct quadratic subfields
$\Q(\sqrt{\Delta_\beta})$, since $17$ has odd valuation only in
$\Delta_{648}$. Their intersection is Galois over $\Q$. The only proper
normal subgroups of $S_3$ are $1$ and $A_3$, so a nontrivial
intersection would contain the quadratic subfield of each, contradicting
uniqueness of that subfield in an $S_3$-extension.
The compositum therefore has group $S_3\times S_3$.
There are $4\cdot4$ pairs with both coordinates fixing a letter, out
of $6\cdot6$ pairs, giving the asserted density $4/9$.
\end{proof}
These densities measure the simple-root criterion.
Indeed $\mathsf C_{\beta,p}(0)=-24\omega D_0(1)$ is a unit, so the
criterion never produces offset zero. At base $81$ the scalar vanishes
by Theorem~\ref{th:exact81}, giving the same precision at \emph{every}
offset and every $p>7$, even in the absence of a simple root.

For a numerical example in base $648$, take $p=11$. Here
$648\equiv-1\pmod{11}$, so $\omega=-1$. Modulo $11^3$ we may replace
$D_0$ by $1$, giving the polynomial
$F(x)=x^3+8(2x+1)(4x+1)(4x+3)$.
One has $F(4)\equiv88\pmod{121}$, $F'(4)\equiv8\pmod{11}$ and
$F(114)\equiv968\pmod{1331}$. The successive digits of the lift after
$4$ are both $-8/8\equiv10\bmod11$, giving $4+10\cdot11=114$ and
$114+10\cdot121=1324$. At $(a,m)=(0,4),(1,114),(2,1324)$ the
valuations of $g_m$ from
$\sum_{j\ge1}(\lfloor4m/p^j\rfloor-4\lfloor m/p^j\rfloor)$
are $1,4,7$. The raw differences $I_{a+1,m}-\chi pI_{a,m}$ have
valuations $5,12,19$ by direct summation modulo $11^6,11^{13},11^{20}$,
respectively. Subtracting $a+1+v_p(g_m)$ gives $3,6,9$ for the
normalized differences, attaining the bound at all three lifts.

We next determine the exact offset-zero valuation at every height
for the primes $11\le p\le997$ in base $648$. For the calculation in
Proposition~\ref{prop:quarticjet} start at $\mathcal L^{\rm dig}_0=1$ and use
\[
 \mathcal L^{\rm dig}_{r+1}(t)=\mathcal L^{\rm dig}_r(t)
         \frac{\prod_{j=1}^4(4t+4r+j)}{(t+r+1)^4}
              \qquad(0\le r\le p-2).
\]
Writing $s=(r+1)^{-1}$ in $\F_p$, the reciprocal denominator is
$s^4(1-4st+10s^2t^2-20s^3t^3)$ modulo $t^4$.
This procedure never divides by a numerator factor that vanishes at
zero. The calculation gives $\bar q_{648}=0$ precisely at $149,241$
in that interval. The complete sums at those primes reduce to $p$
modulo $p^4$, and both $E_{146}\bmod149$ and $E_{238}\bmod241$ vanish.
For an independent computation of the Euler residue use
\[
 \sum_{j=0}^{p-1}(-1)^j e^{(2j+1)t}
   =\frac{1+e^{2pt}}{e^{-t}+e^t}.
\]
Through degree $p-3$ the factorial denominators are units and the
numerator reduces to $2$. Equating coefficients after multiplying by
$(p-3)!$ yields $E_{p-3}\equiv\sum_{j=0}^{p-1}(-1)^j(2j+1)^{p-3}\pmod p$.
At either exceptional prime the constant reduction of $Q_{648}$ is
zero, so \eqref{eq:obstruction} gives at least one extra digit at all
heights and offsets.

To test sharpness put $\mathfrak W_j=I_{j,0}$, so $\mathfrak W_0=1$, and write
$c_{648,p}=-24\omega D_0(1)$ and $Q=Q_{648}$. By
\eqref{eq:obstruction-zero} and $B_a(0)=\mathfrak W_a/p^a$,
\[
 \frac{\mathfrak W_{a+1}-\chi p \mathfrak W_a}{p^{3a+3}}=c_{648,p} Q(p^a).
\]
Since $D_0(1)\equiv1\pmod{p^3}$ and
$w^p=\omega(w/\omega)^p\equiv\omega\pmod{p^2}$, one may use
$c_{648,p}\equiv-24w^p\pmod{p^2}$. The difference
$Q(p)-Q(0)$ belongs to $p^2\Z_p$, so
\[
 Q(1)=\frac{\mathfrak W_1-\chi p}{p^3c_{648,p}},\qquad
 Q(0)\equiv\frac{\mathfrak W_2-\chi p\,\mathfrak W_1}{p^6c_{648,p}}\pmod{p^2}.
\]
The middle two columns below are modulo $p^8$ and the last two modulo $p$.
\[
\begin{array}{c|r|r|r|r|r}
p&c_{648,p}\bmod p^2&\mathfrak W_1&\mathfrak W_2&Q(0)/p&Q(1)/p\\\hline
149&9547&59811597472663502&4853634779273611&140&143\\
241&53859&10499939623592471008&2365562743979928188&62&55
\end{array}
\]
To obtain the entries, start with $s_0=1$ and form $s_k=g_k/648^k$ by
\[
 \frac{s_{k+1}}{s_k}
 =\frac{(4k+1)(4k+2)(4k+3)(4k+4)}{648(k+1)^4}
 =\frac{8(2k+1)(4k+1)(4k+3)}{648(k+1)^3}.
\]
Remove the powers of $p$ from numerator and denominator at every step,
add the difference of their exponents to $v_p(s_k)$ and multiply the
unit part by the resulting unit ratio modulo $p^8$. Restore the power
of $p$ only when adding $(7k+1)s_k$. Stopping at $k=p-1,p^2-1$
gives $\mathfrak W_1,\mathfrak W_2$, respectively. The same recurrence at the two endpoints
of a block gives the preceding example at $11$.

At $a=0$ the nonzero last column gives $v_p(Q(1))=1$. For $a\ge1$,
$Q(p^a)\equiv Q(0)\bmod p^2$ and the penultimate column is nonzero.
Since $c_{648,p}$ is a unit, the valuation of
$B_{a+1}(0)-\chi B_a(0)$ is exactly $2a+3$ at $149,241$ for all $a\ge0$.
At each other prime in the interval $\bar q_{648}\ne0$, so the valuation
is exactly $2a+2$ at every height. The finite-field recurrence, direct
block sums and two-height table are reproduced by checks~29, 30 and~31, respectively, in~\cite{Certificates}.

\paragraph{The same offset criterion for the remaining discriminant-$-7$ parameters.}
The lifting argument of Corollary~\ref{cor:quarticclasses} uses only
\eqref{eq:obstruction} and the constant reduction of $Q$. It therefore
applies to each affine eigenweight satisfying Proposition~\ref{prop:regular}
with the appropriate eigenvalue $p\chi$, replacing the cubic by
\[
 x^3-z\mathcal H_d(x),\qquad
 \mathcal H_d(x)=(x+1/2)(x+1/d)(x+1-1/d),\qquad z=N/\beta .
\]
At base $4096$, $d=2$ and $z=1/64$. At $x=1/6$ the two terms are both
$1/216$, and the derivative is $3/36-(3/64)(4/9)=1/16$.
Thus a lift exists at every $p>7$. At base $1$ we have $d=2$ and $z=64$.
At $x=-2/3$ the two terms are both $-8/27$ and the derivative is
$3(4/9)-192/36=-4$. Here Theorem~\ref{conj:digit} already gives the
precision at all offsets.

At bases $-3969,-3375$ the weights are $65x+8,63x+8$, with signs
$\leg{p}{7},\leg{-15}{p}$, respectively, by
\cite[Theorem~D and Sections~8.3, 9.6]{SDT}.
For $p>7$ the first parameter requires $p\ne13$ for regularity since
$1-z=4225/3969$, while the second has $1-z=189/125$.
Substitution gives
\begin{align*}
 P_{-3969}(x)&=3969x^3+256\mathcal H_4(x)
             =4225x^3+384x^2+176x+24,\\
 P_{-3375}(x)&=1125x^3+576\mathcal H_6(x)
             =1701x^3+864x^2+368x+40 .
\end{align*}
Here $\mathcal H_6(x)=x^3+(3/2)x^2+(23/36)x+5/72$.
For the first polynomial modulo $17$ and the second modulo $37$,
let $R_{17},R_{37}$ be the remainders of $x^{17}-x,x^{37}-x$,
respectively. Reducing powers by $Ax^3=-Bx^2-Cx-D$ gives
\[
 R_{17}=-7x^2-8x+8,\qquad R_{37}=-5x^2+2x-5 .
\]
Coprimality is certified by the following identities in the indicated fields.
\begin{align*}
 (4x^2+3x-3)R_{17}+(5x+6)P_{-3969}&=1\quad\text{in }\F_{17}[x],\\
 9x^2 R_{37}-(8x+12)P_{-3375}&=1\quad\text{in }\F_{37}[x].
\end{align*}
Since $x^p-x$ contains every monic linear factor over $\F_p$ and both
cubics retain degree three, these are irreducibility certificates.
The discriminant formula above gives
\begin{align*}
 \Delta_{-3969}&=\operatorname{disc}(4225,384,176,24)
      =-247261838528=-2^6\cdot107\cdot36107161,\\
 \Delta_{-3375}&=\operatorname{disc}(1701,864,368,40)
      =-76779244224=-2^6\cdot3^5\cdot109\cdot45293 .
\end{align*}
The same sign and transitivity argument gives group $S_3$ for each
splitting field. Thus the density of the simple-root criterion is
$2/3$ for each of these two parameters as well.

In fact the four simple-root criteria at $648,81,-3969,-3375$ hold
simultaneously with density $16/81$. To see independence, the valuations
at $17,107,109$ of the four discriminants are
\[
\begin{array}{c|rrrr}
 &648&81&-3969&-3375\\\hline
 v_{17}&1&0&0&0\\
 v_{107}&0&0&1&0\\
 v_{109}&0&0&0&1
\end{array}
\]
by the displayed factorizations. Thus no product of distinct
discriminants involving $\Delta_{648}$, $\Delta_{-3969}$ or
$\Delta_{-3375}$ can be a square. The remaining nonempty product
is $\Delta_{81}<0$.

For the field argument suppose the compositum of the first $j$
splitting fields has group $S_3^j$. A nontrivial intersection with
the next splitting field would be Galois and would contain its quadratic
subfield, by the normal-subgroup argument above. Every homomorphism
$S_3^j\to\{\pm1\}$ is a product of its restrictions to the factors,
each trivial or the sign. The quadratic subfields of the compositum
are therefore generated by square roots of products of nonempty subsets
of the first $j$ discriminants. Equality with the next quadratic field
would force the corresponding product times the next discriminant to be
a square. This contradicts independence. The intersection is trivial,
so the compositum has degree multiplied by six and group $S_3^{j+1}$.
Induction from $j=1$ gives $S_3^4$. Chebotarev now counts $4^4$ admissible
tuples among $6^4$. At each such prime the lifting argument supplies
precision $p^{3a+3}$ for each of the four weights at every height,
with a possibly different class for each weight.

\paragraph{Computational range.}
The archive~\cite{Certificates} records a CUDA calculation of the complete Bernoulli
residue in base $81$ modulo $p^5$ and the Euler residue in base $648$
modulo $p^4$ for all $781$ primes $5\le p\le6000$. A separate CPU
recurrence reproduced all $1562$ residues. The recorded reconstructions
of $Q_{648}(0)=45Q_{-8}(0)$ agree modulo $p^h$ for $h=36,24,18$ at
$p=11,13,17$, respectively, and $h=12$ at $19,23,29,31,149,241$.

A second calculation in base $81$ tested
\[
 S(p)\equiv8p+\frac{416}{27}p^4\mathcal B_{p-3}\pmod{p^5},
 \qquad d_p\equiv8q_p(3)\pmod p ,
\]
where $d_p=(V_{81}(p)-8p)/p^2$ and $q_p(3)=(3^{p-1}-1)/p$.
The range comprised every prime $5\le p\le100000$ and the additional
prime $2124679$, giving $9591$ distinct prime rows and $19182$ matching
residues. Separate CPU code checked coverage and row arithmetic, and
recomputed both factorial sums and the harmonic expression for the
Bernoulli number at $303$ stratified primes. Only $16843$ and $2124679$
have $\mathcal B_{p-3}\equiv0\bmod p$ in this calculation.
Checks~38, 39 and~41 in~\cite{Certificates} reproduce the CPU comparisons for the two tables and the nine trace values.

The two tests have consequences at higher levels.
For the half sum, $d_p$ vanishes modulo $p$ only at $11$ in this range.
For each of the other $9590$ primes, Theorem~\ref{th:sharp-half-tower}
therefore gives valuation $a+1+v_p(D_M)$ for both the step and the
difference from the limit at every $a\ge0$ and every positive odd $M$,
where $D_M=M(2M-1)g_{(M-1)/2}$. At $11$ the corresponding valuations
are given by Corollary~\ref{cor:half-eleven} and
Proposition~\ref{prop:half-limit-root}.

For the full sum, the following formula holds for every prime $p>3$
and all $a,m\ge0$ in base $81$.
\[
 \frac{B_{a+1}(m)-B_a(m)}{p^{3a+3}}
 \equiv -52\mathcal B_{p-3}
 \left[m^4-\frac{256}{81}(m+1)(m+\tfrac12)(m+\tfrac14)(m+\tfrac34)\right]\pmod p .
\]
For $p>7$, Theorems~\ref{th:exact81} and~\ref{th:height-jets} give
$Q_{81}(x)=pxR(x)$ with $R\in\A$ and $R\equiv R(0)\pmod{p\A}$.
Indeed the constant term of $Q_{81}$ vanishes, its linear coefficient
is divisible by $p$, and all higher coefficients are divisible by $p^2$.
Equation~\eqref{eq:obstruction} then gives
\begin{align*}
 \frac{B_{a+1}(m)-B_a(m)}{p^{3a+3}}
     &=K_\omega[D_0(x)xR(p^ax)](m)\\
     &\equiv R(0)\big(m^4-(256/81)(m+1)\mathcal H(m)\big)\pmod p .
\end{align*}
At $a=m=0$ the left side is $(S(p)-8p)/p^4$. By
Theorem~\ref{th:quartic-complete-wz-five},
\[
 -\frac8{27}R(0)\equiv\frac{416}{27}\mathcal B_{p-3}\pmod p ,
 \qquad R(0)\equiv-52\mathcal B_{p-3}\pmod p .
\]
This proves the formula at regular primes. At $5,7$ the offset identity
of Section~\ref{sec:exceptional-bernoulli-digits} has upper term
$(256/81)(m+1)\mathcal H(m)U(p^a(m+1))$ and lower term
$m^4U(p^am)$ modulo $p$. The two quartic polynomials $U$ there reduce
to the constants $82\bmod5$ and $149\bmod7$, respectively.
These equal $52\mathcal B_2\bmod5$ and $52\mathcal B_4\bmod7$ since
$\mathcal B_2=1/6$ and $\mathcal B_4=-1/30$. Subtracting the lower
term from the upper one gives the stated sign and coefficient.

\appendix
\section{A fourth Taylor coefficient over the prime field}\label{app:transformations}
The aim is to read the normalized prefix defect from a rational function
over $\F_p$. The interpolation formula below will also control its derivative
in Appendix~\ref{sec:two-height-one-tests} and its values at negative
integers in Appendix~\ref{sec:reflection-and-trace}. We use $[t^j]$ for
the coefficient of $t^j$ in an expansion at zero. Throughout these three
appendices $g_k=(4k)!/(k!)^4$, and $S(n)$ denotes
$\sum_{0\le k<n}(35k+8)g_k/81^k$ for integers $n\ge0$.

\label{sec:pure-field-quartic}
Fix a prime $p>7$. Write $w=81^{-1}$ and $z=256w$ in $\mathbb F_p$.
For $0\le r<p$, put
\[
 \mathcal L^{\rm dig}_r(t)=\frac{\prod_{i=1}^{4r}(4t+i)}
                   {\prod_{i=1}^r(t+i)^4},\qquad
 \mathcal J_{81}(t)=\sum_{r=0}^{p-1}w^r(35(r+t)+8)\mathcal L^{\rm dig}_r(t)
 \quad\text{in }\mathbb F_p(t).
\]
The empty product is one. Every denominator is a unit at zero. Set
$h=\lfloor p/2\rfloor$, $b=\lfloor p/3\rfloor$ and
$H_b=\sum_{i=1}^{b}i^{-1}$, $H_h^{(3)}=\sum_{i=1}^{h}i^{-3}$ in $\mathbb F_p$.
We use the Bernoulli polynomials specified by
$\sum_{i\ge0}\mathcal B_i(y)X^i/i!=Xe^{yX}/(e^X-1)$, with
$\mathcal B_i=\mathcal B_i(0)$. Write $B=\mathcal B_{p-3}\bmod p$ and
$\ell=(81^{p-1}-1)/p\bmod p$. As in Proposition~\ref{prop:equiv-mult},
let $Q=Q_{81}$ be the series of \eqref{eq:qdef} for $35x+8$, and put
$c_p=Q'(0)/p\bmod p$.
\begin{proposition}\label{prop:quartic-field-four}
For every prime $p>7$ one has the unconditional identity
\[
 (1-z)c_p=[t^4]\mathcal J_{81}(t)-\frac{35}{6}\ell^3-\frac{700}{3}B
 \quad\text{in }\mathbb F_p.
\]
Consequently Sun's base-$81$ Bernoulli congruence for every positive
multiplier at this prime is equivalent to the following identity entirely
in the prime field:
\[
 81[t^4]\mathcal J_{81}(t)+8960H_b^3+14000H_h^{(3)}=0.
\]
\end{proposition}
\begin{proof}
Write $\widetilde f(x)=\exp(\Lambda x)(35x+8)$ for
$\Lambda=\log((1/81)/\omega)$, with $\omega$ the Teichm\"uller lift
of $w$. From $(p-1)\Lambda=-\log(81^{p-1})$ we have
$\Lambda/p\equiv\ell\pmod p$. Use $G=(T_\omega-p)\widetilde f$ and
the digit identity $G=p^3K_\omega[D_0Q]$.  Here
$K_\omega V=x^3V-256\omega(x+1/4)(x+1/2)(x+3/4)V(x+1)$.
Theorem~\ref{th:exact81} gives $Q(0)=0$. The coefficient bounds of
Theorem~\ref{th:height-jets} yield
$Q(x)\equiv pc_px\pmod{p^2}$ coefficientwise, where any
lift of $c_p$ may be taken. Since $D_0\equiv1\pmod{p}$, we obtain
\[
 [t^4]G(t/p)=p^{-1}[x^4]K_\omega[D_0Q]
        \equiv (1-z)c_p\pmod p.
\]
In this calculation $x=t/p$ denotes formal substitution through degree
four in $\Q_p[[t]]$. It need not carry the unit disc into itself.
More explicitly, $D_0Q=pc_px+p^2W(x)$ for $W\in\A$. Translation by
one preserves $\A$ because the coefficient of $x^i$ in $W(x+1)$ is
the convergent integral sum $\sum_{j\ge i}\binom ji[x^j]W(x)$.
Hence the error after applying $K_\omega$ and dividing the fourth
coefficient by $p$ belongs to $p\Z_p$. The fourth coefficient of
$K_\omega x$ is $1-256\omega$.

For the other side we need the zero digit one order past the calculation
in Proposition~\ref{prop:quarticjet}. Denote that digit by $\Phi_0$.
The product calculation in Proposition~\ref{prop:four-quarters} gives,
for every nonnegative integer $m$,
\[
 \Phi_0(m)\equiv1-\tfrac{20}{3}p^3B m^3\pmod{p^4}.
\]
By the small-precision coefficient bound used in
Theorem~\ref{th:height-jets}, $\Phi_0\bmod p^4$ is represented by
a polynomial of degree at most three. Its evaluations at $0,1,2,3$
determine its coefficients modulo $p^4$ because the Vandermonde
determinant is a $p$-adic unit. This proves in particular
$[x^3]\Phi_0/p^3\equiv-20B/3\pmod p$. For the exact parity assertion, put
$P_0(y)=\prod_{i=1}^{p-1}(1+py/i)$. The change $i\mapsto p-i$ gives
$P_0(-1-y)=P_0(y)$, since $p-1$ is even. On nonnegative integers
$A_0(n)=\sum_{j=0}^{n-1}\log P_0(j)$, extended to $\Z_p$ by its
convergent power-sum series, satisfies
$A_0(x+1)-A_0(x)=\log P_0(x)$. Indeed, replacing $j^s$ by its
power-sum polynomial in the logarithmic series costs at most
$\lfloor\log_p(s+1)\rfloor$ digits, whereas the factor $p^s/s$ has
valuation $s-v_p(s)$. Summing the difference equation from $-n$ to
$-1$ gives $A_0(-n)=-A_0(n)$, hence $A_0$ is odd by continuity.
Separating the multiples of $p$ in the factorials gives
$\log\Phi_0(x)=A_0(4x)-4A_0(x)$. Its linear coefficient is zero.
The exponential therefore has zero coefficients in degrees one, two
and four, since all powers of the logarithm of order at least two
start in degree six. Therefore the
truncation through degree four of $\Phi_0(t/p)$ is integral and
reduces to $1-(20/3)Bt^3$.

The digit product at $x=t/p$ gives
\[
 (T_\omega\widetilde f)(t/p)=
  \Phi_0(t/p)\exp(\Lambda t)
  \sum_{r=0}^{p-1}(1/81)^r(35(r+t)+8)\mathcal L^{\rm dig}_r(t),
\]
where on the right the products defining $\mathcal L^{\rm dig}_r$ are first taken over
$\mathbb Q_p$. The coefficients through degree four of $\exp(\Lambda t)$
reduce to those of $1$. Also $[t]G(t/p)=p^2[x]K_\omega[D_0Q]$
vanishes modulo $p$. Comparing linear terms with
$p\widetilde f(t/p)=(35t+8p)\exp((\Lambda/p)t)$ gives
$[t]\mathcal J_{81}=35$, in agreement with Proposition~\ref{prop:quarticjet}.
Thus the desired coefficient of the transfer is
$[t^4]\mathcal J_{81}-(700/3)B$. For the input term
$p\widetilde f(t/p)=(35t+8p)\exp((\Lambda/p)t)$, the coefficient
is $35\ell^3/6$ modulo $p$. Subtraction proves the first identity.

To remove $\ell$, write $3i=r_i+p e_i$ with $1\le r_i<p$ and
$e_i=\lfloor3i/p\rfloor$ for $1\le i<p$. The $r_i$ permute the
nonzero residues. Dividing the product of all identities by $(p-1)!$
gives $(3^{p-1}-1)/p\equiv\sum_i e_i/r_i
\equiv\frac13\sum_i e_i/i\pmod p$. The middle interval
$b<i<p-b$ has $e_i=1$ and inverse sum zero by $i\mapsto p-i$.
The last interval has $e_i=2$ and inverse sum $-H_b$. Thus
$\ell\equiv4(3^{p-1}-1)/p\equiv-8H_b/3\pmod p$.
For $H_h^{(3)}$ use $i^{-3}=i^{p-4}$ in the prime field and sum powers from
$1$ to $h$. The Bernoulli polynomial formula gives
\[
 H_h^{(3)}=\frac{\mathcal B_{p-3}(1/2)-\mathcal B_{p-3}}{p-3}
    =\frac{2^{4-p}-2}{p-3}B=-2B
    \quad\text{in }\mathbb F_p.
\]
Here the Bernoulli recurrence
$\sum_{i=0}^{j}\binom{j+1}i\mathcal B_i=0$ for $j\ge1$ divides by
$j+1$ to obtain $\mathcal B_j$, so no denominator through index $p-3$
is a multiple of $p$. The identities used above follow by taking
coefficients in the generating function. Subtraction at $y+1,y$ gives
$\mathcal B_d(y+1)-\mathcal B_d(y)=dy^{d-1}$, and adding the series
at $0$ and $1/2$ gives
$\mathcal B_d(1/2)=(2^{1-d}-1)\mathcal B_d$.
Finally $h+1\equiv1/2$ and $2^{4-p}=8$ in $\mathbb F_p$.
By Proposition~\ref{prop:equiv-mult} the Bernoulli prediction is
equivalent to $c_p=-52B$. Since $1-z=-175/81$ is nonzero,
substitution in the first identity gives
$[t^4]\mathcal J_{81}=35\ell^3/6+(28000/81)B$. Inserting the expressions for
$\ell,B$ gives the second assertion.
\end{proof}

The fourth coefficient also has a polynomial description. For
$u\in\{1/4,1/2,3/4\}\subset\mathbb F_p$ denote by $a_u$ its
representative in $\{1,\ldots,p-1\}$ and define
\[
 \mathcal P(t)=\prod_u\prod_{j=1}^{a_u-1}(t+j),\qquad \mathcal F(t)=(35t+8)\mathcal P(t).
\]
The ratios $\mathcal P(t+1)/\mathcal P(t)=\prod_u(t+u)/(t+1)^3$ and
$\mathcal L^{\rm dig}_1(t)=256\mathcal P(t+1)/\mathcal P(t)$ follow by cancelling consecutive factors.
Taking products along $r$ shifts gives
\[
 \mathcal P(t)\mathcal J_{81}(t)=\sum_{r=0}^{p-1}z^r\mathcal F(t+r).
\]
If $\Delta \mathcal F(t)=\mathcal F(t+1)-\mathcal F(t)$, then $\Delta^p=0$ in characteristic $p$.
Indeed the shift $T=1+\Delta$ satisfies $T^p\mathcal F(t)=\mathcal F(t+p)=\mathcal F(t)$,
and $(T-1)^p=T^p-1$ because the intermediate binomial coefficients
vanish. Hence
$(1-zT)\sum_{r=0}^{p-1}z^rT^r=1-z$, while
$1-zT=(1-z)(1-z\Delta/(1-z))$. A finite geometric sum gives
\[
 \mathcal P(t)\mathcal J_{81}(t)=\sum_{j=0}^{p-1}\left(\frac{z}{1-z}\right)^j\Delta^j\mathcal F(t).
\]
Here $\mathcal P(0)\ne0$. Both descriptions compute the same coefficient using
only arithmetic in $\mathbb F_p$. Since $c_p\equiv-52\mathcal B_{p-3}$ by Proposition~\ref{prop:equiv-mult} and Theorem~\ref{th:quartic-complete-wz-five}, the relation with $c_p$ determines this coefficient at every $p>7$.

\begin{corollary}[Finite interpolation at every multiplier]
\label{cor:regular-quartic-prefix-interpolation}
Fix $p>7$ and $s\ge1$. Let $d=s$ when $s\le p-6$ and $d=2s+4$ otherwise. Put
$U_p(n)=(S(pn)-pS(n))/(p^4n^4g_nw^n)$, using $w=1/81$ in
$\mathbb Q_p$ and the notation of Proposition~\ref{prop:equiv-mult}.
For \emph{all} positive integers $n$, including those with
$p\mid ng_n$, the following congruence holds:
\[
 U_p(n)\equiv\sum_{j=0}^{d-1}\binom{n-1}{j}
          \sum_{i=0}^j(-1)^{j-i}\binom ji\,U_p(1+i)\pmod{p^s}.
\]
For all $a\ge0$, $n\equiv n'\pmod{p^a}$ implies
$U_p(n)\equiv U_p(n')\pmod{p^{a+1}}$ for positive $n,n'$. In particular
$U_p(n)\equiv U_p(1)+(n-1)(U_p(2)-U_p(1))\pmod{p^2}$.
\end{corollary}
\begin{proof}
Write $Q(x)=pxR(x)$. By Theorem~\ref{th:height-jets}, the coefficient
of degree $j$ in $R$ is divisible by $p^{\min(j,p-6)}$. For $D_0$ the
same bound follows by the product estimate in that proof. For
$\exp(-\Lambda x)$ the coefficient in degree $j$ has valuation at least
$j-v_p(j!)$. If $j<p$ this is at least $j$, while for $j\ge p$ it is at
least $p-1$ by $v_p(j!)\le(j-1)/(p-1)$. Products preserve the bound
$p^{\min(j,p-6)}$ by the coefficient convolution. The exact identity of
Proposition~\ref{prop:equiv-mult} identifies $U_p(n)$ with the value at
$n$ of $-\exp(-\Lambda x)D_0(x)R(x)$. When $s\le p-6$ all coefficients of degree at least $s$ therefore vanish modulo $p^s$. For arbitrary $s$ apply the coefficient estimate for the prefix certificate in the subsection on the full-multiplier Bernoulli prediction: if $\mathcal W(x)=\exp(-\Lambda x)D_0(x)Q(x)$, then $v_p([x^i]\mathcal W)\ge(i-3)/2$. Since $\mathcal W(0)=0$ and $U_p$ is represented by $-\mathcal W(x)/(px)$, its degree-$j$ coefficient has valuation at least $(j-4)/2$. All coefficients of degree at least $2s+4$ therefore vanish modulo $p^s$.
For the truncation $P_d(x)=\sum_{i<d}([x^i]U_p)x^i$, Pascal's formula gives
$\Delta\binom{x-1}j=\binom{x-1}{j-1}$ for $j\ge1$ and
$\Delta 1=0$. Applying $\Delta^j$ at $1$ therefore extracts precisely
the coefficient of $\binom{x-1}j$ in the Newton expansion. The identity
$\Delta^j=(T-1)^j$ gives this coefficient as
$\sum_{i=0}^j(-1)^{j-i}\binom ji\,P_d(1+i)$.
The expansion holds over $\mathbb Q_p$ for the polynomial obtained by dropping the tail. Its finite differences at one can then be replaced by those of the full series modulo $p^s$. Indeed, each $\binom{n-1}{j}$ is an ordinary integer for the points in question, even when $j!$ is a nonunit. Finally every nonconstant coefficient of $U_p$ is in $p\mathbb Z_p$, by the first bound. The factorization of $n^j-(n')^j$ by $n-n'$ for each $j\ge1$ gives the asserted congruence. This interpolates arbitrarily high digits at all multipliers from finitely many prefix quotients at the indicated prime.
\end{proof}

\paragraph{Sharpness of the uncorrected targets.}
Consider the complete target $S(p)\equiv8p+(416/27)p^4\mathcal B_{p-3}$
modulo $p^5$ and the half target
$V(p)=\sum_{k=0}^{(p-1)/2}(35k+8)g_k/81^k\equiv8p\,3^{p-1}$
modulo $p^3$. Both residues already fail one power further at the
regular prime $p=11$.
Let $c_k=(35k+8)(4k)!/(81^k(k!)^4)$.
Write $\rho_k=(4k)!/(81^k(k!)^4)$, so $\rho_0=1$ and
$\rho_k/\rho_{k-1}=8(2k-1)(4k-3)(4k-1)/(81k^3)$.
In $\mathbb Z/11^6\mathbb Z$, all these denominators for $1\le k<11$ are units.
The following are the consecutive partial sums, reduced after each addition:
\[
\begin{array}{c|rrrrrr}
k&0&1&2&3&4&5\\\hline
\sum_{i=0}^k c_i\bmod 11^6 & 8&1640355&1057155&1026322&479930&521840\\
k&6&7&8&9&10&\\\hline
\sum_{i=0}^k c_i\bmod 11^6 & 633765&1053030&218372&710842&395395 &
\end{array}
\]
Since $\mathcal B_8=-1/30$, substitution gives
$8p+(416/27)p^4\mathcal B_8\equiv1361701\pmod {11^6}$.
The difference divided by $11^5$ is $5\bmod11$.
For the half sum the two residues modulo $11^4$ are $9405$ and $13398$,
and their difference divided by $11^3$ is $8\bmod11$.
Thus an additional digit in either prediction would require a correction.

\paragraph{Independent checks of the prime-field criterion.}
A separate CUDA implementation computed the first five coefficients of each
digit product by polynomial arithmetic modulo $t^5$ in the prime field.
For all 1,225 primes $7<p\le10000$ it gave zero for the last expression in
Proposition~\ref{prop:quartic-field-four}. Independent modular prefix sums
at the 432 primes $100000<p\le105000$ and at $1006003$ satisfied both
the Bernoulli and half-sum predictions. The GPU computed the complete
sum modulo $p^6$ and the half sum modulo $p^4$. For each of these 433 primes
the half-sum residual against $8p3^{p-1}$ was nonzero modulo $p^4$.
The archive~\cite{Certificates} includes the integer kernels, raw residues, coverage checks
and independent factorial recalculations. The half-sum value holds for every $p>7$ by Theorem~\ref{th:quartic-inverse-wz-half}. The complete Bernoulli formula holds for every $p>7$ by Theorem~\ref{th:quartic-complete-wz-five}.

\section{The two base-81 evaluations and an exact harmonic companion}
\label{sec:two-height-one-tests}
Throughout, $p>7$ is prime. Write $g_k=(4k)!/(k!)^4$,
$f(x)=35x+8$, $w=1/81$, and
\[
 S(p)=\sum_{k=0}^{p-1}g_k w^k f(k),\qquad
 V(p)=\sum_{k=0}^{(p-1)/2}g_k w^k f(k).
\]
With $\mathcal B_j$ the Bernoulli numbers in the convention
$\mathcal B_1=-1/2$, the two height-one evaluations are
\begin{align}
 S(p)&\equiv8p+\tfrac{416}{27}p^4\mathcal B_{p-3}\pmod{p^5},
     \label{eq:regular-complete-81-target}\\
 V(p)&\equiv8p3^{p-1}\pmod{p^3}.\label{eq:regular-half-81-target}
\end{align}
Theorem~\ref{th:quartic-complete-wz-five} proves \eqref{eq:regular-complete-81-target} for every $p>7$. Corollary~\ref{cor:quartic-complete-all-heights} gives its all-multiplier form throughout the stated prime range $p>3$. The half-sum congruence \eqref{eq:regular-half-81-target} is proved in Theorem~\ref{th:quartic-inverse-wz-half}. Corollary~\ref{cor:wz-half-all-odd-towers} supplies the two exceptional primes $5,7$ and the exact propagation to all positive heights and all positive odd multipliers.

We derive a second test for the complete evaluation by differentiating
the rational block. The same block identity, specialized at negative
integers, will give the exact reflections in Appendix~\ref{sec:reflection-and-trace}.

\subsection{An exact harmonic companion to the complete sum at base 81}
\label{sec:exact-harmonic-81}
For this subsection fix $p>7$, put $w=1/81$, $g_k=(4k)!/(k!)^4$,
$f(x)=35x+8$ and $S(M)=\sum_{0\le k<M}g_kw^kf(k)$. Set
$L=\log(3^{p-1})$, where the $p$-adic logarithm on $1+p\Z_p$ is defined
by $\log(1+s)=\sum_{i\ge1}(-1)^{i-1}s^i/i$. Let $U_p$ denote the integral
restricted series whose values at positive integers are
\[
 U_p(n)=\frac{S(pn)-pS(n)}{p^4n^4g_nw^n}
\]
as in Proposition~\ref{prop:equiv-mult} and Corollary~\ref{cor:regular-quartic-prefix-interpolation}.
Define $H_j=\sum_{i=1}^j1/i$, $H_0=0$, and recall Sun's harmonic sum from
\eqref{eq:quartic-harmonic},
\[
 J_p=\sum_{k=1}^{p-1}g_kw^k\{4f(k)(H_{4k}-H_k)+35\}.
\]
The following identity uses $U_p'(1)$, the derivative of the analytic extension
of $U_p$ with respect to its argument. The two finite congruences that follow
can be evaluated using ordinary integer prefixes.

\begin{proposition}\label{prop:p5-harmonic-companion}
For every prime $p>7$ one has the exact identity in $\Q_p$
\[
 pJ_p=4L S(p)+\frac{25}{3}\{S(p)-8p\}
                     +\frac{8}{27}p^4 U_p'(1).
\]
Unconditionally this yields
\begin{equation}\label{eq:2prefix-harmonic}
pJ_p\equiv (4L+22/3)S(p)+\frac{27}{560}S(2p)-\frac{179}{3}p
                     \pmod{p^6}.
\end{equation}
For any such prime the full Bernoulli prediction at all multipliers
holds if and only if
\begin{equation}\label{eq:higher-Sun27}
 J_p\equiv 32L+\frac{10400}{81}p^3\mathcal B_{p-3}\pmod{p^4}.
\end{equation}
In particular this equivalence also applies at $p=11,13$.
\end{proposition}
\begin{proof}
For $m\ge0$ introduce the rational function
\[
 \mathcal D(t)=\sum_{r=0}^{p-1}w^r f(r+t)
       \frac{\prod_{i=1}^{4r}(4t+i)}{\prod_{i=1}^r(t+i)^4},
 \qquad \mathcal H(x)=(x+1/4)(x+1/2)(x+3/4).
\]
Each denominator in $\mathcal D(pm)$ is a unit. Splitting the last block into its
$p$ terms gives
\[
 S(p(m+1))-S(pm)=g_mw^{pm}\Phi_0(m)\mathcal D(pm),\qquad
 \Phi_0(m)=g_{pm}/g_m .
\]
Subtract $p(S(m+1)-S(m))$ from the two sides. Taking the difference of the
two prefix defects at $m+1$ and $m$ and dividing by $g_mw^m$ gives
\begin{equation}\label{eq:deformation-prefix-harmonic}
 (w^{p-1})^x\Phi_0(x)\mathcal D(px)
 =p f(x)+p^4\{256w\mathcal H(x)(x+1)U_p(x+1)-x^4U_p(x)\}.
\end{equation}
Indeed, $(m+1)^3g_{m+1}/g_m=256\mathcal H(m)$. At $m=0$ the term with $m^4$ is
zero since $S(0)=0$. This first proves the formula for all integers
$x=m\ge0$. Both sides are restricted series over $\Q_p$: the denominators
$(px+i)^4$ for $1\le i<p$ are invertible in the restricted series algebra,
and $(w^{p-1})^x=\exp(x\log(w^{p-1}))$ since $w^{p-1}\in1+p\Z_p$.
The series therefore agree by the identity theorem, as the nonnegative
integers contain an infinite sequence converging to $0$.

We have $\mathcal D(0)=S(p)$. For the quotient $\mathcal L^{\rm dig}_r(t)$ of products in $\mathcal D$, logarithmic
differentiation in $\Q(t)$ gives
\[
 (\mathcal L^{\rm dig}_r)'(0)=\mathcal L^{\rm dig}_r(0)\left(\sum_{i=1}^{4r}\frac4i-
                         4\sum_{i=1}^r\frac1i\right)
         =4g_r(H_{4r}-H_r).
\]
This calculation takes place before reduction, including when $4r\ge p$. Thus $\mathcal D'(0)=35+J_p$. Balance of the zero digit gives
$\Phi_0(0)=1$ and $\Phi'_0(0)=0$ as in the proof of
Theorem~\ref{th:harmonic-mult}. Also $\log(w^{p-1})=-4L$.
Differentiating \eqref{eq:deformation-prefix-harmonic} at $x=0$ and
cancelling $35p$ yields
\[
 pJ_p-4L S(p)
 =p^4\cdot256w
    \{(\mathcal H(0)+\mathcal H'(0))U_p(1)+\mathcal H(0)U_p'(1)\}.
\]
The three pairwise products of $1/4,1/2,3/4$ sum to
$1/8+3/16+3/8=11/16$. Thus $\mathcal H(0)=3/32$, $\mathcal H'(0)=11/16$, hence $256w\mathcal H(0)=8/27$ and
$(\mathcal H'(0)+\mathcal H(0))/\mathcal H(0)=25/3$. Using
$S(p)-8p=p^4(8/27)U_p(1)$ proves the exact identity.

All nonconstant coefficients of $U_p$ are in $p\Z_p$, and the coefficients
of degree at least two are in $p^2\Z_p$, by the coefficientwise bounds
in the proof of Corollary~\ref{cor:regular-quartic-prefix-interpolation}.
Thus $U_p'(1)\in p\Z_p$ and
$U_p'(1)\equiv U_p(2)-U_p(1)\bmod p^2$.
Indeed a term $u_jx^j$ contributes $(j-2^j+1)u_j$ to the difference
between the derivative and the forward difference. This vanishes for
$j=0,1$ and belongs to $p^2\Z_p$ for $j\ge2$. Now $g_2=2520$,
$S(2)=8+43\cdot24/81=560/27$ and
$(8/27)/(2^4g_2w^2)=27/560$. Therefore
\[
 \frac8{27}p^4U_p'(1)\equiv
 \frac{27}{560}\left(S(2p)-\frac{560}{27}p\right)
 -(S(p)-8p)\pmod {p^6}.
\]
The coefficient of $S(p)$ becomes $4L+25/3-1=4L+22/3$ and the
constant term is $(-200/3-1+8)p=-179p/3$, proving
\eqref{eq:2prefix-harmonic}.
For the last assertion, write $S(p)=8p+p^4 d$ with $d\in\Z_p$.
The exact identity with $L\in p\Z_p$ gives
\[
 (J_p-32L)/p^3\equiv(25/3)d\pmod p .
\]
The multiplier $25/3$ is a unit at every $p>7$. The condition
$d\equiv(416/27)\mathcal B_{p-3}\bmod p$ is consequently equivalent to
\eqref{eq:higher-Sun27}. By Proposition~\ref{prop:equiv-mult} it then holds
at all multipliers in the form stated there. For direct computation of
\eqref{eq:higher-Sun27}, $L\equiv e-e^2/2+e^3/3\bmod p^4$, where
$e=3^{p-1}-1$. Theorem~\ref{th:quartic-complete-wz-five} now proves \eqref{eq:higher-Sun27} for every $p>7$ by this equivalence.
\end{proof}

The derivative also admits a convergent formula to every precision using
only finitely many prefixes for each digit. Let
$\Delta^j U_p(1)=\sum_{i=0}^j(-1)^{j-i}\binom ji\,U_p(1+i)$.
For each $s\ge1$ one has
\[
 U_p'(1)\equiv\sum_{j=1}^{2s+3}
                 \frac{(-1)^{j-1}}j\,\Delta^jU_p(1)\pmod{p^s}.
\]
To see this, write $U_p(X)=\sum_{k\ge0}u_kX^k$. The bounds in
Corollary~\ref{cor:regular-quartic-prefix-interpolation} give
$v_p(u_k)\ge(k-4)/2$. For a monomial $X^k$ the number
$\Delta^jX^k|_{X=1}$ vanishes when $k<j$ and is an integer multiple of
$j!$ otherwise. Indeed expand $(1+Y)^k$ in powers of $Y$ and each $Y^i$ in
the basis of falling factorials; the expansion coefficients are the
integer Stirling numbers of the second kind. The derivative at $X=1$ of
$\binom{X-1}{j}$ equals $(-1)^{j-1}/j$. Newton interpolation of each
monomial thus gives the displayed infinite derivative series before
truncation. Termwise summation is legitimate because the contribution of
$u_kX^k$ to each of the at most $k$ nonzero derivative terms has valuation
at least $v_p(u_k)$; these lower bounds tend to infinity uniformly in $j$.
Every omitted index $j\ge2s+4$ uses only $k\ge j$ and hence contributes
a multiple of $p^s$. This also proves the stated finite bound without
dividing an untracked $p$-adic error by a nonunit.

\section{Reflections, inverse moments and the two base-81 evaluations}
\label{sec:reflection-and-trace}
The complete and half sums $S(p)$ and $V(p)$ are those defined in
Appendix~\ref{sec:two-height-one-tests}.
Theorems~\ref{th:quartic-complete-wz-five} and~\ref{th:quartic-inverse-wz-half} evaluate both residues at the fixed rational base.
In Sections~\ref{sec:reflected-upside-down-81}
and~\ref{sec:quartic-inverse-wz-half} the prime is $p>7$, except where
the small primes are explicitly included. We first obtain a congruence
linking the inverse and direct half sums. That congruence is the input
to the triangular summation. The exact reflected identities that
follow it explain the extra digits and the normalization at nonunit
multipliers. The proof for the complete sum starts from the same
rational certificate and uses its reflected boundary.

\subsection{Reflection to an inverse-factorial series}
\label{sec:reflected-upside-down-81}
Fix $p>7$, let $h=(p-1)/2$, $q_p(3)=(3^{p-1}-1)/p$,
$g_k=(4k)!/(k!)^4$, and set
\[
 I(M)=\sum_{k=1}^{M}\frac{(35k-8)81^k}{k^3g_k}\qquad(M\ge1).
\]
This is the finite truncation of the convergent series evaluated as
$12\pi^2$ by Guillera and Rogers~\cite[Eq.~(58)]{GRUpsideDown}.
Its two truncations at a prime have different denominators.

\begin{proposition}\label{prop:quartic-inverse-leading}
For every $p>7$ the normalized values $p^3I(p-1)$ and $pI(h)$ are
in $\mathbb Z_p$. One has the unconditional congruences
\[
 p^3 I(p-1)\equiv27\pmod p,\qquad
 pI(h)\equiv\frac{81}{8}\,\frac{V(p)-8p}{p^2}\pmod p .
\]
In particular the full inverse sum has exact valuation $-3$ at every
such prime. The half-sum prediction at every positive height is equivalent to $pI(h)\equiv81q_p(3)\bmod p$, the evaluation proved in Theorem~\ref{th:quartic-inverse-wz-half}.
\end{proposition}
\begin{proof}
For $1\le k<p$, put $j=\lfloor4k/p\rfloor$, so
$v_p(g_k)=j$, and $v_p(g_{p-k})=3-j$ because $p\nmid4k$.
The exact rational reflection identity is
\[
 \frac{g_{p-k}g_k}{p^3}
   =\frac{g_p}{k^3}\,
       \frac{\binom{p-1}{k-1}^4}{\binom{4p-1}{4k-1}} .
\]
In fact cancellation of the factorials gives
$g_{p-k}g_k/g_p=\binom{p}{k}^4/\binom{4p}{4k}$. In the numerator
$\binom pk=(p/k)\binom{p-1}{k-1}$, and in the denominator
$\binom{4p}{4k}=(p/k)\binom{4p-1}{4k-1}$. The remaining scalar is
$(p/k)^3$.
We have $g_p\equiv24\bmod p$ by Lucas's theorem applied to
$\prod_{d=2}^4\binom{dp}{p}$. The numerator binomial to the fourth
power is $1\bmod p$. In the denominator product
$-\prod_{i=1}^{4k-1}(1-4p/i)$ the terms with $p\mid i$
give $\prod_{d=1}^j(1-4/d)=(-1)^j\binom3j$. The other factors reduce
to one. Multiplying the resulting unit congruence by $p^3/g_k$ raises
the modulus from $p$ to $p^{4-j}$. Consequently
\[
 g_{p-k}\equiv\frac{24(-1)^{j+1}}{\binom3j}
       \frac{p^3}{k^3g_k}\pmod{p^{4-j}} .
\]
For the complete sum $S(p)$, first remove its $k=0$ term, then
reflect $r=p-k$ in the other terms. Reducing modulo $p$ leaves only
$j=3$. The coefficient in the last display is then $24$. Fermat's
theorem gives $81^{k-p}\equiv81^{k-1}\bmod p$.
Theorem~\ref{th:onestep} at height and offset zero gives
$S(p)\equiv8p\bmod p^3$. Thus
$0\equiv8-(24/81)p^3 I(p-1)\bmod p$.
Indeed the terms with $j<3$ contribute zero to the normalized inverse
sum. This proves the first evaluation.

For the difference $S(p)-V(p)$ use the same reflection in
$h<r<p$. The new range is $1\le k\le h$. After division by $p^2$
only $j=1$ can contribute, giving coefficient $8$ in the reflection formula.
For $j=0$ the term $p/g_k$ vanishes in the field. Thus
\[
 \frac{S(p)-V(p)}{p^2}\equiv-\frac{8}{81}pI(h)\pmod p .
\]
Substitution of $S(p)\equiv8p\bmod p^3$ yields the second formula.
The target $V(p)\equiv8p\,3^{p-1}\bmod p^3$ is equivalent to
$(V(p)-8p)/p^2\equiv8q_p(3)\bmod p$. Theorem~\ref{th:sharp-half-tower}
at starting index $1$ makes $V(p^a)/p^a$ independent of $a\ge1$
modulo $p^2$, proving the stated equivalence.
\end{proof}

The reflection identity also determines its harmonic correction through
two higher digits at once. Define
$H^\circ_{b,s}=\sum_{1\le i\le b,\ p\nmid i}i^{-s}$ and
$A_k=H^\circ_{4k-1,1}-H^\circ_{k-1,1}$. Put
\[
 \mathcal D_k=8A_k^2+8H^\circ_{4k-1,2}-2H^\circ_{k-1,2}.
\]
Then
\[
 \frac{g_{p-k}g_k}{p^3}\equiv
 \frac{24(-1)^{j+1}}{\binom3j k^3}
 (1+4pA_k+p^2\mathcal D_k)\pmod{p^3}.
\]
Indeed $\binom{dp}{p}=d\prod_{i=1}^{p-1}(1+(d-1)p/i)\equiv d\bmod p^3$.
To see this, the sum of reciprocal squares over the nonzero residues
vanishes modulo $p$, and pairing $i$ with $p-i$ makes the sum of
first reciprocals vanish modulo $p^2$. Expanding the product then
gives the displayed congruence. Thus $g_p\equiv24\bmod p^3$.
After extracting the sign and the factors with $p\mid i$ above,
the remaining unit is
$\prod_{i=1}^{k-1}(1-p/i)^4
 /\prod_{1\le i\le4k-1,\ p\nmid i}(1-4p/i)$.
Its logarithm through order two is
$4pA_k+p^2(8H^\circ_{4k-1,2}-2H^\circ_{k-1,2})$.
Exponentiating gives the stated $\mathcal D_k$ at every index.

\begin{theorem}[Reflection of both defects at every multiplier]
\label{th:inverse-both-reflections}
Put $w=1/81$ and $I(0)=0$. For a positive odd integer $M$ put
$J^-(M)=I((M-1)/2)$. Use the restricted prefix function $U_p$ of
Proposition~\ref{prop:p5-harmonic-companion} and the restricted
half-defect function $\mathfrak d_p$ of Theorem~\ref{th:half-second-general}.
Then for every integer $n\ge1$ and every odd integer $M=2m+1\ge1$,
\begin{align}
 p^2I(pn)-I(n)
    &=\frac{p^3 n\,81^n}{g_n}U_p(-n),
                         \label{eq:inverse-all-prefix}\\
 p^2J^-(pM)-J^-(M)
    &=\frac{p\,81^{m+1}}{8(2M-1)g_m}\mathfrak d_p(-m-1).
                         \label{eq:inverse-all-half}
\end{align}
The normalizing factors in these identities are exact, also when $p$
divides $n$, $g_n$ or $(2M-1)g_m$. In particular the normalized complete
defects of the two series at $n$ differ by an element of $pn\mathbb Z_p$.
For the half sums the normalized defects satisfy
\[
 \frac{\mathfrak d_p(-m-1)-\mathfrak d_p(m)}{pM}
       \equiv-e_p\pmod p .
\]
Taking $n$ or $M$ to be an arbitrary multiplier times a power of $p$
also gives the identities at every positive height.
\end{theorem}
\begin{proof}
Write $f(y)=35y+8$ and
$\mathcal L^{\rm dig}_r(t)=\prod_{i=1}^{4r}(4t+i)/\prod_{i=1}^r(t+i)^4$. For
$0\le r<p$ put $k=pn-r\ge1$. At $t=-pn$ both products reverse
without net sign and give the exact rational equality
\[
 \mathcal L^{\rm dig}_r(-pn)=
 \frac{(4pn-1)!}{(pn-1)!^4}\frac{(k-1)!^4}{(4k-1)!}
 =\frac{(pn)^3g_{pn}}{k^3g_k}.
\]
Also $f(r-pn)=8-35k$ and $w^r=w^{pn}81^k$. Consequently for
$\mathcal D(t)=\sum_{r=0}^{p-1}w^r f(r+t)\mathcal L^{\rm dig}_r(t)$ we obtain
\[
 \mathcal D(-pn)=-(pn)^3g_{pn}w^{pn}\{I(pn)-I(p(n-1))\}.
\]
The logarithm of the zero digit $\Phi_0(x)$ is odd, as in
Proposition~\ref{prop:quartic-field-four}. Thus
$\Phi_0(-n)=1/\Phi_0(n)=g_n/g_{pn}$ exactly.

Use \eqref{eq:deformation-prefix-harmonic} at $x=-n$.
The cubic $\mathcal H(x)=(x+1/4)(x+1/2)(x+3/4)$ satisfies
$\mathcal H(-n)=-\mathcal H(n-1)$ and $256\mathcal H(n-1)=n^3g_n/g_{n-1}$.
The product of the exponential factors on the left is
$w^{-(p-1)n}w^{pn}=w^n$. The contribution of $pf(-n)$ after division
by $-pn^3g_nw^n$ is $(35n-8)81^n/(n^3g_n)=I(n)-I(n-1)$.
Moving it to the left gives
\[
 \begin{split}
 p^2\{I(pn)-I(p(n-1))\}-\{I(n)-I(n-1)\}
 =p^3\left\{\frac{nU_p(-n)}{g_nw^n}
       -\frac{(n-1)U_p(1-n)}{g_{n-1}w^{n-1}}\right\}.
 \end{split}
\]
Both sides telescope on summing over the positive integers up to $n$,
and the initial terms vanish. This proves \eqref{eq:inverse-all-prefix}.

Let $\mathcal D_{>h}$ denote the portion of $\mathcal D$ over $r>h$. The proof of
Theorem~\ref{th:half-second-general} separates the complete-prefix
contribution from the upper portion of the block and gives
\[
 \mathfrak d_p(x)=8p^2w(x+1)(4x+3)U_p(x+1)
 -\frac{(w^{p-1})^x\Phi_0(x)\mathcal D_{>h}(px)}
         {p^2(2x+1)(4x+1)} .
\]
For $r>h$ one has $4r\ge2p+2$. The factors at $i=p,2p$ of
$\prod_{i=1}^{4r}(4px+i)$ contribute
$2p^2(1+4x)(1+2x)$. Every denominator $px+i$ with $1\le i\le r<p$
is a unit in $\A$. Thus these factors cancel before evaluation, even
at $x=-1/4,-1/2$, and the identity holds in $\A$.
Put $n=m+1$ and $M=2m+1$. At $x=-n$ the reflected indices $k=pn-r$
run from $pm+1$ to $(pM-1)/2$. Substitute the reflected expression
for $\mathcal D_{>h}(-pn)$ and use $\Phi_0(-n)=g_n/g_{pn}$. This yields
\[
 \begin{split}
 \mathfrak d_p(-n)
  ={}&8p^2wm(4m+1)U_p(-m)\\
   &+\frac{pn^3g_nw^n}{(2n-1)(4n-1)}
            \{J^-(pM)-I(pm)\}.
 \end{split}
\]
Since $n^3g_n=8(2n-1)(4n-3)(4n-1)g_m$, the factor in front of the
braces is $8p(4m+1)g_mw^{m+1}$. For $m\ge1$ formula
\eqref{eq:inverse-all-prefix} replaces
$I(pm)$ by $p^{-2}I(m)+pmU_p(-m)/(g_mw^m)$.
The $U_p(-m)$ terms cancel. For $m=0$ both vanish directly.
Division by the remaining factor gives \eqref{eq:inverse-all-half}.

The corresponding normalized complete defect of the direct sum is
$U_p(n)$ by definition. All nonconstant coefficients of $U_p$ belong to
$p\mathbb Z_p$, so $U_p(-n)-U_p(n)\in pn\mathbb Z_p$ by factorization of
each difference of powers. For the half sums the direct defect is
$\mathfrak d_p(m)$. The coefficientwise expansion
$\mathfrak d_p(X)\equiv d_p+pe_pX\bmod p^2$ gives its divided
difference at $-m-1$ and $m$ congruent to $pe_p\bmod p^2$.
Their difference of arguments is $-M$, giving the stated sign.
Precisely, for $\mathfrak d_p(X)=d_p+pe_pX+p^2R(X)$ the error in
the divided difference is $p^2(R(-m-1)-R(m))/(-M)$.
The quotient multiplying $p^2$ is integral by the factorization
$(x^j-y^j)/(x-y)=\sum_{i=0}^{j-1}x^{j-1-i}y^i$ applied to $R\in\A$,
including when $p\mid M$.
\end{proof}

\begin{theorem}[Exact identities at the negative digit]\label{th:negative-digit-inverse-81}
Let $w=1/81$. Use the restricted prefix function $U_p$ from
Proposition~\ref{prop:p5-harmonic-companion} and the restricted
half-defect function $\mathfrak d_p$ of Theorem~\ref{th:half-second-general}.
For every prime $p>7$ one has the exact identities in $\mathbb Q_p$
\begin{align}
 p^3I(p-1)
  &=\frac{81^p}{g_p}(8-35p)+\frac{729}{8}p+
               \frac{27}{8}p^4U_p(-1),\label{eq:inverse-neg-full}\\
 pI(h)&=\frac{81}{8}\mathfrak d_p(-1).
                  \label{eq:inverse-neg-half}
\end{align}
In particular the complete inverse sum satisfies
\begin{equation}\label{eq:inverse-neg-five}
 p^3I(p-1)\equiv\frac{81^p}{g_p}(8-35p)
              +\frac{729}{64}S(p)\pmod{p^5}.
\end{equation}
Since $S(p)\equiv8p\bmod p^4$, this evaluates $p^3 I(p-1)$ modulo
$p^4$ at every prime $p>7$, solely in terms of $p$, $81^p$ and $g_p$.
Theorem~\ref{th:quartic-complete-wz-five} permits the substitution $S(p)\equiv8p+(416/27)p^4\mathcal B_{p-3}\bmod p^5$ in \eqref{eq:inverse-neg-five}, giving one more digit. For the half sum the second digit satisfies
\[
 pI(h)\equiv\frac{81}{8}(d_p-pe_p)\pmod{p^2},
\]
where $d_p$ and $e_p$ are the intercept and slope in
Theorem~\ref{th:half-second-general}.
\end{theorem}
\begin{proof}
Formula \eqref{eq:inverse-all-prefix} at $n=1$ uses $g_1=24$,
$I(1)=729/8$ and
$I(p)=I(p-1)+(35p-8)81^p/(p^3g_p)$. Substitution gives
\eqref{eq:inverse-neg-full}. At $M=1$ one has $J^-(1)=0$ and
$J^-(p)=I(h)$, so \eqref{eq:inverse-all-half} gives
\eqref{eq:inverse-neg-half}. The coefficientwise congruence for
$\mathfrak d_p$ evaluated at $-1$ yields the two-digit formula.

Since all nonconstant coefficients of $U_p$ are in $p\mathbb Z_p$,
$U_p(-1)\equiv U_p(1)\bmod p$. By definition
$p^4U_p(1)=(27/8)(S(p)-8p)$. Inserting this in the exact identity
gives \eqref{eq:inverse-neg-five} after cancellation of the linear
terms. Its equivalence to the Bernoulli congruence follows since
$729/64$ is a unit. More explicitly the zero-digit calculation in
Proposition~\ref{prop:quartic-field-four} gives
$g_p/24\equiv1-(20/3)p^3\mathcal B_{p-3}\bmod p^4$. Therefore
the unconditional four-digit evaluation in its Bernoulli form is
\[
 p^3 I(p-1)\equiv
 27\cdot81^{p-1}(1-35p/8)+(729/8)p+
 180p^3\mathcal B_{p-3}\pmod{p^4}.
\]
\end{proof}
The regularity of $U_p$ gives one further digit from two positive prefixes.
Its terms of degree at least two belong to $p^2\mathbb Z_p$, hence
$U_p(-1)\equiv3U_p(1)-2U_p(2)\bmod p^2$. Formula \eqref{eq:inverse-neg-full}
therefore determines the inverse sum modulo $p^6$ on replacing
$p^4U_p(-1)$ by
\[
 3\frac{27}{8}\{S(p)-8p\}
 -2\frac{81^2}{16\cdot2520}
       \{S(2p)-(560/27)p\}.
\]
Here $g_2=2520$ and $S(2)=560/27$. Each denominator is a unit for
the primes under consideration.

\subsection{A finite WZ evaluation of the base-81 half sum}
\label{sec:quartic-inverse-wz-half}

Write $g_n=(4n)!/(n!)^4$, $b_n=81^n/g_n$ and
$I(M)=\sum_{n=1}^M(35n-8)b_n/n^3$. For a prime $p>7$ put
$h=(p-1)/2$, $t=\lfloor p/3\rfloor$ and
$q_p(3)=(3^{p-1}-1)/p$. The direct half sum is
$V(p)=\sum_{n=0}^{h}(35n+8)g_n/81^n$. Write
$H_j=\sum_{i=1}^j1/i$, with $H_0=0$.
The rising factorial is $(a)_0=1$ and
$(a)_j=a(a+1)\cdots(a+j-1)$ for $j\ge1$.

\begin{theorem}\label{th:quartic-inverse-wz-half}
For every prime $p>7$ one has
\begin{equation}\label{eq:quartic-inverse-wz-result}
 pI(h)\equiv-54H_t\equiv81q_p(3)\pmod p,
 \qquad V(p)\equiv 8p\,3^{p-1}\pmod{p^3}.
\end{equation}
\end{theorem}

\begin{proof}
We first give an exact summation over a triangle of integers. Its
specialization to $M=h$ reduces the problem to a terminating sum
at argument one. The factorial pattern is suggested by the
three-parameter seed in Au's Example~XVII~\cite{AuWzSeeds81}.
We give the two rational certificates, the boundary terms and the
arithmetic evaluation explicitly.

\paragraph{The rational certificate.}
For integers $n\ge 2$, $0\le k\le n-2$, set
\[
 \mathsf F(n,k)=3^{4n-3k}
 \frac{(2n-k-1)!(n+2)!(n-1)!(n-k-2)!(n-k-1)!}
      {(2n)!(4n-3k-1)!}.
\]
For $0\le k\le n-1$, define
\begin{align*}
 \mathsf C(n,k)={}&27k^3-(108n+54)k^2+(147n^2+153n+33)k\\
          &{}-70n^3-117n^2-53n-6,\\
 \mathsf P(n,k)={}&\frac{27\mathsf C(n,k)}{2(n+1)(2n+1)},\\
 \mathsf G(n,k)={}&3^{4n-3k}\mathsf P(n,k)
 \frac{(2n-k)!(n+2)!(n-1)!(n-k-1)!(n-k)!}
      {(2n)!(4n-3k+3)!}.
\end{align*}
In particular $\mathsf G(n,n-1)$ is defined by ordinary factorials.
We claim the exact equality
\begin{equation}\label{eq:quartic-inverse-wz-local}
 \mathsf F(n+1,k)-\mathsf F(n,k)=\mathsf G(n,k+1)-\mathsf G(n,k)
 \qquad (0\le k\le n-2).
\end{equation}
To verify it put $j=4n-3k$, $e=(2n-k)(n-k-1)(n-k)$ and
$D=j(j+1)(j+2)(j+3)$. Direct cancellation of factorials gives
\begin{align*}
 \frac{\mathsf F(n+1,k)}{\mathsf F(n,k)}
   &=\frac{81e(2n-k+1)(n+3)n}{(2n+1)(2n+2)D},\\
 \frac{\mathsf G(n,k)}{\mathsf F(n,k)}&=\frac{e\mathsf P(n,k)}D,
 &\frac{\mathsf G(n,k+1)}{\mathsf F(n,k)}&=\frac{\mathsf P(n,k+1)}{27j}.
\end{align*}
These three equalities hold also at $k=n-2$. The certificate after
multiplication by $27D$ is the polynomial identity in $k$
\[
 (j+1)(j+2)(j+3)\mathsf P(n,k+1)-27e\mathsf P(n,k)
 =\frac{2187e(2n-k+1)(n+3)n}{(2n+1)(2n+2)}-27D.
\]
For example, one can reproduce $\mathsf P$ by writing it as
$u_3 k^3+u_2 k^2+u_1 k+u_0$ and equating coefficients. With
$d=2(n+1)(2n+1)$, the coefficient list $(du_3,du_2,du_1,du_0)/27$
is
\[
 (27,\,-108n-54,\,147n^2+153n+33,\,-70n^3-117n^2-53n-6).
\]
For the coefficient check, multiply the polynomial identity by $d/27$.
The left side becomes $(j+1)(j+2)(j+3)\mathsf C(n,k+1)-27e\mathsf C(n,k)$ and the
right side becomes $81e(2n-k+1)(n+3)n-dD$. Expanding gives the
following common coefficients, with the coefficients in degrees
five and six both zero:
\[
\begin{array}{c|l}
 i &[k^i]\\ \hline
 4&-81(3n^2+3n+2)\\
 3&54(23n^3+33n^2+34n+6)\\
 2&-9(267n^4+522n^3+704n^2+237n+22)\\
 1&3(700n^5+1797n^4+2916n^3+1371n^2+212n+12)\\
 0&-2n(2n+1)(175n^4+478n^3+803n^2+200n+24).
\end{array}
\]
All cleared denominators are nonzero for $n\ge2$, $0\le k\le n-2$,
because $j\ge n+6$. This proves \eqref{eq:quartic-inverse-wz-local}.

For $n\ge2$ introduce the boundary correction
\[
 \mathsf q(n)=\frac{(4n-1)(4n-2)(4n-3)}{n^3(n-1)^2}.
\]
At $k=0$ we have
\begin{align*}
 \frac{\mathsf F(n,0)}{b_n}&=
   \frac{2(n+2)(n+1)}{n^3(n-1)},\\
 \frac{\mathsf G(n,0)}{\mathsf F(n,0)}&=
   -\frac{27n(n-1)(35n+6)}{8(2n+1)(4n+1)(4n+3)},\\
 \frac{b_{n+1}}{b_n}&=
   \frac{81(n+1)^3}{4(4n+1)(4n+2)(4n+3)}.
\end{align*}
Thus $\mathsf G(n-1,0)/b_n=-2(n+1)(35n-29)/(3n^2(n-1)^2)$
for $n\ge3$, and $b_{n+1}\mathsf q(n+1)=81b_n/(4n^2)$. The algebraic
identity
\[
 \frac{35n-8}{n^3}
 =-\frac{2(n+1)(35n-29)}{3n^2(n-1)^2}
  -\frac43\left(\frac{81}{4n^2}-\mathsf q(n)\right)
\]
can be checked without fractions. After multiplication by
$3n^3(n-1)^2$, its right side becomes
\[
 -2n(n+1)(35n-29)-81n(n-1)^2+4(4n-1)(4n-2)(4n-3)
 =3(35n-8)(n-1)^2.
\]
Multiplication of the rational identity by $b_n$ now yields, for $n\ge3$,
\begin{equation}\label{eq:quartic-inverse-wz-edge}
 \frac{(35n-8)b_n}{n^3}=\mathsf G(n-1,0)
       -\frac43\bigl(b_{n+1}\mathsf q(n+1)-b_n\mathsf q(n)\bigr).
\end{equation}
Summing \eqref{eq:quartic-inverse-wz-local} over $k=0,\ldots,n-2$
and then $n=2,\ldots,M-1$, each interior value of $\mathsf F$
cancels. In detail the row with index $n$ contributes
$\sum_{k=0}^{n-2}\mathsf F(n,k)-\sum_{k=0}^{n-2}\mathsf F(n+1,k)$
to the sum of the left boundary values $\mathsf G(n,0)$. The
uncancelled terms give
\begin{equation}\label{eq:quartic-inverse-wz-triangle}
 \sum_{n=2}^{M-1}\mathsf G(n,0)=
 \sum_{n=2}^{M-1}\bigl(\mathsf F(n,n-2)+\mathsf G(n,n-1)\bigr)
 -\sum_{k=0}^{M-3}\mathsf F(M,k)\qquad(M\ge3).
\end{equation}

\paragraph{The upper edge at a prime.}
Take $M=h$. Both diagonal terms in
\eqref{eq:quartic-inverse-wz-triangle} lie in $\mathbb Z_p$. In fact
their factorial denominators are $(2n)!(n+5)!$ and $(2n)!(n+6)!$,
and $\mathsf P(n,n-1)$ also has denominator dividing $2(n+1)(2n+1)$.
For $2\le n\le h-1$ one has $2n+1<p$ and $n+6\le p-1$ because
$p\ge11$. The summands of $I(2)$ are $p$-integral, as is
$b_3\mathsf q(3)=81b_2/16$. On summing \eqref{eq:quartic-inverse-wz-edge}
from $3$ through $h$ and multiplying by $p$, it follows that
\[
 pI(h)\equiv-\sum_{k=0}^{h-3}p\mathsf F(h,k)
       -\frac43p\,b_{h+1}\mathsf q(h+1)\pmod p.
\]
Since $(p-1)!\equiv-1$ and $(p-2)!\equiv1\pmod p$, the product
$(2p-2)!/p=(p-1)!\prod_{i=1}^{p-2}(p+i)$ reduces to $-1$.
Moreover $(p-1)!\equiv(-1)^h(h!)^2$ and
$81^h=3^{2(p-1)}\equiv1\pmod p$. Hence
\[
 pb_h=\frac{p81^h(h!)^4}{(2p-2)!}\equiv-1,\qquad
 p\,b_{h+1}\mathsf q(h+1)=\frac{81pb_h}{4h^2}\equiv-81\pmod p.
\]
The latter boundary term contributes $108$.

In $\mathsf F(h,k)$ the numerator factorials and $(2h)!$ are units.
The other denominator factorial is $(2p-3-3k)!$. Its valuation is
one precisely when $0\le k\le t-1$, and zero for $t\le k\le h-3$.
Here $t-1\le h-3$ also at the smallest primes $11$ and $13$.
The displayed value of $\mathsf F(n,0)/b_n$ gives
$p\mathsf F(h,0)\equiv-8$. For $0\le k<t-1$ the ratio in the
surviving range is
\begin{align*}
 \frac{\mathsf F(h,k+1)}{\mathsf F(h,k)}
 &=\frac{(4h-3k-3)(4h-3k-2)(4h-3k-1)}
        {27(2h-k-1)(h-k-2)(h-k-1)}\\
 &\equiv\frac{(k+1)(k+4/3)(k+5/3)}
              {(k+2)(k+3/2)(k+5/2)}\pmod p,
\end{align*}
since $h\equiv-1/2$. All denominators in this range are units.
Now sum the products of these successive ratios and put $j=k+1$.
Using $(a)_j=a(a+1)_{j-1}$ gives
\[
 \frac{(1)_{j-1}(4/3)_{j-1}(5/3)_{j-1}}
      {(2)_{j-1}(3/2)_{j-1}(5/2)_{j-1}}
 =\frac{27}{8j}\frac{(1/3)_j(2/3)_j}{(1/2)_j(3/2)_j}
\]
because $(1)_{j-1}/(2)_{j-1}=1/j$ and
$(1/3)(2/3)/((1/2)(3/2))=8/27$. Finally the two
residue classes of $p\bmod3$ give
$\{1/3,2/3\}=\{-t,t+1\}$ as unordered pairs in $\mathbb F_p$.
Indeed $p=3t+1$ gives $-t=1/3$ in the field and $p=3t+2$
gives $-t=2/3$. The initial factor $-8$ produces $-27$ after
multiplication by $27/8$. The minus sign in front of the edge
sum then changes $-27$ to $27$. Thus the entire prime boundary is
\begin{equation}\label{eq:quartic-inverse-wz-harmonic-reduction}
 pI(h)\equiv 27(4+T_t)\pmod p,\qquad
 T_m=\sum_{j=1}^m\frac{(-m)_j(m+1)_j}
                          {j(1/2)_j(3/2)_j}\quad(m\ge0).
\end{equation}

\paragraph{The terminating evaluation.}
We evaluate $T_m$ over $\mathbb Q$ before any reduction. For $m\ge1$
let $B_j=(-m)_j(m)_j/((1/2)_j(3/2)_j)$, $0\le j\le m+1$.
The ratio between the numerators of the $j$th terms for $T_{m-1}$
and $T_m$ is $(m-j)/(m+j)$ for $1\le j\le m$, with the term at
$j=m$ in the shorter sum taken as zero. Consequently
\[
 T_m-T_{m-1}=\frac2m\sum_{j=1}^m B_j.
\]
For $0\le j\le m$ put
$Z_j=(j-1/2)(j+1/2)/(1/4-m^2)$ and use the same formula at $j=m+1$.
Since $B_{j+1}/B_j=(j^2-m^2)/((j+1/2)(j+3/2))$, subtraction gives
\[
 B_{j+1}Z_{j+1}-B_jZ_j=B_j
 \frac{(j^2-m^2)-(j^2-1/4)}{1/4-m^2}=B_j.
\]
Here $B_{m+1}=0$, $B_0=1$ and $Z_0=1/(4m^2-1)$. Therefore
$\sum_{j=0}^m B_j=-1/(4m^2-1)$ and
\[
 T_m-T_{m-1}=\frac{-8m}{4m^2-1}
             =-\frac2{2m-1}-\frac2{2m+1}.
\]
In summing from $1$ to $m$, use
$\sum_{i=1}^m(2i-1)^{-1}=H_{2m}-H_m/2$ and
$\sum_{i=1}^m(2i+1)^{-1}=H_{2m}-H_m/2-1+1/(2m+1)$.
With $T_0=0$ this gives the rational identity
\[
 T_m=2-\frac2{2m+1}-4H_{2m}+2H_m.
\]
In applying this at $m=t$ every displayed denominator is prime to $p$.
The relation $H_{p-1-r}\equiv H_r\bmod p$ follows by pairing $j$ with
$p-j$ in $H_{p-1}$. If $p=3t+1$, then $H_{2t}\equiv H_t$ and
$1/(2t+1)\equiv3$. If $p=3t+2$, then $H_{2t}\equiv H_{t+1}
\equiv H_t+3$ and $1/(2t+1)\equiv-3$. Both cases give
$4+T_t\equiv-2H_t\pmod p$. This proves the first congruence in
\eqref{eq:quartic-inverse-wz-result}.

\paragraph{The Fermat quotient and the direct sum.}
The product argument in Appendix~\ref{app:transformations} already
gives $H_t\equiv-3q_p(3)/2\pmod p$. We give an independent
roots-of-unity computation to keep the summation proof self-contained.
Let $\zeta_3$ be a primitive cube root of unity and work in
$\mathbb Z_{(p)}[\zeta_3]$. The polynomial
$\mathcal L(X)=\sum_{j=1}^{p-1}X^j/j$ satisfies
\[
 \mathcal L(X)\equiv\frac{1-X^p-(1-X)^p}{p}\pmod p
\]
coefficientwise, since $\binom pj/p=\binom{p-1}{j-1}/j
\equiv(-1)^{j-1}/j$. In $\mathcal L(\zeta_3)+\mathcal L(\zeta_3^2)$ the coefficient
multiplying $1/j$ is $2$ if $3\mid j$ and $-1$ otherwise. Its value
therefore reduces to $3\sum_{i=1}^t1/(3i)-H_{p-1}\equiv H_t$.
Set $A=(1-\zeta_3)^p+(1-\zeta_3^2)^p\in\mathbb Z$.
Using $\zeta_3^p+\zeta_3^{2p}=-1$ in the polynomial identity gives
$H_t\equiv (3-A)/p$. Frobenius gives $A\equiv3\pmod p$.
The equalities $(1-\zeta_3)^2=-3\zeta_3$ and
$(1-\zeta_3)(1-\zeta_3^2)=3$ give
\[
 A^2=(-3)^p(\zeta_3^p+\zeta_3^{2p})+2\cdot3^p=3^{p+1}.
\]
Thus
\[
 \frac{3-A}{p}=-\frac{9q_p(3)}{A+3}\equiv-\frac32q_p(3)\pmod p.
\]
This proves $pI(h)\equiv81q_p(3)$. By
Proposition~\ref{prop:quartic-inverse-leading},
$(V(p)-8p)/p^2\equiv(8/81)pI(h)\equiv8q_p(3)\bmod p$.
Multiplying by $p^2$ and substituting the definition of $q_p(3)$
gives the asserted evaluation of $V(p)$.
\end{proof}

At $p=11$ and $13$ the upper edge has respectively three and four
terms, all simple poles. In increasing order of $k$ the successive
residues $p\mathsf F(h,k)$ are $(3,7,10)$ modulo $11$ and
$(5,1,5,8)$ modulo $13$, obtained from the initial value $-8$ and
the displayed ratio. For $11$ one obtains
$\sum_k p\mathsf F(h,k)\equiv9$ and $108\equiv9$, hence
$pI(h)\equiv0\bmod11$. For $13$ the corresponding residues are
$6$ and $4$, so $pI(h)\equiv11\bmod13$. The direct sums are
$V(11)\equiv88\bmod1331$ and $V(13)\equiv2132\bmod2197$.

\begin{corollary}[The half-sum prediction at every prime and height]
\label{cor:wz-half-all-odd-towers}
Let $p>3$ be prime, $q_p(3)=(3^{p-1}-1)/p$,
$g_k=(4k)!/(k!)^4$, and
$V(M)=\sum_{k=0}^{(M-1)/2}(35k+8)g_k/81^k$ for positive odd $M$.
For every positive odd integer $n$ and $m=(n-1)/2$,
\begin{equation}\label{eq:wz-propagated-odd-half}
 \frac{V(pn)-pV(n)}{p^2n(2n-1)g_m}
       \equiv 8\,81^{-m}q_p(3)\pmod p .
\end{equation}
The quotient is integral even when $p$ divides $n(2n-1)g_m$. In particular
\begin{equation}\label{eq:wz-original-sun-half}
 \frac{V(p^a)}{p^a}\equiv8\cdot3^{p-1}\pmod{p^2}
       \qquad(a\ge1).
\end{equation}
This proves the half-sum assertions of \cite[Conjecture~5.3]{ZWSun} and
\cite[Conjecture~29(ii)]{SunOpen2019} in their stated ranges.
More generally let $M$ be any positive odd integer, $T=(M-1)/2$,
$D_M=M(2M-1)g_T$, and $J_a(M)=V(Mp^a)/p^a$. With
$J_\infty(M)=\lim_{a\to\infty}J_a(M)$ one has for every $a\ge0$
\[
 \frac{J_{a+1}(M)-J_a(M)}{p^{a+1}D_M}
 \equiv\frac{J_\infty(M)-J_a(M)}{p^{a+1}D_M}
 \equiv 8\,81^{-T}q_p(3)\pmod p.
\]
Consequently both differences have valuation exactly $a+1+v_p(D_M)$
when $3^{p-1}\not\equiv1\bmod p^2$. If $3^{p-1}\equiv1\bmod p^2$,
both have valuation at least $a+2+v_p(D_M)$.
\end{corollary}
\begin{proof}
Write $d_p=(V(p)-8p)/p^2$. Theorem~\ref{th:quartic-inverse-wz-half}
gives $d_p\equiv8q_p(3)\bmod p$ at every $p>7$. At the two remaining
primes direct rational calculation gives
\begin{align*}
 V(5)&=12320/243,       &d_5&=104/243\equiv3\pmod5,\\
 V(7)&=22902880/177147, &d_7&=264952/177147\equiv6\pmod7.
\end{align*}
For the displayed values of $V$ start with $8$ and add
$43\cdot24/81$, $78\cdot2520/81^2$ and, only for $p=7$,
$113\cdot369600/81^3$. These residues equal $8q_5(3)$ and $8q_7(3)$ since
$q_5(3)=16$ and $q_7(3)=104$. Substitution of $d_p$ in
\eqref{eq:sharp-half-one} and Theorem~\ref{th:sharp-half-tower} gives
the odd-index and limit assertions and their valuations. For $M=1$ we
have $D_1=1$, so each successive difference after $J_1(1)$ is a
multiple of $p^2$. Therefore $J_a(1)\equiv J_1(1)=8+p d_p
\equiv8+8p q_p(3)=8\cdot3^{p-1}\bmod p^2$ for every $a\ge1$.
\end{proof}

\paragraph{A direct check at all heights for the two small primes.}
There is a separate proof of \eqref{eq:wz-original-sun-half} at
$p=5,7$ using only the complete blocks of Section~\ref{sec:small-81-lattice}.
It also determines the half block at every offset modulo $p^2$.
Keep $w=1/81$, $h=(p-1)/2$, and let $\omega$ be the Teichm\"uller
lift of $w\bmod p$. Denote the normalized complete block by $B_a$
as in that section, and define the normalized half block by
\[
 X_a(m)=\frac{1}{p^ag_m\omega^m}
 \sum_{k=mp^a}^{mp^a+(p^a-1)/2}(35k+8)g_kw^k .
\]
In particular $X_0=B_0$ and $X_a(0)=V(p^a)/p^a$.
Splitting the range into $h$ complete blocks followed by the half
block with leading digit $h$ gives
\[
 X_{a+1}(x)=
 \frac1p\sum_{r=0}^{h-1}\omega^r\Phi_r(x)B_a(px+r)
 +\frac{\omega^h\Phi_h(x)}p X_a(px+h).
\]
Indeed $(p^{a+1}-1)/2=hp^a+(p^a-1)/2$ and
$\omega^{pm+r}/\omega^m=\omega^r$. The recurrence defines restricted
series agreeing with the sums at every nonnegative integer.

Write $\A=\Z_p\langle x\rangle$. In the digit product
$\Phi_r(x)=\Phi_0(x)g_r\prod_{i=1}^{4r}(1+4px/i)
\prod_{i=1}^r(1+px/i)^{-4}$, one has $\Phi_0\equiv1\bmod p^3\A$.
The $\lfloor4r/p\rfloor$ factors with $p\mid i$ are integral and
$g_r$ is divisible by $p^{\lfloor4r/p\rfloor}$. All other factors
have their degree-$j$ coefficients in $p^j\Z_p$. Thus
$\Phi_h/p\in\A$, $\Phi_r/p^2\in\A$ for $r>h$, and
$v_p([x^j]\Phi_r)\ge\min(j,3)$. Subtracting the terms with $r>h$
from $B_1$ gives $X_1\in\A$, since $B_0,B_1\in\A$.
For $Y\in\A$, each degree-$j$ coefficient of $Y(px+r)$ is a multiple
of $p^j$ by binomial expansion. Applying the recurrence with $a=0,1$
shows that both $X_1$ and $X_2$ have degree at most two modulo $p^2$,
since the common division by $p$ loses at most one digit.

Here are the three evaluations needed for each prime:
\[
\begin{array}{c|ccc|ccc}
 &X_1(0)&X_1(1)&X_1(2)&X_2(0)&X_2(1)&X_2(2)\\ \hline
 p=5 &23&3&23&23&3&23\\
 p=7 &1&8&1&1&8&1
\end{array}
\]
All entries in a row are reduced modulo $p^2$. To compute them
using integers only, set $b=mp^a$, $c=b+(p^a-1)/2$ and form
$R_{b-1}=0$, $R_k=81R_{k-1}+(35k+8)g_k$ for $b\le k\le c$.
Then $R_c/81^c$ is the numerator of $X_a(m)$.
Remove $p^{a+v_p(g_m)}$ from $R_c$ and use
$\omega^{-m}\equiv81^{pm}\bmod p^2$. Thus the residue is
\[
 \frac{R_c}{p^{a+v_p(g_m)}}\,
 \frac{81^{pm-c}}{g_m/p^{v_p(g_m)}}\pmod {p^2}.
\]
The determinant for interpolation at $0,1,2$ is $2$, so
$X_2-X_1\in p^2\A$. For $a\ge2$ the lattice computation in
Section~\ref{sec:small-81-lattice} gives $B_a-B_{a-1}\in p^4\A$.
Subtracting two successive recurrences now gives
\[
 X_{a+1}(x)-X_a(x)\equiv
 \frac{\omega^h\Phi_h(x)}p (X_a-X_{a-1})(px+h)
 \pmod {p^3\A}.
\]
The multiplier is integral. Induction yields $X_a\equiv X_1\bmod
p^2\A$ for every $a\ge1$. At $m=0$ the two residues are $23\bmod25$
and $1\bmod49$, respectively $8\cdot3^4$ and $8\cdot3^6$ in these
rings. This proof of the pure-power assertion uses no primitive
trace at a singular prime.
\subsection{An exact central-binomial formula for the complete prefix}
\label{sec:quartic-complete-catalan}
Set $g_k=(4k)!/(k!)^4$, $\mathfrak c_k=\binom{2k}{k}$ and
$S(M)=\sum_{k=0}^{M-1}(35k+8)g_k/81^k$. The next formula for arbitrary
$M$ reduces the complete prediction to one central-binomial sum at $1/3$.

\begin{proposition}\label{prop:quartic-complete-gauss}
For $M\ge1$ set
\[
 \mathcal M(M)=\sum_{s=1}^{M-1}\frac{\mathfrak c_s}{3^s(s+M)}
        \prod_{i=1}^{s-1}\frac{i+3M}{i+M}.
\]
An empty sum is zero and an empty product is one. One has in $\mathbb Q$
\begin{equation}\label{eq:quartic-complete-gauss}
 S(M)=\frac{4M \mathfrak c_M\binom{3M}{M}}{3\cdot27^{M-1}}
        \bigl(1+3M \mathcal M(M)\bigr).
\end{equation}
In particular, if $p>7$ is prime, $q=(3^{p-1}-1)/p$ and
$B=\mathcal B_{p-3}$, the full predicted congruence
$S(p)\equiv8p+(416/27)p^4B\bmod p^5$ holds exactly when
\begin{equation}\label{eq:quartic-complete-gauss-target}
 \mathcal M(p)\equiv q+pq^2+p^2\left(\frac{q^3}{3}+\frac{124}{81}B\right)
        \pmod {p^3}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Reflection of the finite WZ pair.}
For $n\ge3$ and $0\le k\le n$ put
\[
 A(n,k)=4\,3^{3k-4n}
 \frac{(2n-1)!(4n-3k)!}{(2n-k)!(n-3)!n!(n-k+1)!(n-k)!}.
\]
For $n\ge4$ and $0\le k\le n$ put
\[
 D(n,k)=A(n,k)\,
 \frac{(-2n+k)(-n+k-1)(-n+k)\mathsf P(-n,-k)}
 {(-4n+3k)(-4n+3k+1)(-4n+3k+2)(-4n+3k+3)},
\]
where $\mathsf P$ is the explicitly defined polynomial in $k$ with rational
coefficients in $n$ from Section~\ref{sec:quartic-inverse-wz-half}.
The factors in this denominator are nonzero because $4n-3k\ge n\ge4$.
Extend $A(n,n+1)=0$ for $n\ge3$. The same polynomial certificate
\eqref{eq:quartic-inverse-wz-local} gives
\[
 A(n,k)-A(n-1,k)=D(n,k)-D(n,k-1)
 \quad(n\ge4,\ 1\le k\le n).
\]
Here is one direct way to justify the reflection including the outer
edge. For any integer $a\ge0$, the pole of $\Gamma(-a+u)$ at $u=0$
has principal part $(-1)^a/(a!u)$, by $\Gamma(1+u)=1+O(u)$ and the
functional equation. In the factorial expressions for $\mathsf F$,
$\mathsf G$ replace each $j!$ by $\Gamma(j+1)$ and substitute the
arguments $(-n+x,-k)$. Identity \eqref{eq:quartic-inverse-wz-local}
extends to those arguments because its certificate is rational. Here and below the operation on a Laurent series $R$ is
$-[x^{-3}]R$, the negative of its coefficient at $x^{-3}$.
This operation applied to $\mathsf F(-n+x,-k)$ gives $A(n,k)$.
Indeed its five numerator gamma arguments at $x=0$ are
$-2n+k,-n+3,-n,-n+k-1,-n+k$, with perturbations $2x,x,x,x,x$.
The denominator arguments are $-2n+1,-4n+3k$, with perturbations
$2x,4x$. Inserting the seven principal parts gives the factor $4$
and the displayed factorial quotient. More explicitly, the sum of
the five pole indices is $6n-3k-2$, and that of the two denominator
indices is $6n-3k-1$. The sign of the quotient is therefore minus.
The ratio of the perturbation factors is $(2\cdot4)/2=4$, and
$3^{4x}$ has constant term one. At $k=n+1$ the last numerator
argument is positive and the coefficient is zero. In
$\mathsf G(-n+x,-k)$ the rational multiplier is finite in the stated
range and gives $D(n,k)$. In particular $D(n,n)=0$ because of
the factor $-n+k$. The coefficient equation before reversing signs
is $A(n-1,k)-A(n,k)=D(n,k-1)-D(n,k)$. At $k=n$ the term
$A(n-1,n)$ is the zero boundary just verified.

Write $J(n)=\sum_{k=1}^n A(n,k)$. Summing over $1\le k\le n$
now gives $D(n,0)=J(n-1)-J(n)$. The reflected form of
\eqref{eq:quartic-inverse-wz-edge} for $m\ge3$ is
\[
 (35m+8)g_m/81^m=D(m+1,0)
        +27\big((m+1)g_{m+1}/81^{m+1}-mg_m/81^m\big).
\]
In fact the ratio
$b_{-m+x}=81^{-m+x}\Gamma(1-m+x)^4/\Gamma(1-4m+4x)$
has leading coefficient $-4\cdot81^{-m}(4m-1)!/((m-1)!)^4
=-m^3g_m/81^m$ at $x^{-3}$. Also
\[
 \frac{m^3g_m}{81^m}\mathsf q(-m)
 =\frac{(4m+1)(4m+2)(4m+3)}{(m+1)^2}\frac{g_m}{81^m}
 =\frac{81}{4}(m+1)\frac{g_{m+1}}{81^{m+1}}.
\]
In \eqref{eq:quartic-inverse-wz-edge} put $n=-m+x$ and apply
$-[x^{-3}]$. The left factor $(35n-8)/n^3$ has value
$(35m+8)/m^3$ at $x=0$. The $\mathsf G$ term gives $D(m+1,0)$,
and the two $\mathsf q$ terms have the reversed indices $m-1,m$, converting
$-4/3$ into $(4/3)(81/4)=27$ after interchanging the endpoints.
Hence $S(M)+J(M)-27Mg_M/81^M$ is constant for $M\ge3$.
At $M=3$ the first quantity is $S(3)=12320/243$, the three
terms of $J(3)$ are $2240/2187,400/243,80/27$, and
$81g_3/81^3=123200/2187$. These values give zero for the constant.
In $J(M)$ set
$j=M-k$. Since $(2M-1)!/((M-3)!M!)=(M-1)(M-2)\binom{2M-1}{M}$,
defining
$\mathcal E_M(y)=\sum_{j=0}^{M-1}(y+j+1)_{2j}/((j+1)!j!27^j)$
gives
\begin{equation}\label{eq:quartic-complete-catalan}
 S(M)=27Mg_M/81^M
   -\frac{4(M-1)(M-2)\binom{2M-1}{M}}{3^M}\,\mathcal E_M(M).
\end{equation}
For the index substitution, $3^{3k-4M}=3^{-M}27^{-j}$,
$(4M-3k)!/(2M-k)!=(M+3j)!/(M+j)!=(M+j+1)_{2j}$, and
$(M-k+1)!(M-k)!=(j+1)!j!$. Hence $\mathcal E_M(y)$ is a polynomial in $y$ of degree $2M-2$. Its leading
coefficient is $1/(M!(M-1)!27^{M-1})$.

\paragraph{Catalan interpolation.}
Set $K_j=\mathfrak c_j/(j+1)$ and let $m$ be an integer with $M\le m\le3M$.
The factors in $(-m+j+1)_{2j}$ run from $j+1-m$ to $3j-m$.
Since $j\le M-1<m$, this product is zero if $m\le3j$. For $3j<m$
there are $2j$ negative factors, giving
$(m-j-1)!/(m-3j-1)!$. Division by $(j+1)!j!27^j$ yields
$K_j\binom{m-j-1}{2j}/27^j$. Since
$\lfloor(m-1)/3\rfloor\le M-1$, summing all nonzero terms gives
\begin{equation}\label{eq:quartic-catalan-samples}
 \mathcal E_M(-m)=3^{2-m}\frac{m \mathfrak c_m}{(m+1)(m+2)}.
\end{equation}
To verify the evaluation, denote the sum with $0\le j\le(m-1)/3$ by
$\mathfrak a_m$ for every $m\ge1$. For fixed $j$, summing over $m$ first gives
$\sum_{m\ge3j+1}\binom{m-j-1}{2j}X^{m-1}=X^{3j}/(1-X)^{2j+1}$.
The Catalan series $K(X)=\sum_{j\ge0}K_j X^j=(1-\sqrt{1-4X})/(2X)$
therefore gives
\begin{align*}
 \sum_{m\ge1}\mathfrak a_mX^{m-1}
 &=\frac1{1-X}K\!\left(\frac{X^3}{27(1-X)^2}\right)\\
 &=\frac{27}{2X^3}\left(1-X-(1-X/3)\sqrt{1-4X/3}\right).
\end{align*}
We used $(1-X)^2-4X^3/27=(1-X/3)^2(1-4X/3)$ and the square root
with constant term one. For $a\ge1$ the coefficient of $X^a$ in
$\sqrt{1-4X/3}$ is $-2K_{a-1}/3^a$. Consequently
$\mathfrak a_m=3^{1-m}(K_{m+1}-K_m)=3^{2-m}m \mathfrak c_m/((m+1)(m+2))$.

Write $\mathcal P_M(m)=\mathcal E_M(-m)$. The consecutive sample values satisfy
$3m(m+3)\mathfrak a_{m+1}=2(2m+1)(m+1)\mathfrak a_m$. Thus the polynomial
$3m(m+3)\mathcal P_M(m+1)-2(2m+1)(m+1)\mathcal P_M(m)$ vanishes for
$m=M,\ldots,3M-1$. Its degree is $2M$, and the difference of its
leading coefficients is $-1/(M!(M-1)!27^{M-1})$. These $2M$ zeros
and its leading coefficient prove the polynomial identity
\[
 3m(m+3)\mathcal P_M(m+1)-2(2m+1)(m+1)\mathcal P_M(m)
 =-\frac{\prod_{a=M}^{3M-1}(m-a)}{M!(M-1)!27^{M-1}}.
\]
Put $m=-r$ and, for positive $r$, define
$W_r=(r+3M-1)!/((r+M-1)!M!(M-1)!27^{M-1})$. The identity becomes
\[
 2(2r-1)(r-1)\mathcal E_M(r)=3r(r-3)\mathcal E_M(r-1)+W_r.
\]
For $r=3$ this gives $20\mathcal E_M(3)=W_3$ because the
factor multiplying $\mathcal E_M(r-1)$ vanishes. For $r\ge3$
put $w_r=3^r/((r-1)(r-2)\mathfrak c_r)$. For $r\ge4$ its successive ratio
is $w_r/w_{r-1}=3r(r-3)/(2(2r-1)(r-1))$. Dividing the preceding
recurrence by $2(2r-1)(r-1)w_r$ and summing, starting at $r=3$,
yields
\[
 \mathcal E_M(M)=w_M\sum_{r=3}^M
           \frac{(r-2)\mathfrak c_{r-1}W_r}{r3^r}.
\]
Here $\mathfrak c_r/(2(2r-1))=\mathfrak c_{r-1}/r$.

\paragraph{Cancellation of the two outer boundaries.}
For $0\le s\le M$ put $u_s=\mathfrak c_s/3^s$ and
$v_s=\binom{3M+s}{2M}$. Since
$W_{s+1}=M\mathfrak c_M v_s/27^{M-1}$ and
$\binom{2M-1}{M}=\mathfrak c_M/2$, equation \eqref{eq:quartic-complete-catalan}
becomes
\[
 \frac{S(M)}{M}=\frac{27g_M}{81^M}-\frac{2\mathfrak c_M}{27^{M-1}}
 \sum_{s=2}^{M-1}(u_{s+1}-u_s)v_s.
\]
In fact $u_{s+1}-u_s=(s-1)u_s/(3(s+1))$. Finite summation by
parts expresses the sum as
$u_Mv_{M-1}-u_2 v_2-\sum_{s=3}^{M-1}u_s(v_s-v_{s-1})$.
Its first term cancels $27g_M/81^M$ exactly since
$v_{M-1}=\binom{4M}{2M}/2$ and $\mathfrak c_M^2\binom{4M}{2M}=g_M$.
The identities $u_1=u_2=2/3$ and
$v_s-v_{s-1}=2Mv_{s-1}/(M+s)$ give
\[
 \frac{S(M)}{M}=\frac{2\mathfrak c_M}{27^{M-1}}\left(
     \frac23v_0+2M\sum_{s=1}^{M-1}\frac{u_s v_{s-1}}{s+M}\right).
\]
Because $v_{s-1}/v_0=\prod_{i=1}^{s-1}(i+3M)/(i+M)$ and
$v_0=\binom{3M}{M}$, this proves \eqref{eq:quartic-complete-gauss}
for $M\ge3$. At $M=1$ both sides equal $8$, and at $M=2$ both equal
$8+43\cdot24/81=560/27$. In fact $\mathcal M(1)=0$, while
$\mathcal M(2)=2/9$ and the right side at $2$ is
$(4\cdot2\cdot6\cdot15/81)(1+6\cdot2/9)=560/27$.

\paragraph{The last digit of the complete prefix.}
For $p>7$ the binomial expansion gives
$\mathfrak c_p\binom{3p}{p}\equiv6(1-8p^3B/3)\bmod p^4$.
For clarity, $\binom{ap}{p}/a=\prod_{i=1}^{p-1}(1+(a-1)p/i)$.
In its logarithm the first two terms are $(a-1)pH_{p-1}$ and
$-(a-1)^2p^2H_{p-1}^{(2)}/2$, where
$H_j^{(r)}=\sum_{i=1}^j i^{-r}$. Terms of logarithmic order $i\ge4$
vanish modulo $p^4$ since $i-v_p(i)\ge4$ for $p\ge11$.
The cubic term vanishes modulo
$p^4$ since $H_{p-1}^{(3)}\equiv0\bmod p$ by pairing $i,p-i$.
The classical harmonic congruences
$H_{p-1}\equiv-p^2B/3\bmod p^3$ and
$H_{p-1}^{(2)}\equiv2pB/3\bmod p^2$, from Glaisher's congruence~\cite[Eq.~(1.2)]{ZZW} and the pairing
$2H_{p-1}\equiv-pH_{p-1}^{(2)}\bmod p^3$, give $\binom{ap}{p}/a\equiv
1-a(a-1)p^3B/3\bmod p^4$. Indeed the logarithmic coefficient is
$-((a-1)+(a-1)^2)B/3$ and its square contributes only in order six.
Taking $a=2,3$ gives $-(2+6)B/3=-8B/3$.
Also $27^{p-1}=(1+pq)^3$ as integers.
After division of \eqref{eq:quartic-complete-gauss} by $8p$ the
proposed right side becomes $1+(52/27)p^3B\bmod p^4$. Moving the
known factors to that side gives
\[
 1+3p\mathcal M(p)\equiv(1+pq)^3\bigl(1+(124/27)p^3B\bigr)\pmod{p^4}.
\]
Subtracting $1$ and dividing by $3p$ proves
\eqref{eq:quartic-complete-gauss-target}.
\end{proof}

\subsection{Evaluation of the fifth-power congruence at every prime}
\label{sec:quartic-complete-wz-five}
The complete sum at base $81$ is evaluated modulo $p^5$ at height one by a terminating transformation and Saalsch\"utz summation. The all-height and all-multiplier forms then follow from the reduction in Section~\ref{sec:endpoints-new}.

\begin{theorem}\label{th:quartic-complete-wz-five}
For every prime $p>7$, with $g_k=(4k)!/(k!)^4$, one has
\begin{equation}\label{eq:quartic-complete-wz-five}
 S(p)=\sum_{k=0}^{p-1}(35k+8)g_k/81^k
   \equiv 8p+\frac{416}{27}p^4\mathcal B_{p-3}\pmod {p^5}.
\end{equation}
\end{theorem}

\begin{proof}
Fix $p>7$ and put $t=\lfloor p/3\rfloor$, $B=\mathcal B_{p-3}$ and
$\mathfrak c_j=\binom{2j}{j}$. The rising factorial is denoted by $(a)_j$ as
in Section~\ref{sec:quartic-inverse-wz-half}. Define
\[
 \mathcal F_p(x)=\sum_{s=0}^{p-1}\frac{\mathfrak c_s}{3^s}\frac{(3x)_s}{(1+x)_s},
 \qquad \mathcal T_p(x)=(1+x)_{p-1}\mathcal F_p(x).
\]
Since $(3p)_s/(1+p)_s=(3p/(s+p))\prod_{i=1}^{s-1}(i+3p)/(i+p)$
for $s\ge1$, the factor $1+3p\mathcal M(p)$ in
\eqref{eq:quartic-complete-gauss} is $\mathcal F_p(p)$. Multiplication by the
common denominator shows that $\mathcal T_p$ is a polynomial of degree at
most $p-1$. Its $s$th term is
$\mathfrak c_s(3x)_s(1+x+s)_{p-1-s}/3^s$. We first interpolate this polynomial.

\paragraph{All interpolation nodes, including the integer poles.}
For $n\ge0$ put
\[
 d_n=[z^n](1+z)^{2n/3}(1+4z/3)^{-1/2}.
\]
At $x=-n/3$, $0\le n\le p-1$, the polynomial summands with $s>n$
contain the zero factor $(-n)_s$. For $0\le s\le n$ factor off
$(1+2n/3)_{p-1-n}$ and use $(-n)_s=(-1)^s n!/(n-s)!$. This gives
\begin{align*}
 \mathcal T_p(-n/3)&=n!(1+2n/3)_{p-1-n}
      \sum_{s=0}^n \binom{2n/3}{n-s}\frac{(-1)^s \mathfrak c_s}{3^s}\\
 &=n!(1+2n/3)_{p-1-n}d_n.
\end{align*}
The calculation uses polynomial terms even at the integers where the
rational presentation of $\mathcal F_p$ has a denominator zero. Explicitly,
$(1-n/3+s)_{n-s}=(n-s)!\binom{2n/3}{n-s}$ and
$[z^s](1+4z/3)^{-1/2}=(-1)^s \mathfrak c_s/3^s$. No factor vanishing at
a node was divided out.

To evaluate $d_n$, let $\eta=z/(1+z)^{2/3}$ and take the unique inverse
series $z=z(\eta)$ with linear coefficient one. Put
$\phi(z)=(1+z)^{2/3}$ and $\psi(z)=(1+4z/3)^{-1/2}$.
The change of variables in formal coefficient extraction gives
\[
 \sum_{n\ge0} d_n \eta^n
 =\frac{\psi(z)}{1-z\phi'(z)/\phi(z)}
 =\frac{3(1+z)}{(3+z)\sqrt{1+4z/3}}
 =\left(1+\frac{4\eta^3}{27}\right)^{-1/2}.
\]
Indeed the coefficient of $\eta^n$ in the first quotient is its formal
residue after multiplication by $d\eta/\eta^{n+1}$. Since
$d\eta/\eta=(1-z\phi'(z)/\phi(z))dz/z$, this residue is
$[z^n]\psi(z)\phi(z)^n$. For the last equality square both sides,
use $(z+3)^2(4z+3)=27(1+z)^2+4z^3$, and compare constant terms.
The binomial series now gives $d_n=0$ for $3\nmid n$ and
$d_{3m}=(-1)^m\mathfrak c_m/27^m$. Consequently the only nonzero nodes are
\[
 \mathcal T_p(-m)=\frac{(-1)^m(3m)!(p-1-m)!}{(m!)^2 27^m}
               \qquad(0\le m\le t).
\]

Use Lagrange interpolation on the nodes $n=0,\ldots,p-1$ for the
polynomial $\mathcal T_p(-n/3)$, evaluated at $n=-3p$. For the weight at $n=j$ compute
\[
 \prod_{\substack{0\le i<p\\ i\ne j}}\frac{-3p-i}{j-i}
 =\frac{(-1)^{p-1}(3p)_p}{(3p+j)(-1)^{p-1-j}j!(p-1-j)!}
 =\frac{(-1)^j(3p)_p}{(3p+j)j!(p-1-j)!}.
\]
At $j=3m$ its sign cancels
the sign of $\mathcal T_p(-m)$. After dividing the result by $(1+p)_{p-1}$,
we obtain
\[
 \mathcal F_p(p)=\frac{(3p)_p}{3(1+p)_{p-1}}
 \sum_{m=0}^t\frac{(p-1-m)!}{(p-1-3m)!(m!)^2\,27^m(p+m)}.
\]
The identities $(1-p)_{3m}/(1-p)_m=(p-1-m)!/(p-1-3m)!$ and
$(p)_m/(1+p)_m=p/(p+m)$ convert this to
\begin{align}
 \mathcal F_p(p)&=\frac{\binom{4p}{p}}{2\binom{2p}{p}}\,Y_p,
                         \label{eq:quartic-complete-cubic-interpolation}\\
 Y_p&=\sum_{j=0}^t
 \frac{(-t)_j(t+1-2p/3)_j(1-p/3)_j(p)_j}
      {(1-p)_j(1+p)_j(1)_j\,j!}.\nonumber
\end{align}
Indeed the three factors in $3^{-3j}(1-p)_{3j}$ have parameters
$(1-p)/3,(2-p)/3,(3-p)/3$. The first two, in some order, are
$-t$ and $t+1-2p/3$ in both residue classes modulo three. The
remaining prefactor is
\[
 \frac{(3p)_p}{3p(1+p)_{p-1}}
 =\frac{(4p-1)!p!}{(3p)!(2p-1)!}
 =\frac{\binom{4p}{p}}{2\binom{2p}{p}}.
\]
This calculation takes place in $\Q$, including the cancellation of
$p$ in the term $m=0$. In $Y_p$ the denominators are units because
$0\le j\le t<p$.

\paragraph{Reduction to a finite summation of Pfaff and Saalsch\"utz.}
Let $u,v$ be the two roots of $X^2-X/3-8/9$ in a splitting field
over $\Q_p$, so $u+v=1/3$ and $uv=-8/9$. Both are integral over
$\Z_p$ since the polynomial is monic with integral coefficients. For $1\le i\le t$ we
have the exact polynomial identity
\[
 (i+ux)(i+vx)(i-x/3)-i(i-x)(i+x)=8x^3/27.
\]
All the constant denominators $i$ are units at $p$. At $x=p$ this
identity shows that replacing
$(1-p)_j(1+p)_j(1)_j/(1-p/3)_j$ in the denominator by
$(1+up)_j(1+vp)_j$ changes each unit factor only modulo $p^3$.
Every nonconstant summand in $Y_p$ contains $p$ from $(p)_j$.
Thus the replacement preserves $Y_p\bmod p^4$. All products of the
pairs involving $u,v$ are rational with $p$-integral coefficients,
including at $p=11$ where the roots coincide modulo $p$.

The Pfaff--Saalsch\"utz formula \cite[Eq.~16.4.3]{DLMF} states that, for a nonnegative integer $m$,
\begin{equation}\label{eq:quartic-terminating-saalschutz}
 \sum_{j=0}^m\frac{(-m)_j(a)_j(b)_j}{(c)_j(d)_j j!}
 =\frac{(c-a)_m(c-b)_m}{(c)_m(c-a-b)_m},
 \qquad d=1+a+b-c-m.
\end{equation}
One first proves $\sum_{j=0}^m(-1)^j\binom mj(A)_j/(C)_j
=(C-A)_m/(C)_m$ by induction. Pascal's identity expresses the sum at
$m+1$ as the sum at $m$ minus $A/C$ times that sum with both
parameters increased by one. The inductive values differ by the
factor $1-A/(C+m)$, giving the asserted expression at $m+1$.
Next expand $(a)_j/(c)_j$ in the left side of
\eqref{eq:quartic-terminating-saalschutz} as
$\sum_{i=0}^j(-1)^i\binom ji(c-a)_i/(c)_i$ by the identity just proved.
Switch the two finite sums. At fixed $i$ the inner sum, after taking
out $\binom mi(b)_i/(d)_i$, is
$\sum_{l=0}^{m-i}(-1)^l\binom{m-i}{l}(b+i)_l/(d+i)_l
=(d-b)_{m-i}/(d+i)_{m-i}$.
Now $(d)_i(d+i)_{m-i}=(d)_m$ and
$(d-b)_{m-i}=(-1)^{m-i}(c-a)_m/(c-a)_i$.
The remaining sum is therefore
$(-1)^m(c-a)_m/(d)_m$ times
$\sum_{i=0}^m(-1)^i\binom mi(b)_i/(c)_i=(c-b)_m/(c)_m$.
Using $(d)_m=(-1)^m(c-a-b)_m$ proves
\eqref{eq:quartic-terminating-saalschutz} as a rational identity.

Apply it with $m=t$, $a=t+1-2p/3$, $b=p$ and $c=1+up$.
Then $d=1+(1/3-u)p=1+vp$. The other arguments are
$c-a=-t+(1-v)p$, $c-b=1+(u-1)p$ and $c-a-b=-t-vp$.
Thus the denominator factors reduce to the nonzero integers
$1,\ldots,t$ or $-t,\ldots,-1$ modulo the maximal ideal. Reversing
the order in $(-t+z)_t=(-1)^t(1-z)_t$ cancels the two signs.
The resulting evaluation is
\[
 Y_p\equiv\prod_{i=1}^t
 \frac{(1+(u-1)p/i)(1+(v-1)p/i)}{(1+up/i)(1+vp/i)}\pmod {p^4}.
\]
Write $H_j^{(r)}=\sum_{i=1}^j i^{-r}$ and $H_j=H_j^{(1)}$.
For $r=1,2,3$ the numbers
$(u-1)^r+(v-1)^r-u^r-v^r$ are respectively
$-2,4/3,-20/3$. To see the third value, use
$u^2+v^2=(u+v)^2-2uv=17/9$, which gives
$-3(17/9)+3(1/3)-2=-20/3$.
All unit factors lie in $1+p\mathbb Z_p$ after forming symmetric
pairs. The logarithmic term of order $k$ is
$(-1)^{k-1}p^k((u-1)^k+(v-1)^k-u^k-v^k)H_t^{(k)}/k$.
For $k\ge4$ its valuation is at least $k-v_p(k)\ge4$, so the
first three terms give
\begin{equation}\label{eq:quartic-complete-third-harmonics}
 \log Y_p\equiv-2pH_t-\tfrac23p^2H_t^{(2)}-
                 \tfrac{20}{9}p^3H_t^{(3)}\pmod {p^4}.
\end{equation}

\paragraph{The harmonic sums at the third.}
The following identity holds in $\mathbb Q$:
\begin{equation}\label{eq:quartic-complete-third-product-wz}
 3^{p-1}\prod_{i=1}^{p-1}\left(1-\frac p{3i}\right)
 =\prod_{i=1}^{t}\left(1-\frac{2p}{3i}\right).
\end{equation}
Indeed the numerator on the left, after cancelling the powers of
three, consists of the integers $3i-p$. The $t$ negative ones are
$-(p-3j)$, $1\le j\le t$. The $t$ ones above $p$ are $2p-3j$,
$1\le j\le t$, by putting $i=p-j$. Among $1,\ldots,p-1$, the
absolute values of the negative factors have residue $p\bmod3$, and
the remaining positive factors below $p$ have residue $-p\bmod3$.
They are all distinct, and account for the $p-1-t$ numbers in that
interval prime to three. Cancelling those factors from $(p-1)!$
leaves $(-1)^t\prod_{j=1}^t(2p-3j)/(3j)$, the right side.

Put $L=\log(3^{p-1})$. Taking logarithms of
\eqref{eq:quartic-complete-third-product-wz}, multiplying by three
gives a short-product logarithm
$-2pH_t-(2/3)p^2H_t^{(2)}-(8/27)p^3H_t^{(3)}$ modulo $p^4$.
Subtracting this from \eqref{eq:quartic-complete-third-harmonics}
changes the cubic coefficient to $-20/9+8/27=-52/27$. Therefore
\[
 \log Y_p-3L\equiv
   3\sum_{i=1}^{p-1}\log(1-p/(3i))-
                  \tfrac{52}{27}p^3H_t^{(3)}\pmod {p^4}.
\]
The harmonic congruences used in
Proposition~\ref{prop:quartic-complete-gauss} yield
\[
 \sum_{i=1}^{p-1}\log(1-p/(3i))
 \equiv-\tfrac p3H_{p-1}-\tfrac{p^2}{18}H_{p-1}^{(2)}
             -\tfrac{p^3}{81}H_{p-1}^{(3)}
 \equiv\tfrac{2}{27}p^3 B\pmod {p^4}.
\]
To calculate the shorter cubic sum, let $b=p-3$. Fermat's theorem
and the power-sum formula imply
$H_t^{(3)}\equiv (\mathcal B_b(t+1)-\mathcal B_b)/b\bmod p$,
where $\mathcal B_b(X)$ is the $b$th Bernoulli polynomial with
$\mathcal B_1=-1/2$. The possible values of $t+1$ modulo $p$ are
$1/3$ and $2/3$. As $b$ is even, reflection and multiplication of the
Bernoulli polynomials give
\[
 \mathcal B_b(1/3)=\mathcal B_b(2/3)
       =\frac{3^{1-b}-1}{2}\mathcal B_b\equiv13B\pmod p.
\]
Indeed the multiplication identity at $0$ says
$\sum_{j=0}^2\mathcal B_b(j/3)=3^{1-b}\mathcal B_b$, and follows
by summing $ue^{ju/3}/(e^u-1)$ over $j$. Since $b\equiv-3\bmod p$,
we get $H_t^{(3)}\equiv(13-1)B/(-3)=-4B\bmod p$.
The total cubic coefficient is $3(2/27)+4(52/27)=214/27$. Thus
\[
 \log Y_p\equiv 3L+\tfrac{214}{27}p^3 B\pmod {p^4},\qquad
 Y_p\equiv27^{p-1}\bigl(1+\tfrac{214}{27}p^3 B\bigr)\pmod {p^4}.
\]

Finally \eqref{eq:quartic-complete-gauss} and
\eqref{eq:quartic-complete-cubic-interpolation} give
$S(p)=2p\binom{3p}{p}\binom{4p}{p}Y_p/(3\cdot27^{p-1})$.
The product expansion
$\binom{ap}{p}/a\equiv1-a(a-1)p^3B/3\bmod p^4$, proved in the
preceding proposition, gives
$\binom{3p}{p}\binom{4p}{p}\equiv12(1-6p^3B)\bmod p^4$.
Multiplication yields
$S(p)\equiv8p(1+(214/27-6)p^3B)\bmod p^5$.
Since $8(214/27-6)=416/27$, this is
\eqref{eq:quartic-complete-wz-five}.
\end{proof}

\begin{corollary}[One further digit of the complete sum]
\label{cor:quartic-complete-wz-six}
Let $p>7$ be prime, $t=\lfloor p/3\rfloor$, and write
$H_n^{(r)}=\sum_{j=1}^n j^{-r}$, $H_n=H_n^{(1)}$. Define the ordered
double harmonic sum $H_n(1,3)=\sum_{1\le i<j\le n}1/(ij^3)$.
With $S(p)$ as in Theorem~\ref{th:quartic-complete-wz-five}, one has
\begin{equation}\label{eq:quartic-complete-wz-six}
 S(p)\equiv 8p\left(1+\frac{52}{3}pH_{p-1}
      -\frac{52}{27}p^3H_t^{(3)}
      -\frac{p^4}{27}\bigl(68H_t^{(4)}+32H_t(1,3)\bigr)\right)
           \pmod {p^6}.
\end{equation}
\end{corollary}

\begin{proof}
Retain $Y_p,u,v$ from \eqref{eq:quartic-complete-cubic-interpolation}
and put $Y_p^*=\prod_{i=1}^t
(i+(u-1)p)(i+(v-1)p)/((i+up)(i+vp))$. To compute the signed
error of the finite summation, use its summand before evaluation by
\eqref{eq:quartic-terminating-saalschutz}. The ratio of the original
$j$th summand to that summand, for $1\le j\le t$, is exactly
\[
 \prod_{i=1}^j\frac{(i+up)(i+vp)(i-p/3)}{i(i-p)(i+p)}
 =\prod_{i=1}^j\left(1+\frac{8p^3}{27i(i-p)(i+p)}\right)
 \equiv 1+\frac{8p^3}{27}H_j^{(3)}\pmod {p^5}.
\]
For this quotient the factors involving $u,v$ are units. To avoid
any cancellation of possible zero numerators it suffices to read the
display as a multiplication of each replacement summand by its
explicit factor. Modulo $p^2$ the replacement summand is
$p(-t)_j(t+1)_j/(j(j!)^2)$, because $(p)_j\equiv p(j-1)!\bmod p^2$
and all the other factors can be reduced modulo $p$. Define, for
$n\ge0$, $c_{n,j}=(-1)^j\binom nj\binom{n+j}j$ when $0\le j\le n$,
and set
\[
 R_n=\sum_{j=1}^n c_{n,j}H_j^{(3)}/j.
\]
It follows that $Y_p-Y_p^*\equiv(8/27)p^4R_t\bmod p^5$.

We give an exact evaluation of $R_n$. For $n\ge1$ set
$w_j=(-n)_j(n)_j/(j!)^2=n c_{n,j}/(n+j)$ when $0\le j\le n$,
and $w_{n+1}=0$. The ratio $c_{n-1,j}/c_{n,j}=(n-j)/(n+j)$
(with the shorter sum extended by zero) gives
\[
 R_n-R_{n-1}=\frac2n\sum_{j=1}^n w_j H_j^{(3)}.
\]
Since $w_{j+1}/w_j=(j^2-n^2)/(j+1)^2$, the quantities
$V_j=-j^2w_j/n^2$ satisfy $V_{j+1}-V_j=w_j$ through $j=n$.
Thus $\sum_{j=i}^n w_j=i^2w_i/n^2$. Interchanging two finite sums now gives
$\sum_{j=1}^n w_j H_j^{(3)}=n^{-2}\sum_{i=1}^n w_i/i$.
To evaluate the latter sum, use the rational identity
\[
 1+\sum_{j=1}^n\frac{x\,c_{n,j}}{x+j}
      =\prod_{j=1}^n\frac{j-x}{j+x}.
\]
Both sides have residue $-j c_{n,j}$ at $x=-j$. Indeed the residue of
the product is $(n+j)!/(j!(-1)^{j-1}(j-1)!(n-j)!)$.
Their difference is therefore a bounded polynomial which vanishes at
$x=0$. The derivative at $0$ gives $\sum_{j=1}^n c_{n,j}/j=-2H_n$.
Evaluation at $x=n$ gives $\sum_{j=1}^n c_{n,j}/(n+j)=-1/n$.
Subtracting these equalities yields $\sum_{i=1}^n w_i/i=-2H_n+1/n$.
Consequently $R_n-R_{n-1}=-4H_n/n^3+2/n^4$. Summing these differences
and separating the terms with equal indices gives
\[
 R_n=-4H_n(1,3)-2H_n^{(4)}.
\]

The logarithm of $Y_p/Y_p^*$ is congruent to $(8/27)p^4R_t\bmod p^5$,
since $Y_p^*\equiv1\bmod p$. Indeed
$\log(Y_p/Y_p^*)=\log(1+(Y_p-Y_p^*)/Y_p^*)$, whose terms starting
with the square have valuation at least eight. The coefficient at $p^4H_t^{(4)}$ in
$\log Y_p^*$ is $-56/27$. Indeed $u^3+v^3=25/27$, and
\[
 (u-1)^4+(v-1)^4-u^4-v^4
 =-4(25/27)+6(17/9)-4/3+2=224/27.
\]
Adding the contribution from $R_t$ to that fourth coefficient and
retaining the first three from \eqref{eq:quartic-complete-third-harmonics}
therefore gives
\[
 \log Y_p\equiv-2pH_t-\tfrac23p^2H_t^{(2)}-
      \tfrac{20}{9}p^3H_t^{(3)}-\tfrac83p^4H_t^{(4)}-
      \tfrac{32}{27}p^4H_t(1,3)\pmod {p^5}.
\]

Now use \eqref{eq:quartic-complete-third-product-wz}. The coefficient
at $p^4H_t^{(4)}$ in $3\sum_{i=1}^{t}\log(1-2p/(3i))$ is $-4/27$.
Thus, after subtracting $3\log(3^{p-1})$, the contributions from the
shorter sums are $-(52/27)p^3 H_t^{(3)}$ and
$-(p^4/27)(68H_t^{(4)}+32H_t(1,3))$, in addition to
$3\sum_{i=1}^{p-1}\log(1-p/(3i))$ from the longer sum.
The other factors of $S(p)/(8p)$ contribute
$\log(\binom{3p}{p}\binom{4p}{p}/12)
=\sum_{i=1}^{p-1}(\log(1+2p/i)+\log(1+3p/i))$.
After combining the three logarithms, the first two longer terms are
$4pH_{p-1}-(20/3)p^2H_{p-1}^{(2)}$. The two coefficients are
$2+3-3/3=4$ and $-(2^2+3^2+3/9)/2=-20/3$.
All terms of order $j\ge5$ have valuation at least $j-v_p(j)\ge5$.
The longer terms of orders
three and four vanish modulo $p^5$. In fact $H_{p-1}^{(4)}\equiv0\bmod p$
by summing fourth inverse powers over $\mathbb F_p^\times$.
Pairing $i$ and $p-i$ gives
$2H_{p-1}^{(3)}\equiv-3pH_{p-1}^{(4)}\equiv0\bmod p^2$.
The same pairing for the first power gives
$2H_{p-1}\equiv-pH_{p-1}^{(2)}-p^2H_{p-1}^{(3)}-p^3H_{p-1}^{(4)}
\equiv-pH_{p-1}^{(2)}\bmod p^4$. The combined longer contribution
is therefore $(52/3)pH_{p-1}$ modulo $p^5$.

The logarithm of $S(p)/(8p)$ now starts at order $p^3$, so its square
vanishes modulo $p^5$. Exponentiation and multiplication by $8p$
give \eqref{eq:quartic-complete-wz-six}.
\end{proof}

\begin{corollary}[The complete base-$81$ sum at every multiplier and height]
\label{cor:quartic-complete-all-heights}
Let $p>3$ be prime, $g_k=(4k)!/(k!)^4$ and
$S(M)=\sum_{k=0}^{M-1}(35k+8)g_k/81^k$ for $M\ge1$.
With Bernoulli numbers defined by
$t/(e^t-1)=\sum_{j\ge0}\mathcal B_j t^j/j!$, for every integer $n\ge1$
the quotient below belongs to $\mathbb Z_p$ and satisfies
\begin{equation}\label{eq:proved-complete-all-multipliers}
 \frac{S(pn)-pS(n)}{p^4n^4 g_n\,81^{-n}}
 \equiv 52\mathcal B_{p-3}\pmod p .
\end{equation}
For every integer $a\ge1$,
\begin{equation}\label{eq:proved-complete-all-heights}
 \frac{S(p^a)}{p^a}\equiv
 8+\frac{416}{27}p^3\mathcal B_{p-3}\pmod {p^4}.
\end{equation}
These are the complete-sum assertions of
\cite[Conjecture~29(ii)]{SunOpen2019} and \cite[Conjecture~5.3]{ZWSun}.
For $p>7$, the extra digit in Corollary~\ref{cor:quartic-complete-wz-six}
also persists at every positive height. More precisely, with
$t=\lfloor p/3\rfloor$ and its harmonic notation one has
\begin{align}
 \frac{S(p^a)}{p^a}
 &\equiv 8\bigg(1+\frac{52}{3}pH_{p-1}
             -\frac{52}{27}p^3H_t^{(3)}\notag\\
 &\hspace{25mm}-\frac{p^4}{27}
             \big(68H_t^{(4)}+32H_t(1,3)\big)\bigg)
                         \pmod {p^5}\qquad (a\ge1).
 \label{eq:proved-sixth-all-heights}
\end{align}
\end{corollary}
\begin{proof}
For $p>7$ the height-one identity of Theorem~\ref{th:quartic-complete-wz-five}
is condition (2) of Proposition~\ref{prop:equiv-mult}. Its condition (1)
holds by Theorem~\ref{th:exact81}, proving
\eqref{eq:proved-complete-all-multipliers}, including cases where $p\mid n g_n$.
For $p=5,7$ use the multiplier evaluation in
Section~\ref{sec:exceptional-bernoulli-digits}. At these two primes
the pure-power conclusion \eqref{eq:proved-complete-all-heights}
also follows independently from Section~\ref{sec:small-81-lattice}.
At $m=0$ its block values are $383\bmod625$ and $1723\bmod2401$,
respectively. The correction $(416/27)\mathcal B_{p-3}$ reduces to
$3\bmod5$ and $5\bmod7$, so the predicted values are precisely
$8+3\cdot125$ and $8+5\cdot343$.
At $n=1$ we have $S(1)=8$ and $g_1/81=24/81=8/27$.
Thus $S(p)\equiv 8p+(416/27)p^4\mathcal B_{p-3}\bmod p^5$,
giving \eqref{eq:proved-complete-all-heights} for $a=1$.
For $a\ge2$ insert $n=p^{a-1}$ into
\eqref{eq:proved-complete-all-multipliers}. The numerator is divisible
by $p^{4a}g_{p^{a-1}}$ in $\mathbb Z_p$. Hence
\[
 \frac{S(p^a)}{p^a}-\frac{S(p^{a-1})}{p^{a-1}}
 \in p^{3a}\mathbb Z_p\subseteq p^4\mathbb Z_p .
\]
Induction gives the assertion for every positive height.
In fact, let $M\ge1$ be arbitrary. Legendre's identity
$v_p((pM)!)=M+v_p(M!)$ gives $v_p(g_{pM})=v_p(g_M)$.
The same computation at $n=Mp^{a-1}$, for $a\ge2$, gives
\[
 \frac{S(Mp^a)}{p^a}-\frac{S(Mp^{a-1})}{p^{a-1}}
 \in p^{3a} M^4g_M\mathbb Z_p .
\]
On summing over heights, $S(Mp^a)/p^a$ is therefore congruent to
$S(Mp)/p$ modulo $p^6M^4g_M$ for every $a\ge1$.
At $M=1$ divide \eqref{eq:quartic-complete-wz-six} by $p$ to obtain
\eqref{eq:proved-sixth-all-heights}.
\end{proof}

\newpage
\section*{Code and reproducibility}
The computational archive~\cite{Certificates} is available at
\mbox{\doi{10.5281/zenodo.24996866}}.
It covers this paper and its companion~\cite{SDT}.
The sources and data for the present article are in \texttt{Paper\_II/repro}
and \texttt{Paper\_II/GPU}. The directory \texttt{Independent} contains
additional calculations from the defining sums and rational functions.
The file \texttt{CHECKS.csv} at the root associates each numbered check
with the corresponding part of the paper, the script and its arguments.

\smallskip\noindent\emph{Reproducing the calculations.}
From the extracted directory, \verb|python verify.py --quick| runs four
checks using only the Python standard library. For all 50 checks of
the two articles, use Python~3.12, run
\verb|python -m pip install -r requirements.txt| and then
\verb|python verify.py --extended|. The latter command verifies the
SHA-256 digests, runs the scripts in separate temporary copies and
compares their outputs with the transcripts in \texttt{expected}.
The full suite runs on a CPU. The CUDA sources and tables document the
separate GPU calculations.

\smallskip\noindent\emph{Descent and specialization.}
Run \verb|python verify.py --only 18 41 46|
to examine three calculations for Theorem~\ref{th:euler-cusp}. Check~18 verifies 29 rational identities and specializations
from Section~\ref{sec:base81exact} and the comparison at $\tau=2$.
Check~46 divides the columns of $\mathsf G_2$ by $t,t^2,t^3$ at
$y=-1-t$ and checks regularity at $t=0$. In the notation of the proof,
$\mathsf g_2/t=-1$ and $(a_2/t)|_{t=0}=-3/8$. Thus the triangular
matrix $C(0)$ has determinant $(-1)^3(-3/8)^3=27/512$.
Check~41 independently computes both sides of $Q_{648}(0)=45Q_{-8}(0)$
at the nine prime powers listed in Section~\ref{sec:offsets}.
These congruences test the specialization at finite precision.
The proof of the vanishing at the pole uses the divisibility in the
completed ring established in Theorem~\ref{th:euler-cusp}.

\smallskip\noindent\emph{Finite sums and certificates.}
Checks~17 and~48 reproduce the calculations of Section~\ref{sec:numerics},
including both height-one evaluations at each of 166 primes.
Checks~19--21 and~42 cover height expansions, terminating sums,
the exceptional half sums and their behaviour at higher levels. Check~49 reconstructs
100 base-81 certificates modulo $p^{40}$ and 20 control records
by interpolating complete prefix sums. Checks~22 and~23 treat $5$ and $7$, and check~24 treats $3$. Checks~25--28 and~47 treat the integer
prefixes, binary offsets and isogeny identities.
Checks~29--31 reproduce the prime-field calculation, lifted classes
and exceptional values at 149 and 241. Check~38 independently
recomputes all $1{,}562$ residues at bases 81 and 648. For the larger
table of $9{,}591$ rows, check~39 verifies coverage and the stated
congruences in every row and recomputes the factorial sums at 303
selected primes.

Check~40 examines the interval data of Appendix~\ref{app:transformations}.
Checks~43--45 and~50 test boundary terms, interpolation and reflections.
For Appendix~\ref{sec:reflection-and-trace}, checks~32--35 cover the
finite summation identities, reflected boundary and harmonic refinement.
In particular, check~34 evaluates the original quartic sum modulo $p^6$
at all 299 primes $11\le p\le1999$. The finite checks have the ranges
and precisions stated here. The general evaluations follow from the
identities proved in the text.


\begin{thebibliography}{99}

\bibitem{Sun} Z.-H. Sun, \emph{New conjectures involving binomial coefficients and Ap\'ery-like numbers}, preprint, 2021. \arxiv{2111.04538v2}.

\bibitem{SDT} S. Pineda Montoya, \emph{Stationary digit transfer for factorial ratios and supercongruences at double Hasse roots}, manuscript, version~7, 9 December 2026.

\bibitem{ZWSun} Z.-W. Sun, \emph{Super congruences and Euler numbers}, Sci. China Math. \textbf{54} (2011), no.~12, 2509--2535. \doi{10.1007/s11425-011-4302-x}.

\bibitem{SunSplit} Z.-H. Sun, \emph{Congruences involving the products of three binomial coefficients II}, preprint, 2026. \arxiv{2611.16834v1}.

\bibitem{OZ} R. Osburn and W. Zudilin, \emph{On the (K.2) supercongruence of Van Hamme}, J. Math. Anal. Appl. \textbf{433} (2016), no.~1, 706--711. \doi{10.1016/j.jmaa.2015.08.009}.

\bibitem{Five} S. Pineda Montoya, \emph{Five binomial parameters of discriminant seven and a Cartier calculation on the Klein quartic}, unpublished research manuscript, 29 November 2026.

\bibitem{Chisholm} S. Chisholm, A. Deines, L. Long, G. Nebe and H. Swisher, \emph{$p$-adic analogues of Ramanujan type formulas for $1/\pi$}, Mathematics \textbf{1} (2013), no.~1, 9--30. \doi{10.3390/math1010009}.

\bibitem{ZZW} W. Zhang, Y. Zhang and J. Wu, \emph{A Ramanujan-type supercongruence related to harmonic numbers}, AIMS Math. \textbf{10} (2025), 11444--11464. \doi{10.3934/math.2025521}.

\bibitem{Swisher} H. Swisher, \emph{On the supercongruence conjectures of van Hamme}, Res. Math. Sci. \textbf{2} (2015), Art.~18. \doi{10.1186/s40687-015-0037-6}.

\bibitem{GuoZudilin} V.~J.~W. Guo and W. Zudilin, \emph{Dwork-type supercongruences through a creative $q$-microscope}, J. Combin. Theory Ser. A \textbf{178} (2021), Paper No.~105362. \doi{10.1016/j.jcta.2020.105362}.

\bibitem{SunII} Z.-H. Sun, \emph{Congruences concerning Legendre polynomials II}, J. Number Theory \textbf{133} (2013), 1950--1976. \doi{10.1016/j.jnt.2012.11.004}.

\bibitem{SunYeSplit} Z.-H. Sun and D. Ye, \emph{Supercongruences involving products of three binomial coefficients via Beukers' method}, Results Math. \textbf{80} (2025), no.~5, Paper No.~143. \doi{10.1007/s00025-025-02451-0}. Theorem numbers refer to the preprint \emph{Supercongruences via Beukers' method}, \arxiv{2408.09776v4}.

\bibitem{R11} S. Pineda Montoya, \emph{Reciprocal weights and cubic moments at CM parameters of discriminants $-3,-4,-7,-8,-19$}, unpublished research manuscript, 30 November 2026.

\bibitem{Counter} S. Pineda Montoya, \emph{Exact counterexamples and uniform corrections for binomial moment congruences}, unpublished research manuscript, 2026.

\bibitem{BerthelotOgus} P. Berthelot and A. Ogus, \emph{Notes on Crystalline Cohomology}, Princeton Univ. Press, Princeton, NJ, 1978; reissued 2015. \doi{10.1515/9781400867318}.

\bibitem{Silverman} J.~H. Silverman, \emph{The Arithmetic of Elliptic Curves}, 2nd ed., Grad. Texts in Math., vol.~106, Springer, Dordrecht, 2009. \doi{10.1007/978-0-387-09494-6}.

\bibitem{SunOpen2019} Z.-W. Sun, \emph{Open conjectures on congruences}, Nanjing Univ. J. Math. Biquarterly \textbf{36} (2019), no.~1, 1--99. \doi{10.3969/j.issn.0469-5097.2019.01.01}.

\bibitem{CXH} Y. Chen, X. Xie and B. He, \emph{On some congruences of certain binomial sums}, Ramanujan J. \textbf{40} (2016), 237--244. \doi{10.1007/s11139-015-9687-7}.

\bibitem{EulerSun} Z.-W. Sun, \emph{A refinement of a congruence result by van Hamme and Mortenson}, Illinois J. Math. \textbf{56} (2012), 967--979. \doi{10.1215/ijm/1391178558}.

\bibitem{SunPi3} Z.-W. Sun, \emph{A new series for $\pi^3$ and related congruences}, Internat. J. Math. \textbf{26} (2015), no.~8, 1550055. \doi{10.1142/S0129167X1550055X}.

\bibitem{LiuTruncated} J.-C. Liu, \emph{Congruences for truncated hypergeometric series \({}_2F_1\)}, Bull. Aust. Math. Soc. \textbf{96} (2017), no.~1, 14--23. \doi{10.1017/S0004972717000181}.

\bibitem{GosperSum} R.~W. Gosper, Jr., \emph{Decision procedure for indefinite hypergeometric summation}, Proc. Natl. Acad. Sci. USA \textbf{75} (1978), no.~1, 40--42. \doi{10.1073/pnas.75.1.40}.

\bibitem{SunHarmonic} Z.-W. Sun, \emph{Series with summands involving harmonic numbers}, \arxiv{2210.07238v9}. Equation numbers refer to this version.

\bibitem{ChebSerre} J.-P. Serre, \emph{Quelques applications du théorème de densité de Chebotarev}, Publ. Math. Inst. Hautes Études Sci. \textbf{54} (1981), 123--201. \doi{10.1007/BF02698692}.

\bibitem{DLMF} NIST Digital Library of Mathematical Functions, Ch.~16, \emph{Generalized Hypergeometric Functions and Meijer $G$-Function}, \url{https://dlmf.nist.gov/16.4.E3}, \url{https://dlmf.nist.gov/16.6.E1} and \url{https://dlmf.nist.gov/16.12.E2}.

\bibitem{GRUpsideDown} J. Guillera and M. Rogers,
\emph{Ramanujan series upside-down},
J. Aust. Math. Soc. \textbf{97} (2014), no.~1, 78--106.
\doi{10.1017/S1446788714000147}. \arxiv{1206.3981v1}.

\bibitem{AuWzSeeds81} K.~C. Au, \emph{Wilf--Zeilberger seeds and non-trivial hypergeometric identities}, J. Symbolic Comput. \textbf{130} (2025), Art.~102421. \doi{10.1016/j.jsc.2025.102421}.

\bibitem{Certificates} S. Pineda Montoya, \emph{Computational Certificates for Stationary Digit Transfer and Supercongruences at Complex Multiplication Parameters}, Zenodo, version~1.0.0, 2026. \mbox{\doi{10.5281/zenodo.24996866}}.

\end{thebibliography}
\end{document}